\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{graphicx,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}

\DeclareMathOperator{\Ran}{Ran}

\title{Electric-field hotspot packing and power channels\\in dielectric media}
\author{Daniel Wang\\\href{mailto:denialk391@gmail.com}{denialk391@gmail.com}\\[0.5em]AI-assisted research manuscript}
\date{13 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We study quantified versions of two questions on field concentration and
power channels posed by Miller and Monticone in OQ14. At a fixed driving
frequency and under a common positive permittivity bound, we construct
arbitrarily many simultaneous localized electric-field peaks in a single
driven field, both in a two-dimensional invariant setting and in finite
three-dimensional dielectrics. We also construct arbitrarily many localized
peaks in a single normalized outgoing mode of a finite smooth dielectric,
with prescribed real part of the complex resonance frequency and an
arbitrarily high quality-factor target. The modal normalization is a
reciprocal-residue normalization.
Its relation to other possible interpretations of the original modal-volume
question requires separate justification.

For a specified channel definition, we construct, for every finite $N$,
an $N$-dimensional counted input space through the same square section
at fixed frequency, material bounds, and thresholds. The construction
applies when the permitted absolute-bypass threshold exceeds the required
passage threshold and when the selected output is the complete outgoing
scattering map, including reflection. Thus the corresponding unrestricted
uniform finiteness assertion fails. The result does not decide stricter
bypass conditions or receiving-only output formulations. These quantified
results do not resolve every interpretation of the original OQ14. The
formal verification and its scope are described in Appendix~\ref{ver:lean}.
\end{abstract}
\clearpage
{\small\linespread{0.92}\selectfont\tableofcontents}
\clearpage
\section{Introduction: concentration and power channels}\label{pr:section}

Diffraction provides familiar scales for focusing and for the number of
spatial patterns communicated through an aperture. Inhomogeneous dielectric
media also support strong near fields and resonant energy storage. Motivated
by OQ14 of Miller and Monticone~\cite[Section 5.6]{millerMonticone2026},
we study two related questions: how many localized electric-field maxima
can a single field produce, and how many independent inputs can carry power
through a prescribed section? Both questions require explicit choices of
normalization, geometric resources, and admissibility conditions.

For the \emph{hotspot} question, we seek finitely many disjoint observation
regions and one field with a large, localized electric-field maximum in each.
A local singularity at a dielectric corner suggests a mechanism,
but a packing theorem also requires a globally admissible field that excites
all regions and retains the peaks after rounding. We distinguish driven
fields, normalized by incoming power, from outgoing resonant modes, for
which a different normalization is required. No fixed fraction of the
total energy is required in each peak.

For the \emph{channel} question, fix a square $D$ in a plane and consider
a linear space of incident fields. Every field in the space must satisfy
three tests: a lower bound on power in selected outputs, a lower bound on
signed power flux through $D$, and an upper bound on the integral of absolute
flux over the rest of the plane. Requiring these inequalities for each basis
vector alone would not control their coherent superpositions. The square is
a measurement section and need not be the only topological route between
input and output.

Figure~\ref{fig:channel-geometry} shows the measurement geometry and the
distinction between flux through the square and flux elsewhere in its plane.
\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(150,65)
  \put(2,45){\makebox(38,6)[l]{\small View of the plane $z=0$}}
  \put(3,7){\framebox(66,37){}}
  \put(26,16){\framebox(20,20){\large $D$}}
  \put(28,10){\makebox(16,5){\scriptsize fixed square}}
  \put(6,37){\makebox(19,5)[l]{\scriptsize $\Pi\setminus D$}}
  \put(4,1){\makebox(65,5)[l]{\scriptsize plane continues beyond frame}}
  \put(78,45){\makebox(70,6)[l]{\small Power accounting}}
  \put(79,37){\vector(1,0){12}}
  \put(76,41){\makebox(21,4){\scriptsize input $a$}}
  \put(92,31){\framebox(26,14){\shortstack{\scriptsize dielectric\\[-1pt]\scriptsize device}}}
  \put(119,37){\vector(1,0){12}}
  \put(131,33){\makebox(18,8)[l]{\shortstack[l]{\scriptsize selected\\[-1pt]\scriptsize output $Ta$}}}
  \put(79,19){\makebox(68,7)[l]{\scriptsize On $D$: signed forward flux}}
  \put(79,11){\makebox(68,7)[l]{\scriptsize Outside $D$: absolute flux}}
  \put(79,3){\makebox(68,7)[l]{\scriptsize Inequalities hold for every $a\in W$}}
\end{picture}
\caption{Schematic of the channel definition. The left panel is a view of
the whole measurement plane, with a fixed square $D$; the outer frame only
marks the drawing boundary. The right panel indicates input--output power
accounting, not a prescribed one-way device geometry. Passage uses signed
flux through $D$, whereas bypass measures the absolute flux on the rest of
the plane. In the counterexample the selected output is the complete
outgoing scattering map, including reflection.}
\label{fig:channel-geometry}
\end{figure}

Across each device family, the driving frequency or the real part of the
resonance frequency, as appropriate, and the material bounds are fixed.
For channels, the square and the thresholds are also fixed. The surrounding
device may grow; the formulation imposes no
positive lower bound on feature size and no uniform upper bound on quality
factor, number of interfaces, or matching complexity. A bound depending on
one of these additional resources addresses a more restricted question.
The precise admissibility and power conventions follow below.

\subsection{Main results and their meaning}
The following summary is informal; the linked statements give the exact
hypotheses and conclusions.
\begin{itemize}
\item \textbf{Driven hotspots.}  Theorem~\ref{hs:packing} gives
  simultaneous peaks in a two-dimensional invariant geometry, with incoming
  power normalized per unit invariant length.  Theorem~\ref{hs:three-packing}
  gives a finite three-dimensional construction driven by one unit-power
  illumination.  In that theorem the observation neighborhoods project into
  a prescribed planar patch; their maxima need not lie on the plane.
\item \textbf{Modal hotspots.}  Theorem~\ref{ms:modal-packing} constructs
  arbitrarily many localized peaks in one normalized outgoing mode of a
  finite smooth dielectric.  The real part of its resonance frequency, its
  quality-factor target and common material bounds can be prescribed. The
  norm is a reciprocal resonance-residue normalization, not an all-space
  positive-energy norm;
  the modal-volume conclusions are stated separately in
  Corollary~\ref{ms:modal-volume}. Equivalence to other possible
  interpretations of the original modal-volume question is not established.
\item \textbf{Unrestricted channels.}  Theorem~\ref{uc:counterexample}
  constructs an $N$-dimensional counted input subspace for every finite
  $N$, while the frequency, material interval, square and thresholds remain
  fixed.  It applies when $0<\eta<\delta$, with the complete outgoing
  scattering map selected.  Thus the proposed uniform finite count, as
  quantified below over these allowed parameters, is false.  This does not
  settle $\delta\leq\eta$, a specified receiving-only output, or fixed total
  device support. These results do not settle the original broad OQ14 for
  every possible interpretation of its undefined thresholds and outputs.
\end{itemize}
For intuition, the channel construction uses a distant radial dielectric
stack to amplify independent local field patterns.  Small dielectric
inclusions turn those patterns into local flux circulation near the square's
edge.  The proof must control both the full self-consistent field and the
absolute flux over the \emph{whole} plane, uniformly over coherent inputs;
a large local field by itself would not establish the conclusion.

\subsection{How to read the argument}
Sections~\ref{hs:section} and~\ref{hs:three-section} develop the driven
hotspot constructions.  Sections~\ref{hs:modal-next-section}
and~\ref{ms:section} treat excitation and normalization of a single
resonant mode.  Section~\ref{ch:section} gives channel bounds that retain an
explicit field resource; the intervening channel sections examine the
passage, control and physical-construction issues.  The unrestricted
counterexample is stated and proved in Section~\ref{uc:section}.
Appendix~\ref{ver:section} separates mathematical results, formal checks
and numerical diagnostics.  A reader interested in the central conclusion
can read this introduction and the theorem statements first, then return to
the supporting estimates.

\subsection{Precise targets and conventions}
The source question does not fix every normalization, threshold, geometric
resource, or interpretation of a mode.  The definitions below make our
choices explicit; they are not quotations of an already quantified theorem.

\begin{assumption}[Ordinary dielectric class]\label{pr:class}
Fix $\omega>0$, $k_0=\omega\sqrt{\eps_0\mu_0}$, and $1<\eps_+<\infty$. Use $e^{-i\omega t}$ and
\begin{equation}\label{pr:maxwell}
 \nabla\times E=i\omega\mu_0H,\qquad
 \nabla\times H=-i\omega\eps_0\eps_r E,
 \qquad 1\leq\eps_r(x)\leq\eps_+.
\end{equation}
The medium is real, scalar, reciprocal and nonmagnetic. There are no impressed interior sources, conductors, gain, or negative permittivities. Each geometry is piecewise smooth with finitely many pieces, but that number and all feature scales can vary. The exterior background is vacuum. Compactly supported three-dimensional dielectric perturbations form the default radiation class. Ideal leads and translationally invariant systems must instead be expressly labeled and supplied with their own exterior/port conventions.
\end{assumption}
The case $\eps_+=1$ is homogeneous and is excluded only from hotspot constructions that need contrast. A broader positive class fixes the \emph{same} $0<\eps_-\leq\eps_r\leq\eps_+$ for every member. Allowing $\eps_-\to0$ is a different target. Tensor permittivity requires separate statements. Losslessness here concerns one frequency; a nondispersive energy interpretation is an additional assumption.

\begin{assumption}[Scattering and power]\label{pr:scattering}
For each device specify a well-posed outgoing Maxwell scattering problem
with incoming and selected outgoing Hilbert spaces
$\mathcal H_{\rm in},\mathcal H_{\rm out}$. Let
$T:\mathcal H_{\rm in}\to\mathcal H_{\rm out}$ be the selected scattering
map. The physical incoming power is $\|a\|^2$ and the selected output
power is $\|Ta\|^2$. The total field depends linearly on $a$, belongs to
$H_{\rm loc}(\operatorname{curl})$, and includes all feedback. The full
scattering map includes reflected and unselected radiation. Thus
$T^*T\leq I$. At any exceptional frequency a finite, unique
limiting-absorption field must be justified separately; adding a freely
chosen trapped mode is forbidden.
\end{assumption}
This assumption is an admissibility condition, not a theorem that arbitrary rough coefficients yield a scattering theory. Radiation channels can be normalized by incoming spherical-wave flux. An ideal waveguide uses its complete propagating-mode power form. Neither convention counts an infinite-power plane wave as a unit-power input.

\begin{definition}[Counted subspaces through one physical section]\label{pr:count}
Fix the square $D=(-L/2,L/2)^2\times\{0\}$, its orientation $+\hat z$, and
$A=L^2$, together with a source-free neighborhood of $\overline D$.
Fix $0<\tau<1$, $\eta>0$ and $\delta\geq0$. For the total fields
$(E_a,H_a)$ corresponding to $a\in\mathcal H_{\rm in}$, write
$S_z(a)=\tfrac12\operatorname{Re}(E_a\times\overline{H_a})\cdot\hat z$
for the normal component of the time-averaged Poynting vector. A linear
subspace $W\subset\mathcal H_{\rm in}$ is counted if \emph{every}
$a\in W$ satisfies
\begin{align}
 \|Ta\|^2&\geq\tau\|a\|^2,\label{pr:transmission}\\
 P_D(a):=\tfrac12\operatorname{Re}\int_D(E_a\times\overline{H_a})\cdot\hat z\,\dd A
 &\geq\eta\|Ta\|^2,\label{pr:passage}\\
 \int_{\{z=0\}\setminus D}|S_z(a)|\,\dd A&\leq\delta\|a\|^2.\label{pr:bypass}
\end{align}
These integrals require legitimate physical traces with integrable flux. Otherwise a specified regularized measurement must replace them, with its own target. No product of arbitrary distributional tangential traces is assumed defined. The passage interpretation is operational; $D$ need not be a sole topological connection.
\end{definition}
Using a square freezes shape. An extension to other fixed Lipschitz sections must list shape constants. In particular one cannot replace $D$ with increasingly long thin sections of equal area while claiming a fixed-section counterexample.

\begin{conjecture}[Primary channel target: DISPROVED as quantified]\label{pr:channel-target}
For fixed parameters in Definition~\ref{pr:count} and Assumptions~\ref{pr:class}--\ref{pr:scattering}, there is a finite bound on $\dim W$ uniform over admissible devices. A stronger target for scaled copies of the same shape is
\begin{equation}\label{pr:area-bound}
 \dim W\leq C(\tau,\eta,\delta,\eps_-/\eps_+,\text{declared shape data})
                 (1+k_0^2\eps_+A).
\end{equation}
Surrounding support, resonator quality factor, matching structures, port number, interface count and minimum feature size are not bounded resources of the area-only conjecture. A theorem depending on any of them must say so.
\end{conjecture}
Finiteness precedes the scaling question; no optimal coefficient is requested. Theorem~\ref{uc:counterexample} disproves this assertion for every fixed $\delta>\eta>0$ when all outgoing radiation is selected. It does not settle a modified assertion with $\delta\leq\eta$ or specified receiving outputs. Fixing total support is also a different problem. Our flux-resource result additionally needs $\delta<\eta\tau$; other parameter values are not silently discarded from the target.

If $W_\tau=\Ran\mathbf1_{[\tau,1]}(T^*T)$ satisfies both passage conditions, a bound on counted subspaces bounds $\dim W_\tau$. Without that hypothesis there may be unrelated efficient channels bypassing $D$. Without compactness, the spectral projection is the definition; a discrete singular-value decomposition is not assumed. Nonzero coupling alone uses no positive threshold and answers a different question.

\begin{definition}[Separate hotspot targets]\label{pr:hotspot-target}
Fix contrast, frequency, a nonempty open patch $\mathcal P$, $N\in\N$, a localization length $\ell>0$ (as small relative to $\lambda_0=2\pi/k_0$ as desired), and a peak target $M>0$. The driven target seeks one admissible medium and one physical unit-power incident field with $N$ disjoint observation neighborhoods in $\mathcal P$, each containing a peak exceeding $M$ and having a controlled boundary below a fixed fraction of its peak. In a two-dimensional reduction power is per invariant length and localized regions are transverse, not finite three-dimensional points. A modal target instead requires a genuine mode and a defined modal normalization, for example the relevant electric-energy integral divided by local electric energy density. A driven monochromatic scattering field has infinite all-space energy and cannot be inserted into that formula.
\end{definition}
No $N$-independent excitation coefficient or nonvanishing fraction of total energy per hotspot is required. Such conditions would define substantially stronger problems.

\subsection{Relation to previous work}
Table~\ref{pr:prior-art} summarizes relevant results and the hypotheses
needed to compare them with the formulations above.
\begin{longtable}{@{}p{.20\textwidth}p{.38\textwidth}p{.35\textwidth}@{}}
\caption{Selected prior work and its relation to the present questions.}\label{pr:prior-art}\\
\toprule Source & Scope & Distinction from the present questions\\\midrule\endfirsthead
\toprule Source & Scope & Distinction from the present questions\\\midrule\endhead
Miller (2023), S2/S12~\cite{miller2023} & Uniform-medium channel counting motivates thickness estimates. S2 labels the nonuniform-index replacement conjectural; S12 distinguishes approximate aperture counting and design-specific Green operators. & A uniform estimate for actual structured interiors, including their total resonant response.\\[4pt]
Kuang et al. (2025), II/E~\cite{kuang2025} & Background Green operators between domains separable by a spherical surface; sizes and separations enter. Power normalization adds source/receiver response factors. & Their Eq.~(1) retains the norms of those factors. Appendix E rejects general monotonicity of singular-value ratios and a step-shaped spectrum assumption.\\[4pt]
Costabel et al. (1999)~\cite{costabel1999} & Piecewise constant positive coefficients on a bounded polyhedral partition; singular parts are linked to scalar transmission problems with stated boundary conditions. & Local singular structure alone does not prove global excitation, outgoing scattering, or simultaneous peaks.\\[4pt]
Zhao et al. (2020)~\cite{zhao2020} & Mode-volume optimization with Maxwell constraints, refractive-index limits, minimum feature constraints and numerical dual bounds; polarization matters. & Numerical feature-size scaling is neither a packing proof nor a channel theorem. Driven fields need a different normalization.\\
\bottomrule
\end{longtable}

Harrach, Lin, and Liu~\cite{harrach2018} establish field localization and
a partial-boundary-data Runge approximation result for Maxwell equations
in bounded domains. Their boundary-input setting differs from the present
open-scattering constructions and their power normalization. Bille-Lauridsen
and M\o rk~\cite{billeLauridsen2026} analyze singularity regularization in
dielectric bowtie geometries using electrostatic and quasinormal-mode
calculations; their local scaling results do not imply simultaneous global
hotspot packing.

The supplied 33-page report~\cite{priorreport} proves a full-vector count with an explicit local field-norm resource, and identifies Bragg amplification, evanescent local flux, and resonant-feedback obstructions. We audit and retain these with their restrictions. Its ENZ slot construction varies both the lower permittivity bound and the section shape; that observation alone excludes it as a counterexample to Conjecture~\ref{pr:channel-target}. We do not claim an independent recertification of every ENZ numerical result.

The supplied HTML notes~\cite{priorhtml} concern invariant slabs and fibers, scalar compact-support scattering, and finite-dimensional formal checks. Their fixed-propagation-constant magnetic variational form is monotone in $\eps^{-1}$ on a common divergence-free domain. Converting that count to a count of all propagation constants at fixed frequency needs additional spectral arguments; the notes themselves flag that step as numerically checked only. Neither a slab count nor such a fiber comparison is a full-device section theorem. The companion file named \texttt{optical\_channel\_bounds.pdf} was absent from the supplied Downloads location. No unprovided Lean or simulation archive was reconstructed or represented as verified.

A targeted search through 17 October 2026 also inspected primary recent work on metawaveguide microrings~\cite{gafsi2025}, singular dielectric cavities~\cite{mao2025}, and multi-plane communication-mode synthesis~\cite{deAngelis2026}. These concern specific confinement or wavefront-synthesis systems. None of the inspected material supplies the all-device fixed-section theorem with the quantifiers above. This is a limited search outcome, not a claim of exhaustive novelty or absence of a solution elsewhere.

\section{Simultaneous driven hotspots in an invariant Maxwell geometry}
\label{hs:section}

Can one finite-power illumination produce many strong, sharply localized
electric-field peaks at once?  We first answer a cross-sectional version
of this question.  The dielectric pattern and the fields are invariant
along one direction, so each peak in the picture represents an infinitely
long ridge.  The three-dimensional construction in
Section~\ref{hs:three-section} removes that invariant direction by a
separate argument.

The mechanism begins with two dielectric regions meeting at a sharp
corner.  At an excited corner, the field can grow without bound even
though its local energy remains finite.  A physical device in our
construction has rounded, smooth interfaces: rounding cuts off this
growth, leaving a finite peak.  The proof chooses the rounding small
enough that this peak is high while the field on a surrounding collar
remains bounded.  Figure~\ref{hs:fig-corner} shows the local geometry;
the full construction places finitely many such neighborhoods in one
device and uses one incident field to excite them all.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(370,128)
\put(24,29){\color{black!20}\rule{35pt}{35pt}}
\put(59,64){\color{black!20}\rule{35pt}{35pt}}
\put(24,29){\framebox(70,70){}}
\put(59,29){\line(0,1){70}}
\put(24,64){\line(1,0){70}}
\put(59,64){\circle{54}}
\put(59,64){\circle*{3}}
\put(11,107){\makebox(100,13){sharp local model}}
\put(27,6){\makebox(64,13){one corner}}
\put(106,77){\vector(-1,-1){34}}
\put(108,77){\makebox(80,12)[l]{observation disk}}
\put(138,64){\vector(-1,0){76}}
\put(141,59){\makebox(100,14)[l]{meeting point}}
\put(250,90){\makebox(110,13)[l]{shaded: dielectric}}
\put(250,69){\makebox(110,13)[l]{white: background}}
\put(250,43){\makebox(110,13)[l]{circle: disk boundary}}
\end{picture}
\caption{Schematic of one sharp two-dimensional checkerboard neighborhood.
Two opposite dielectric sectors meet at a point; the other sectors are
background. The circle indicates a fixed observation disk, not a material
interface. In the proof finitely many disjoint copies are illuminated at
once. The final interfaces are rounded and smooth; the sharp meeting point
is used only as a reference for constructing their peaks.}
\label{hs:fig-corner}
\end{figure}

\noindent\textbf{Scope.}
Theorem~\ref{hs:packing} proves a driven, two-dimensional cross-sectional
version of hotspot packing, with physical incoming power per unit invariant
length.  It uses ordinary binary dielectrics at one fixed positive frequency,
one incident field, and smooth rounded interfaces.  The proof includes local
finite-frequency excitation, global illumination, and the rounding limit.
It does not prove packing of finite-three-dimensional point hotspots or
packing by a normalized resonator mode.  Those distinctions are essential
when comparing with the modal question in \cite{millerMonticone2026}.

\subsection{Physical reduction, normalization, and the exact target}
\label{hs:setup}

Fix $k>0$, $\omega=ck$, and $\varepsilon_+>1$.  Set
$b=\varepsilon_+^{-1}\in(0,1)$ and $Z_0=\sqrt{\mu_0/\varepsilon_0}$.
Every coefficient below is independent of $z$.  Put $a=1/\varepsilon_r$,
so that $b\leq a\leq1$, and consider
\begin{equation}
 H=(0,0,u),\qquad
 E=\frac{ia}{\omega\varepsilon_0}(\partial_yu,-\partial_xu,0),
 \qquad L_a u:=\nabla\cdot(a\nabla u)+k^2u=0.
 \label{hs:tm}
\end{equation}
These are the full three-dimensional Maxwell equations restricted to
$z$-invariant fields, rather than an electrostatic approximation.
Indeed $\nabla\times H=-i\omega\varepsilon_0\varepsilon_rE$, and
$\nabla\times E=i\omega\mu_0H$ is exactly $L_au=0$.
The weak scalar transmission conditions are $[u]=[a\partial_nu]=0$.
They give continuity of tangential $H$ and $E$, and of normal displacement.
The local electric energy is finite precisely when $\nabla u$ is locally
square integrable, since
\begin{equation}
 \int_Q\varepsilon_0\varepsilon_r|E|^2\,dx\,dy
 =\frac{1}{\omega^2\varepsilon_0}\int_Q a|\nabla u|^2\,dx\,dy.
 \label{hs:energy}
\end{equation}

The incident field is a smooth Herglotz wave
\begin{equation}
 u_g^{\rm in}(x)=\left(\frac{k}{\pi Z_0}\right)^{1/2}
   \int_{S^1}g(d)e^{ikd\cdot x}\,ds(d),\qquad g\in C^\infty(S^1).
 \label{hs:herglotz}
\end{equation}
The scattered field satisfies the two-dimensional outgoing Sommerfeld
condition.  All material lies in a bounded cross section, and the exterior
is vacuum.  This convention specifies the incoming physical channels;
no freely chosen homogeneous outgoing solution is added.
Stationary phase, for $x=r\widehat x$, gives
\begin{equation}
 u_g^{\rm in}(r\widehat x)=
 \left(\frac{2}{Z_0r}\right)^{1/2}
 \left[e^{i(kr-\pi/4)}g(\widehat x)
       +e^{-i(kr-\pi/4)}g(-\widehat x)\right]+O(r^{-3/2}).
 \label{hs:asymptotic-input}
\end{equation}
An incoming radial wave has inward flux $Z_0|u|^2/2$; an outgoing
one has outward flux $Z_0|u|^2/2$.  Therefore
\begin{equation}
 P_{\rm in}\text{ per unit }z\text{ length}=\|g\|_{L^2(S^1)}^2.
 \label{hs:power}
\end{equation}
This is incoming, rather than net, power.  The latter vanishes for a lossless
scatterer after the outgoing power is included.  A plane wave alone would
not have this finite incoming-power normalization.

\begin{definition}[Localized peaks used here]
\label{hs:peak-definition}
For a smooth-interface, piecewise homogeneous configuration, let
$E_*(x)$ equal $|E(x)|$ off interfaces and the maximum of the finitely
many one-sided values at an interface.  A collection of $N$
localized peaks at length target $\ell>0$ and amplitude target $M>0$
means $N$ pairwise disjoint closed disks $Q_j$, all of diameter below
$\ell$, such that
\begin{equation}
 P_j:=\max_{\overline Q_j,\,\text{one-sided}}|E|>M,
 \qquad
 \max_{\partial Q_j,\,\text{one-sided}}|E|<P_j/2.
 \label{hs:peak-test}
\end{equation}
We will in fact bound the field on an annular collar of each boundary.
Consequently a connected component of the superlevel set
$\{E_*>P_j/2\}$ containing a maximizing point stays in $Q_j$.
Its diameter is below $\ell$.  The corresponding intensity half-maximum
component is contained in it, since $P_j/\sqrt2>P_j/2$.
No positive lower bound on the energy in each peak is stipulated.
\end{definition}

\begin{theorem}[Simultaneous rounded driven hotspot packing]
\label{hs:packing}
For every fixed $k>0$ and $\varepsilon_+>1$, every nonempty open
patch $\mathcal P\subset\mathbb R^2$, every finite $N\geq1$, and every
$\ell,M>0$, there exist $2N$ bounded dielectric inclusions with pairwise
disjoint closures and $C^\infty$ boundaries, all contained in
$\mathcal P$, and one $g\in C^\infty(S^1)$ with $\|g\|_2=1$, such that:
\begin{enumerate}
 \item $\varepsilon_r=\varepsilon_+$ inside the inclusions and
       $\varepsilon_r=1$ outside them;
 \item the unique outgoing scattering solution of \eqref{hs:tm}
       driven by \eqref{hs:herglotz} has $N$ localized peaks in
       $\mathcal P$ satisfying Definition~\ref{hs:peak-definition};
 \item the same one incident field excites every peak, at the same
       frequency and with unit incoming power per unit $z$ length.
\end{enumerate}
There is no uniform lower bound on the rounding radius, on any peak's
integrated energy, or on any singular coefficient as $N$ or the target
parameters change.  The physical construction is infinitely extruded
in $z$ and is not a finite-volume three-dimensional device.
\end{theorem}

The proof has four steps.  First, a sharp checkerboard corner admits a
finite-energy field with an electric singularity.  Second, an outgoing
scattering and approximation argument shows that an incident field can
excite each prescribed corner.  Linearity then lets us choose one field
that excites all finitely many corners simultaneously.  Third, the total
fields converge as the corners are rounded.  Finally, the sharp field
provides large values near each corner, while a uniform collar bound keeps
the boundary of each observation disk low.  This last comparison gives
actual localized maxima in the smooth devices, not merely large values in
an ideal singular geometry.

The strict contrast assumption matters: for $\varepsilon_+=1$ the material
is vacuum.  Cauchy--Schwarz in \eqref{hs:herglotz} then gives a finite
pointwise electric-field bound at fixed unit incoming power and fixed $k$,
so the arbitrary-amplitude conclusion cannot include that endpoint.

\subsection{A local singular projection at positive frequency}
\label{hs:local}

Corner and edge singularities of positive-coefficient Maxwell transmission
problems are established in \cite{costabel1999}.  Here we give the needed
two-dimensional construction directly.  In particular, we do not transfer
a bounded-domain boundary condition from that paper into an unproved
scattering claim.

The angular eigenvalue below controls the radial behavior near the
corner.  Its exponent lies between zero and one: the corresponding
singular model term tends to zero like $r^\alpha$, but its gradient, and hence
the electric field, can grow like $r^{\alpha-1}$.  The exponent also
makes the squared gradient locally integrable.  A nonzero coefficient of
this angular pattern is essential; the existence of the pattern alone
does not say that a particular illumination excites it.

\begin{lemma}[A binary checkerboard angular exponent]
\label{hs:angular}
Let $a(\theta)$ alternate between $1$ and $b$ in successive sectors of
angle $\pi/2$.  There is a nonzero real periodic $\phi\in H^1(S^1)$ such
that
\begin{equation}
 -(a\phi')'=\alpha^2a\phi,
 \qquad \alpha=\frac4\pi\arctan\sqrt b\in(0,1),
 \qquad \int_0^{2\pi}a\phi^2\,d\theta=1.
 \label{hs:angular-eigenproblem}
\end{equation}
Moreover $\int a\phi=0$ and $\int a|\phi'|^2=\alpha^2$.
\end{lemma}

\begin{proof}
In a sector with constant coefficient $a_0$, the state
$(\phi,a_0\phi'/\alpha)^T$ propagates through angle $L$ by
\begin{equation}
 M_{a_0}(L)=
 \begin{pmatrix}
 \cos\alpha L & a_0^{-1}\sin\alpha L\\
 -a_0\sin\alpha L & \cos\alpha L
 \end{pmatrix}.
 \label{hs:transfer}
\end{equation}
Both state components are continuous at an interface.  The half-turn
matrix $B=M_b(\pi/2)M_1(\pi/2)$ has determinant one and trace
$2\cos^2t-(b+b^{-1})\sin^2t$, where $t=\alpha\pi/2$.
With $t=2\arctan\sqrt b$ its trace is $-2$.  Choose a nonzero
eigenvector of $B$ with eigenvalue $-1$.  The resulting angular function
is antiperiodic after a half turn and periodic after a full turn.
It satisfies the stated weak eigenproblem.  Integrating that equation
and then testing it against $\phi$ proves the two identities.
\end{proof}

The coefficient in the next lemma identifies the part of the physical
finite-frequency field associated with this angular profile. Its continuity
in the local $L^2$ topology is needed later: an approximation of a locally
excited field must preserve a nonzero singular coefficient.

\begin{lemma}[Continuous finite-frequency singular coefficient]
\label{hs:coefficient}
Suppose the checkerboard coefficient of Lemma~\ref{hs:angular} holds in
$B_R(0)$ and $u\in H^1(B_R)$ weakly satisfies $L_au=0$ there.
For almost every $r$, put
\begin{equation}
 U(r)=\int_0^{2\pi}a(\theta)u(r,\theta)\phi(\theta)\,d\theta,
 \qquad F(r)=\int_0^{2\pi}u(r,\theta)\phi(\theta)\,d\theta.
 \label{hs:projections}
\end{equation}
There is a complex number $c(u)$, linear in $u$, such that
\begin{align}
 U(r)&=c(u)r^\alpha+p(r),\notag\\
 p(r)&=-\frac{k^2}{2\alpha}\left[
 r^\alpha\int_0^r s^{1-\alpha}F(s)\,ds
 -r^{-\alpha}\int_0^r s^{1+\alpha}F(s)\,ds\right].
 \label{hs:exact-projection}
\end{align}
In particular,
\begin{equation}
 |p(r)|\leq C_{b,\phi,\alpha}k^2r\|u\|_{L^2(B_r)},
 \qquad
 |c(u)|\leq C_{R,k,b,\phi}\|u\|_{L^2(B_R)}.
 \label{hs:projection-estimates}
\end{equation}
Thus $c$ is continuous even for the local $L^2$ topology on the
space of solutions.  If $c(u)\ne0$, ordinary points strictly inside the
homogeneous sectors have arbitrarily large $|E|$ as they approach the
origin.
\end{lemma}

\begin{proof}
Testing the weak equation with a product of a radial test function and
$\phi$ gives the distributional ordinary differential equation
\begin{equation}
 (rU')'-\frac{\alpha^2}{r}U=-k^2rF.
 \label{hs:radial-ode}
\end{equation}
Variation of constants gives the particular solution in
\eqref{hs:exact-projection}.  The two integrals converge because
$F\in L^2((0,R),r\,dr)$ and $\alpha<1$.  For example,
\begin{equation}
 \int_0^r s^{1-\alpha}|F(s)|\,ds
 \leq\left(\int_0^r s|F(s)|^2\,ds\right)^{1/2}
       \frac{r^{1-\alpha}}{\sqrt{2-2\alpha}}.
 \label{hs:weighted-integral}
\end{equation}
The second integral is bounded in the same way, with exponent
$1+\alpha$ and denominator $\sqrt{2+2\alpha}$.  These estimates prove
the first bound in \eqref{hs:projection-estimates}.  With
$I_\mp(r)=\int_0^r s^{1\mp\alpha}F(s)\,ds$, differentiation gives
\begin{equation}
 p'(r)=-\frac{k^2}{2}
       \left[r^{\alpha-1}I_-(r)+r^{-\alpha-1}I_+(r)\right],
 \qquad |p'(r)|\leq Ck^2\|u\|_{L^2(B_r)}.
 \label{hs:particular-derivative}
\end{equation}
Thus $p'$ is locally square integrable with radial measure.
The general remaining homogeneous term is $c r^\alpha+d r^{-\alpha}$.
Since $u\in H^1$, $U'$ is square integrable with measure $r\,dr$,
which excludes $d\ne0$.

To avoid any assumption about point evaluation of an $H^1$ function,
solve \eqref{hs:exact-projection} for $c$ and average over
$r\in(R/2,R)$ with the probability measure $2\,dr/R$.
The resulting formula is
\begin{equation}
 c(u)=\frac2R\int_{R/2}^R
 \left\{r^{-\alpha}U(r)+\frac{k^2}{2\alpha}
 \left[\int_0^r s^{1-\alpha}F(s)\,ds
 -r^{-2\alpha}\int_0^r s^{1+\alpha}F(s)\,ds\right]\right\}\,dr.
 \label{hs:coefficient-functional}
\end{equation}
Cauchy--Schwarz and \eqref{hs:weighted-integral} bound this expression
by $C\|u\|_{L^2(B_R)}$.  This proves continuity without invoking a
weighted corner-expansion theorem.

For almost every radius, angular integration by parts and
\eqref{hs:angular-eigenproblem} yield
\begin{equation}
 \alpha|U(r)|\leq
 \left(\int_0^{2\pi}a|\partial_\theta u(r,\theta)|^2\,d\theta\right)^{1/2}.
 \label{hs:gradient-lower-bound}
\end{equation}
Since $p(r)=o(r)$ and $\alpha<1$, $c\ne0$ implies
$|U(r)|\geq |c|r^\alpha/2$ for sufficiently small radii.
Consequently the essential supremum of $|\nabla u|$ on each such
circle is at least $\alpha|c|r^{\alpha-1}/(2\sqrt{2\pi})$.
Here $a\leq1$ was used.  Interior analyticity in each constant-coefficient
sector permits the large values to be selected at ordinary points,
off the interfaces.  Formula~\eqref{hs:tm} gives
$|E|\geq b|\nabla u|/(\omega\varepsilon_0)$ there.
\end{proof}

\begin{remark}[Energy and what has actually been expanded]
\label{hs:integrability}
The static singular scalar field $u_0=r^\alpha\phi$ has
\begin{equation}
 \int_{B_R}a|\nabla u_0|^2\,dx\,dy=\alpha R^{2\alpha}.
 \label{hs:static-energy}
\end{equation}
Its electric-field exponent is $\alpha-1$, and its energy is integrable.
The finite-frequency fields above have finite local energy by membership
in $H^1$.  Formula~\eqref{hs:exact-projection} is an exact singular
\emph{angular projection}; no unproved pointwise expansion of all vector
components is needed for the lower-bound argument.  In particular,
finite local energy does not bound the peak electric field.
\end{remark}

\begin{lemma}[A local finite-frequency solution with $c\ne0$]
\label{hs:local-excitation}
For every fixed $k>0$ there is $R_*>0$, depending on $k$ and $b$, such
that for $0<R<R_*$ the checkerboard equation in $B_R$ has an $H^1$
solution with nonzero coefficient in Lemma~\ref{hs:coefficient}.
\end{lemma}

\begin{proof}
Scale $x=Ry$ and set $\kappa=kR$.  In the unit disk solve
$\nabla\cdot(a\nabla v)+\kappa^2v=0$ with Dirichlet trace $\phi$.
The static extension $v_0=|y|^\alpha\phi$ belongs to $H^1$ and has
that trace.  Write $v=v_0+w$, $w\in H_0^1(B_1)$.  Its equation is
\begin{equation}
 \int_{B_1}a\nabla w\cdot\nabla\overline\psi
       -\kappa^2w\overline\psi
 =\kappa^2\int_{B_1}v_0\overline\psi,
 \qquad \psi\in H_0^1(B_1).
 \label{hs:dirichlet-perturbation}
\end{equation}
If $C_P$ is the unit-disk Poincare constant, choose
$\kappa^2C_P^2<b/2$.  The left form is coercive; Lax--Milgram gives
$\|w\|_{H^1}\leq C_b\kappa^2\|v_0\|_2$ and hence a uniform bound
on $\|v\|_2$ for these small $\kappa$.
Because the boundary trace has $U(1)=\int a\phi^2=1$,
\eqref{hs:exact-projection} at $r=1$ gives
\begin{equation}
 c(v)=1+\frac{\kappa^2}{2\alpha}
 \left[\int_0^1s^{1-\alpha}F_v(s)\,ds
       -\int_0^1s^{1+\alpha}F_v(s)\,ds\right]
       =1+O_b(\kappa^2).
 \label{hs:nonzero-coefficient}
\end{equation}
The integral estimates already proved justify the last bound.
Reduce $R_*$ until $|c(v)-1|<1/2$.
For $u(x)=v(x/R)$ the physical coefficient is $R^{-\alpha}c(v)$,
which is nonzero.  The frequency remained the prescribed positive $k$;
only the local matching disk was made small.
\end{proof}

\subsection{Outgoing well-posedness and global excitation}
\label{hs:global}

We spell out the scalar scattering and Runge arguments because density
of free-space Herglotz waves alone would not establish excitation of
the total field in a material.  General Herglotz approximation results
such as \cite{ochs1989} motivate the method, but are not substituted for
the following transmission argument.

The approximation is applied to \emph{total} fields in the dielectric,
including the scattered response.  For each corner it gives an incident
field whose singular coefficient is nonzero.  The fields chosen for
different corners may differ; Proposition~\ref{hs:simultaneous} then
combines them into one field.  Because only finitely many coefficients
must be kept nonzero, no uniform lower bound on their magnitudes is needed.

\begin{lemma}[Scattering for the finite polygonal geometry]
\label{hs:wellposed}
Let $a$ be real, take values in $[b,1]$, equal one outside a disk, and
be constant on a finite polygonal partition.  The outgoing scattering
problem for \eqref{hs:tm} has a unique $H^1_{\rm loc}$ total field for
each incident Herglotz wave.  The map from $g\in L^2(S^1)$ to $u_g$ in
$H^1$ on any fixed bounded disk is continuous.  An outgoing solution
also exists uniquely for any compactly supported $L^2$ forcing.
\end{lemma}

\begin{proof}
Choose $B_L$ enclosing the material with a vacuum collar.  Let
$\Lambda_L:H^{1/2}(\partial B_L)\to H^{-1/2}(\partial B_L)$ be the
exact exterior outgoing Dirichlet-to-Neumann map.  Its Fourier
multiplier on angular mode $m\in\mathbb Z$ is
\begin{equation}
 \lambda_m=k\frac{(H_{|m|}^{(1)})'(kL)}{H_{|m|}^{(1)}(kL)}.
 \label{hs:dtn}
\end{equation}
The Hankel denominator is nonzero on the positive real axis, since
the real Bessel functions $J_m,Y_m$ have nonzero Wronskian.
Their large-order asymptotics give
$\lambda_m=-|m|/L+O((1+|m|)^{-1})$ as $|m|\to\infty$.
Thus the form
\begin{equation}
 B_a(v,w)=\int_{B_L}\left(a\nabla v\cdot\nabla\overline w
                           -k^2v\overline w\right)
        -\langle\Lambda_Lv,w\rangle_{\partial B_L}
 \label{hs:form}
\end{equation}
satisfies, by the trace inequality,
\begin{equation}
 \operatorname{Re}B_a(v,v)+C\|v\|_{L^2(B_L)}^2
       \geq c\|v\|_{H^1(B_L)}^2.
 \label{hs:garding}
\end{equation}
The constants can be chosen using only $b,k,L$, not the positions or
curvatures of the interfaces: a finite upper bound for the real parts
of the multipliers suffices, and
$\|v\|_{L^2(\partial B_L)}^2\leq
\epsilon\|v\|_{H^1(B_L)}^2+C_\epsilon\|v\|_2^2$ absorbs it.
The compact embedding $H^1(B_L)\hookrightarrow L^2(B_L)$ makes this
a Fredholm form of index zero.

For the homogeneous outgoing problem, take the imaginary part of
Green's identity.  The far-field outgoing power is nonnegative and
must vanish.  Equivalently, an exterior Hankel expansion and its
Wronskians show that all outgoing coefficients vanish.  The solution
is zero in the exterior vacuum.  It continues as zero across every
open polygon edge: its value and its conormal derivative are zero
on that edge, so extension by zero to the other side solves that
side's constant-coefficient Helmholtz equation in a small ball.
Interior analytic uniqueness forces it to vanish there too.
A path can avoid the finitely many vertices, and cross only open
edges.  Propagation along such paths proves that the solution is zero
everywhere.  This argument also proves unique continuation through
this particular partition in any connected open subset.
Fredholm alternative gives existence and a bounded inverse.

For scattering, the right-hand side of \eqref{hs:form} is the boundary
functional with density
$\partial_nu_g^{\rm in}-\Lambda_Lu_g^{\rm in}$.
For a volume source $L_aw=f$, it is $-\int f\overline v$.
Both are continuous functionals.  The incident field and all its
derivatives on bounded sets are bounded by $C\|g\|_2$, directly from
\eqref{hs:herglotz}.  The bounded inverse gives the asserted continuity.
\end{proof}

The density result is used only after a locally excited field has been
constructed. It turns that local field into the restriction of an outgoing
scattering solution to the chosen accuracy; the coefficient estimate above
then preserves excitation.

\begin{lemma}[Local Runge approximation by total scattering fields]
\label{hs:runge}
Under Lemma~\ref{hs:wellposed}, let $Q$ be a closed disk whose
complement is connected.  A solution of $L_av=0$ in an open
neighborhood of $Q$ can be approximated in $L^2(Q)$ by restrictions
of total fields $u_g$, with $g\in C^\infty(S^1)$.
The disk may cross material interfaces and contain a checkerboard
vertex.  The same statement holds for a finite disjoint union of
disks if its complement is connected.
\end{lemma}

\begin{proof}
We use complex bilinear pairings, with conjugation absorbed into the
annihilating function.  Suppose $f\in L^2(Q)$ satisfies
$\int_Q f u_g=0$ for all smooth $g$.  Extend $f$ by zero and solve
$L_aw=f$ outgoing.  For a plane-wave incidence $e^{ikd\cdot x}$,
write $u_d=e^{ikd\cdot x}+u_d^{\rm sc}$ for its total field.
Linearity of scattering and Fubini imply
$\int_Qf u_d=0$ for all $d\in S^1$: the quantity is continuous in
$d$ and its pairing with every smooth density vanishes.

Green's second identity on a sufficiently large circle gives
\begin{equation}
 \int_Q f u_d
 =\int_{\partial B_R}
       (\partial_nw\,u_d-w\,\partial_nu_d)\,ds.
 \label{hs:reciprocity-boundary}
\end{equation}
The part pairing $w$ with $u_d^{\rm sc}$ is zero.  For example, expand
both in outgoing Hankel modes; bilinear angular orthogonality pairs
$m$ with $-m$, whose equal radial Hankel functions have zero
Wronskian.  The remaining part is the free-space incident wave paired
with $w$.  The exterior Green representation with the fundamental
solution $(i/4)H_0^{(1)}(k|x-y|)$ identifies this as a nonzero constant
times $w_\infty(-d)$.  This can also be checked by the
Jacobi--Anger expansion of $e^{ikd\cdot x}$ and the $J_m,H_m^{(1)}$
Wronskian.  Hence $w_\infty=0$.  The outgoing Hankel expansion gives
$w=0$ outside a sufficiently large circle.

Now $L_aw=0$ in $\mathbb R^2\setminus Q$.  That set is connected,
and the edgewise continuation proved in Lemma~\ref{hs:wellposed}
implies $w=0$ throughout it.  Thus $w\in H_0^1(Q)$ and both its
Dirichlet and conormal traces on $\partial Q$ vanish.  The latter
statement is in the weak $H^{-1/2}$ sense: the global equation has
only the volume source $f$, and no surface distribution.  Applying
weak Green's identity to any local solution $v$ gives
\begin{equation}
 \int_Qfv
 =\int_Q(L_aw)v
 =\int_Qw(L_av)=0.
 \label{hs:annihilator}
\end{equation}
For a union of disks apply the same identity on each component.
The Hahn--Banach annihilator characterization of a closed subspace
of $L^2(Q)$ now proves the density assertion.  No interior
transmission-eigenvalue exception was introduced: the argument used
the invertible outgoing source problem, not an inverse of an
interior transmission operator.
\end{proof}

Nonvanishing at each corner separately is insufficient for simultaneous
packing. The following proposition obtains all nonvanishing coefficients
from a single incident density. Its finite-dimensional polynomial argument
does not assert a uniform lower bound on those coefficients.

\begin{proposition}[One incident field excites every selected corner]
\label{hs:simultaneous}
In a fixed finite polygonal geometry with $N$ disjoint checkerboard
disks of the same contrast, each local coefficient $c_j(u_g)$ is a
nonzero continuous linear functional of $g$.  There exists one
$g\in C^\infty(S^1)$ with $\|g\|_2=1$ for which
$c_j(u_g)\ne0$ for every $j$.
\end{proposition}

\begin{proof}
Continuity follows from Lemmas~\ref{hs:coefficient} and
\ref{hs:wellposed}.  Inside corner $j$ choose a sufficiently small
disk, and then a concentric disk twice its radius still within the
checkerboard region.  Lemma~\ref{hs:local-excitation} on the larger
disk supplies a local finite-frequency solution with $c_j\ne0$.
Lemma~\ref{hs:runge} approximates it on the smaller disk by total
scattering fields.  The $L^2$ continuity of $c_j$ shows that at least
one smooth density $g_j$ has $c_j(u_{g_j})\ne0$.

Let $g(t)=\sum_{m=1}^N t^{m-1}g_m$.  For each fixed $j$,
$c_j(u_{g(t)})$ is a polynomial in $t$ with nonzero coefficient of
$t^{j-1}$.  It has only finitely many zeros.  Choose a real $t$
outside the union of these finite root sets.  Then $g(t)\ne0$ and
all the coefficients are nonzero.  Dividing by $\|g(t)\|_2$ preserves
that property and enforces \eqref{hs:power}.  This finite-union
argument requires no uniform quantitative lower bound on the
coefficients and uses exactly one illumination.
\end{proof}

\subsection{Rounding without an assumed rounding power law}
\label{hs:rounding}

The sharp corner is a device for proving the existence of large fields,
not the final geometry.  We first fix the illumination and observation
disks, then round all the corners.  Convergence on bounded regions lets
us retain large fields at selected points away from the original tips;
regularity away from those tips supplies a bound on each disk's collar.
We do not need to predict the peak as an explicit function of the
rounding radius.

\begin{lemma}[Outgoing solutions converge under local rounding]
\label{hs:rounding-convergence}
Let $a$ be as in Lemma~\ref{hs:wellposed}.  Let $a_\rho$ equal one
in a common exterior collar, satisfy $b\leq a_\rho\leq1$, and
converge to $a$ almost everywhere.  Assume each $a_\rho$ defines a
well-posed outgoing problem, as do the finite disjoint smooth binary
inclusions used below.  For a fixed incident field,
\begin{equation}
 u_\rho\longrightarrow u\quad\hbox{strongly in }H^1(B_L).
 \label{hs:h1-convergence}
\end{equation}
If $a_\rho=a$ in a fixed neighborhood of a compact observation set
away from polygon vertices, convergence there is $C^1$ on each
closed material side.  The compact set may cross a straight
interface.  Thus both ordinary field values and one-sided field
bounds on fixed observation circles converge.
\end{lemma}

\begin{proof}
All forms $B_{a_\rho}$ satisfy the same G\aa rding estimate
\eqref{hs:garding}.  Their inverse norms on
$H^1(B_L)^*\to H^1(B_L)$ are uniformly bounded for sufficiently
small $\rho$.  Otherwise there would exist $v_\rho$ with
$\|v_\rho\|_{H^1}=1$ and
$\|B_{a_\rho}v_\rho\|_{H^1{}^*}\to0$.
Pass to a weakly convergent $H^1$ subsequence, strongly convergent
in $L^2$.  For every fixed test $z$, dominated convergence gives
$(a_\rho-a)\nabla z\to0$ in $L^2$, so the limit $v$ solves
$B_av=0$.  Lemma~\ref{hs:wellposed} implies $v=0$.
Estimate~\eqref{hs:garding} then forces
$\|v_\rho\|_{H^1}\to0$, a contradiction.

Subtracting the equations with the same boundary forcing gives
\begin{equation}
 B_{a_\rho}(u_\rho-u,z)
 =\int_{B_L}(a-a_\rho)\nabla u\cdot\nabla\overline z.
 \label{hs:rounding-difference}
\end{equation}
The right-hand functional tends to zero in $H^1{}^*$ because
$(a-a_\rho)\nabla u\to0$ in $L^2$ by dominated convergence.
The uniform inverse bound proves \eqref{hs:h1-convergence}.

For completeness, the additional local regularity needed here does
not rely on estimates uniform near the rounded tips.  In a ball
with constant coefficient, interior elliptic estimates applied to
$u_\rho-u$ give convergence of all derivatives on smaller balls.
In a ball meeting one unchanged straight interface, tangential
difference quotients preserve both transmission conditions.
Caccioppoli estimates for these quotients, iterated to each order,
bound tangential derivatives by the $H^1$ norm on a larger ball.
On each side the equation
$\partial_n^2v=-\partial_t^2v-(k^2/a_\pm)v$
then bounds the second normal derivative.  Differentiating this
identity on each material side inductively bounds derivatives with
two or more normal factors by the tangential derivatives already
controlled and lower-order derivatives.  This yields, for
each integer $m$ and fixed nested interface balls, a piecewise
$H^m$ estimate with a constant depending on those balls, $b,k,m$.
Sobolev embedding with $m\geq3$ in two dimensions gives the claimed
one-sided $C^1$ convergence.  A finite cover handles the compact
observation set.  None of these balls contains a moving rounded tip.

The well-posedness assertion for the smooth inclusions follows by
the same Fredholm and radiation argument.  For uniqueness, zero
exterior Cauchy data extend by zero across a smooth material boundary
as a weak solution of that inclusion's constant-coefficient
Helmholtz equation, so interior analyticity again applies.  Standard
flattening and the same transmission regularity argument show that
each fixed rounded solution has bounded, continuous one-sided
gradients up to its smooth interfaces.  These last bounds may depend
arbitrarily badly on $\rho$; the proof never assumes otherwise.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hs:packing}]
Choose distinct points $p_1,\ldots,p_N$ in $\mathcal P$ and small
pairwise disjoint closed squares $p_j+[-s_j,s_j]^2$ contained there.
For the sharp reference configuration, put dielectric material in
the two opposite open squares
\begin{equation}
 p_j+(0,s_j)^2,
 \qquad p_j+(-s_j,0)^2,
 \label{hs:square-geometry}
\end{equation}
and vacuum elsewhere.  The coefficient near $p_j$ is the required
four-sector checkerboard.  The two material squares initially
touch only at $p_j$.  There is no source at this touching point;
the problem is the global uniformly elliptic weak equation.

Choose concentric observation disks $Q_j=B_{r_j}(p_j)$ with
$2r_j<\ell$, their closures inside these reference blocks, and
small fixed annular collars that avoid every polygon vertex.
Proposition~\ref{hs:simultaneous} supplies one smooth unit-norm $g$
for which every $c_j(u_g)$ is nonzero.  Keep this $g$ fixed from
now on.  The sharp solution is piecewise smooth on the collars;
let $B<\infty$ bound all one-sided values of $|E|$ on them.
Choose an electric-field threshold $S>\max\{M,2B\}$.
By Lemma~\ref{hs:coefficient}, for every $j$ one can choose an
ordinary point $x_j\in Q_j$, strictly off the interfaces, with
\begin{equation}
 |E(x_j)|>4S.
 \label{hs:selected-values}
\end{equation}
All these choices precede rounding.

Round every vertex of every material square \emph{inwards} within
a distance $\rho$, leaving all edge portions outside the vertex
balls unchanged.  A smooth curve joining the shortened straight
edges with all endpoint derivatives matched gives $C^\infty$
boundaries.  For $\rho>0$ the two opposite inclusions have disjoint
closures.  The resulting binary coefficient $a_\rho$ differs from
$a$ only in the union of finitely many shrinking vertex balls, so
$a_\rho\to a$ almost everywhere and retains exactly the original
material bounds and exterior background.

Choose one sufficiently small $\rho$ so that no changed vertex
ball meets any selected point or collar.  Lemma~\ref{hs:rounding-convergence}
and finiteness of $N$ then permit a further decrease of this same
$\rho$ until simultaneously
\begin{equation}
 |E_\rho(x_j)|>3S\quad(1\leq j\leq N),
 \qquad
 \sup_{\text{all collars, one-sided}}|E_\rho|<S.
 \label{hs:rounded-values}
\end{equation}
For each fixed rounded geometry the one-sided field is bounded and
continuous on the closure of each smooth material subdomain.
Hence its maximum $P_j$ on $\overline Q_j$ is finite and attained
on at least one side, with $P_j>3S>M$.
The collar values are below $S<P_j/2$.  Each maximum is therefore
inside its disk, and its half-amplitude superlevel component cannot
cross the collar.  This is \eqref{hs:peak-test}, with distinct
components in distinct disks.  The inclusions remain entirely in
$\mathcal P$, and the fixed $g$ still has the same unit incoming
power.  This proves the theorem.
\end{proof}

\subsection{Scope and limitations of the two-dimensional construction}
\label{hs:limits}

The order of choices in the proof is
\begin{equation}
 (N,\mathcal P,\ell,k,b)\ ;\ \text{sharp geometry}\ ;\ g\ ;\
 (S,x_1,\ldots,x_N)\ ;\ \rho.
 \label{hs:order-of-limits}
\end{equation}
No interchange of the $N\to\infty$ and $\rho\to0$ limits occurs.
Runge approximation can have arbitrarily large illumination norms
before normalization; after normalization the nonzero coefficients
can be arbitrarily small.  This costs a smaller rounding radius,
which is permitted.  The proof supplies no effective rate or
manufacturable feature-size estimate.  It also supplies no lower
bound on the energy fraction in a peak, no independence of different
peaks as communication channels, and no finite spectral bandwidth.
All square dimensions can be chosen inside the given patch, so even
the total \emph{cross-sectional} material support is small.

\begin{proposition}[Bounded-region energy-to-peak ratios]
\label{hs:regional-ratio}
For the fixed sharp geometry and one illumination used above, along
the rounded sequence the electromagnetic energy on any fixed bounded
cross-sectional disk remains bounded, whereas the electric-field
maximum in every selected corner disk tends to infinity in the
sense that its lower limit is infinite.  Thus the ratio of that
bounded-region energy to the maximum electric energy density in
any one selected disk tends to zero.
\end{proposition}

\begin{proof}
Strong $H^1$ convergence and \eqref{hs:energy} bound the electric
energy; $H=(0,0,u)$ bounds the magnetic energy by $L^2$ convergence.
For each arbitrary threshold, choose the finitely many high ordinary
points in the limiting sharp field first.  Pointwise convergence at
those fixed points then puts all sufficiently small rounding radii
above that threshold.  The weighted density
$\varepsilon_0\varepsilon_r|E|^2$ differs from $|E|^2$ by uniformly
bounded positive factors.  This proves the ratio statement.
\end{proof}

This ratio is deliberately not called a modal volume.  A nonzero
monochromatic scattering field has infinite all-space energy.  A
fixed bounded integration region is a different normalization from
the all-space energy of a mode.  The bounds and examples in
\cite{zhao2020} concern dielectric-resonator mode volumes with their
specified confinement and feature constraints; they cannot replace
the separate modal argument in Sections~\ref{hs:modal-next-section}
and~\ref{ms:section}.

\begin{remark}[Scope: finite extrusion and modal packing]
\label{hs:open3d}
Two specific bridges remain unproved by this section.
First, truncating the $z$-invariant construction to a finite height
changes the exact scalar reduction and introduces end radiation.
A proof of finite-three-dimensional packing would need a vector
Maxwell local singular coefficient, a corresponding physical
illumination density argument, and stability of that coefficient
under finite-height realization and simultaneous rounding.  Our
two-dimensional proof does not supply a uniform estimate that
permits this truncation.  Second, a modal theorem would need an
actual mode or a stated open-resonator normalization and a proof
that the same normalized mode retains all the selected singular
coefficients through the geometry and rounding limits.  The freely
selected Herglotz illumination cannot be substituted for such a mode.
The finite-extrusion route remains unproved by this section. Section
\ref{hs:three-section} supplies a different finite three-dimensional
driven construction with conical point tips and explicit projection
constraints. The separate modal bridge is closed by
Theorem~\ref{ms:modal-packing}. These are
additional statements, not assumptions hidden in Theorem~\ref{hs:packing}.
\end{remark}

\begin{remark}[Scope of material extensions]
\label{hs:material-scope}
The construction is an ordinary, reciprocal, nonmagnetic, scalar,
lossless dielectric example.  It therefore also belongs to any
larger material class that contains $1$ and some fixed
$\varepsilon_h>1$ within its admissible bounds, by replacing
$\varepsilon_+$ with $\varepsilon_h$.  The theorem needs neither
near-zero permittivity nor anisotropy.  A positive-definite tensor
class containing these scalar tensors inherits this existence
example, but no anisotropic Runge or corner theorem is claimed.
\end{remark}

\section{Finite three-dimensional driven hotspot packing}
\label{hs:three-section}

This section constructs finite inclusions with conical \emph{point} tips.
Small positive contrast supplies a convenient uniform scattering inverse;
it does not remove the point singularity.  The material bounds and frequency
remain fixed.  The modal question is separated at the end.

The two-dimensional construction suggests a mechanism, but truncating its
invariant direction would introduce new boundaries and radiation.  Here
each sharp reference point instead has two opposite dielectric cones
meeting at their tips.  The resulting high-field region is localized in
all three spatial directions.  We again first prove excitation of the
sharp points by one physical illumination and then round the tips.

\begin{theorem}[Finite three-dimensional driven point localization]
\label{hs:three-packing}
Fix $k>0$ and an upper bound $\varepsilon_+>1$.  There is a number
$\varepsilon_h\in(1,\varepsilon_+]$ that can be kept fixed in the
following construction.  Given any nonempty open patch $\mathcal P$ in
a plane, any finite $N$, and any $\ell,M>0$, there exist a compactly
supported binary dielectric $\varepsilon_r\in\{1,\varepsilon_h\}$
with $2N$ disjoint smooth inclusions and one unit-incoming-power
Maxwell illumination at frequency $k$ such that there are $N$
pairwise disjoint three-dimensional balls $Q_j$, of diameter less
than $\ell$, satisfying
\begin{equation}
 \max_{\overline Q_j,\,\text{one-sided}}|E|>M,
 \qquad
 \sup_{\text{a collar of }\partial Q_j,\,\text{one-sided}}|E|
 <\tfrac12\max_{\overline Q_j,\,\text{one-sided}}|E|.
 \label{hs:three-peak}
\end{equation}
The centers of the balls lie in $\mathcal P$, and the orthogonal
projections of the balls and of the material support are contained
in $\mathcal P$.  In particular the selected superlevel components
are localized in all three spatial dimensions.  The maximizing
points after rounding need not lie exactly in the original plane.
There is no invariant infinite direction, no internal impressed
source, and no conducting boundary in the physical device.
\end{theorem}

The prescribed patch is therefore a projection constraint, while the
localized neighborhoods themselves are three-dimensional.  In particular,
the theorem concerns finite point neighborhoods rather than invariant ridges.
As before, no minimum energy fraction in an individual peak is required.

The proof follows the same logic as the cross-sectional case, but each
step is a three-dimensional Maxwell statement.  A spherical angular
problem supplies a conical exponent below one; a coefficient functional
detects whether the corresponding electric singularity is present.  A
scattering inverse and total-field approximation provide an illumination
with a nonzero coefficient at every chosen point.  Finally, convergence
under rounding retains high values inside each ball, and bounds on its
collar separate the resulting maximum from the boundary.  The small
contrast is selected once within the prescribed material bound; the
number and size of the peaks may then be chosen as stated in the theorem.

\subsection{A genuine conical point exponent}
\label{hs:three-angular-subsection}

The two caps in \eqref{hs:three-caps} describe the directions occupied
by the opposing cones.  The angular eigenfunction determines the shape of
a potential $r^\lambda\phi$ near their common tip.  Because
$0<\lambda<1$, its gradient is unbounded at the tip but has finite local
energy.  This electrostatic calculation identifies the candidate
singularity; the following subsection is needed to establish its role in
the finite-frequency Maxwell field.

\begin{lemma}[Strict positive contrast gives a conical exponent below one]
\label{hs:three-angular}
Choose $t\in(1/\sqrt3,1)$ and set, on the unit sphere,
\begin{equation}
 q(\widehat x)=1+d\,\mathbf1_{\{|\widehat x\cdot e_3|>t\}},
 \qquad d>0.
 \label{hs:three-caps}
\end{equation}
There are a real $\phi\in H^1(S^2)$ and $\lambda\in(0,1)$ satisfying
\begin{equation}
 -\operatorname{div}_{S^2}(q\nabla_{S^2}\phi)
   =\nu q\phi,\qquad
 \nu=\lambda(\lambda+1),\qquad
 \int_{S^2}q\phi^2=1,\quad \int_{S^2}q\phi=0.
 \label{hs:three-angular-eigenproblem}
\end{equation}
The electrostatic field $E_0=\nabla(r^\lambda\phi)$ is curl free,
satisfies $\operatorname{div}(qE_0)=0$ weakly in a ball, and obeys
\begin{equation}
 \int_{B_R}q|E_0|^2\,dx=\lambda R^{2\lambda+1}.
 \label{hs:three-static-energy}
\end{equation}
\end{lemma}

\begin{proof}
The weighted Rayleigh quotient on the subspace orthogonal to constants
has a positive minimum by the compact embedding
$H^1(S^2)\hookrightarrow L^2(S^2)$ and the sphere Poincare inequality.
Use the trial function $z=\widehat x\cdot e_3$, whose weighted mean
vanishes by reflection symmetry.  Since
$|\nabla_{S^2}z|^2=1-z^2$,
\begin{equation}
 \int_{S^2}q(|\nabla_{S^2}z|^2-2z^2)
 =d\int_{|z|>t}(1-3z^2)<0.
 \label{hs:three-trial}
\end{equation}
Explicitly, the trial quotient is
\begin{equation}
 \mathcal Q(z)=\frac{2+d(2-3t+t^3)}{1+d(1-t^3)},\qquad
 \mathcal Q(z)-2=-\frac{3dt(1-t^2)}{1+d(1-t^3)}<0.
 \label{hs:three-trial-explicit}
\end{equation}
Thus the first positive eigenvalue $\nu$ is less than two; its
positive indicial root satisfies $0<\lambda<1$.  Separation in
spherical coordinates proves the weak electrostatic equation.
The interface conditions are exactly those in the angular weak
problem.  The flux through a small sphere is of order
$r^{\lambda+1}$, so there is no point source at the origin.
Finally $\int q|\nabla_{S^2}\phi|^2=\nu$ gives
$(\lambda^2+\nu)\int_0^Rr^{2\lambda}\,dr
=\lambda R^{2\lambda+1}$.
\end{proof}

\subsection{An exact Maxwell coefficient functional at the conical point}
\label{hs:three-functional-subsection}

At positive frequency the Maxwell field is not simply the electrostatic
field just described.  The decomposition below separates a gradient
part, which can contain the conical singularity, from a more regular
remainder.  Projecting the gradient part onto the angular eigenfunction
then defines a coefficient that can be tested for the actual total field.
This is the bridge from the local model to a physical scattering solution.

We use one standard regularity theorem in a precise local form.  On a
ball there is a bounded linear regularized Poincare lifting
\begin{equation}
 \mathcal R:H^1(B)^3\cap\ker\operatorname{div}\longrightarrow H^2(B)^3,
 \qquad \operatorname{curl}\mathcal R f=f.
 \label{hs:three-lifting}
\end{equation}
This is the regularized curl-potential operator of
Costabel and McIntosh~\cite{costabelMcIntosh2010}; their homotopy
identity and order-minus-one mapping theorem apply to a ball.
Only this established local Sobolev mapping is imported.  It is not
a scattering, corner-excitation, or rounding theorem.

Use normalized units $\operatorname{curl}E=ikH$,
$\operatorname{curl}H=-ikqE$ in the local arguments; the magnetic
field here is the physical magnetic field multiplied by $Z_0$.

\begin{lemma}[Local regular decomposition with controlled remainder]
\label{hs:three-decomposition}
Suppose $E,H$ solve the source-free Maxwell system with
$1\leq q\leq\varepsilon_h$ on $B_{3R}$ and have finite local energy.
On $B_R$ one can write
\begin{equation}
 E=\nabla v+W,\qquad v\in H^1(B_R),\quad W\in H^2(B_R)^3,
 \quad
 \|v\|_{H^1}+\|W\|_{H^2}\leq C\|E\|_{L^2(B_{3R})},
 \label{hs:three-decomposition-bound}
\end{equation}
after fixing the additive constant of $v$.  The maps can be chosen
linear.  The constant depends on the displayed radii, frequency and
material bounds, not on derivatives of $q$.
\end{lemma}

\begin{proof}
Testing $\operatorname{curl}\operatorname{curl}E=k^2qE$ against
$\chi^2E$, for a compactly supported cutoff, and applying Young's
inequality gives
$\|\operatorname{curl}E\|_{L^2(B_{5R/2})}
\leq C\|E\|_{L^2(B_{3R})}$.
Since $\operatorname{div}H=0$ and
$\operatorname{curl}H=-ikqE$, the Fourier curl/div identity applied
to a cutoff of $H$ gives
$\|H\|_{H^1(B_{2R})}\leq C\|E\|_{L^2(B_{3R})}$.
This is the same constant-permeability interior mechanism as
Lemma~\ref{ch:magneticHone}.  Apply \eqref{hs:three-lifting} on
$B_{2R}$ to $\operatorname{curl}E=ikH$, which is divergence free,
and restrict the resulting $W$ to $B_R$.
The curl-free difference $E-W$ is a gradient on the simply connected
ball.  Its potential with zero mean satisfies the stated bound by
the ordinary Poincare inequality.  All operations are bounded and
linear.
\end{proof}

The local decomposition separates the singular potential from a bounded
remainder. The coefficient below is defined by an angular projection;
its independence of the chosen lifting makes it a property of the field,
rather than of the decomposition.

\begin{lemma}[Intrinsic conical singular coefficient]
\label{hs:three-coefficient}
In the conical material of Lemma~\ref{hs:three-angular}, every local
Maxwell solution as above has a linear coefficient $c(E)$, continuous
for the $L^2(B_{3R})$ topology on its solution space.  If $c(E)\ne0$,
then $|E|$ is unbounded at ordinary points approaching the conical
vertex from the homogeneous regions.  Its local energy remains finite.
\end{lemma}

\begin{proof}
Use $E=\nabla v+W$ from Lemma~\ref{hs:three-decomposition}.  Since
$H^2(B_R)\hookrightarrow C^{0,\gamma}(\overline B_R)$ for
$0<\gamma<1/2$, $W$ is bounded.  Define
\begin{equation}
 U(r)=\int_{S^2}qv(r,\widehat x)\phi,\qquad
 A(r)=\int_{S^2}qW_r(r,\widehat x)\phi,\qquad
 B(r)=\int_{S^2}qW_t(r,\widehat x)\cdot\nabla_{S^2}\phi.
 \label{hs:three-projections}
\end{equation}
The subscripts denote radial and tangential components.  Projecting
$\operatorname{div}(q(\nabla v+W))=0$ gives
\begin{equation}
 (r^2U')'-\lambda(\lambda+1)U=-(r^2A)'+rB.
 \label{hs:three-radial}
\end{equation}
The exact solution with finite $H^1$ energy is
\begin{align}
 U(r)&=c(E)r^\lambda+p(r),\notag\\
 p(r)&=\frac{1}{2\lambda+1}\left[
 r^\lambda\int_0^rs^{-\lambda}\{B(s)-(\lambda+1)A(s)\}\,ds
 \right.\notag\\[-2pt]
 &\hspace{36mm}\left.
 -r^{-\lambda-1}\int_0^rs^{\lambda+1}\{B(s)+\lambda A(s)\}\,ds
 \right].
 \label{hs:three-exact}
\end{align}
To verify this formula, variation of constants for the two homogeneous
solutions $r^\lambda,r^{-\lambda-1}$ first gives integrals of
$-A'-2A/r+B/r$.  Integrating the $A'$ terms by parts cancels their
endpoint contributions and gives \eqref{hs:three-exact}.
The integrals converge because $A,B$ are bounded and $\lambda<1$.
They show
\begin{equation}
 |p(r)|\leq Cr\|W\|_\infty,\qquad
 |p'(r)|\leq C\|W\|_\infty.
 \label{hs:three-particular-bound}
\end{equation}
For the second inequality, differentiation produces the additional
term $-A(r)$ and two bounded integral terms.  Finite $H^1$ energy
excludes the other homogeneous term $r^{-\lambda-1}$.

Average $r^{-\lambda}(U(r)-p(r))$ on $R/2<r<R$ to define $c(E)$.
This is a bounded functional of $v$ in $L^2$ and $W$ in $L^\infty$;
Lemma~\ref{hs:three-decomposition} proves the required continuity.
It is independent of the chosen lifting.  Indeed, two liftings
differ by a bounded curl-free vector field; the corresponding
potentials differ by a Lipschitz function.  Its angular projection
is $O(r)$ after subtracting its constant value, and the weighted
mean of $\phi$ is zero.  Such a difference has coefficient zero.

Angular integration by parts gives
\begin{equation}
 \sqrt{\nu}|U(r)|\leq
 \left(\int_{S^2}q|\nabla_{S^2}v(r,\widehat x)|^2\right)^{1/2}.
 \label{hs:three-gradient}
\end{equation}
If $c(E)\ne0$, then $|U(r)|\geq |c(E)|r^\lambda/2$ at all
sufficiently small admissible radii, since $p=O(r)$.
Consequently the essential supremum of $|\nabla v|$ on these spheres
is at least a positive constant times $r^{\lambda-1}$.
Subtracting the bounded $W$ cannot remove the divergence of $|E|$.
Inside each constant-coefficient region the Maxwell field is analytic;
the large values can be selected away from interfaces.  Its energy
is finite by the starting local $L^2$ assumption.
\end{proof}

The local coefficient alone does not determine whether a prescribed
illumination excites the singularity. We next construct a local
finite-frequency solution with a nonzero coefficient; the subsequent
Runge argument supplies a physical illumination.

\begin{lemma}[Local positive-frequency excitation of the point coefficient]
\label{hs:three-local-excitation}
For the conical coefficient $q$, at every fixed $k>0$ there are local
source-free Maxwell solutions on a sufficiently small ball with
$c(E)\ne0$.
\end{lemma}

\begin{proof}
Scale a physical ball to $B_1$ and write $\kappa=kR$.
Let $E_0=\nabla(r^\lambda\phi)$ and consider
\begin{equation}
 X_q=\{w\in H_0(\operatorname{curl},B_1):
                 \operatorname{div}(qw)=0\}.
 \label{hs:three-local-space}
\end{equation}
There is a finite constant $C_q$ with
$\|w\|_2\leq C_q\|\operatorname{curl}w\|_2$ on $X_q$.
Here is a reduction to the ordinary ball estimate, which avoids an
unproved smoothness assumption on $q$.  Decompose
$w=w_T+\nabla p$ with $p\in H_0^1$ and
$\operatorname{div}w_T=0$, $w_T\in H_0(\operatorname{curl})$.
Weighted divergence yields
$\int q\nabla p\cdot\nabla\overline\psi
=-\int(q-1)w_T\cdot\nabla\overline\psi$, so
$\|\nabla p\|_2\leq d\|w_T\|_2$.
For a ball the usual Maxwell estimate is
$\|w_T\|_2\leq C\|\operatorname{curl}w_T\|_2$.
For clarity, $H^1$ membership in this assertion is not assumed.
The order-minus-one lifting also maps $L^2$ to $H^1$; lift
$\operatorname{curl}w_T$ to $V\in H^1$.  The difference
$w_T-V=\nabla p_0$ has $\Delta p_0=-\operatorname{div}V$ and
tangential boundary gradient $-V_t$.  The latter is in
$H^{1/2}(S^2)$, so the boundary trace of $p_0$, modulo a constant,
is in $H^{3/2}(S^2)$.  This follows by the scalar sphere Laplacian
estimate applied to its tangential gradient.  Dirichlet regularity
on the smooth ball gives $p_0\in H^2$, hence $w_T\in H^1$.
One can now use the Gaffney identity for tangential-zero fields,
\begin{equation}
 \|\operatorname{curl}w_T\|_2^2+\|\operatorname{div}w_T\|_2^2
 =\|\nabla w_T\|_2^2+2\|w_T\cdot n\|_{L^2(S^2)}^2,
 \label{hs:three-gaffney}
\end{equation}
initially for smooth fields and then by trace-preserving approximation
on the smooth ball.  Poincare's inequality with the tangential trace
condition excludes constant vectors and bounds the $L^2$ norm.
Thus $C_q\leq(1+d)C$ is sufficient.

Solve on $X_q$
\begin{equation}
 \int\operatorname{curl}w\cdot\operatorname{curl}\overline z
       -\kappa^2q w\cdot\overline z
 =\kappa^2\int qE_0\cdot\overline z.
 \label{hs:three-local-variational}
\end{equation}
For $\kappa^2\varepsilon_h C_q^2<1/2$ this is coercive and gives
$\|w\|_{H(\operatorname{curl})}\leq C\kappa^2\|E_0\|_2$.
It is also the equation for every test in $H_0(\operatorname{curl})$:
the weighted Helmholtz decomposition splits such a test into an
$X_q$ part and a gradient from $H_0^1$, and both sides vanish on
the gradient part.  Hence $E=E_0+w$ satisfies
$\operatorname{curl}\operatorname{curl}E=\kappa^2qE$ and
$H=(i\kappa)^{-1}\operatorname{curl}E$ completes the exact Maxwell
solution.

On an interior ball, cutoff curl/div regularity gives
\begin{equation}
 \|\operatorname{curl}w\|_{H^1(B_{1/2})}
 \leq C\left(\|\operatorname{curl}w\|_2
              +\kappa^2\|q(E_0+w)\|_2\right)=O(\kappa^2).
 \label{hs:three-local-curl-small}
\end{equation}
Apply the lifting to $\operatorname{curl}w$.  Its $W$ has $H^2$
norm $O(\kappa^2)$; the potential in $E=\nabla v+W$ differs from
$r^\lambda\phi$, up to a constant, by $O(\kappa^2)$ in $H^1$.
The averaged formula in Lemma~\ref{hs:three-coefficient} therefore
gives $c(E)=1+O(\kappa^2)$.  This proves nontriviality for small
positive $\kappa$.  The local tangential boundary data used to
construct this solution are a mathematical matching device.  The
physical construction below uses global incoming waves and has no
PEC boundary.
\end{proof}

\subsection{A uniform finite-device Maxwell inverse at fixed small contrast}
\label{hs:three-volume-subsection}

The following inverse controls the complete response of the finite
dielectric, including multiple scattering among the inclusions.  Small
contrast makes the volume operator invertible uniformly over the family
used for rounding.  It is a device for controlling the global problem;
the local conical exponent remains below one at every positive contrast.

\begin{lemma}[Uniform volume-integral inverse]
\label{hs:three-volume}
Fix a ball $B_L$ and $k>0$.  There is $C_{kL}<\infty$ such that
the electric volume operator
\begin{equation}
 \mathcal K_k f=(k^2I+\nabla\nabla)\Phi_k*f,
 \qquad \Phi_k(x)=\frac{e^{ik|x|}}{4\pi|x|},
 \label{hs:three-volume-operator}
\end{equation}
restricted to $B_L$, with $f$ zero extended, has $L^2$ norm at most
$C_{kL}$.  For $0<d<(2C_{kL})^{-1}$ and any measurable
$0\leq\chi\leq d$ supported in $B_L$,
\begin{equation}
 E=E^{\rm in}+\mathcal K_k(\chi E)
 \label{hs:three-volume-equation}
\end{equation}
has a unique solution and
$\|(I-\mathcal K_k\chi)^{-1}\|\leq2$.
It is the unique outgoing Maxwell scattering field for
$\varepsilon_r=1+\chi$.  An outgoing electric source problem with
compact $L^2$ forcing is likewise well posed.
\end{lemma}

\begin{proof}
Split
$\mathcal K_k=\nabla\nabla\Phi_0*
 +[k^2I\Phi_k+\nabla\nabla(\Phi_k-\Phi_0)]*$.
The first operator has Fourier multiplier
$-\xi\xi^T/|\xi|^2$, of norm at most one on all-space $L^2$;
this includes its distributional diagonal term.  The bracketed
matrix kernel is locally integrable: the expansion
$\Phi_k-\Phi_0=ik/(4\pi)-k^2|x|/(8\pi)+O(k^3|x|^2)$
shows a Hessian of order $1/|x|$.  Away from zero it is smooth.
Young's inequality after cutting the kernel off at $|x|=2L$
therefore bounds the remainder by its finite matrix $L^1$ norm.
Rescaling $x$ by $L$ shows that the resulting constant depends only
on $kL$.  This proves the operator estimate.

The Neumann series proves the inverse bound, uniformly over all
the admitted geometries.  The dyadic kernel
$k^{-2}\mathcal K_k$ is the outgoing fundamental solution of
$\operatorname{curl}\operatorname{curl}-k^2$.  Consequently
\eqref{hs:three-volume-equation} gives the Maxwell equations and
radiation condition in distributions.  Conversely, subtracting
that representation from an outgoing solution gives an entire
outgoing vacuum solution, which is zero by the spherical-wave
expansion.  This proves uniqueness and equivalence, including for
discontinuous $\chi$.  An electric forcing $f\in L^2_c$ replaces
$E^{\rm in}$ by $k^{-2}\mathcal K_k f$ on a ball enclosing its
support; the same inverse applies when that support is in $B_L$.
Only this latter case is needed below.
\end{proof}

For the theorem choose $L=1/k$ and fix once and for all
\begin{equation}
 0<d<\min\{\varepsilon_+-1,(2C_1)^{-1}\},
 \qquad \varepsilon_h=1+d.
 \label{hs:three-fixed-contrast}
\end{equation}
Every finite collection of tips and inclusions can be placed in a
much smaller ball whose projected closure lies in $\mathcal P$.
The containing comparison ball of radius $1/k$ is only used for
the inverse; it is not extra material.

\subsection{Physical illumination, total-field density, and rounding}
\label{hs:three-global-subsection}

The incoming field is a superposition of plane waves with a square
integrable angular density.  Its incoming power is finite and can be
normalized to one.  The density result below concerns the resulting
\emph{total} fields in the actual dielectric, not just the incident waves.
It connects the local conical solutions to one globally admissible source.

We now restore physical units: $E$ is the physical electric field
and $H$ is the physical magnetic field, without the local $Z_0$
rescaling used above.  For a smooth tangential density
$g:S^2\to\mathbb C^3$,
$d\cdot g(d)=0$, use the physical electric incident field
\begin{equation}
 E_g^{\rm in}(x)=\frac{k\sqrt{Z_0}}{\sqrt2\,\pi}
                 \int_{S^2}g(d)e^{ikd\cdot x}\,dS(d),
 \qquad
 H_g^{\rm in}(x)=\frac{k}{\sqrt{2Z_0}\,\pi}
                 \int_{S^2}d\times g(d)e^{ikd\cdot x}\,dS(d).
 \label{hs:three-illumination}
\end{equation}
Stationary phase on the sphere gives an incoming electric amplitude
$\sqrt{2Z_0}\,g(-\widehat x)/r$, up to a phase of unit modulus.
The radial incoming flux is $|E^{\rm in}_{\rm incoming}|^2/(2Z_0)$,
so the total incoming power is exactly $\|g\|_{L^2(S^2)}^2$.
This is finite total power, rather than power per invariant length.

\begin{lemma}[Total-field Maxwell Runge approximation for these devices]
\label{hs:three-runge}
Let the small-contrast coefficient be piecewise constant, with finitely
many smooth interface pieces and finitely many conical vertices and
joining curves.  Let $Q$ be a closed ball, or a finite disjoint union
of closed balls, compactly contained in the comparison ball $B_L$
and with connected complement.  A source-free Maxwell
electric field defined on a neighborhood of $Q$ can be approximated
in $L^2(Q)^3$ by total electric fields from
\eqref{hs:three-illumination}.
\end{lemma}

\begin{proof}
Take $f\in L^2(Q)^3$ annihilating all such total fields under the
complex bilinear pairing, and solve
$(\operatorname{curl}\operatorname{curl}-k^2\varepsilon_r)W=f$
outgoing by Lemma~\ref{hs:three-volume}.  Orthogonality to every
smooth tangential density says
$\int_Q f\cdot E_{d,p}=0$ for all incident plane waves
$p e^{ikd\cdot x}$ with $p\cdot d=0$.  Continuity in $d,p$
justifies passing from integrated illuminations to individual
plane waves.  Maxwell Green's identity, without complex conjugation,
equates this integral to a nonzero constant times
$p\cdot W_\infty(-d)$.  One may obtain the identity directly by
inserting the dyadic outgoing representation; the pairing of two
outgoing solutions has zero boundary Wronskian.  Since the electric
far field is tangential, testing all $p\perp d$ proves
$W_\infty=0$.  The vacuum vector spherical-wave expansion then
gives $W=0$ outside a sufficiently large sphere.

The exterior of $Q$ is connected.  Unique continuation here is
elementary within each material: the electric and magnetic fields
satisfy constant-coefficient Helmholtz equations.  Zero extends
across an open smooth interface because both tangential electric
and magnetic traces are zero; extending by zero gives a weak
constant-coefficient Maxwell solution on a ball crossing that
interface, hence an analytic one.  Paths avoid the finitely many
vertices and joining curves and cross only open interface pieces.
Thus $W=0$ outside $Q$.
Both $W$ and $\operatorname{curl}W$ are in local
$H(\operatorname{curl})$, and have zero tangential traces on
$\partial Q$.  For every local homogeneous solution $V$, Green's
identity consequently gives
$\int_Q f\cdot V=\int_QW\cdot
(\operatorname{curl}\operatorname{curl}-k^2\varepsilon_r)V=0$.
The annihilator characterization of the $L^2$ closure proves density.
This is density of total fields in the actual material, not an
assumed free-space approximation inside it.
\end{proof}

The rounding estimate has two distinct roles: $L^2$ convergence transfers
large values from the sharp reference field, while the collar bound confines
the resulting peaks. The latter depends on regularity estimates in fixed
smooth-interface charts away from the shrinking tips; convergence in
$L^2$ alone does not supply a pointwise bound on the collars.

\begin{lemma}[Finite-device rounding continuity]
\label{hs:three-rounding}
Let $\chi_\rho,\chi$ be supported in the common comparison ball,
$0\leq\chi_\rho,\chi\leq d$, with $\chi_\rho\to\chi$ almost
everywhere.  For one fixed incident field, their total electric
fields satisfy $E_\rho\to E$ in $L^2(B_L)^3$.
For the smooth rounded conical family used here, suppose in addition
that the coefficients agree exactly with one fixed smooth reference
body on a neighborhood of each prescribed sphere collar, for every
sufficiently small rounding parameter.  The collars avoid all vertices
and joining curves.  Then the continuous electric fields on both closed
material sides have one common finite bound on those collars.  This
includes collars intersecting smooth conical interfaces.
\end{lemma}

\begin{proof}
Subtract the volume equations:
\begin{equation}
 E_\rho-E=(I-\mathcal K_k\chi_\rho)^{-1}
                  \mathcal K_k((\chi_\rho-\chi)E).
 \label{hs:three-rounding-identity}
\end{equation}
Dominated convergence makes the last multiplication tend to zero
in $L^2$, and Lemma~\ref{hs:three-volume} bounds both operators
uniformly.  This proves the first claim.

For the collar bound, write the actual total field as
$E_\rho=\nabla v_\rho+W_\rho$, retaining the same fixed smooth
incident field.  The convergent volume unknowns have bounded source
norms; the compact scalar Green operators give bounded local scalar
potential and gradient norms, and bounded $H^2$ correction norms.
Choose a fixed smooth rounded reference body that agrees with every
later body near the collar.  Its regular interfaces supply fixed
signed graph charts; homogeneous neighborhoods complete the cover.

In each chart the actual scalar transmission equation is localized
with nested smooth cutoffs.  A regional difference-quotient energy
estimate first derives the mixed derivative entering the differentiated
forcing.  Thus no second derivative of the original potential on an
outer cutoff annulus is assumed.  Two tangential iterations and the
normal-flux equation then give continuous tangential and flux
representatives with bounds depending only on the original scalar and
forcing norms and the fixed chart data.  Reconstructing the physical
gradient gives uniformly bounded actual electric branches on both
closed material sides.  A finite cover of the compact sphere gives
one bound on an open collar, chosen before the rounding index.
The same local regularity argument, without a uniform constant, gives
continuous one-sided branches for every fixed smooth rounded device.
No estimate uniform at a shrinking tip is used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hs:three-packing}]
Select distinct centers $p_j$ in the planar patch and sufficiently
small disjoint balls about them.  Put two opposite dielectric cones
at each center, with opening angle from \eqref{hs:three-caps}.
They agree exactly with the homogeneous conical geometry on a
smaller ball, and are smoothly capped farther away, all within
the selected neighborhood.  Their closures touch only at the
center in this sharp reference geometry.  The projections of all
these neighborhoods lie in $\mathcal P$, and their total support
fits in a ball of radius $1/k$.

For each selected vertex, Lemma~\ref{hs:three-local-excitation}
constructs a local finite-frequency field with nonzero coefficient.
Lemma~\ref{hs:three-runge} approximates it on a slightly larger
ball than that used to measure the coefficient.
Lemma~\ref{hs:three-coefficient} then shows that the coefficient
$c_j(E_g)$ is a nonzero continuous linear functional of the smooth
tangential incident density $g$.  Choose one density outside the
finite union of its kernels, exactly as in
Proposition~\ref{hs:simultaneous}, and divide by its $L^2(S^2)$ norm.
All coefficients remain nonzero, and the incoming power is one.

Fix disjoint observation balls $Q_j$ of diameter less than $\ell$
inside the exact conical regions, and round all tips inward while
leaving their collars unchanged.  The result has $2N$ disjoint smooth
inclusions and the same two material values.  The changed sets shrink
to the finite vertex set.  Lemma~\ref{hs:three-rounding} gives a common
bound $B$ for both actual material-side traces on all fixed collars,
uniformly for sufficiently small rounding parameters.

Choose $S>\max\{M,2B\}$.  Each nonzero conical coefficient supplies
a positive-volume superlevel $|E|>2S$ inside its observation ball.
Local $L^2$ convergence preserves a positive-volume superlevel
$|E_\rho|>S$ in every ball for all sufficiently small $\rho$.
The continuous one-sided branches attain their joint maximum on the
compact ball.  Each maximum exceeds $S$ and twice the collar bound.
The collar is therefore a strict low barrier for its half-amplitude
superlevel set.  Its full connected component is compact and stays
strictly inside the observation ball, proving \eqref{hs:three-peak}.
All choices of illumination precede rounding; the same normalized
input is used for every rounded field.
\end{proof}

\begin{corollary}[Finite-region volume-to-peak ratios in three dimensions]
\label{hs:three-regional-volume}
Along the rounded sequence for one fixed sharp configuration and
one normalized input, electromagnetic energy in a fixed bounded
region stays bounded, while the electric maximum in every selected
ball tends to infinity.  Each resulting finite-region energy-to-peak
ratio tends to zero.  This is a driven local-energy statement, not
an all-space modal normalization.
\end{corollary}

\begin{proof}
The electric $L^2$ norms are uniformly bounded by the volume inverse.
The magnetic fields are bounded on fixed bounded regions by the
Maxwell equations, the local curl estimate, and exterior vacuum
regularity; a slightly larger comparison ball may be used for the
cutoffs.  For every finite amplitude threshold, the sharp field has a
positive-volume superlevel in every selected ball.  Local $L^2$
convergence preserves a smaller superlevel for every sufficiently late
rounded device.  The attained one-sided maxima therefore diverge
along the same family.  The material factors are bounded above and below.
\end{proof}

\subsection{What an exact mode can mean in a finite dielectric device}
\label{hs:three-modal-subsection}

\begin{proposition}[Absence of real-frequency finite-energy modes]
\label{hs:three-no-real-mode}
Let the real positive scalar permittivity be constant on finitely
many material pieces with piecewise smooth interfaces, and equal
one outside a bounded set.  At a fixed real $\omega>0$, a source-free
Maxwell field with finite all-space electromagnetic energy is zero.
The same conclusion holds for an outgoing source-free field,
without a finite-energy assumption.
\end{proposition}

\begin{proof}
In the exterior vacuum every Cartesian component satisfies the
scalar Helmholtz equation.  A spherical harmonic expansion of an
$L^2$ exterior solution has radial terms proportional to incoming
and outgoing spherical Hankel functions.  Each nonzero radial
combination has nondecaying mean radial $L^2$ mass, because its
leading amplitude is a nonzero combination of $e^{ikr}$ and
$e^{-ikr}$ divided by $r$.  It cannot be square integrable on
$(R,\infty)$ with volume weight $r^2$.  Orthogonality of spherical
harmonics excludes cancellation between different angular terms.
Thus a finite-energy field is zero in the exterior.
For an outgoing source-free field, the real part of the complex
Poynting identity instead sets its nonnegative far-field radiation
power to zero, giving the same exterior conclusion.
Tangential electric and magnetic continuity then propagates zero
across each open smooth material interface by the constant-coefficient
extension argument used in Lemma~\ref{hs:three-runge}.
Paths can avoid the finite lower-dimensional interface singular sets.
Hence the field is zero everywhere.
\end{proof}

This proposition diagnoses an inappropriate literal interpretation
of the modal numerator; it does \emph{not} refute the tutorial's
high-$Q$ or quasinormal-mode interpretation.  A finite radiating
resonator has complex-frequency poles.  Their outgoing fields grow
at spatial infinity and require a specified regularized mode norm,
or a justified high-$Q$ approximation, instead of the ordinary
positive all-space energy integral.  The tutorial explicitly notes
open-cavity generalizations of its mode-volume definition.

\begin{remark}[The driven proof and the separate modal construction]
\label{hs:three-modal-gap}
Theorem~\ref{hs:three-packing} establishes the finite-device \emph{driven}
point-localization statement given above.  It does not turn the chosen
illumination into a resonator mode.  A possible modal route starts
with a simple isolated dielectric resonance, inserts finitely many
small conical inclusions where its electric field is nonzero, and
then rounds their tips.  To complete that route one must prove
that a single continued resonance has nonzero conical coefficients
at every selected vertex, and that the chosen resonance normalization
stays finite and nonzero under insertion and rounding.  These are
not consequences of Runge approximation: Runge varies external
illumination, whereas a pole's eigenfield is fixed by its homogeneous
outgoing eigenproblem.  Strong local field convergence without a
coefficient topology also does not prove nonzero singular coefficients.
Sections~\ref{hs:modal-next-section} and~\ref{ms:section} establish
these conditions for the particular modal family considered there.
Eventual nonzero excitation
is proved by a strict annular pairing in
Theorem~\ref{hs:modal-coefficient-continuation}, without requiring
continuation of the intrinsic coefficient through zero contrast; a simple pole,
its genuine reciprocal normalization and its rounded continuation
are proved in Lemmas~\ref{ms:sphere-simple}--\ref{ms:rounding}.
The resulting closed modal statement is
Theorem~\ref{ms:modal-packing}.  It does not rely on varying a driven
illumination or on a divergent all-space positive energy integral.
\end{remark}

\section{Excitation of conical points by one genuine resonance}
\label{hs:modal-next-section}

This section proves a local bridge that the driven-field construction
does not provide: a single analytically continued Maxwell resonance
retains a nonzero electric singular coefficient at every member of a
finite family of newly inserted conical points.  The contrast of the
insertions may depend on that finite family; the bounds
$1\leq\varepsilon_r\leq\varepsilon_+$ do not change.  A resonance here
has a complex frequency and satisfies the analytically continued
outgoing condition.  It is not a real-frequency driven solution.

The issue is not merely whether each cone \emph{can} support a singular
field.  A resonator mode is selected by the global source-free problem,
so we cannot tune an independent illumination at each tip.  We start with
one mode that is nonzero at the proposed insertion points, add small
positive-contrast cones, and show that the resulting \emph{same} continued
mode excites each tip.  This section proves the local excitation step;
Section~\ref{ms:section} constructs and normalizes the global mode.

\subsection{The angular branch through a homogeneous medium}

The two spherical caps below encode opposite conical sectors.  As their
contrast tends to zero, the angular eigenfunction approaches a linear
potential along the cone axis.  Its electric field approaches a constant
axial vector.  At every positive contrast in the family the exponent is
less than one, so a nonzero coefficient produces an unbounded field at
the sharp tip.  The limiting constant field tells us which component of
the original mode can excite this singularity.

Fix an axis $e\in S^2$, a number $t\in(1/\sqrt3,1)$, and put
\begin{equation}
 a(\widehat x)=\mathbf1_{\{|\widehat x\cdot e|>t\}},\qquad
 q_\eta(\widehat x)=1+\eta a(\widehat x).
 \label{hs:modal-angular-material}
\end{equation}
The physical permittivity near a selected point is
$\varepsilon_b q_\eta$, where $1<\varepsilon_b<\varepsilon_+$ is the
permittivity of its initially homogeneous host.  The contrast parameter is real and positive.  We need a convergent
real angular family; analytic continuation of its singular coefficient
or of its angular eigenfunction is not required.

\begin{lemma}[A positive-contrast angular family]
\label{hs:modal-angular-branch}
Fix $1/2\leq t<1$ and any sequence $\eta_j>0$ tending to zero.
There are real, axisymmetric, odd angular eigenfunctions $\phi_j$
and numbers $0<\lambda_j<1$, $\nu_j=\lambda_j(\lambda_j+1)$,
satisfying
\begin{equation}
 -\operatorname{div}_{S^2}(q_{\eta_j}\nabla_{S^2}\phi_j)
       =\nu_j q_{\eta_j}\phi_j,
 \qquad \int_{S^2}q_{\eta_j}\phi_j\,dS=0.
 \label{hs:modal-angular-branch-equation}
\end{equation}
They may be normalized so that $\nu_j\to2$, $\lambda_j\to1$,
$\phi_j(\widehat x)\to\widehat x\cdot e$, and, almost everywhere on
the sphere, the corresponding
angular electric vector
$\lambda_j\phi_j\widehat x+\nabla_{S^2}\phi_j$ tends to $e$.
The angular bounds needed for dominated convergence are uniform
along this family.  The construction below uses $t=3/4$.
\end{lemma}

\begin{proof}
Use the regular polar and odd equatorial Legendre solutions of the
angular equation, and impose potential continuity and weighted normal
flux continuity at the cap boundary.  Their matching determinant
$D(\eta,t,\nu)$ is continuous for $0\leq\nu\leq2$.
It is negative at zero and equals $\eta t>0$ at two, so it has
a root $\nu_j\in(0,2)$ for each positive contrast.  The associated
piecewise profile and its weighted flux satisfy the full weak angular
equation; odd symmetry gives the zero weighted mean.

At zero contrast the only determinant root in $[0,2]$ is two.
Indeed, test its weak angular equation against $\widehat x\cdot e$
and test the weak tangential gradient identity against the constant
axial vector.  These give, for the same strictly positive profile-axis
pairing $I$, the identity $2I=\nu I$.  Positivity follows from the
polar and odd equatorial profiles for $t\geq1/2$.
Every subsequential limit of the roots is a zero-contrast root by
continuity of the determinant.  Compactness therefore gives
$\nu_j\to2$ and $\lambda_j=(-1+\sqrt{1+4\nu_j})/2\to1$.
The convergent Legendre series and their first derivatives give
the stated normalized profile and electric-vector limits, together
with the uniform angular majorants.  This supplies the real family
used in the annular pairing argument.
\end{proof}

\subsection{Nonvanishing from an annular pairing}

We use only positive real contrasts in the following excitation step.
The singular coefficient need not be continued analytically, or even
shown to converge, as the contrast tends to zero.

The proof tests each mode against a localized angular pattern on an
annulus around the tip. The key estimate is uniform as the contrast tends
to zero: if the singular coefficient vanished, the pairing would be small
compared with the annulus size. The same pairing converges to a nonzero
multiple of the original mode's axial field. Choosing the annulus
sufficiently close to the tip makes these conclusions incompatible. The
uniform estimate depends on cancellation of the constant part of the
regular correction; simple $L^2$ convergence alone cannot provide it.

\begin{theorem}[Eventual excitation by a convergent mode family]
\label{hs:modal-coefficient-continuation}
Let $\eta_j>0$ tend to zero and let $E_j$ be actual outgoing
volume-response Maxwell fields in a fixed conical ball $B_b(p)$ with material
$\varepsilon_bq_{\eta_j}$ as in \eqref{hs:modal-angular-material}.
Assume their frequencies are nonzero and bounded, their compactly
supported volume sources have uniformly bounded $L^2$ norms in one
fixed containing ball, and $E_j\to E_0$ in $L^2(B_b(p))^3$.
Suppose $E_0$ has a continuous representative near $p$ and
$E_0(p)\cdot e\ne0$.  Then the intrinsic conical coefficients of
$E_j$ are nonzero for all sufficiently large $j$.
\end{theorem}

\begin{proof}
The real angular eigenpairs in Lemma~\ref{hs:modal-angular-branch}
have $\nu_j\to2$, $\lambda_j\to1$, and $\lambda_j<1$ for
all sufficiently large $j$.  The actual compact-source volume
representation supplies the decomposition used in
Lemma~\ref{hs:three-coefficient}.  Its regular correction $W_j$
has a common bound
\begin{equation}
 |W_j(x)-W_j(p)|\leq M|x-p|^\alpha
 \qquad (x\in B_b(p)),
 \label{hs:modal-holder-bound}
\end{equation}
for some $M<\infty$ and $\alpha>0$.  Indeed, on the fixed source
ball the difference of two scalar outgoing Green rows has squared
$L^2$ norm $O(|x-p|)$: split the source ball into a near part and
its complement and use the $1/r$ kernel and its $1/r^2$ derivative.
Cauchy--Schwarz and the uniform source and frequency bounds give
\eqref{hs:modal-holder-bound}, with $\alpha=1/2$.

Let $P_j(\zeta)$ be the electric field's angularly projected pairing
with a smooth nonnegative radial test $\zeta$ supported in $(0,b)$.
Subtracting the constant $W_j(p)$ before solving the projected
radial equation removes the apparent $1/(1-\lambda_j)$ singularity.
The angular eigenvalue identity cancels the constant correction
exactly.  The remaining forcing is $O(r^\alpha)$, and the regular
particular solution is $O(r^{1+\alpha})$ uniformly as
$\lambda_j\uparrow1$.  Finite local energy excludes the singular
homogeneous solution.  Consequently, if the intrinsic coefficient
is zero, there is a constant $C$ independent of $j$ such that
\begin{equation}
 |P_j(\zeta)|\leq CM\int_0^b r^{2+\alpha}|\zeta(r)|\,dr.
 \label{hs:modal-zero-pair-bound}
\end{equation}
This is the zero-coefficient consequence of the same radial
projection and coefficient formula used in
Lemma~\ref{hs:three-coefficient}.

For each fixed $\zeta$, the $L^2$ convergence of the actual fields
and convergence of the real angular projections give
$P_j(\zeta)\to P_0(\zeta)$.  The limiting pairing has the form
\begin{equation}
 P_0(\zeta)=c_t\int_0^b r^2\zeta(r)A(r)\,dr,
 \qquad c_t>0,\quad A(r)\longrightarrow E_0(p)\cdot e
 \quad(r\downarrow0),
\end{equation}
where $A$ is the corresponding spherical average of the continuous
limiting field.  Choose a nonzero nonnegative bump supported in a
sufficiently small annulus.  Continuity and $A(0)\ne0$ give a
strict lower bound on $|P_0(\zeta)|$ proportional to
$\int r^2\zeta$, whereas the right side of
\eqref{hs:modal-zero-pair-bound} has the extra factor $r^\alpha$.
Thus the latter is strictly smaller than $|P_0(\zeta)|$.  The
convergence of $P_j$ contradicts zero coefficient for every
sufficiently large $j$.  The conclusion uses the actual fields and
their local $L^2$ limit; it does not infer nonvanishing merely from
$L^2$ closeness without this quantitative projection estimate.
\end{proof}

\begin{corollary}[Simultaneous excitation by one mode]
\label{hs:modal-all-coefficients}
Suppose one family of actual resonant fields satisfies the theorem
at each of finitely many disjoint conical balls, with the same
positive contrasts $\eta_j\downarrow0$, and that its limiting field
has a nonzero axial component at each center.  Then one sufficiently
large index $j$ gives one resonance whose intrinsic coefficient is
nonzero at every selected vertex.  The contrast can also be chosen
below any prescribed positive ceiling, including that required by
$\varepsilon_b(1+\eta_j)\leq\varepsilon_+$.
\end{corollary}

\begin{proof}
Apply the theorem at each center and take the maximum of the finitely
many resulting indices.  The selected coefficients belong to the
same actual eigenfield and the same complex resonance.
\end{proof}
\subsection{Conditional transfer to rounded modal peaks}

The next proposition isolates the global spectral assumptions needed by
the local argument: one continuing resonance, a stable nonzero normalization,
and control of the rounded fields on collars. It is a conditional transfer
statement; the next section verifies its hypotheses for an explicit
sphere-based family.

\begin{proposition}[Transfer from a simple resonance to rounded modal peaks]
\label{hs:modal-transfer}
Assume a finite homogeneous dielectric sphere with permittivity
$\varepsilon_b\in(1,\varepsilon_+)$ has a simple resonance in the
axisymmetric TM sector, whose axial electric component is nonzero
on an open interval of its symmetry axis.  Assume furthermore:
\begin{enumerate}
\item This sector's eigenpair has a holomorphic continuation under
the finite axisymmetric cone insertions in
Corollary~\ref{hs:modal-all-coefficients}.
\item An explicitly specified genuine QNM normalization is finite,
nonzero and continuous along that branch and under the rounded
approximations below.
\item Rounding the conical vertices while retaining the same
material values gives a nearby resonance and normalized eigenfield
converging locally in $L^2$, with uniformly bounded one-sided fields
on fixed smooth-interface collars away from the vertices.
\end{enumerate}
Then, for every finite $N$ and every $M,\ell>0$, one normalized
resonance of a finite smooth dielectric has $N$ disjoint
three-dimensional peak balls of diameter less than $\ell$, each
with one-sided maximum larger than $M$ and a collar maximum smaller
than half its peak.  Their centers may be placed on a line in a
prescribed open plane patch, and their projections may be contained
in that patch, provided that the chosen nonzero axial interval is
positioned to meet the patch.  If the symmetry axis lies in that
plane and the rounding remains axisymmetric, a maximizing point
in each ball can itself be selected in the plane patch.  The
surrounding resonator need not project into the patch.  A maximum
off the symmetry axis may belong to a rotational ring inside its
small ball; no nondegeneracy or uniqueness of a maximum is asserted.
\end{proposition}

\begin{proof}
Choose $N$ distinct axial centers in a sufficiently short nonzero
subinterval and choose disjoint balls and insertions as small as
necessary.  Axisymmetric insertions preserve the indicated sector.
Choose one small positive contrast from
Corollary~\ref{hs:modal-all-coefficients}.  Its one normalized sharp
resonance is unbounded at every tip.  The uniform collar hypothesis
gives one bound for all sufficiently late rounded modes on the
chosen collars.  In each ball, essential unboundedness gives a
positive-volume superlevel above twice that common collar bound and
the target $M$, with strict margins.  Local $L^2$ convergence
preserves a positive-volume superlevel above these thresholds at
every sufficiently small rounding scale.  The eventual collar bound
and finiteness of the collection let one choose a common scale.
Smooth-interface regularity
makes the one-sided maxima on the closed balls finite and attained;
each peak lies inside its ball because of the collar inequality.
This is the same final compactness step as the driven construction,
but it is applied to a homogeneous resonance branch with its stated
QNM normalization.

For the last placement assertion, an axisymmetric vector field
obeys $E(\mathcal R x)=\mathcal R E(x)$ under rotations about its
axis, and therefore $|E|$ is invariant.  The same is true for its
one-sided material traces.  A ball centered on that axis is
rotation invariant.  Rotate any maximizing point into the specified
plane through the axis; it stays in the same ball and retains its
maximal value.  The projection constraint puts this representative
in the prescribed patch.
\end{proof}

This proposition is a proved implication with explicit global
hypotheses.  Lemmas~\ref{ms:sphere-simple}, \ref{ms:continuation},
\ref{ms:normalization}, and~\ref{ms:rounding} supply those hypotheses
for the finite-device construction in Theorem~\ref{ms:modal-packing}.
Theorem~\ref{hs:modal-coefficient-continuation} and
Corollary~\ref{hs:modal-all-coefficients} establish its local
excitation bridge.  No resonance is inferred from a driven field,
and no radiating mode is normalized by a divergent all-space positive
energy integral.  A real dilation fixes the real part of the
nonzero resonance frequency; its negative imaginary part remains
part of the QNM statement.

\section{Spectral construction and normalization of the modal branch}
\label{ms:section}

This section supplies the global hypotheses used by
Proposition~\ref{hs:modal-transfer}.  Frequencies in this section are
complex vacuum wavenumbers.  An outgoing resonance means the
analytic continuation of the vacuum outgoing Green function from
$\operatorname{Im}k>0$; no decay at real spatial infinity is imposed
when $\operatorname{Im}k<0$.  The material is still real, positive,
scalar, nondispersive, and equal to vacuum outside a bounded set.
The normalization below is a reciprocal Green-function residue norm.
It is not a positive all-space energy integral.

The construction starts with a dielectric sphere whose selected electric
resonance has a nonzero axial field.  A sequence of radial dipole
resonances provides arbitrarily high quality factor.  Small conical
insertions preserve one simple resonance in a specified symmetry sector;
the preceding section shows that the continued field excites all their
tips.  Rounding then yields a smooth finite device with large, localized
peaks in that same mode.  Finally, a spatial dilation restores the exact
target real frequency without changing the quality factor.

There are two distinct reasons for the spectral machinery.  The pole
must survive changes of the material and remain a genuine outgoing
Maxwell solution; separately, the amplitude of its eigenfield must be
fixed by a nonzero normalization that also survives those changes.  The
following subsections establish those properties before combining them
in Theorem~\ref{ms:modal-packing}.

\subsection{A compact analytic pencil and continuity under rounding}

An eigenfield can be multiplied by any nonzero constant, so convergence
of modes requires a choice of scale.  The operator pencil below first
locates resonances as values of $k$ at which the source-free volume
equation has a nonzero solution.  Splitting off the static part leaves
a compact analytic problem.  This form also controls changes in the
material that converge almost everywhere, as happens when tips are
rounded; pointwise material convergence alone would not generally give
operator-norm convergence of the original multiplication operator.

Let $B$ be a ball containing all material changes, let
$X=L^2(B;\C^3)$, and extend its elements by zero when applying
whole-space operators.  Write $\chi=\varepsilon_r-1$.  With
$\Phi_k(x)=e^{ik|x|}/(4\pi|x|)$, put
\begin{equation}
 K(k)f=\left.(k^2I+\nabla\nabla)\Phi_k*f\right|_B,
 \qquad L_\chi(k)=I-K(k)\chi.
 \label{ms:pencil}
\end{equation}
Multiplication by $\chi$ is included in the last expression.
The static longitudinal Fourier projection, compressed to $B$, is
denoted by $P$.  It satisfies $P=P^*$ and $0\leq P\leq I$.
The distributional identity
\begin{equation}
 K(k)=-P+R(k),\qquad
 R(k)=k^2\Phi_k I+\nabla\nabla(\Phi_k-\Phi_0),\qquad R(0)=0
 \label{ms:compact-split}
\end{equation}
holds as an identity of bounded operators on $X$.

\begin{lemma}[Analytic Fredholm reduction with a fixed material bound]
\label{ms:fredholm}
For every measurable $0\leq\chi\leq C$ supported in $B$,
\begin{equation}
 L_\chi(k)=A_\chi F_\chi(k),\quad
 A_\chi=I+P\chi,\quad
 F_\chi(k)=I-A_\chi^{-1}R(k)\chi
 \label{ms:factorization}
\end{equation}
has $A_\chi$ invertible with $\|A_\chi^{-1}\|\leq1+C$.
The operator $R(k)$ is an entire Hilbert--Schmidt family, and
$F_\chi$ is an analytic identity-minus-compact pencil with
$F_\chi(0)=I$.  Its noninvertible values are isolated, of finite
algebraic multiplicity.  At $k\ne0$, its kernel is exactly the
restriction to $B$ of the finite local-energy Maxwell resonances
for this material, with exterior field given by \eqref{ms:pencil}.

If $0\leq\chi_j\leq C$ and $\chi_j\to\chi$ almost everywhere
in this same ball, then $F_{\chi_j}(k)\to F_\chi(k)$ in operator
norm, locally uniformly in $k$, as do all $k$ derivatives.
\end{lemma}

\begin{proof}
The Fourier symbol of $\nabla\nabla\Phi_0$ is
$-\xi\xi^T/|\xi|^2$, including its distributional local term.
Taylor expansion of $e^{ikr}$ shows that each entry of the
remaining kernel in \eqref{ms:compact-split} is $O(1/r)$ as
$r\downarrow0$, uniformly for $k$ in compact subsets of $\C$.
The constant term $ik/(4\pi)$ in $\Phi_k-\Phi_0$ has zero Hessian.
The squared kernel is locally integrable in three dimensions;
on bounded $B\times B$ it is integrable.  Its parameter power
series and derivatives have the same local majorants on compact
parameter sets.  This proves the entire Hilbert--Schmidt assertion.

Put $s=\sqrt\chi$.  The positive selfadjoint operator $I+sPs$
has inverse of norm at most one, and direct multiplication gives
\begin{equation}
 A_\chi^{-1}=I-Ps(I+sPs)^{-1}s.
 \label{ms:static-inverse}
\end{equation}
This proves the stated bound and factorization.  Analytic Fredholm
theory applies, with the invertible value at zero fixing its
nontrivial alternative.  This application needs no small contrast,
smooth boundary, or uniform feature size.

For completeness, the volume representation is an exact Maxwell
equation.  In distributions,
$(\operatorname{curl}\operatorname{curl}-k^2)K(k)f=k^2f$.
Consequently a kernel vector extended by $E=K(k)(\chi E)$
satisfies $\operatorname{curl}\operatorname{curl}E
=k^2(1+\chi)E$.  Its curl is locally square integrable, by
the first-derivative Newton-potential estimate; equivalently this
follows from local cutoff testing.  Set $H=(ik)^{-1}\operatorname{curl}E$
in units with vacuum impedance one.  This gives the two first-order
Maxwell equations and the outgoing continued representation.
Conversely, subtracting this volume field from any such resonance
leaves an entire vacuum Maxwell field regular at the origin and
outgoing outside a ball.  In each vector spherical harmonic its
regular radial function and outgoing radial function have nonzero
Wronskian for $k\ne0$, so all coefficients vanish.  Thus the
restriction is a kernel vector.  A zero restriction gives the zero
global field.

Almost-everywhere convergence and the common bound give strong
convergence of the multiplication operators.  The resolvent identity
and \eqref{ms:static-inverse} give strong convergence of $A_{\chi_j}^{-1}$
with a uniform bound.  Dominated convergence of the integral kernels
gives $R(k)\chi_j\to R(k)\chi$ in Hilbert--Schmidt norm.
A uniformly bounded strongly convergent operator sequence converges
in norm after composition on the right with a fixed compact operator:
approximate that compact operator by finite-rank operators.
Apply this observation to $A_{\chi_j}^{-1}R(k)\chi$ and add the
Hilbert--Schmidt difference.  Compactness in the parameter $k$ makes
the convergence locally uniform; Cauchy's formula gives the same
claim for derivatives.
\end{proof}

All these arguments also hold on a fixed closed symmetry sector
preserved by $P$, $R(k)$, and the material multiplication.  We use
the axisymmetric electric sector: $E$ has only meridional components
and $H$ only the azimuthal component in cylindrical coordinates.
Rotationally invariant scalar material preserves this sector.
It is closed in $L^2$ and orthogonal to the axisymmetric magnetic
sector, both for the Hermitian pairing and for the unconjugated
bilinear pairing.  At the coordinate axis these statements are
understood in the distributional and almost-everywhere sense.

\begin{lemma}[Persistence of a simple resonance]
\label{ms:continuation}
Suppose the restriction of $F_\chi$ to such a fixed sector has an
isolated characteristic value $k_*$ of algebraic multiplicity one.
An analytic $L^\infty$ material perturbation has a locally
holomorphic continued wavenumber $k_\eta$ and nonzero eigenfield
$E_\eta\in X$.  Their values at zero are $k_*$ and a prescribed
nonzero eigenfield.  If instead bounded nonnegative materials
$\chi_j$ converge almost everywhere to $\chi$, and preserve this
sector, they have unique nearby simple characteristic values
$k_j\to k_*$ and eigenfields $E_j\to E$ in $X$, after one fixed
nonzero linear functional fixes their scale.
\end{lemma}

\begin{proof}
Choose closed complements of the one-dimensional kernel and
cokernel of $F_\chi(k_*)$.  The block between those complements
is invertible, and remains so in a small operator-norm neighborhood.
Block elimination reduces the kernel equation to a single scalar
analytic function $f(k)$, multiplied by invertible analytic block
operators.  Algebraic multiplicity one is exactly
$f(k_*)=0$, $f'(k_*)\ne0$.
For an analytic material perturbation, $A_\chi^{-1}$ continues
analytically by a Neumann series near the base material, so every
block is jointly analytic.  The scalar analytic implicit-function
theorem supplies $k_\eta$; back substitution supplies $E_\eta$.
For almost-everywhere material convergence, Lemma~\ref{ms:fredholm}
gives uniform convergence of the blocks and scalar functions on a
small closed disk.  Rouch\'e's theorem gives exactly one zero,
counting multiplicity.  It tends to $k_*$ and is simple.  Back
substitution and a linear functional nonzero on $E$ give the stated
field convergence.  This reduction must use $F$ for the
almost-everywhere convergence claim: the leading multiplication
in $L$ need not converge in operator norm.  Multiplication by $A$
is analytic and invertible and does not alter a characteristic
value's multiplicity or its right kernel.
\end{proof}

\subsection{A simple sphere resonance without a genericity assumption}

We use a sphere because its modes can be separated into angular and
radial factors and its resonance condition can be written explicitly.
The selected dipole-like mode has nonzero axial electric field near the
center, providing places for the cone tips.  Simplicity is required only
within the invariant sector used for the construction; the familiar
degeneracy among other azimuthal directions is not asserted to disappear.

Choose an algebraic real refractive index
$1<n<\sqrt{\varepsilon_+}$, leaving a positive margin for the
subsequent insertions.  Rational numbers already provide this
choice for every $\varepsilon_+>1$.  In a sphere of radius $a$ and
permittivity $n^2$, write $z=ka$ and
$\psi_l(z)=zj_l(z)$, $\xi_l(z)=zh_l^{(1)}(z)$.
Matching the tangential electric and magnetic fields of the regular
interior electric multipole and the outgoing exterior multipole
gives, for $l\geq1$, the determinant
\begin{equation}
 D_l(z)=n\psi_l(nz)\xi_l'(z)-\xi_l(z)\psi_l'(nz).
 \label{ms:mie-denominator}
\end{equation}
Primes mean derivatives with respect to the displayed argument.
For example the interior tangential electric component is
proportional to $\psi_l'(nz)/(nz)$, and its tangential magnetic
component to $n\psi_l(nz)/(nz)$; their exterior analogues are
$\xi_l'(z)/z$ and $\xi_l(z)/z$.  Eliminating their two amplitudes
gives \eqref{ms:mie-denominator}.

\begin{lemma}[Simplicity and separation of electric sphere poles]
\label{ms:sphere-simple}
For algebraic $n>1$, every nonzero zero of $D_l$ is simple, and
$D_l$ and $D_j$ have no common nonzero zero if $l\ne j$.
In the axisymmetric electric sector each such zero is therefore a
simple Maxwell characteristic value.  There are $l=1$ poles
\begin{equation}
 z_m=\frac{\pi(m+1/2)}{n}
       -\frac{i}{2n}\log\frac{n+1}{n-1}+O(m^{-1}),
 \qquad m\longrightarrow\infty.
 \label{ms:pole-asymptotic}
\end{equation}
Their real parts are positive, imaginary parts negative, and
$\operatorname{Re}z_m/(-2\operatorname{Im}z_m)\to\infty$.
The $l=1,m_{\rm az}=0$ interior electric field has a nonzero axial
component at the center and on a sufficiently short axial interval.
\end{lemma}

\begin{proof}
The exact finite spherical-Hankel expansions\cite{dlmfExplicit} are
\begin{align}
 \xi_l(z)&=(-i)^{l+1}e^{iz}p_l(z),&
 z h_l^{(2)}(z)&=i^{l+1}e^{-iz}\widetilde p_l(z),\\
 p_l(z)&=\sum_{s=0}^l\frac{i^s(l+s)!}{2^s s!(l-s)!z^s},&
 \widetilde p_l(z)&=\sum_{s=0}^l\frac{(-i)^s(l+s)!}{2^s s!(l-s)!z^s}.
 \label{ms:hankel-polynomials}
\end{align}
Using $\psi_l=(\xi_l+zh_l^{(2)})/2$, the determinant, up to a
nonzero factor independent of its zero condition, is
\begin{equation}
 C_{l,+}(z)e^{inz}+C_{l,-}(z)e^{-inz},
 \label{ms:exp-polynomial}
\end{equation}
where, with $p=p_l$, $\widetilde p=\widetilde p_l$,
\begin{align}
 C_{l,+}&=(-i)^{l+1}\{i(n-1)p(z)p(nz)
                  +np(nz)p'(z)-p(z)p'(nz)\},\\
 C_{l,-}&=i^{l+1}\{i(n+1)p(z)\widetilde p(nz)
             +n\widetilde p(nz)p'(z)-p(z)\widetilde p'(nz)\}.
 \label{ms:rational-coefficients}
\end{align}
These are rational functions with algebraic coefficients.  They
cannot vanish together at $z\ne0$: the two corresponding equations
would annihilate both independent interior Riccati--Hankel
solutions.  Their nonzero Wronskian would then force both
$\xi_l(z)$ and $\xi_l'(z)$ to vanish, contradicting uniqueness
for their second-order radial equation.  Thus at any zero of $D_l$
both coefficients are nonzero and the equation is equivalently
\begin{equation}
 e^{2inz}=R_l(z):=-C_{l,-}(z)/C_{l,+}(z).
 \label{ms:rational-pole}
\end{equation}
The expansion $p_l(z)=1+i l(l+1)/(2z)+O(z^{-2})$ gives
\begin{equation}
 R_l(z)=(-1)^l\frac{n+1}{n-1}
       \left(1-\frac{i l(l+1)}{nz}+O(z^{-2})\right).
 \label{ms:rational-asymptotic}
\end{equation}
For different parity the leading constants differ; for the same
parity and distinct $l$ the coefficients of $1/z$ differ.  Hence
$R_l-R_j$ is never identically zero when $l\ne j$.

The Lindemann--Weierstrass theorem implies that $e^\alpha$ is
transcendental for every nonzero algebraic complex
$\alpha$\cite{bezivinRobba1989}.  If $D_l$ and $D_j$ had a common
nonzero zero $z$, the nontrivial rational equation
$R_l(z)=R_j(z)$ would make $z$ algebraic.  Equation
\eqref{ms:rational-pole} would make $e^{2inz}$ algebraic, a
contradiction.  If $D_l$ had a multiple nonzero zero, differentiation
of \eqref{ms:rational-pole} would give
$R_l'(z)=2inR_l(z)$.  This too is a nontrivial rational equation:
$R_l'/R_l\to0$ at infinity, whereas $2in\ne0$.
It again makes $z$ algebraic and yields the same contradiction.
No division by a zero coefficient was used at a pole.

Separation of variables decomposes the axisymmetric electric
sector into the degrees $l=1,2,\ldots$, with one azimuthal mode
at each degree.  Regularity at the origin and the outgoing condition
leave one radial amplitude on each side of the sphere.  Locally in
$k\ne0$, solving the inhomogeneous radial equations and matching
them reduces each block, by analytic invertible elimination, to
its two-by-two tangential matching matrix.  Its determinant is
\eqref{ms:mie-denominator} times a nonzero analytic factor.
Thus a simple zero is a one-dimensional simple characteristic
value of that block.  Lemma~\ref{ms:fredholm} excludes accumulation
at a finite nonzero $k$; the other angular blocks are invertible
near the selected zero.  The proved separation across $l$ gives
algebraic multiplicity one in the whole selected sector.
The familiar degeneracy across the other azimuthal indices in the
full sphere is irrelevant to this invariant-sector statement.

For $l=1$ let $r_\infty=-(n+1)/(n-1)$ and choose the centers
$z_m^0$ equal to the two leading terms in
\eqref{ms:pole-asymptotic}.  They obey $e^{2inz_m^0}=r_\infty$.
On the circle $|z-z_m^0|=C/m$, the modulus of
$e^{2inz}-r_\infty$ is at least $cC/m$ for large $m$, with
$c>0$ independent of $m$.  The rational correction
$R_1(z)-r_\infty$ is at most $C_0/m$ there.  Taking $C$ large
enough, Rouch\'e's theorem gives exactly one zero in this disk.
This proves \eqref{ms:pole-asymptotic}.  Finally
$\psi_1(u)=u^2/3+O(u^4)$.  The regular electric dipole vector
spherical wave therefore tends to a nonzero constant axial vector
at the center, for a nonzero radial amplitude.  The amplitude
cannot vanish without making the whole matched eigenfield zero.
Analyticity in the homogeneous core preserves the nonzero component
on a short axial interval.
\end{proof}

\subsection{Reciprocal normalization of the resonant mode}

An outgoing mode at a complex resonance frequency grows at real spatial
infinity, so its ordinary positive all-space energy is not a finite
normalization.  Instead, we use the coefficient of the Green operator's
pole.  A simple pole has a nonzero derivative pairing, and this pairing
sets the scale of the mode.  The definition below is bilinear and may be
complex; setting it to one is a choice of mode amplitude, not a claim
that it equals positive stored energy.

The bilinear pairing in the remainder of this section has no
complex conjugation.  Reciprocity gives $K(k)^T=K(k)$ on $X$.
For a simple characteristic value in the selected sector, define
\begin{equation}
 d(E,k,\chi)=-\int_B \chi E\cdot K'(k)(\chi E)\,dx,
 \qquad \mathcal N(E)=-\frac{k}{2}d(E,k,\chi).
 \label{ms:residue-norm}
\end{equation}
The derivative kernel is a bounded compact operator; these are
finite integrals of locally square-integrable fields.  Their values
are independent of which containing ball is used.

\begin{lemma}[Nonzero residue norm and its stability]
\label{ms:normalization}
At a simple nonzero Maxwell pole in the selected sector,
$\mathcal N(E)\ne0$.  Scaling $E$ by $a\in\C$ scales
$\mathcal N$ by $a^2$.  The reciprocal electric Green operator for
$\operatorname{curl}\operatorname{curl}-k^2\varepsilon_r$,
with both the source and output restricted to this sector, has residue
\begin{equation}
 \operatorname*{Res}_{k=k_*}G(k;x,y)
       =-\frac{E(x)\otimes E(y)}{2k_*\mathcal N(E)}.
 \label{ms:green-residue}
\end{equation}
The norm is continuous along the almost-everywhere material and
eigenfield convergence of Lemma~\ref{ms:continuation}, and
holomorphic along its analytic branches.  A local nonzero analytic
choice of scale makes $\mathcal N=1$.
\end{lemma}

\begin{proof}
The functional $\ell_E(v)=\int_B\chi E\cdot v$ is nonzero:
if $\chi E=0$, the volume equation makes $E=0$.  It lies in the
left kernel of $L_\chi(k_*)$, since
$\ell_E L_\chi=\langle\chi E,\cdot\rangle-
\langle K(k_*)\chi E,\chi\,\cdot\rangle=0$.
It is a nonzero functional also on the chosen sector, because that
sector is closed under complex conjugation and multiplication by
the real rotationally invariant $\chi$.  Its derivative pairing
$\ell_E L_\chi'(k_*)E$ is exactly $d$.
The scalar Schur reduction in Lemma~\ref{ms:continuation} shows
that this pairing is nonzero at a simple characteristic value;
otherwise the scalar zero would have multiplicity at least two.
The residue of $L_\chi^{-1}$ is therefore
$E\otimes\ell_E/d$.

The vacuum electric resolvent is $G_0(k)=k^{-2}K(k)$, with its
natural restriction when the source is supported in $B$.
The full electric field for a compact source is
$L_\chi(k)^{-1}G_0(k)f$ in $B$.  At the pole, reciprocity and
$K(k_*)\chi E=E$ give
\begin{equation}
 \ell_E G_0(k_*)f=k_*^{-2}\int E(y)\cdot f(y)\,dy.
\end{equation}
For an arbitrary compact source, first project it onto the selected
sector.  The same identity for sources outside $B$ follows from
the global volume representation and the symmetric kernel.  Since
$E$ lies in the sector, the projection can be removed from its
bilinear pairing with $E$; the Maxwell source itself remains the
projected source.
Multiplying the two residue factors yields
$E\otimes E/(k_*^2d)$, which is
\eqref{ms:green-residue}.  This is a genuine pole normalization
of a quasinormal mode, consistent with reciprocal Green-residue
normalizations\cite{muljarov2016}; the sign reflects the displayed
choice of Maxwell operator.  For a degenerate full-space pole the
formula describes the selected symmetry block, not a claim that
the entire Green residue has rank one.

Under rounding, $\chi_j E_j\to\chi E$ in $L^2$: split the
difference into the uniformly bounded multiplier times $E_j-E$
and dominated convergence applied to $(\chi_j-\chi)E$.
Operator-norm continuity of $K'(k)$ proves convergence of $d$
and $\mathcal N$.  Holomorphy and quadratic scaling follow from
the formulas.  A nonzero analytic square root of $\mathcal N$
on a sufficiently small parameter disk normalizes the field.
\end{proof}

\begin{lemma}[Normalized resonance convergence and fixed-collar bounds]
\label{ms:rounding}
Fix the finite axisymmetric conical construction and a simple
sector pole with $\mathcal N=1$.  Round all its vertices
axisymmetrically within balls of radius $\rho$, leaving the material
values and all other interfaces fixed.  For sufficiently small
$\rho$, there is a simple sector pole $k_\rho\to k_*$ and
eigenfield with $\mathcal N(E_\rho)=1$ converging to $E$ locally
in $L^2$.  On the fixed collars around the selected tips, contained
in their conical neighborhoods and separated from the vertices,
the one-sided fields have a common finite bound independent of
the sufficiently small rounding radius.
\end{lemma}

\begin{proof}
The rounded coefficients converge almost everywhere with fixed
support and the same positive material bound.  Apply
Lemmas~\ref{ms:fredholm}--\ref{ms:normalization} and choose the
square-root scale converging to the sharp field's scale.
The volume representation supplies local $L^2$ convergence also
on any larger fixed ball, by the same static and compact estimates.
For the collar estimate, the convergent normalized volume unknowns
give uniformly bounded compact $L^2$ sources and frequencies.
The scalar Green representation writes the actual electric field as
$E_\rho=\nabla v_\rho+W_\rho$, with
$W_\rho=k_\rho^2\Phi_{k_\rho}*(\chi_\rho E_\rho)$.
On a fixed containing ball the scalar Green operator, its gradient,
and the dynamic-minus-static Hessian have uniform operator bounds.
The static Hessian is controlled by the Fourier Newton projection.
After multiplication by a fixed smooth cutoff, $W_\rho$ therefore
has uniformly bounded first and second weak derivatives.  The
localized scalar potential and its first gradient are uniformly
bounded in $L^2$ as well.

Choose a smooth reference rounding before the final family index.
Every sufficiently late rounded body agrees exactly with it on the
fixed collars.  Cover those collars by finitely many fixed signed
$C^4$ graph charts, including constant-material charts at points
away from the interfaces.  The scalar Gauss equation becomes a
positive binary transmission equation in each flattened chart.
A regional difference-quotient estimate supplies the mixed scalar
derivative needed in the outer-cutoff forcing.  Product rules then
bound both tangential derivatives of that forcing from the original
data and fixed cutoff constants.  Thus the subsequent localized
iterations do not assume extra scalar regularity on the outer
cutoff annulus.

Two tangential iterations bound the tangential gradient components.
The divergence equation gives the corresponding bounds for the
normal flux.  The local Sobolev estimates for these derivative
arrays yield continuous bounded representatives.  On the inner
cutoff plateau they are the original tangential gradient and
physical flux; the positive material values reconstruct the actual
one-sided electric components.  Taking a finite cover gives a
single collar bound chosen before the rounding index and the peak
threshold.
\end{proof}

\subsection{Modal hotspot theorem}

The theorem assembles the local excitation and global continuation steps.
All peaks belong to the same mode; the construction does not require a
separate mode for each observation region. The target
frequency is the real part of the complex resonance frequency, and the
norm is the reciprocal residue normalization defined above.  The theorem
allows the support and fine feature scales to vary with the requested
number and strength of peaks.

\begin{theorem}[Arbitrarily many peaks in one normalized finite-device mode]
\label{ms:modal-packing}
Fix $\varepsilon_+>1$, a real target wavenumber $k_0>0$, a
nonempty open patch $\mathcal P$ of a plane, a positive integer
$N$, and numbers $\ell,M,Q_0>0$.  There is a finite smooth
piecewise-constant dielectric with vacuum exterior and
$1\leq\varepsilon_r\leq\varepsilon_+$, and one nonzero outgoing
Maxwell quasinormal mode $(E,H,k_*)$, such that
\begin{equation}
 \operatorname{Re}k_*=k_0,\qquad
 \operatorname{Im}k_*<0,\qquad
 \frac{\operatorname{Re}k_*}{-2\operatorname{Im}k_*}>Q_0,
 \qquad \mathcal N(E)=1.
 \label{ms:modal-parameters}
\end{equation}
There are $N$ disjoint three-dimensional observation balls of
diameter less than $\ell$, centered in $\mathcal P$ and with
orthogonal projections contained in $\mathcal P$.  In each ball
the one-sided electric-field maximum exceeds $M$ and is more than
twice a uniform bound for both material-side fields on an open
collar of its boundary.  A point
attaining each maximum can be chosen in $\mathcal P$.
Thus each peak's half-amplitude connected region stays in its
small ball.  No uniform support-size bound, minimum feature size,
nondegeneracy of the maximum, or positive energy fraction per peak
is asserted.  The insertion contrast may depend on $N$; the common
material bounds do not.
\end{theorem}

\begin{proof}
Take an algebraic index $n$ strictly between one and
$\sqrt{\varepsilon_+}$.  Lemma~\ref{ms:sphere-simple} gives a
simple axisymmetric electric dipole pole with quality factor
strictly greater than $Q_0$.  Scale the sphere initially to make
the real part of its wavenumber $k_0$.  Put its symmetry axis in
the target plane and its center in the open patch.  Choose $N$
distinct points on a sufficiently short axial interval where the
background axial component is nonzero, with ample clearance from
the patch boundary.  Choose disjoint arbitrarily small conical
neighborhoods and close their material insertions smoothly away
from their vertices, inside the homogeneous sphere.

Axisymmetry preserves the electric sector.  Lemma~\ref{ms:continuation}
gives one holomorphic pole and eigenfield under simultaneous
positive cone contrast $\eta$.  Theorem~\ref{hs:modal-coefficient-continuation}
and Corollary~\ref{hs:modal-all-coefficients} give nonzero singular
coefficients at all $N$ vertices for one sufficiently small
$\eta>0$.  Choose it also so that $n^2(1+\eta)<\varepsilon_+$,
the pole remains simple, its imaginary part remains negative, and
its quality factor remains strictly above $Q_0$.
Lemma~\ref{ms:normalization} fixes its genuine norm to one.
Lemma~\ref{ms:rounding} supplies every rounding and normalization
hypothesis of Proposition~\ref{hs:modal-transfer}.  Its high-point
and collar argument now proves all the simultaneous strict peak
inequalities for sufficiently small rounding radius.  The same
axisymmetric rotation argument puts an actual maximizing point
of each ball in the specified plane.

There is one final harmless adjustment because the real pole
frequency has shifted.  About a point in the interior of the patch,
dilate space by $s=\operatorname{Re}k_*/k_0>0$.  Maxwell scaling
sends the wavenumber to $k_*/s$, keeps the quality factor and
material values unchanged, and tends to the identity as the
insertion contrast tends to zero.  A normalized field scales as
$E_s(x)=s^{-3/2}E(x/s)$: indeed \eqref{ms:residue-norm} and
the scaled kernel give $\mathcal N(E(x/s))=s^3\mathcal N(E)$.
Choose all observation-ball diameters with strict margins below
$\ell$, their projections with strict interior clearance, and
their pre-scaling peak targets larger than $s^{3/2}M$ for every
$s$ in a fixed small neighborhood of one.  These choices can be
made before the final rounding.  The dilation therefore preserves
every desired inequality and sets the exact real frequency.
\end{proof}

\begin{corollary}[Vanishing residue-normalized localization ratios]
\label{ms:modal-volume}
For one fixed sharp modal construction with $N$ tips, its rounded
normalized modes, with the frequency-adjusting dilations and corresponding
observation balls, have reciprocal norm one, and the maximum in each
selected ball tends to infinity. Consequently
\begin{equation}
 \frac{|\mathcal N(E_\rho)|}
 {\displaystyle\max_{x\text{ in ball }j}
        \varepsilon_\rho(x)|E_\rho(x)|^2}\longrightarrow0
 \quad (1\leq j\leq N).
\end{equation}
These are positive intensity ratios formed from the genuine
reciprocal norm.  The displayed maximum is over both continuous
material-side traces on the closed observation ball; at an interface,
each trace is weighted by the permittivity of that same side.
The same representatives are defined continuously on the phase closures
in a strictly larger ball and agree almost everywhere there with the
actual field. Thus their values on the observation ball are intrinsic,
including at tangential contact between its sphere and an interface.
A directional complex mode volume uses
$\mathcal N/[\varepsilon(u\cdot E)^2]$ instead; selecting a
Cartesian component of size at least $|E|/\sqrt3$ gives the same
vanishing magnitude along a subsequence with a fixed component.
No divergent all-space positive energy is substituted for
$\mathcal N$.
\end{corollary}

\begin{proof}
For every finite amplitude threshold, essential unboundedness of
the fixed sharp eigenfield gives a positive-volume superlevel in
each selected ball.  Local $L^2$ convergence preserves a
positive-volume superlevel above any smaller threshold for every
sufficiently late rounded field.  Its attained one-sided maximum
is at least that threshold.  This proves divergence of every
maximum along the fixed rounded family.
For the maximum selection, first construct the two continuous phase
representatives on a larger closed ball and then restrict these same
functions to the smaller observation ball. Two such representatives
agree on the open phase by continuity and almost-everywhere equality;
taking phase limits proves equality on its closure in the smaller ball.
This argument also handles tangencies, where continuity and
almost-everywhere equality on the smaller ball alone would not suffice.
The normalized numerator is one, and the positive permittivities
have a common lower bound.  There are only three Cartesian
components, so the indicated subsequence exists for a directional
volume.  The finite-frequency dilation has a finite nonzero limit
and leaves the vanishing-ratio conclusion unchanged.
\end{proof}

\section[Channel bounds with an explicit field resource]{Channel bounds: complete operators and a resource-dependent Maxwell theorem}
\label{ch:section}

An efficient channel is an input pattern whose selected output retains a
specified fraction of its incident power.  The question here is more
restrictive: every coherent combination of the counted inputs must also
carry positive power through the \emph{same} section, while the absolute
flux outside it stays small.  Counting individual basis fields is not enough,
because interference changes their flux.  Nor does a count of modes of an
empty aperture automatically control the fields inside an arbitrary device.

The route in this section makes explicit the missing physical resource.  A
bound on the field in a box around the section limits how many independent
inputs can each produce a prescribed through-flux.  The argument first
replaces the sharp section by a smooth window, then controls that window's
flux by the local magnetic field.  Maxwell's equations provide a derivative
bound on that field, allowing a finite-dimensional approximation in the box.
The resulting count depends on the local field resource; a resonator can make
that resource large even when its incident power is fixed.  Thus the estimate
is useful when the resource is separately controlled, but it is not an
area-only bound for the unrestricted class.

The unrestricted fixed-section assertion is disproved later in
Theorem~\ref{uc:counterexample} for $\delta>\eta$. The stronger small-bypass
regime of the resource bounds below remains a separate question.
This section proves three usable conclusions: an exact finite-rank reduction,
a local full-vector field-resource estimate, and a bridge from the prescribed
absolute-bypass condition to that estimate.  The local estimates reproduce
the argument in the supplied report and make its assumptions explicit
\cite[Section 3]{priorreport}.  The outer-window construction below avoids that
report's extra conserved-collar assumption for a sharp section.  None of these
results bounds resonant amplification by external passivity.

\subsection{What the cited channel bounds actually control}
\label{ch:literature}

Miller's Supplement S2 explicitly treats the maximum-index substitution as a
conjecture; S12 distinguishes homogeneous-background SVD estimates from a
design-specific calculation of the complete Green function.  These are useful
diagnostics, without a uniform theorem for every structured interior
\cite[Supplements S2 and S12]{miller2023}.

Kuang, Miller, and Miller first identify the physically normalized map as
$R_R^{1/2}T_RGT_SR_S^{-1/2}$.  Their Eq.~(1) retains the product of the two
endpoint operator norms when bounding its singular values by those of $G$.
Their explicit domain bounds concern the background Green operator, with
source/receiver size and separation data and spherical separation; their
relative-channel thresholds use a sum-rule normalization.  Appendix E rejects
the older largest-singular-value normalization as a general monotonic bound
\cite[Section II and Appendix E]{kuang2025}.  In particular, neither the
endpoint norms nor these geometric data are determined by the area of the
internal section.  A continuum use additionally needs bounded endpoint maps:
invertibility of a finite resistance matrix does not prove a uniformly bounded
inverse in an infinite-dimensional current space.

\subsection{Exact operator reduction}
\label{ch:operators}

We begin with a simple observation about the complete input-to-output map.
Suppose it can be approximated, uniformly on the candidate input space, by a
map with only $M$ output directions.  If there were more than $M$ independent
efficient inputs, some nonzero combination would disappear under the
approximating map.  The approximation error would then have to carry its
entire output, contradicting the efficiency threshold.  The following
lemma states this argument without assuming that the full map is compact.

Throughout, norms in the incident and delivered channel spaces are physical
power norms.  Let $T:\mathcal H_{\rm in}\to\mathcal H_{\rm out}$ be a bounded
operator, and fix $0<\tau<1$.  A counted linear subspace $W$ satisfies
\begin{equation}
 \|Ta\|^2\geq\tau\|a\|^2\qquad(a\in W).
 \label{ch:throughput}
\end{equation}
The other passage requirements are imposed separately below.

\begin{lemma}[Finite-rank obstruction]
\label{ch:ranklemma}
If a linear map $R:W\to\mathcal H_{\rm out}$ has rank at most $M$ and
$\|T|_W-R\|<\sqrt\tau$, then $\dim W\leq M$.
\end{lemma}
\begin{proof}
If $\dim W>M$, choose $M+1$ linearly independent vectors in $W$.
The restriction of $R$ to their span has a nonzero kernel vector $a$.
Then $\|Ta\|=\|(T-R)a\|<\sqrt\tau\|a\|$, contradicting
\eqref{ch:throughput}.  This proof also covers an infinite-dimensional $W$.
The strict inequality is indispensable: on $\mathbb C^{M+1}$,
$T=\sqrt\tau I$ and $R=0$ attain equality in the norm estimate.
\end{proof}

\begin{definition}[Approximation number]
\label{ch:approxdef}
For a bounded operator $U$ between Hilbert spaces, define
\begin{equation}
 a_{M+1}(U)=\inf_{\operatorname{rank}R\leq M}\|U-R\|.
 \label{ch:approxnumber}
\end{equation}
No compactness is required for this definition.  Thus
$a_{M+1}(T|_W)<\sqrt\tau$ is sufficient in Lemma~\ref{ch:ranklemma}.
\end{definition}

\begin{proposition}[Factorization with every amplification factor retained]
\label{ch:factorization}
Suppose $T=AGB+E$, where all maps are bounded between their stated Hilbert
spaces and $\|E\|\leq e$.  If $\operatorname{rank}G_M\leq M$, then
\begin{equation}
 \operatorname{rank}(AG_MB)\leq M,\qquad
 \|T-AG_MB\|\leq \|A\|\,\|B\|\,\|G-G_M\|+e.
 \label{ch:factorerror}
\end{equation}
Consequently $\dim W\leq M$ if the right side is less than $\sqrt\tau$.
If $G$ is compact, one may replace $\|G-G_M\|$ by its $(M+1)$st singular
value using the truncated singular-value expansion.
\end{proposition}
\begin{proof}
The image of $AG_MB$ is contained in the image under $A$ of the
at-most-$M$-dimensional image of $G_M$.  Submultiplicativity and the triangle
inequality prove \eqref{ch:factorerror}.  Apply Lemma~\ref{ch:ranklemma}.
For compact $G$, its singular expansion is an orthogonal expansion and the
norm of its discarded tail is exactly its next singular value.
\end{proof}

\begin{remark}[Algebraic examples; no Maxwell realization]
\label{ch:algebraaudit}
For $G_N=\operatorname{diag}(1,2^{-1},\ldots,N^{-1})$ and
$A_N=\operatorname{diag}(1,2,\ldots,N)$, the full map $A_NG_N=I_N$
is passive and has $N$ unit transmission singular values.  Passivity controls
the product, not $\|A_N\|=N$.  Likewise, the finite-rank orthogonal projections
onto the first $N$ coordinates of $\ell^2$ are individually compact
contractions, although their counts above any fixed threshold below one grow
without bound.  Finally, compressing $\operatorname{diag}(100,1,1)$ to the
last two coordinates decreases every singular value, but increases the ratio
of the second to the first from $1/100$ to $1$.  These exact examples identify
invalid operator inferences.  They supply no dielectric realization and no
section or bypass certificate.
\end{remark}

\subsection{Local Maxwell hypotheses and a legitimate weighted flux}
\label{ch:local}

To apply a finite-dimensional argument to passage through a section, we need
a measurement that is defined for the actual fields and can be estimated by
volume norms.  The smooth weight $\psi$ below measures flux through a window
on the section plane; it is a mathematical aid, not a change in the physical
square.  A cutoff in the longitudinal direction turns this weighted plane
measurement into a volume integral.  The term involving the transverse gradient
of $\psi$ records power crossing the side of that window, so conservation
does not require us to assume that this lateral flux vanishes.

Let $B\subset\mathbb R^3$ be an open rectangular box with side lengths
$L_1,L_2,L_3$ and volume $V_B$.  The physical dielectric extends beyond $B$;
no physical boundary condition is imposed on its faces.  A fixed well-posed
scattering problem supplies fields depending linearly on the input $a$.
Write
\begin{equation}
 e_a=\sqrt{\varepsilon_0}E_a,\qquad h_a=\sqrt{\mu_0}H_a,
 \qquad c_0=(\varepsilon_0\mu_0)^{-1/2},\qquad k_0=\omega/c_0.
 \label{ch:normalization}
\end{equation}
Assume on $B$, in distributions,
\begin{equation}
 \nabla\times e_a=ik_0h_a,\qquad
 \nabla\times h_a=-ik_0\varepsilon_r e_a,\qquad
 0<\varepsilon_-\leq\varepsilon_r(x)\leq\varepsilon_+<\infty.
 \label{ch:localmaxwell}
\end{equation}
The real scalar coefficient may be merely measurable.  Define the local
weighted field resource
\begin{equation}
 \mathcal E_B(a)=\int_B(\varepsilon_r|e_a|^2+|h_a|^2)\,dx.
 \label{ch:resource}
\end{equation}
Each field has finite resource.  A uniform bound relative to incident power
will be an \emph{additional} assumption.  For nondispersive material this
integral is four times the time-averaged local electromagnetic energy.
In dispersive material a physical stored-energy formula requires frequency
derivatives of the constitutive law, absent from these hypotheses.

Choose a real $\psi\in W^{1,\infty}_c(\mathbb R^2)$ with $0\leq\psi\leq1$,
and $\ell>0$, so that $B$ contains a neighborhood of
$\operatorname{supp}\psi\times[0,\ell]$, including a negative-$z$ collar.
Let $\chi\in W^{1,\infty}(0,\ell)$ be real, with
$\chi(0)=1$, $\chi(\ell)=0$.  Set
\begin{equation}
 g(x,y,z)=
 \begin{cases}
  (\chi(z)\nabla_\perp\psi(x,y),\chi'(z)\psi(x,y)),&0<z<\ell,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad G=\|g\|_\infty.
 \label{ch:g}
\end{equation}
Select real cutoffs $0\leq\zeta,\rho\leq1$ in
$W^{1,\infty}_c(B)$, with $\zeta=1$ on $\operatorname{supp}g$ and
$\rho=1$ on $\operatorname{supp}\zeta$.  Introduce explicit constants
\begin{equation}
 \begin{split}
 d_1&=\|\nabla\rho\|_\infty,\qquad d_2=\|\nabla\zeta\|_\infty,\\
 C_H&=k_0^2\varepsilon_++d_1^2,\qquad
 C_E=\left(2+\frac{4d_2^2}{k_0^2\varepsilon_-}\right)^{1/2},\qquad
 K=\frac{c_0GC_E}{2\sqrt{\varepsilon_-}}.
 \end{split}
 \label{ch:constants}
\end{equation}

\begin{lemma}[Canonical weak flux]
\label{ch:fluxlemma}
Define the Hermitian cross-Poynting vector
\begin{equation}
 p(a,b)=\frac{c_0}{4}
 \left(e_a\times\overline{h_b}+\overline{e_b}\times h_a\right).
 \label{ch:crosspoynting}
\end{equation}
For almost every $z$ near $[0,\ell]$, put
$F_{ab}(z)=\int_{\mathbb R^2}\psi p_z(a,b)\,dx\,dy$.
This is a $W^{1,1}$ function of $z$, with its unique continuous
representative satisfying
\begin{equation}
 F'_{ab}(z)=\int_{\mathbb R^2}\nabla_\perp\psi\cdot p_\perp(a,b)\,dx\,dy,
 \qquad
 q_\psi(a,b):=F_{ab}(0)=-\int_Bg\cdot p(a,b)\,dx.
 \label{ch:weakflux}
\end{equation}
The diagonal $p(a,a)$ is the physical real time-averaged Poynting vector.
\end{lemma}
\begin{proof}
Both fields are locally in $H(\operatorname{curl})$ by
\eqref{ch:localmaxwell}; their cross products belong to $L^1$.
For such fields the identity
$\operatorname{div}(u\times v)=v\cdot\operatorname{curl}u-
u\cdot\operatorname{curl}v$ holds in distributions.  To justify it, mollify
both fields in a relatively compact neighborhood of the test function;
the fields and their curls converge in $L^2$, and every product converges
in $L^1$.  For the first cross product in \eqref{ch:crosspoynting} its
divergence is
$ik_0(h_a\cdot\overline{h_b}-\varepsilon_r e_a\cdot\overline{e_b})$.
The second has the opposite divergence, since $\varepsilon_r$ is real.
Thus $\operatorname{div}p(a,b)=0$.  Testing this with
$\psi(x,y)\theta(z)$ and using Fubini proves the derivative formula in
\eqref{ch:weakflux}.  Both terms are integrable in $z$, establishing
$W^{1,1}$ membership.  Finally integrate $(\chi F_{ab})'$ between zero
and $\ell$ and use the endpoint values of $\chi$.  This gives the volume
formula, including its transverse-gradient contribution.
\end{proof}

The transverse-gradient contribution accounts for lateral collar flux.
Dropping it would assert an unproved conservation law for the individual
aperture.  This construction requires no $L^2$ tangential trace of a rough
Maxwell field.

\subsection{Magnetic compactness and its quantitative cost}
\label{ch:magnetic}

The counting step uses the magnetic field because its curl and divergence
give a local first-derivative estimate even when the dielectric coefficient
is only measurable.  The cutoff $\rho$ localizes the field inside the box.
We first bound its gradient by the local field resource, then show that its
$L^2$ norm controls the weighted flux.  Together, these estimates prevent an
input with substantial passage and bounded resource from living entirely in
arbitrarily fine box eigenfunctions.

\begin{lemma}[Uniform magnetic regularity]
\label{ch:magneticHone}
The zero extension of $\rho h_a$ is in $H^1_0(B)^3$, and
\begin{equation}
 \|\nabla(\rho h_a)\|_2^2\leq C_H\mathcal E_B(a).
 \label{ch:Honebound}
\end{equation}
\end{lemma}
\begin{proof}
Taking divergence of $\operatorname{curl}e_a=ik_0h_a$ gives
$\operatorname{div}h_a=0$.  The compactly supported zero extension
$v=\rho h_a$ has curl and divergence in $L^2$.  The Fourier identity
$|\xi|^2|\widehat v|^2=|\xi\times\widehat v|^2+
|\xi\cdot\widehat v|^2$ gives
\begin{equation}
 \|\nabla v\|_2^2=\|\operatorname{curl}v\|_2^2+
 \|\operatorname{div}v\|_2^2.
 \label{ch:divcurl}
\end{equation}
It proves $H^1$ membership; compact support supplies zero boundary trace.
Let $X^2=\int_B\varepsilon_r|e_a|^2$ and $Y^2=\int_B|h_a|^2$.
Minkowski's inequality in the direct sum of the curl and divergence spaces,
and $|u\times v|^2+|u\cdot v|^2=|u|^2|v|^2$ for real $u$, give
\begin{equation}
 \|\nabla(\rho h_a)\|_2
 \leq k_0\sqrt{\varepsilon_+}X+d_1Y
 \leq\sqrt{C_H}\sqrt{X^2+Y^2}.
 \label{ch:Honeproof}
\end{equation}
No derivative of $\varepsilon_r$ occurs.
\end{proof}

\begin{lemma}[Caccioppoli and flux domination]
\label{ch:caccioppoli}
The complete physical fields obey
\begin{equation}
 \int_{\operatorname{supp}g}\varepsilon_r|e_a|^2
 \leq C_E^2\int_{\operatorname{supp}\zeta}|h_a|^2,
 \qquad
 |q_\psi(a,a)|\leq K\|\rho h_a\|_2^2.
 \label{ch:fluxdomination}
\end{equation}
\end{lemma}
\begin{proof}
Eliminating $e_a$ gives the distributional equation
\begin{equation}
 \operatorname{curl}(\varepsilon_r^{-1}\operatorname{curl}h_a)
 =k_0^2h_a.
 \label{ch:magneticsecond}
\end{equation}
Test with $\zeta^2h_a$, permissible by compactly supported
$H(\operatorname{curl})$ approximation.  Write
$A_0=\int_B\zeta^2\varepsilon_r^{-1}|\operatorname{curl}h_a|^2$ and
$J_0=\int_B\varepsilon_r^{-1}|\nabla\zeta\times h_a|^2$.
Taking real parts and applying Young's inequality gives
\begin{equation}
 A_0\leq k_0^2\int_B\zeta^2|h_a|^2+2\sqrt{A_0J_0}
 \leq k_0^2\int_B\zeta^2|h_a|^2+\tfrac12 A_0+2J_0.
 \label{ch:caccioppoliproof}
\end{equation}
Use $\varepsilon_r^{-1}\leq\varepsilon_-^{-1}$ and
$\varepsilon_r|e_a|^2=k_0^{-2}\varepsilon_r^{-1}
|\operatorname{curl}h_a|^2$ to obtain the first estimate in
\eqref{ch:fluxdomination}.  The volume representation and
Cauchy--Schwarz then give
\begin{equation}
 |q_\psi(a,a)|\leq\frac{c_0G}{2}
 \|e_a\|_{L^2(\operatorname{supp}g)}
 \|h_a\|_{L^2(\operatorname{supp}g)}
 \leq\frac{c_0GC_E}{2\sqrt{\varepsilon_-}}
 \|h_a\|_{L^2(\operatorname{supp}\zeta)}^2
 \leq K\|\rho h_a\|_2^2.
 \label{ch:fluxproof}
\end{equation}
This is a vector Maxwell estimate, including the actual reflected and
evanescent fields, not a scalar reduction or a propagating-wave cutoff.
\end{proof}

The next theorem implements that idea.  If the input space had more
dimensions than the retained box eigenfunctions, a nonzero combination would
have no component in any of those low-frequency directions.  Its gradient
bound would make its remaining magnetic field too small to carry the required
flux.  The count is therefore finite at fixed $B_W$, with an explicit cost
when $B_W$ increases.

\begin{theorem}[Through-flux resource bound]
\label{ch:resourcecount}
Let $W$ have finite dimension $N$, and suppose
$q_\psi(a,a)\geq p\|a\|^2$ for every $a\in W$, where $p>0$.
Define
\begin{equation}
 B_W=\sup_{a\in W,\,\|a\|=1}\mathcal E_B(a),\qquad
 \Lambda=K C_H B_W/p.
 \label{ch:cutoff}
\end{equation}
Then, with $N_{D,B}(\Lambda)$ the scalar Dirichlet eigenvalue count of the
comparison box,
\begin{equation}
 N\leq 3N_{D,B}(\Lambda)
 \leq\frac{V_B}{2\pi^2}\left(\frac{K C_H B_W}{p}\right)^{3/2}.
 \label{ch:count}
\end{equation}
Here $B_W$ is finite for a finite-dimensional $W$, but it is not uniformly
bounded by the fixed physical class.
\end{theorem}
\begin{proof}
Let $\Pi_\Lambda$ project onto vector Dirichlet eigenfunctions with scalar
eigenvalue at most $\Lambda$.  Its rank is $3N_{D,B}(\Lambda)$.
If $N$ exceeds that rank, there is a unit $a\in W$ with
$\Pi_\Lambda(\rho h_a)=0$.  Writing $\lambda_{\rm next}>\Lambda$ for
the next scalar eigenvalue, Parseval and \eqref{ch:Honebound} imply
\begin{equation}
 \|\rho h_a\|_2^2\leq
 \frac{\|\nabla(\rho h_a)\|_2^2}{\lambda_{\rm next}}
 \leq\frac{C_HB_W}{\lambda_{\rm next}}.
 \label{ch:tail}
\end{equation}
Equation~\eqref{ch:fluxdomination} contradicts $q_\psi(a,a)\geq p$.
The box eigenvalues are
\begin{equation}
 \lambda_{\mathbf n}=\pi^2\sum_{i=1}^3 n_i^2/L_i^2,
 \qquad\mathbf n\in\{1,2,\ldots\}^3.
 \label{ch:boxspectrum}
\end{equation}
For each point below the cutoff, the unit cell
$\prod_i[n_i-1,n_i]$ lies in the positive octant of
$\sum_i x_i^2/L_i^2\leq\Lambda/\pi^2$.  These cells have disjoint
interiors.  Their total volume is at most the ellipsoid-octant volume,
giving $N_{D,B}(\Lambda)\leq V_B\Lambda^{3/2}/(6\pi^2)$.
Multiplication by three proves \eqref{ch:count} without a Weyl asymptotic
or a remainder depending on fine material interfaces.
\end{proof}

\begin{theorem}[Cost averaged over an orthonormal input basis]
\label{ch:average}
Under the hypotheses of Theorem~\ref{ch:resourcecount}, let
$a_1,\ldots,a_N$ be any orthonormal basis of $W$, and set
$\mathcal E_{\rm sum}=\sum_i\mathcal E_B(a_i)$,
$B_{\rm avg}=\mathcal E_{\rm sum}/N$.  If $\lambda_j^{\rm vec}$ lists
the Dirichlet spectrum with three component multiplicity, then
\begin{equation}
 \mathcal E_{\rm sum}\geq\frac{p}{K C_H}
 \sum_{j=1}^N\lambda_j^{\rm vec}
 \geq\frac{3p}{5K C_H}
 \left(\frac{2\pi^2}{V_B}\right)^{2/3}N^{5/3},\qquad
 N\leq\frac{V_B}{2\pi^2}
 \left(\frac{5K C_HB_{\rm avg}}{3p}\right)^{3/2}.
 \label{ch:averagebound}
\end{equation}
\end{theorem}
\begin{proof}
Let $A:\mathbb C^N\to H^1_0(B)^3$ take coefficients to
$\rho h_{\sum_i c_i a_i}$.  Its $L^2$ Gram matrix $S=A^*A$ obeys
$S\geq(p/K)I$, by flux coercivity and \eqref{ch:fluxdomination}.
The columns $u_i$ of $AS^{-1/2}$ are $L^2$-orthonormal.  Let $D_\nabla$
be their positive semidefinite gradient Gram matrix.  Cyclicity of finite
matrix trace gives
\begin{equation}
 \sum_i\|\nabla(\rho h_{a_i})\|_2^2
 =\operatorname{Tr}(S D_\nabla)
 \geq\frac pK\operatorname{Tr}D_\nabla
 \geq\frac pK\sum_{j=1}^N\lambda_j^{\rm vec}.
 \label{ch:averageproof}
\end{equation}
For the last inequality, expand the $u_i$ in a vector Dirichlet eigenbasis
$v_j$.  The weights $w_j=\sum_i|\langle u_i,v_j\rangle|^2$ are between
zero and one by Bessel's inequality and sum to $N$.  Among such weights,
$\sum_j\lambda_j^{\rm vec}w_j$ is minimized by filling the first $N$
positions; equivalently compare all weights with the cutoff
$\lambda_N^{\rm vec}$.  All series are nonnegative.
The left side of \eqref{ch:averageproof} is at most
$C_H\mathcal E_{\rm sum}$.  The box count gives
$\lambda_j^{\rm vec}\geq(2\pi^2j/V_B)^{2/3}$, and
$\sum_{j=1}^Nj^{2/3}\geq\int_0^Nx^{2/3}dx=3N^{5/3}/5$.
This proves both inequalities.  Basis independence of
$\mathcal E_{\rm sum}$ follows because it is the trace of the positive
resource quadratic form restricted to $W$.
\end{proof}

\subsection{Absolute bypass supplies the sharp-section bridge}
\label{ch:bypassbridge}

The preceding theorem concerns a smooth window, whereas the question is
posed for the sharp square $D$.  Choose a window equal to one on $D$ and
tapering to zero outside it.  The correction introduced by the taper can
have either sign, but its magnitude is at most the allowed absolute bypass.
Passage and throughput supply the positive contribution $\eta\tau$ per unit
incident power, leaving a positive margin precisely when the sufficient
condition $\delta<\eta\tau$ holds.  This is a condition for this bridge;
it does not settle the other threshold regimes.

The following trace hypothesis states explicitly how the physical section
measurement is related to Lemma~\ref{ch:fluxlemma}.  It is automatic for
smooth fields on a neighborhood of the section, and also whenever the
relevant plane Poynting integrals converge in $L^1$ to their plane-$0$
values.  It is not inferred from $H(\operatorname{curl})$ alone.

\begin{assumption}[Physical section compatibility]
\label{ch:tracecompatibility}
For each $a\in W$ there is a real flux density $s_a$ on the entire section
plane, integrable on $D$ and absolutely integrable on its complement,
such that
\begin{equation}
 P_D(a)=\int_Ds_a,\qquad
 q_\psi(a,a)=\int_{\mathbb R^2}\psi s_a,\qquad
 \int_{\mathbb R^2\setminus D}|s_a|\leq\delta\|a\|^2.
 \label{ch:traceagreement}
\end{equation}
Here $s_a=\tfrac12\operatorname{Re}(E_a\times\overline{H_a})\cdot\hat z$
when that classical trace exists.  A separately specified regularized
measurement may be used if it establishes these identities.
\end{assumption}

\begin{lemma}[An outer window preserves passage up to bypass]
\label{ch:outerwindow}
Take $\psi=1$ on the same fixed section $D$, with $0\leq\psi\leq1$
and compact support in a slightly larger transverse region.  Under
Assumption~\ref{ch:tracecompatibility} and the physical passage condition
$P_D(a)\geq\eta\|Ta\|^2$, one has, for every $a\in W$,
\begin{equation}
 q_\psi(a,a)\geq\eta\|Ta\|^2-\delta\|a\|^2.
 \label{ch:outerwindowbound}
\end{equation}
If also \eqref{ch:throughput} holds and $\delta<\eta\tau$, then
$q_\psi(a,a)\geq p\|a\|^2$ with $p=\eta\tau-\delta>0$.
\end{lemma}
\begin{proof}
Because $\psi=1$ on $D$,
$q_\psi(a,a)=P_D(a)+\int_{\mathbb R^2\setminus D}\psi s_a$.
The second integral is at least
$-\int_{\mathbb R^2\setminus D}|s_a|$.
Apply the passage and bypass hypotheses, then the throughput bound.
\end{proof}

\begin{remark}[Scope of the outer-window argument]
\label{ch:outerwindowscope}
The physical section $D$ has not been enlarged: its prescribed bypass
condition controls the correction outside it.  The window is only an
analytical device.  No limit of a discontinuous indicator, no unproved
zero lateral flux, and no assumption about how much flux avoids an inner
edge strip are used.  The new restriction $\delta<\eta\tau$ is genuine
for this coercivity argument.  For larger tolerances this proof yields no
positive lower bound, and makes no claim of impossibility or of a
counterexample.  A sharp flux defined on an exceptional plane without the
compatibility in Assumption~\ref{ch:tracecompatibility} is likewise outside
the conclusion.
\end{remark}

\begin{theorem}[Approximation of the complete transmission map under stated resources]
\label{ch:fulloutput}
Let $W$ be a closed input subspace satisfying passage and absolute bypass,
Assumption~\ref{ch:tracecompatibility}, and the preceding local Maxwell
hypotheses.  Suppose for some finite $B_*$,
\begin{equation}
 \mathcal E_B(a)\leq B_*\|a\|^2\qquad(a\in W).
 \label{ch:uniformresource}
\end{equation}
For any $\Lambda\geq0$, let
$L_\Lambda a=\Pi_\Lambda(\rho h_a)$, let
$\mathcal K_\Lambda=\ker L_\Lambda$, and let $P_\Lambda$ be the
orthogonal projection of $W$ onto $\mathcal K_\Lambda^\perp$.
The operator $R_\Lambda=T|_W P_\Lambda$ satisfies
\begin{equation}
 \operatorname{rank}R_\Lambda\leq3N_{D,B}(\Lambda),\qquad
 \|T|_W-R_\Lambda\|^2
 \leq\frac1\eta\left(\delta+
             \frac{K C_H B_*}{\lambda_{\rm next}}\right),
 \label{ch:fulloutputerror}
\end{equation}
where $\lambda_{\rm next}$ is the first scalar box eigenvalue exceeding
$\Lambda$.  In particular, for $p=\eta\tau-\delta>0$ and
$\Lambda=K C_HB_*/p$, the norm error is strictly below $\sqrt\tau$.
If every vector in $W$ also satisfies \eqref{ch:throughput}, then
\begin{equation}
 \dim W\leq\frac{V_B}{2\pi^2}
       \left(\frac{K C_HB_*}{\eta\tau-\delta}\right)^{3/2}.
 \label{ch:physicalcount}
\end{equation}
\end{theorem}
\begin{proof}
The resource bound makes $a\mapsto\rho h_a$ bounded, so
$\mathcal K_\Lambda$ is closed.  Since $L_\Lambda$ has rank at most
$3N_{D,B}(\Lambda)$, its kernel has codimension at most that number;
this proves the rank statement.  For $b\in\mathcal K_\Lambda$,
the spectral-tail estimate and Lemmas~\ref{ch:caccioppoli}
and \ref{ch:outerwindow} give
\begin{equation}
 \eta\|Tb\|^2\leq q_\psi(b,b)+\delta\|b\|^2
 \leq\left(\frac{K C_HB_*}{\lambda_{\rm next}}+\delta\right)\|b\|^2.
 \label{ch:kerneloutput}
\end{equation}
Apply this to $b=(I-P_\Lambda)a$, whose norm is at most $\|a\|$.
Because $\lambda_{\rm next}>\Lambda=K C_HB_*/p$, the error is
strictly below $\sqrt\tau$ (if $B_*=0$, positivity of $p$ already
precludes a nonzero counted subspace).  Lemma~\ref{ch:ranklemma} and
the explicit box count finish the proof.
\end{proof}

\begin{corollary}[Conditional uniform family bound]
\label{ch:spectralcor}
Let $V_\tau=\operatorname{Ran}\mathbf1_{[\tau,\infty)}(T^*T)$.
If passage, absolute bypass, trace compatibility, common local geometry,
and a common finite resource $B_*$ hold for every vector of $V_\tau$,
with $\delta<\eta\tau$, then \eqref{ch:physicalcount} bounds
$\dim V_\tau$, without an a priori compactness assumption on $T$.
It is the usual count of squared singular values at least $\tau$ when
$T$ is compact.  Alternatively a uniform bound on the basis-average
resource over every finite-dimensional subspace gives the last bound in
\eqref{ch:averagebound}, with $p=\eta\tau-\delta$.
\end{corollary}
\begin{proof}
The spectral theorem implies \eqref{ch:throughput} on $V_\tau$.
Apply Theorem~\ref{ch:fulloutput}, or apply Theorem~\ref{ch:average}
to every finite-dimensional subspace.  An infinite-dimensional Hilbert
space contains finite orthonormal sets of arbitrarily large cardinality,
so a common finite upper bound forces finite dimension.
\end{proof}

The map $R_\Lambda$ is defined using the complete $T$, including all
matching and resonant feedback.  It is not obtained by deleting a component
of an isolated link and then silently applying an uncontrolled inverse.
Its cost is the explicitly retained norm $B_*$ of the actual full field.
Thus Theorem~\ref{ch:fulloutput} discharges the output-approximation step
under a resource hypothesis; it does not discharge that hypothesis.

\begin{corollary}[Essential-norm consequence]
\label{ch:essential}
Under Theorem~\ref{ch:fulloutput}'s hypotheses, without assuming a
throughput lower bound, the distance of $T|_W$ from the compact operators
is at most $\sqrt{\delta/\eta}$.  In particular, exact zero bypass makes
$T|_W$ compact.
\end{corollary}
\begin{proof}
The finite-rank $R_\Lambda$ are compact and
$\lambda_{\rm next}\to\infty$ as $\Lambda\to\infty$.
Take the limit superior in \eqref{ch:fulloutputerror}.  When $\delta=0$,
these finite-rank operators converge to $T|_W$ in operator norm.
A norm limit of compact operators is compact: given any bounded input
sequence, use a diagonal subsequence convergent under each approximant,
then the uniform approximation makes its images under $T$ Cauchy.
\end{proof}

\subsection{An explicit area scaling with its extra resource exposed}
\label{ch:explicitconstants}

\begin{corollary}[Conditional square-enclosure area scaling]
\label{ch:arearesource}
Suppose $D\subset[-L/2,L/2]^2$ and there is a source-free comparison box
\begin{equation}
 B=(-L/2-4r,L/2+4r)^2\times(-3r,4r),\qquad r>0,
 \label{ch:explicitbox}
\end{equation}
on which the material bounds and \eqref{ch:uniformresource} hold.
There are admissible cutoffs with
\begin{equation}
 V_B=7r(L+8r)^2,\quad
 G\leq\sqrt3/r,\quad d_1,d_2\leq\sqrt3/r,\quad
 C_H\leq k_0^2\varepsilon_++3/r^2,\quad
 K\leq\frac{c_0\sqrt3}{2r\sqrt{\varepsilon_-}}
       \sqrt{2+\frac{12}{k_0^2\varepsilon_-r^2}}.
 \label{ch:explicitconstantsvalue}
\end{equation}
In particular, if $r=(k_0\sqrt{\varepsilon_+})^{-1}$ is admissible and
$\kappa=\varepsilon_+/\varepsilon_-$, then, with
$p=\eta\tau-\delta>0$,
\begin{equation}
 \dim W\leq\frac{7}{2\pi^2}
 (k_0\sqrt{\varepsilon_+}L+8)^2
 \left(2\sqrt3\sqrt\kappa\sqrt{2+12\kappa}\,
       \frac{\omega B_*}{p}\right)^{3/2}.
 \label{ch:arearesourcebound}
\end{equation}
For a scaled fixed shape with $L^2\leq c_D|D|$, this is
$O(1+k_0^2\varepsilon_+|D|)$ \emph{only if} $\omega B_*$, the material
ratio, thresholds, shape constant, and the required collar remain controlled.
\end{corollary}
\begin{proof}
For a one-dimensional interval use the function equal to one on that
interval, decreasing linearly to zero across an exterior strip of width
$r$, and zero beyond the strip.  Its Lipschitz constant is $1/r$.
Let $Q_s=[-L/2-s,L/2+s]^2$.  Take $\psi$ as the product of the two
one-dimensional cutoffs equal to one on $Q_0$ and zero outside $Q_r$,
and take $\chi(z)=1-z/r$ on $(0,r)$.  Then
$|\nabla_\perp\psi|\leq\sqrt2/r$ and $|g|\leq\sqrt3/r$.
Take $\zeta$ as the product cutoff equal to one on
$Q_r\times[0,r]$, supported on $Q_{2r}\times[-r,2r]$;
take $\rho$ equal to one on the latter box and supported on
$Q_{3r}\times[-2r,3r]$.  Each has gradient bounded by $\sqrt3/r$,
and both supports are compact in \eqref{ch:explicitbox}.
Equality on the indicated closed supports suffices in the preceding
estimates.  This proves \eqref{ch:explicitconstantsvalue}.
Substitute $r=(k_0\sqrt{\varepsilon_+})^{-1}$ in
\eqref{ch:physicalcount}, using $\omega=c_0k_0$; straightforward
cancellation gives \eqref{ch:arearesourcebound}.
Finally $(x+8)^2\leq2x^2+128$ proves the asserted order with every
additional dependency retained.
\end{proof}

\begin{corollary}[Local extension to real symmetric anisotropy]
\label{ch:anisotropy}
All local estimates and their conditional channel consequences remain
valid for measurable real symmetric tensors $\varepsilon_r(x)$ satisfying
$\varepsilon_-I\leq\varepsilon_r\leq\varepsilon_+I$, provided
$\varepsilon_r|e|^2$ is replaced by
$\overline e\cdot\varepsilon_r e$ in the resource.
\end{corollary}
\begin{proof}
Symmetry and reality give the same cross-Poynting cancellation.
The magnetic estimate uses
$|\varepsilon_r e|^2\leq\varepsilon_+
\overline e\cdot\varepsilon_r e$.
In the Caccioppoli step use the positive quadratic form of
$\varepsilon_r^{-1}$, its Cauchy--Schwarz inequality, and
$\varepsilon_r^{-1}\leq\varepsilon_-^{-1}I$.
The identity
$k_0^{-2}\overline{\operatorname{curl}h}\cdot
\varepsilon_r^{-1}\operatorname{curl}h=
\overline e\cdot\varepsilon_r e$ replaces its scalar version.
Every remaining step is unchanged.  Constant scalar permeability is still
essential to this proof of $\operatorname{div}h=0$.
\end{proof}

\subsection{The scope of the resource route}
\label{ch:open}

\begin{remark}[Open question: removing the resource in the small-bypass regime]
\label{ch:missing}
There is no estimate here, from $1\leq\varepsilon_r\leq\varepsilon_+$,
the fixed section, passivity, passage, and absolute bypass alone, that
uniformly bounds $B_*$ or replaces its role by a uniform approximation
estimate for the full $T$.  A possible sufficient missing theorem is:
every admitted counted subspace has a finite-rank approximation with error
strictly below $\sqrt\tau$ and rank bounded solely by the frozen parameters.
An area scaling additionally requires a rank of order
$1+k_0^2\varepsilon_+|D|$.  Theorem~\ref{ch:fulloutput} supplies such an
approximation \emph{with} $B_*$; it does not eliminate it.  Even proving
unbounded local amplification would only invalidate that proof route,
not construct an arbitrarily large channel subspace.  Conversely,
pointwise compactness for each device would not make the bound uniform
over a sequence of devices. Theorem~\ref{uc:counterexample} later disproves
the unrestricted assertion in the allowed range $\delta>\eta$; it leaves
the stricter regime $\delta<\eta\tau$ used here unresolved without resources.
\end{remark}

\section{Resonant amplification and candidate channel mechanisms}
\label{cx:section}

We examine several mechanisms relevant to the fixed-section channel
question. A passive device can have large internal fields; locally
evanescent fields can carry positive flux through interference; and a
finite-dimensional resonator model does not by itself realize a Maxwell
device. The examples distinguish exact Maxwell constructions from
finite-dimensional models, and do not identify a model port with a physical
channel through the prescribed section. The physical examples use the fixed
real scalar material class $1\leq\varepsilon_r\leq\varepsilon_+$ at one
positive frequency, with vacuum exterior. The section and thresholds are
fixed, whereas support size and resonance lifetime may grow. The radial,
local-flux, and mirror-network examples originate in the prior report
\cite{priorreport}; they are rederived here with their hypotheses explicit.
The physical counterexample to the quantified fixed-section assertion is
given separately in Theorem~\ref{uc:counterexample}.

\subsection{An exact bounded-index Maxwell amplification obstruction}

First consider a single incoming spherical wave surrounded by concentric
dielectric layers. Adding sufficiently many layer pairs makes the core field
arbitrarily large while the outgoing wave still carries exactly the incident
power. This provides a concrete reason that passivity alone cannot supply the uniform
local field bound needed by Section~\ref{ch:section}.  It is a one-channel
reflection example, so it does not itself establish many channels through the
prescribed square.

\begin{proposition}[Unbounded local amplification, one reflected channel]
\label{cx:bragg}
For every fixed $\varepsilon_+>1$ and $k_0>0$ there are a fixed ball
$B_{r_0}$ and finite radial dielectric structures $\varepsilon_M$, with
$1\leq\varepsilon_M\leq\varepsilon_+$, for which a unit-power incoming
spherical radiation channel produces electric and magnetic squared field
norms in $B_{r_0}$ growing proportionally to $q^{2M}$, for some fixed $q>1$.
The exterior radius grows linearly with $M$. The selected scattering
coefficient has modulus one and the net power through every concentric
sphere is zero.
\end{proposition}

\begin{proof}
Choose $1<q<\sqrt{\varepsilon_+}$. Write
$\widehat j_1(x)=xj_1(x)=\sin(x)/x-\cos(x)$. Its derivative has arbitrarily
large positive roots: at $(m+1/2)\pi>1$ its sign alternates, since its value
is $(-1)^m(1-x^{-2})$. Choose such a root $x_0>1$ large enough that
$q^2+2/x_0^2\leq\varepsilon_+$, and put $r_0=x_0/k_0$.
The root is not simultaneously a zero of $\widehat j_1$, by uniqueness for
its second-order ordinary differential equation away from zero.

For a tangential, surface-divergence-free vector spherical harmonic
$X_{1m}$ with $\int_{S^2}|X_{1m}|^2\,d\Omega=1$, set
\begin{equation}
 E=\frac{u(r)}r X_{1m},\qquad
 H=\frac1{i\omega\mu_0}\nabla\times E,
 \qquad
 u''+\left(k_0^2\varepsilon_M(r)-\frac2{r^2}\right)u=0.
 \label{cx:radial-maxwell}
\end{equation}
This is the exact TE multipole reduction of both Maxwell curl equations.
At radial interfaces continuity of tangential $E$ and $H$ is exactly
continuity of $u,u'$; permeability is constant and the normal electric
component vanishes. The integrated outgoing power is
\begin{equation}
 P(r)=\frac1{2\omega\mu_0}\operatorname{Im}(\overline u u').
 \label{cx:radial-power}
\end{equation}
In the core take $\varepsilon_M=1$ and
$u=C_M\widehat j_1(k_0r)$, which is regular at zero and has $u'(r_0)=0$.

Append $M$ low/high shell pairs. A shell of type $n\in\{1,q\}$ has
width $\pi/(2k_0n)$ and coefficient
$\varepsilon_M(r)=n^2+2/(k_0r)^2$. Thus its radial equation is exactly
$u''+(k_0n)^2u=0$. On the state $(u,u'/k_0)^T$, its transfer matrix is
$\left(\begin{smallmatrix}0&1/n\\-n&0\end{smallmatrix}\right)$.
A pair has transfer matrix $-\operatorname{diag}(q^{-1},q)$, so
\begin{equation}
 R_M=r_0+\frac{M\pi}{2k_0}(1+q^{-1}),\quad
 u(R_M)=(-q^{-1})^M C_M\widehat j_1(x_0),\quad u'(R_M)=0.
 \label{cx:bragg-transfer}
\end{equation}
All shells obey the claimed material bounds. In the vacuum exterior put
$u=a\widehat h^{(2)}_1(k_0r)+b_M\widehat h^{(1)}_1(k_0r)$, where
$\widehat h^{(1)}_1(x)=-e^{ix}(1+i/x)$ and
$\widehat h^{(2)}_1=\overline{\widehat h^{(1)}_1}$ on the positive real
axis. Direct differentiation gives the Wronskian $2i$ and
\begin{equation}
 |(\widehat h^{(1)}_1)'(x)|^2=1-x^{-2}+x^{-4},\quad
 b_M=-a\frac{(\widehat h^{(2)}_1)'(k_0R_M)}
                    {(\widehat h^{(1)}_1)'(k_0R_M)},\quad
 u(R_M)=\frac{2ia}{(\widehat h^{(1)}_1)'(k_0R_M)}.
 \label{cx:bragg-exterior}
\end{equation}
Incoming power is $k_0|a|^2/(2\omega\mu_0)$; choose
$|a|^2=2\omega\mu_0/k_0$. Consequently
\begin{equation}
 |C_M|^2=
 \frac{4q^{2M}|a|^2}{|\widehat j_1(x_0)|^2
             |(\widehat h^{(1)}_1)'(k_0R_M)|^2}.
 \label{cx:bragg-growth}
\end{equation}
For $x\geq1$ the derivative factor squared lies in $[3/4,1]$.
The core fields are fixed nonzero profiles times $C_M$, proving the
norm statement. A fixed interior section on which their traces are
nonzero has the corresponding trace growth. Equation~\eqref{cx:bragg-exterior}
gives $|b_M|=|a|$, while the core radial function is a constant times a
real function. Equation~\eqref{cx:radial-power} and conservation then give
zero total radial flux at every radius. No independently chosen trapped
amplitude was inserted: $C_M$ is fixed by the incoming amplitude and
the interface matching.
\end{proof}

\begin{remark}[Scope of the amplification example]
\label{cx:bragg-scope}
External passivity does not uniformly bound the incident-power-to-local-field
map over the admitted class with unrestricted support. The prior report's
$q=2$ example required $\varepsilon_+>4$; choosing $x_0$ and $q$ as above
extends this obstruction to every $\varepsilon_+>1$. This does not disprove
a uniform channel count, a fixed-support estimate, or a theorem restricted
to counted fields with positive through-power. A complete spherical
scattering phase is not an additional transmitted channel. This exact
construction establishes neither an increasing number of transmitted
directions nor the required absolute bypass bound.
\end{remark}

\subsection{Evanescent pairs can carry real power locally}

An individual exponentially decaying or growing factor is often associated
with reactive rather than transported power.  A suitable phase relation
between the two factors changes their interference: the combined field has
positive real normal flux.  The example below gives arbitrarily many such
independent local solutions.  Their existence in a collar does not show that
they can all be generated by finite-power incident fields while meeting the
global bypass requirement.

\begin{proposition}[Infinite positive local flux index]
\label{cx:evanescent}
On a fixed rectangular section $D=(0,L)\times(0,W)$ and homogeneous
source-free collar $D\times(-h,h)$, the space of smooth local Maxwell
solutions has positive flux subspaces of arbitrarily large finite
dimension. This remains true if every superposition has zero real
normal flux on the four collar sidewalls.
\end{proposition}

\begin{proof}
Let $k^2=\omega^2\mu_0\varepsilon_0\varepsilon_c$ and take every integer
$m$ with $q_m=m\pi/L>k$. Put $\kappa_m=\sqrt{q_m^2-k^2}$ and
\begin{equation}
 f_m(z)=a_m(e^{-\kappa_mz}+i e^{\kappa_mz}),\qquad
 |a_m|^2=\frac{2\omega\mu_0}{\kappa_mLW},\qquad
 E_m=(0,f_m\sin(q_mx),0),
 \label{cx:evanescent-electric}
\end{equation}
\begin{equation}
 H_m=\frac1{\omega\mu_0}
       (i f'_m\sin(q_mx),0,-i q_m f_m\cos(q_mx)).
 \label{cx:evanescent-magnetic}
\end{equation}
Both curl equations hold by $f_m''=(q_m^2-k^2)f_m$.
The normal power density is
\begin{equation}
\frac{\operatorname{Im}(\overline f_m f'_m)\sin^2(q_mx)}{2\omega\mu_0}
=\frac{\kappa_m|a_m|^2\sin^2(q_mx)}{\omega\mu_0}.
\label{cx:evanescent-density}
\end{equation}
Sine orthogonality therefore gives, for every finite coefficient vector,
\begin{equation}
 P_D\left(\sum_m c_m(E_m,H_m)\right)=\sum_m|c_m|^2.
 \label{cx:evanescent-gram}
\end{equation}
On the $x$ sidewalls $E$ vanishes, and on the $y$ sidewalls the normal
Poynting component vanishes identically. Both statements hold for
every finite superposition, not just for basis fields.
\end{proof}

\begin{remark}[Scope of the local evanescent example]
\label{cx:evanescent-scope}
A single decreasing exponential carries zero real normal power. Its
coherent combination with an increasing exponential does not. Thus a
propagating-wave count cannot be justified by discarding each evanescent
term separately. These are exact \emph{local} vector Maxwell fields in
ordinary material, but their norms at the collar ends grow rapidly with
transverse order. No finite passive dielectric device producing these
data from power-normalized external channels has been constructed.
Zero sidewall flux is a property of the fields, not permission to install
conducting walls. Nor does it control the field on the rest of the
infinite section plane. Hence this proposition does not establish
global absolute bypass or a physical counterexample.
\end{remark}

\subsection{An exact feedback diagnostic independent of mode reduction}

\begin{proposition}[Lossless scattering algebra]
\label{cx:mirror-network}
For any $N$ and any $0<\xi_j\leq1$, reciprocal unitary two-port networks
with isolated transmission powers $\xi_j$ can be cascaded with lossless
phases to produce $N$ perfectly transmitted orthogonal network channels.
\end{proposition}

\begin{proof}
For direction $j$, use two identical mirrors with
$r_j=i\sqrt{1-\xi_j}$ and $t_j=\sqrt{\xi_j}$. The symmetric matrix
$\left(\begin{smallmatrix}r_j&t_j\\t_j&r_j\end{smallmatrix}\right)$
is unitary. With propagation phase $p_j=i$, the convergent reflection
series gives
\begin{equation}
 t_{{\rm all},j}=\frac{t_j^2p_j}{1-r_j^2p_j^2}=i,
 \qquad
 r_{{\rm all},j}=r_j+
       \frac{t_j^2r_jp_j^2}{1-r_j^2p_j^2}=0.
 \label{cx:mirror-feedback}
\end{equation}
The direct sum has transmission $iI_N$. The feedback inverse is exactly
$\operatorname{diag}(\xi_j^{-1})$, compensating arbitrarily weak isolated
links.
\end{proof}

\noindent\textbf{What is disproved.}
An isolated-link singular-value tail together with external passivity
does not control the completed scattering transmission. This proposition
is stronger as an algebraic diagnostic than a coupled-mode approximation,
but still supplies no bounded-index synthesis through the same physical $D$.

\subsection{Matched resonator pairs: energy, bandwidth, and errors}

The following model uses the energy/power normalization conventional in
temporal coupled-mode theory \cite{fan2003,suh2004}. Its equations and all
conclusions about them are proved directly; their agreement with a
particular Maxwell device remains an additional question.

\begin{definition}[MODEL: a reciprocal resonator pair]
\label{cx:pair-model}
Let $x,y$ be energy-normalized resonator amplitudes, so stored model energy
is $|x|^2+|y|^2$. Let $a,b$ be incoming amplitudes with incident power
$|a|^2+|b|^2$. For $J,\gamma>0$, set
\begin{align}
 \dot x&=(-i\omega_0-\gamma)x-iJy+\sqrt{2\gamma}\,a,
 &a_-&=-a+\sqrt{2\gamma}\,x,\notag\\
 \dot y&=(-i\omega_0-\gamma)y-iJx+\sqrt{2\gamma}\,b,
 &b_-&=-b+\sqrt{2\gamma}\,y.
 \label{cx:pair-dynamics}
\end{align}
The $-1$ direct reflection is part of the model's port convention.
\end{definition}

\begin{proposition}[Exact matching and cost in the model]
\label{cx:pair-solution}
For harmonic drive at $\omega=\omega_0+\Delta$ with $a=1,b=0$, define
$D_\Delta=(\gamma-i\Delta)^2+J^2$. Then
\begin{align}
 x&=\frac{\sqrt{2\gamma}(\gamma-i\Delta)}{D_\Delta},&
 y&=\frac{-i\sqrt{2\gamma}J}{D_\Delta},\notag\\
 t&=\frac{-2i\gamma J}{D_\Delta},&
 r&=\frac{\gamma^2+\Delta^2-J^2}{D_\Delta}.
 \label{cx:pair-scattering}
\end{align}
The model is lossless and passive. At $\Delta=0$, $\gamma=J$ it has
$t=-i,r=0$, internal energy $J^{-1}$, and left-to-right internal current
$1$. At this matched setting,
\begin{equation}
 |t(\Delta)|^2=\frac1{1+\Delta^4/(4J^4)},\qquad
 {\rm FWHM}=2\sqrt2 J.
 \label{cx:matched-linewidth}
\end{equation}
\end{proposition}

\begin{proof}
Substitution of harmonic time dependence gives the linear system with
matrix $\left(\begin{smallmatrix}\gamma-i\Delta&iJ\\
iJ&\gamma-i\Delta\end{smallmatrix}\right)$; inversion proves
\eqref{cx:pair-scattering}. Direct differentiation of the energy gives
\begin{equation}
 \frac{d}{dt}(|x|^2+|y|^2)
 =|a|^2+|b|^2-|a_-|^2-|b_-|^2.
 \label{cx:pair-energy-balance}
\end{equation}
The internal left-to-right exchange is
$I_{L\to R}=-2J\operatorname{Im}(\overline x y)$, from the individual
energy derivatives. At matching $x=1/\sqrt{2J}$ and $y=-ix$, giving the
energy and current. Finally,
$|D_\Delta|^2=(2J^2-\Delta^2)^2+4J^2\Delta^2
=4J^4+\Delta^4$ gives the line shape and its half-power frequencies.
The poles are at $\Delta=\pm J-i\gamma$, and hence remain strictly
below the real axis for every member of the family.
\end{proof}

\begin{remark}[Model sensitivities]
\label{cx:pair-sensitivity}
At $\Delta=0$, writing $s=\gamma/J$ gives
$|t|^2=4s^2/(1+s^2)^2$. Thus $|t|^2\geq\tau$ exactly when
\begin{equation}
 \frac{1-\sqrt{1-\tau}}{\sqrt\tau}\leq s\leq
 \frac{1+\sqrt{1-\tau}}{\sqrt\tau}.
 \label{cx:rate-tolerance}
\end{equation}
At matching, a common frequency detuning obeys the threshold exactly when
$|\Delta|\leq\sqrt2 J(\tau^{-1}-1)^{1/4}$.
If both resonators instead have an additional unobserved amplitude decay
$\kappa\geq0$, replace the diagonal rate in the equations by
$\gamma+\kappa$ while keeping the driven/output couplings
$\sqrt{2\gamma}$. For $\gamma=J$ and $\Delta=0$,
\begin{equation}
 |t|^2=\frac4{[(1+\kappa/J)^2+1]^2}.
 \label{cx:loss-tolerance}
\end{equation}
Consequently fixed loss destroys the small-$J$ limit. To approach unit
transmission it is necessary here that $\kappa/J\to0$.
For a fixed threshold, the exact permitted ratio is
$\kappa/J\leq\sqrt{2/\sqrt\tau-1}-1$.
These costs cannot be suppressed by saying merely that each cavity has
large $Q$: its leakage and errors must be compared to its weak link.
\end{remark}

\begin{theorem}[$N$ weak directions and a stable certificate in the model]
\label{cx:n-model}
Let $J=\operatorname{diag}(J_1,\ldots,J_N)$ with all $J_j>0$. At the
common frequency $\omega_0$, take $N$ independent pairs with external
rates $J_j$. Put
\begin{equation}
 G=\operatorname{diag}(J^{1/2},J^{1/2}),\quad
 B_0=\begin{pmatrix}I&iI\\iI&I\end{pmatrix},\quad
 A_0=GB_0G,\quad
 E_L a=(a,0)^T,\quad E_R a=(0,a)^T.
 \label{cx:weighted-matrices}
\end{equation}
Their transmission and reflection are $T_0=-iI_N$, $R_0=0$; their
internal energy matrix is $J^{-1}$ and exchange-current matrix is $I_N$.
If the system matrix changes to $A=A_0+\mathcal E$, keeping the same
port couplings, define
$F=G^{-1}\mathcal E G^{-1}$ and $\rho=\|F\|$. Whenever
$\rho<\sqrt2$, the system remains invertible and
\begin{equation}
 \|T-T_0\|\leq\frac{\rho}{1-\rho/\sqrt2},\qquad
 T=2E_R^*(B_0+F)^{-1}E_L.
 \label{cx:weighted-error}
\end{equation}
In particular every input is transmitted with power greater than
$\tau$ if
\begin{equation}
 \rho<\frac{1-\sqrt\tau}{1+(1-\sqrt\tau)/\sqrt2}.
 \label{cx:rho-certificate}
\end{equation}
\end{theorem}

\begin{proof}
The unperturbed statement follows pairwise from
Proposition~\ref{cx:pair-solution}. Also $B_0^*B_0=2I$, so
$\|B_0^{-1}\|=1/\sqrt2$ and
$\|(B_0+F)^{-1}\|\leq1/(\sqrt2-\rho)$ by the Neumann series.
The resolvent identity gives
\begin{equation}
 \|T-T_0\|
 \leq2\|(B_0+F)^{-1}\|\|F\|\|B_0^{-1}\|
 \leq\frac{\sqrt2\rho}{\sqrt2-\rho}.
 \label{cx:resolvent-proof}
\end{equation}
The triangle inequality gives $\|Ta\|\geq(1-\|T-T_0\|)\|a\|$.
Solving the sufficient strict inequality
$\rho/(1-\rho/\sqrt2)<1-\sqrt\tau$ gives
\eqref{cx:rho-certificate}.
\end{proof}

\begin{remark}[Model generality and port errors]
\label{cx:port-errors}
The perturbation may mix different pairs and need not be diagonal.
A sufficient unweighted condition is
$\|\mathcal E\|/\min_jJ_j\to0$, since
$\rho\leq\|\mathcal E\|/\min_jJ_j$; weighted control can be much sharper.
If normalized input/output couplings also change to $E_L+L$ and $E_R+R$,
and there is a direct transmission correction $D_0$, the same proof yields
\begin{equation}
 \|T-T_0\|\leq
 \frac{\rho}{1-\rho/\sqrt2}
 +\frac{2(\|L\|+\|R\|+\|L\|\|R\|)}{\sqrt2-\rho}
 +\|D_0\|.
 \label{cx:all-errors}
\end{equation}
The normalization here is relative to the original $G$; for example the
physical input matrix in the model is $\sqrt2G(E_L+L)$.
An arbitrary algebraic perturbation is not automatically passive or
reciprocal. Any proposed physical realization must also establish those
properties and the power normalization of its actual ports. The estimate
is a sufficient matrix certificate once those facts hold.
\end{remark}

\subsection{Compression and coherent passage certification}

For a proposed device, the relevant test is a bound on every vector in the
input subspace.  The compressed transmission matrix and the section-flux
matrix below give convenient sufficient tests for that purpose.  The
absolute-bypass test is stronger than a bound on net signed flux: return flow
outside the section must be counted even where opposite contributions cancel.

\begin{proposition}[Physical channel certificate if its data exist]
\label{cx:compression}
Let $T:\mathcal H_{\rm in}\to\mathcal H_{\rm out}$ be a bounded physical
transmission operator between power Hilbert spaces. Let $V$ and $Z$ be
isometries from $\mathbb C^N$ into its input and output spaces, and let
$M=Z^*TV$. If $U$ is unitary and
$\|M-U\|\leq e<1-\sqrt\tau$, then
$\|TVa\|^2>\tau\|a\|^2$ for every nonzero $a$.
If $T$ is a contraction, and its physical section-flux matrix on these
inputs obeys $Q_D\succeq\eta I_N$, then the passage inequality
$P_D(Va)\geq\eta\|TVa\|^2$ also holds for every $a$.
\end{proposition}

\begin{proof}
The isometry $Z$ gives $\|TVa\|\geq\|Z^*TVa\|$; the unitary comparison
gives $\|Ma\|\geq(1-e)\|a\|$. For the second statement,
$P_D(Va)=a^*Q_Da\geq\eta\|a\|^2\geq\eta\|TVa\|^2$.
The exact, potentially weaker passage test is
$Q_D-\eta V^*T^*TV\succeq0$. None of these conclusions needs compactness
or a discrete singular-value decomposition of the full operator.
\end{proof}

\begin{lemma}[A sufficient absolute-bypass certificate]
\label{cx:absolute-bypass}
Suppose actual basis fields have well-defined pointwise traces on
$\Pi\setminus D$, where $\Pi$ is the section plane, and define the
Hermitian matrix
\begin{equation}
 F_{ij}(s)=\frac14\left(E_j(s)\times\overline{H_i(s)}
                 +\overline{E_i(s)}\times H_j(s)\right)\cdot n.
 \label{cx:pointwise-flux}
\end{equation}
If these traces are regular enough that $\int_{\Pi\setminus D}\|F(s)\|\,dA$
is defined and at most $\delta$, then every coherent vector satisfies
\begin{equation}
 \int_{\Pi\setminus D}|S_n(a;s)|\,dA\leq\delta\|a\|^2.
 \label{cx:bypass-certificate}
\end{equation}
\end{lemma}

\begin{proof}
Expansion gives $S_n(a;s)=a^*F(s)a$. Pointwise,
$|a^*F(s)a|\leq\|F(s)\|\|a\|^2$; integrate.
\end{proof}

\begin{remark}[Limitations of basis-only and signed-flux tests]
\label{cx:coherent-failure}
Let $F(s)=h(s)\left(\begin{smallmatrix}0&L\\L&0\end{smallmatrix}\right)$,
with $\int|h|=1$. Each coordinate basis vector has zero local flux,
but $a=(1,1)^T/\sqrt2$ has absolute integrated flux $L$. If additionally
$\int h=0$, the full \emph{signed} integrated flux matrix vanishes while
the same absolute bypass remains $L$. This elementary example disproves
both inference rules for Hermitian flux data; it is not asserted to be
a global Maxwell realization. The evanescent pair in
Proposition~\ref{cx:evanescent} gives an actual local Maxwell instance
of individually zero-flux exponential fields acquiring power by
interference. Likewise a basis test for signed passage can fail:
$Q=\left(\begin{smallmatrix}1&2\\2&1\end{smallmatrix}\right)$ has positive
diagonal but a negative eigenvalue. Section-flux conditions require a
full matrix inequality; absolute bypass requires additional control such
as Lemma~\ref{cx:absolute-bypass}. Rough Maxwell traces are not silently
assumed to have these pointwise products.
\end{remark}

\subsection{Physical realization attempts and their specific obstructions}

\begin{proposition}[A restricted radial angular-momentum obstruction]
\label{cx:angular-obstruction}
For a radial scalar dielectric with $\varepsilon(r)\leq\varepsilon_+$
on $0<r\leq R$, a regular real TE radial solution of angular order
$\ell\geq1$ obeys
\begin{equation}
 u''=\left(\frac{\ell(\ell+1)}{r^2}-k_0^2\varepsilon(r)\right)u.
 \label{cx:angular-equation}
\end{equation}
If $\ell(\ell+1)>k_0^2\varepsilon_+R^2$ and the nonzero leading
coefficient in $u\sim cr^{\ell+1}$ is positive, then $u,u'>0$ on
$(0,R]$. In particular, neither $u(R)=0$ nor $u'(R)=0$ can hold.
\end{proposition}

\begin{proof}
The regular solution also satisfies
$u'(r)\sim(\ell+1)c r^\ell$. To justify this from the equation rather
than differentiate an asymptotic without control, put
$v=r^{-\ell-1}u$. Then
$(r^{2\ell+2}v')'=-k_0^2\varepsilon(r)r^{2\ell+2}v$.
The integration constant at zero must vanish for $v$ to have its finite
limit $c$, so boundedness of $\varepsilon,v$ gives $v'=O(r)$.
Thus both $u$ and $u'$ are positive for sufficiently small positive radius.
As long as $u>0$, the displayed strict inequality gives $u''>0$, so
$u'$ is increasing and remains positive. A first zero of either $u$
or $u'$ is consequently impossible. Across radial interfaces $u,u'$
are continuous; the same argument applies piecewise and hence globally.
\end{proof}

\noindent\textbf{Radial shells and partial waves.}
Proposition~\ref{cx:bragg} proves that bounded-index reflectors can produce
arbitrarily large internal amplitude. Repeating its exactly compensated
shell profile for order $\ell$ would require
$\varepsilon=n^2+\ell(\ell+1)/(k_0r)^2$. At a fixed inner radius this
eventually violates the fixed material upper bound. Increasing the
radius avoids that violation but does not place the high-order power
through the original $D$. Proposition~\ref{cx:angular-obstruction}
also blocks the particular real-core Neumann or Dirichlet tuning in a
fixed small ball at high $\ell$. It is not a general exclusion of open
resonances, nonspherical matching, or fields coupled from a larger
exterior structure. The exact radial example is a one-port reflector;
turning its stored energy into $N$ independently driven opposite-side
ports is an unproved step.

\medskip
\noindent\textbf{Planar dielectric Bragg cavities.}
At normal incidence, bounded-index quarter-wave layers do realize
lossless one-dimensional mirrors; a symmetric resonant pair can realize
the scalar feedback algebra. This statement follows by the same
two-by-two transfer-matrix multiplication used above. Such an exact
planar realization has infinite transverse extent and its plane waves
are normalized per transverse area. It does not supply finite total
incoming power with absolute flux confined to a prescribed finite $D$.
Truncating the mirrors adds lateral leakage and diffraction. An $N$-cavity
proposal must prove that these errors, along with off-diagonal mixing and
detuning, satisfy the relative bounds of
Theorem~\ref{cx:n-model} for the weakest direction. Merely increasing
the number of mirror layers supplies no such multidimensional estimate.

\medskip
\noindent\textbf{Many small tips coupled to large remote resonators.}
Arbitrarily fine dielectric tips or corners could create linearly
independent local trace patterns. Linear independence does not bound
the smallest singular value of the physical coupling matrix, and the
field-to-output inverse is precisely where its weakness might be
compensated. No bounded-index synthesis is established that makes all
$N$ resonances coincide at the prescribed frequency while controlling
leakage, parasitic coupling, and model error relative to that smallest
coupling. Remote support growth is allowed, so its expense alone is not
an obstruction. In contrast, assuming ideal independently tunable
impedances or perfect conducting partitions would change the physical
class. These routes remain candidates, not impossibility results.

\medskip
\noindent\textbf{Thin dielectric guides and broadened channels.}
A weakly confined guide mode, when it exists, does not automatically
satisfy the fixed-aperture bypass requirement. The prior report's
qualified planar-guide construction explicitly changes the lower
permittivity bound toward zero, varies the section shape with unbounded
diameter, and uses infinite leads. It therefore cannot be transferred
to the present fixed ordinary-dielectric, fixed-background, same-section
problem. Counting outputs at different frequencies, adding internal
sources, or sending the threshold $\tau$ to zero would likewise answer
different questions.

\begin{remark}[Open physical realization of the network model]
\label{cx:missing-bridge}
For each $N$ one would need an actual finite dielectric and power
isometries $V_N,Z_N$ at the same frequency whose completed compression
obeys the bound in \eqref{cx:all-errors} with a fixed margin below
$1-\sqrt\tau$, together with the physical section inequality in
Proposition~\ref{cx:compression} and an absolute-bypass estimate such
as \eqref{cx:bypass-certificate}. In a resonator implementation this
requires a justified Maxwell reduction and a weighted error matrix;
$o(\min_jJ_j)$ unweighted error is sufficient but has not been proved.
The matrices $J^{-1}$ and $I_N$ in Theorem~\ref{cx:n-model} are model
energy and internal-current matrices, not computed Maxwell energy or
section-flux matrices. If this bridge were established for arbitrary
$N$, the fixed-parameter finite channel bound would be false. Its
absence means that neither a disproof nor a universal bound has been
obtained by this network-model track. The different physical construction
in Theorem~\ref{uc:counterexample} gives a counterexample in the regime
$\delta>\eta$ without establishing this model reduction.
\end{remark}

\section{Coherent bypass and limits of local constructions}
\label{ca:section}

Theorem~\ref{uc:counterexample} gives a physical construction for
$\delta>\eta$. Here we examine the implications of coherent passage and
absolute bypass separately from that construction. These conditions imply
a global feasibility restriction, but they do not bound the dimension of
local Maxwell solutions normalized by total plane flux, even when bypass is
controlled on the entire transverse plane. The local fields constructed
below do not by themselves have the required far-field accessibility.

\subsection{A global power-budget restriction}

\begin{proposition}[A necessary threshold condition]
\label{ca:powerbudget}
Consider the compact-scatterer vacuum-exterior class of
Assumptions~\ref{pr:class}--\ref{pr:scattering}, with a legitimate integrable
flux on the full plane $\Pi=\{z=0\}$.  Use the usual radiation normalization:
the angular incoming and outgoing far-field amplitudes $a_\infty,b_\infty$
have squared norms equal to their powers, with
$\|b_\infty\|^2\leq\|a_\infty\|^2=\|a\|^2$.
Then
\begin{equation}
 -\|a\|^2\leq P_\Pi(a)\leq\|a\|^2,
 \qquad
 |P_D(a)|\leq(1+\delta)\|a\|^2
 \label{ca:powerbudgeteq}
\end{equation}
whenever the absolute bypass is at most $\delta\|a\|^2$.
Consequently a nonzero counted subspace requires
\begin{equation}
 \eta\tau\leq1+\delta.
 \label{ca:thresholdfeasibility}
\end{equation}
In particular, its dimension is zero if $\eta\tau>1+\delta$.
\end{proposition}
\begin{proof}
Apply the real Poynting conservation law in a large upper half-ball.
Its flat face has outward normal $-\hat z$.  On passing to infinity,
the hemispherical outward flux is the outgoing upper-hemisphere power
minus the incoming upper-hemisphere power.  Thus
\begin{equation}
 P_\Pi(a)=\|\mathbf1_{\Omega_+}b_\infty\|^2
          -\|\mathbf1_{\Omega_+}a_\infty\|^2.
 \label{ca:hemisphere}
\end{equation}
Here the far-field assertion can be checked directly: the magnetic
amplitudes of outgoing and incoming waves are respectively
$Z_0^{-1}\hat r\times E_{\rm out}$ and
$-Z_0^{-1}\hat r\times E_{\rm in}$.  The incoming--outgoing cross terms
in the real radial Poynting flux cancel, leaving their squared-power
difference.  The definition of the radiation power amplitudes includes
this integrated far-field limit.  Integrability of the plane flux permits
the disk integral to converge to $P_\Pi$.
Each term on the right of \eqref{ca:hemisphere} is nonnegative, and no
larger than $\|a\|^2$, proving the first bound.  Also
$|P_D-P_\Pi|\leq\int_{\Pi\setminus D}|S_z|\leq\delta\|a\|^2$.
Finally the counted inequalities give
$\eta\tau\|a\|^2\leq P_D(a)\leq(1+\delta)\|a\|^2$.
\end{proof}

\begin{remark}[Loewner bounds do not count dimension]
\label{ca:loewner}
On any finite counted input space let $Q_D$ be its Hermitian section-flux
matrix.  Polarization and Proposition~\ref{ca:powerbudget} give
\begin{equation}
 \eta T^*T\preceq Q_D\preceq(1+\delta)I,
 \qquad \tau I\preceq T^*T\preceq I.
 \label{ca:loewnereq}
\end{equation}
For $0<\eta\leq1$, the choice $T=I_N$, $Q_D=I_N$, with zero signed and
absolute bypass, satisfies these algebraic inequalities for every $N$.
This is not a physical construction.  It establishes precisely that the
coherent Loewner inequalities and global power budget alone supply no rank
bound.  A spatial Maxwell-to-input accessibility restriction is necessary.
\end{remark}

\subsection{Arbitrarily many local fields with whole-plane coherent bypass control}

The next theorem strengthens the local evanescent example of
Proposition~\ref{cx:evanescent}: it certifies absolute bypass on all of
$\Pi\setminus D$, rather than only vanishing flux on the sides of a
finite collar.  Its normalization is total \emph{local plane flux}, not
power supplied by asymptotic incoming channels.

\begin{theorem}[Coherent local passage with arbitrarily small bypass]
\label{ca:localpackets}
Fix $k_0>0$, $L>0$, $h>0$, an integer $N\geq1$, and $0<\delta<1$.
Let $D=(-L/2,L/2)^2$ and
$\Omega_h=\mathbb R^2\times(-h,h)$.  There are $N$ linearly independent,
smooth, source-free vacuum Maxwell fields on $\Omega_h$, with finite
weighted field norm there, such that every coefficient vector
$a\in\mathbb C^N$ has
\begin{equation}
 S_z(a;x,y,0)\geq0,\quad
 P_\Pi(a)=\|a\|^2,\quad
 P_D(a)\geq(1-\delta)\|a\|^2,\quad
 \int_{\Pi\setminus D}|S_z(a)|\leq\delta\|a\|^2.
 \label{ca:packetflux}
\end{equation}
All tangential Fourier supports can be chosen above any prescribed
transverse wavenumber.  Thus local source-free Maxwell equations and
all-superposition passage and whole-plane bypass alone do not bound the
dimension, even at fixed section, frequency, and homogeneous permittivity.
\end{theorem}

\begin{proof}
Use the unitary Fourier transform on each transverse coordinate.  For
$b>0$, define
\begin{equation}
 \widehat\phi_b(\xi)=(2b)^{-1/2}\mathbf1_{[-b,b]}(\xi),\qquad
 \phi_b(x)=\frac{\sin(bx)}{\sqrt{\pi b}\,x},\qquad
 g_b(x,y)=\phi_b(x)\phi_b(y),
 \label{ca:sinc}
\end{equation}
with the continuous value at zero.  Plancherel gives
$\|\phi_b\|_2=\|g_b\|_2=1$.  Since $|\sin(bx)|\leq1$,
\begin{equation}
 \int_{|x|\geq L/2}|\phi_b(x)|^2\,dx\leq\frac4{\pi bL},
 \qquad
 \int_{\mathbb R^2\setminus D}|g_b|^2\leq\frac8{\pi bL}.
 \label{ca:sincescape}
\end{equation}
Choose $b\geq8N/(\pi L\delta)$, and choose $Q>k_0$ as large as
desired.  For $j=1,\ldots,N$, put
\begin{equation}
 K_j=Q+3bj,\qquad f_j(x,y)=e^{iK_jx}g_b(x,y),\qquad
 f_a=\sum_{j=1}^Na_jf_j.
 \label{ca:packets}
\end{equation}
Their Fourier supports are disjoint rectangles
$[K_j-b,K_j+b]\times[-b,b]$.  Thus the $f_j$ are orthonormal and
$\|f_a\|_2^2=\|a\|^2$.  Pointwise Cauchy--Schwarz gives
$|f_a|^2\leq N|g_b|^2\|a\|^2$, hence
\begin{equation}
 \int_{\mathbb R^2\setminus D}|f_a|^2\leq\delta\|a\|^2.
 \label{ca:packettail}
\end{equation}
Every support lies in $\xi_x\geq Q+2b>k_0$, entirely in the
evanescent sector, but its union is bounded for each finite $N,Q,b$.

Use the normalized fields $e=\sqrt{\varepsilon_0}E$,
$h=\sqrt{\mu_0}H$ of \eqref{ch:normalization}, and set
$C=\sqrt{2/c_0}$.  Prescribe the tangential data at $z=0$ by
\begin{equation}
 e_t=(0,Cf_a),\qquad h_t=(-Cf_a,0),\qquad
 e_z=\frac{iC}{k_0}\partial_yf_a,\qquad
 h_z=-\frac{iC}{k_0}\partial_xf_a.
 \label{ca:cauchydata}
\end{equation}
The normal components are determined by the two normal curl equations.
For completeness, the full extension is constructed, not assumed.  Put
$J(v_x,v_y)=(-v_y,v_x)$ and evolve the tangential components by
\begin{equation}
 \begin{aligned}
 e_z&=\frac{i}{k_0}(\partial_xh_y-\partial_yh_x),&
 \partial_z e_t&=\nabla_te_z-ik_0J h_t,\\
 h_z&=-\frac{i}{k_0}(\partial_xe_y-\partial_ye_x),&
 \partial_z h_t&=\nabla_th_z+ik_0J e_t.
 \end{aligned}
 \label{ca:cauchyevolution}
\end{equation}
After transverse Fourier transformation this is a four-component constant
coefficient ordinary differential equation for each $\xi$.  Its matrix
entries are polynomials of degree at most two in $\xi$, with fixed
coefficients depending on $k_0$.  On the bounded Fourier support the
matrix exponential and every fixed number of its derivatives are bounded
for $|z|\leq h$.  Inverse Fourier transformation therefore supplies smooth
fields, with every transverse derivative and every $z$ derivative in
$L^2(\Omega_h)$.  In particular their weighted field norm is finite.
The normal definitions and the tangential evolution are exactly all six
curl equations, so
$\operatorname{curl}e=ik_0h$ and
$\operatorname{curl}h=-ik_0e$.  This also proves the divergence conditions.

At the measurement plane,
$S_z=(c_0/2)\operatorname{Re}(e\times\overline h)\cdot\hat z
=(c_0C^2/2)|f_a|^2=|f_a|^2$.
Orthogonality and \eqref{ca:packettail} give all four assertions in
\eqref{ca:packetflux}.  They hold for every vector, not merely for the
basis fields or a sample of random inputs.  Nonzero $f_a$ also proves
linear independence of the fields.
\end{proof}

\begin{proposition}[The flux normalization permits unbounded field resource]
\label{ca:packetresource}
For the fields in Theorem~\ref{ca:localpackets}, set $q_{\min}=Q+2b$.
Their local slab resource satisfies
\begin{equation}
 \int_{\Omega_h}(|e_a|^2+|h_a|^2)\,dx\,dy\,dz
 \geq\frac{4h}{c_0k_0^2}q_{\min}^2\|a\|^2.
 \label{ca:packetresourceeq}
\end{equation}
Thus the same coherent flux and bypass bounds coexist with arbitrarily
large resource at fixed $N,D,h,k_0,\delta$ in this local class.
\end{proposition}
\begin{proof}
The vacuum Maxwell equations imply $(\Delta+k_0^2)h_z=0$.
For each Fourier frequency in the support, put
$\kappa(\xi)=\sqrt{|\xi|^2-k_0^2}>0$.
The component has the form
$u(z)=u(0)\cosh(\kappa z)+u'(0)\sinh(\kappa z)/\kappa$.
When $|u|^2$ is integrated on $(-h,h)$ its cross term is odd, and both
remaining terms are nonnegative.  Hence
$\int_{-h}^h|u(z)|^2dz\geq2h|u(0)|^2$.
Plancherel and \eqref{ca:cauchydata} yield
\begin{equation}
 \int_{\Omega_h}|h_z|^2\geq
 \frac{2hC^2}{k_0^2}\|\partial_xf_a\|_2^2
 \geq\frac{4h}{c_0k_0^2}q_{\min}^2\|a\|^2,
 \label{ca:packetresproof}
\end{equation}
which is bounded above by the total resource.
\end{proof}

\subsection{Why the local theorem is not the requested counterexample}

\begin{proposition}[Failure of a vacuum outgoing completion]
\label{ca:outgoingfailure}
No nonzero field of Theorem~\ref{ca:localpackets} can be continued into an
entire homogeneous vacuum upper half-space with the outgoing condition
that every evanescent Fourier component decays as $z\to+\infty$.
\end{proposition}
\begin{proof}
The transverse Fourier support is preserved by vacuum evolution and
contains only $|\xi|>k_0$, with a positive distance from the light circle.
An outgoing continuation therefore has exponentially decaying $L^2$
electric and magnetic slices as $z\to+\infty$, implying
$P_\Pi(z)\to0$ by Cauchy--Schwarz.
On the other hand, the full-plane integrated flux of a source-free vacuum
solution with these $L^2$ slices is independent of $z$.  One way to justify
this is to integrate the divergence-free real Poynting vector over a
transverse cutoff of radius $R$.  Its lateral error is bounded by
$C/R$ times the $L^1$ norm of the transverse Poynting field integrated
over the finite $z$ interval.  That norm is finite by Cauchy--Schwarz,
so the error tends to zero.  Conservation would give
$P_\Pi(z)=P_\Pi(0)=\|a\|^2>0$, a contradiction.
\end{proof}

The example therefore cannot acquire a physical incoming-power
normalization by simply declaring its coefficient space to be an incident
channel space.  Formally appending $T=I_N$ would satisfy throughput and,
for $\eta\leq1-\delta$, passage, but it would not construct the global
field-to-port map required in Assumption~\ref{pr:scattering}.

\begin{proposition}[No exact realization of these entire slab data by a compact exterior device]
\label{ca:compactcompletion}
Suppose a proposed dielectric perturbation is compactly supported outside
$\Omega_h$ and the exterior convention consists of propagating incoming
radiation and outgoing scattered radiation.  It cannot have a nonzero
field of Theorem~\ref{ca:localpackets} as its exact total field on all of
$\Omega_h$.
\end{proposition}
\begin{proof}
The Fourier Cauchy construction defines a homogeneous Maxwell solution
$F^0=(e^0,h^0)$ on all of $\mathbb R^3$: for every finite $z$ its bounded
Fourier support makes the matrix exponential well defined.  Let $F$ be
the proposed scattering field.  The difference $F-F^0$ is a homogeneous
vacuum Maxwell field in the unbounded connected component of the
complement of the material support, and is zero on the entire open slab.
Each component satisfies the constant-coefficient Helmholtz equation,
so analytic continuation implies equality throughout that connected
component, in particular everywhere outside a sufficiently large ball.

Choose $z_0$ above that ball.  The entire half-space $z>z_0$ is vacuum,
and $F=F^0$ there.  Its transverse spectrum is the same bounded set
$|\xi|>k_0$ as before.  In a homogeneous exterior half-space the stated
radiation convention permits incoming propagating components, outgoing
propagating components, and evanescent components decaying toward
infinity; it excludes growing evanescent components.  This follows as
well by transverse Fourier transformation of the outgoing vacuum Green
function and of the incident propagating angular spectrum: the
longitudinal root for $|\xi|>k_0$ has positive imaginary part.
There are no propagating components in the present support.  The field
therefore decays toward $+\infty$ in $L^2$ slices, contradicting its
conserved flux $\|a\|^2>0$, exactly as in
Proposition~\ref{ca:outgoingfailure}.
\end{proof}

Thus even the exact local packet data are not a ready-made physical
counterexample.  A resonant construction would need a quantitatively
controlled \emph{approximation} to suitable concentrated data, or
different accessible fields, with input power and every coherent error
tracked.  Proposition~\ref{ca:compactcompletion} does not exclude that
possibility, nor does it exclude arbitrary external resonant matching.

\subsection{Matching theory and the global realization problem}

The reflectionless-scattering analysis of Stone and coauthors~\cite{stone2021}
gives a Maxwell formulation of reflection zeros
and structural tuning to a real-frequency reflectionless state.  Its
multichannel state is a selected coherent input vector.  Such a state
does not assert an $N$-dimensional subspace with uniformly high
transmission at the same frequency, nor does it certify passage and
absolute bypass through a fixed small section.  Applying that framework
therefore still requires the simultaneous synthesis and error control
identified in Remark~\ref{cx:missing-bridge}.

\begin{remark}[Global bridge required beyond these local packets]
\label{ca:decisivebridge}
The local analysis identifies two substantive global tasks.
A proof must restrict the radiatively accessible trace subspaces of all
admitted bounded-index devices strongly enough to give the uniform
finite-rank estimate of Lemma~\ref{ch:ranklemma}, despite arbitrary
external support and feedback.  A disproof must realize an unbounded
sequence of positive-flux trace subspaces with power-normalized incident
and delivered channels and controlled absolute bypass.  Theorem
\ref{ca:localpackets} shows that local Maxwell equations and even a
whole-plane coherent bypass certificate cannot replace that global step.
Proposition~\ref{ca:powerbudget} only closes the empty parameter regime
$\eta\tau>1+\delta$; it does not resolve the meaningful positive-throughput
regime. These packet arguments do not give a physical counterexample.
The subsequent edge-sphere construction in Theorem~\ref{uc:counterexample}
does supply one for $\delta>\eta$, without completing these exact packets.
\end{remark}

\begin{remark}[Formalization boundary]
\label{ca:leanboundary}
Finite-dimensional Loewner consequences, norm perturbation certificates,
and dimension lemmas can be formalized independently.  Such Lean
statements do not formalize the existence of a Maxwell scattering
realization. The local packet argument requires Fourier analysis,
the stated Maxwell evolution, and flux integration; finite-dimensional
certificates alone cannot supply a global realization. The later
edge-sphere construction in Theorem~\ref{uc:counterexample} supplies
that realization through its actual material volume equation and
whole-plane error estimates. Section~\ref{ver:lean} identifies its
complete Lean existence endpoint, including the physical incoming
Hilbert space and the same-device passivity identity. The global bridge
is proved within this chain, rather than introduced as a mathematical
axiom.
\end{remark}

\section{Radial channels: bypass, local synthesis, and gain limits}
\label{cn:section}

The large multiplicity $2\ell+1$ of a spherical partial wave and the
unbounded radial Bragg amplification in Proposition~\ref{cx:bragg}
suggest a concrete possible counterexample.  This section tests that
proposal directly at the physical section.  The resulting obstruction
does not assume a field-energy bound or a bound on the exterior support.
It applies to a single angular order in a homogeneous core, including
arbitrary coherent combinations of all azimuthal indices and both
electric and magnetic multipoles.  Mixed angular orders and a structured
core remain outside its scope.

The distinction between field amplitude and transported power is central to
this test. A high-order spherical mode can have many angular patterns and a
large field in the core, but neither fact says that all of those patterns
carry power through $D$ without a comparable return outside it. We first
isolate that return using symmetry, then examine a single spherical order.
The later synthesis and gain estimates show how far one can go by adjusting
the radial medium; they do not by themselves supply a counted channel space.

\subsection{Inversion parity and the threshold regime}

\begin{proposition}[An odd plane flux must return outside the section]
\label{cn:odd-return}
Let $s\in L^1(\mathbb R^2)$ be a real normal power density, and suppose
$s(2c-x)=-s(x)$ almost everywhere for some point $c$ in the section
plane.  For any measurable section $D$,
\begin{equation}\label{cn:odd-return-bound}
 \int_{\mathbb R^2\setminus D}|s|\,dA
 \ \geq\ \left|\int_Ds\,dA\right|.
\end{equation}
Consequently a nonzero counted input with this symmetry requires
$\delta\geq\eta\tau$.  This conclusion does not require that $D$ be
centered at $c$.
\end{proposition}
\begin{proof}
The intersection $D\cap(2c-D)$ is invariant under $x\mapsto2c-x$,
so its signed integral is zero.  The reflection of
$D\setminus(2c-D)$ is contained in the complement of $D$, and has the
opposite signed integral.  Taking its absolute integral proves
\eqref{cn:odd-return-bound}.  The counted-input inequalities then give
$\delta\|a\|^2\geq P_D(a)\geq\eta\tau\|a\|^2$.
\end{proof}

\begin{remark}[Application to a Maxwell parity sector]
\label{cn:parity}
In a medium invariant under inversion about $c$, a field satisfying
$E(2c-x)=\sigma E(x)$, $\sigma\in\{1,-1\}$, satisfies
$H(2c-x)=-\sigma H(x)$ by the first curl equation.  Its real Poynting
vector is therefore odd.  If $c$ lies in the section plane and the
required traces are integrable, Proposition~\ref{cn:odd-return} applies.
In particular, a coherent sum of electric-type multipoles of one
angular order has one parity, as does a coherent sum of magnetic-type
multipoles of that order.  Merely using their azimuthal degeneracy does
not give passage in the regime $\delta<\eta\tau$.  If the square is
centered at $c$, its signed passage is exactly zero.  Mixing the two
parities is necessary for this centered construction; it is not
sufficient, as the next theorem shows.
\end{remark}

\subsection{Both polarizations of a regular spherical partial wave}

Fix a homogeneous ball centered at the center of $D$, with real
permittivity $n^2\eps_0$ and permeability $\mu_0$.  Write
$k=nk_0$ and $Z=\sqrt{\mu_0/(n^2\eps_0)}$.  Let
$\nu=\ell(\ell+1)$, $\ell\geq1$, and let $Y_{\ell m}$ be any
orthonormal complex spherical-harmonic basis.  For coefficient vectors
$A,B\in\mathbb C^{2\ell+1}$ define
\begin{equation}\label{cn:angular-fields}
 Y_A=\sum_m A_mY_{\ell m},\quad
 \Psi_A=\nu^{-1/2}\nabla_{\mathbb S^2}Y_A,\quad
 X_A=\widehat r\times\Psi_A,
\end{equation}
and similarly for $B$.  With $j=j_\ell(kr)$, put
\begin{equation}\label{cn:radial-fields}
 u=rj,\qquad a_\ell(r)=\frac{\sqrt\nu\,j}{kr},\qquad
 b_\ell(r)=\frac{u'}{kr}.
\end{equation}
The notation $a_\ell,b_\ell$ in this section denotes radial functions,
not external incoming amplitudes.  The general regular field at this
one angular order can be written
\begin{align}
 E&=jX_A-a_\ell Y_B\widehat r-b_\ell\Psi_B,\notag\\
 H&=-\frac{i}{Z}
       (-a_\ell Y_A\widehat r-b_\ell\Psi_A+jX_B).
 \label{cn:multipoles}
\end{align}
The usual two regular spherical Maxwell waves give this representation:
if $M_A=jX_A$ and $N_A=k^{-1}\nabla\times M_A$, direct spherical
differentiation gives
$N_A=-a_\ell Y_A\widehat r-b_\ell\Psi_A$,
$\nabla\times N_A=kM_A$, and hence both Maxwell curl equations
hold in \eqref{cn:multipoles}.  Regularity excludes the singular
spherical Bessel solution.  All possible complex coefficients,
including those generated by a distant resonant dielectric, are allowed.

\begin{lemma}[The plane flux separates into opposite parities]
\label{cn:flux-split}
On the equatorial plane $z=0$, a field \eqref{cn:multipoles} has
\begin{equation}\label{cn:flux-decomposition}
 S_z(r,\varphi)=F_\ell(r)O(\varphi)+G_\ell(r)C(\varphi),
\end{equation}
where the real angular functions satisfy
$O(\varphi+\pi)=-O(\varphi)$ and
$C(\varphi+\pi)=C(\varphi)$, and
\begin{equation}\label{cn:radial-flux-factors}
 F_\ell=\frac{a_\ell j}{2Z}
        =\frac{\sqrt\nu\,u^2}{2Zkr^3},\qquad
 G_\ell=\frac{a_\ell b_\ell}{2Z}
        =\frac{\sqrt\nu\,u u'}{2Zk^2r^3}.
\end{equation}
Explicitly, with all angular expressions evaluated at $\theta=\pi/2$,
\begin{align}
 O&=-\operatorname{Im}
       (\overline{Y_A}\Psi_{A,\theta}
         +\overline{Y_B}\Psi_{B,\theta}),\notag\\
 C&=\operatorname{Im}
       (Y_B\overline{X_{A,\theta}}
         -\overline{Y_A}X_{B,\theta}).
 \label{cn:angular-flux-factors}
\end{align}
\end{lemma}
\begin{proof}
At the equator $\widehat z=-\widehat\theta$.  In
$E\times\overline H$, the tangential terms arise only by crossing one
radial and one tangential component.  Substituting
\eqref{cn:multipoles}, and using
$X\times\widehat r=\Psi$,
$\Psi\times\widehat r=-X$,
$\widehat r\times X=-\Psi$, gives
\eqref{cn:flux-decomposition}--\eqref{cn:angular-flux-factors}.
For completeness, the tangential vector inside the factor $i/Z$ is
\begin{equation}\label{cn:cross-product-check}
 a_\ell j(Y_B\overline{\Psi_B}-\overline{Y_A}\Psi_A)
 +a_\ell b_\ell
       (Y_B\overline{X_A}-\overline{Y_A}X_B).
\end{equation}
Taking one half its real part after multiplication by $i/Z$, then
changing from the $\theta$ component to $z$, gives the stated signs.

The spherical-harmonic inversion identity gives
$Y_A(\pi/2,\varphi+\pi)=(-1)^\ell Y_A(\pi/2,\varphi)$,
whereas its $\theta$ derivative gains the opposite sign.  Since
$X_\theta=-\nu^{-1/2}\partial_\varphi Y$ at the equator,
$X_\theta$ gains the same sign as $Y$.  These facts prove the two
angular parity assertions for arbitrary coherent coefficients.
\end{proof}

\begin{lemma}[Radial growth below the angular turning scale]
\label{cn:radial-growth}
Let $R_2>0$ and assume $\nu>k^2R_2^2$.  Define
\begin{equation}\label{cn:exponent}
 \gamma=\frac{1+\sqrt{1+4(\nu-k^2R_2^2)}}2>1.
\end{equation}
Then the regular real solution $u=rj_\ell(kr)$ is positive with
$u'>0$ for $0<r\leq R_2$, and
\begin{equation}\label{cn:log-derivative}
 \gamma\leq\frac{ru'(r)}{u(r)}\leq\ell+1,
 \qquad
 \frac{u(t)}{u(s)}\geq(t/s)^\gamma
 \quad(0<s\leq t\leq R_2).
\end{equation}
\end{lemma}
\begin{proof}
The radial equation is
$u''=(\nu/r^2-k^2)u$ and
$u(r)=c r^{\ell+1}(1+O(r^2))$ with $c>0$.
The coefficient of $u$ is positive throughout this interval, so a
first zero of $u$ or $u'$ is impossible.  For $w=ru'/u$ the equation is
\begin{equation}\label{cn:riccati}
 rw'=\nu-k^2r^2+w-w^2.
\end{equation}
At $w=\gamma$ its right side is
$k^2(R_2^2-r^2)\geq0$, and at $w=\ell+1$ it is $-k^2r^2<0$.
The initial expansion has
$w=\ell+1-k^2r^2/(2\ell+3)+O(r^4)$, so $w$ begins in the
interval $[\gamma,\ell+1]$ and cannot exit it.  A first crossing at
the lower endpoint can equivalently be excluded by the scalar
comparison equation, including the equality case at $R_2$.
Integrating $u'/u\geq\gamma/r$ proves the ratio bound.
\end{proof}

\begin{theorem}[High angular degeneracy cannot evade absolute bypass in a homogeneous core]
\label{cn:radial-bypass}
Let $R=L/\sqrt2$ be the circumradius of the fixed square $D$, fix
$1<s<t$, and assume a homogeneous source-free ball of radius $tR$
about its center.  Consider any regular Maxwell field in this ball
supported in one angular order $\ell$, with arbitrary coefficients
$A,B$ in \eqref{cn:multipoles}.  If
$\ell(\ell+1)>k^2t^2R^2$, let $\gamma$ be
\eqref{cn:exponent} with $R_2=tR$, and set
\begin{equation}\label{cn:bypass-constant}
 B_\ell(s,t)=\frac{\gamma}{\ell+1}
       \bigl(t^{2\gamma-2}-s^{2\gamma-2}\bigr).
\end{equation}
Then its physical flux obeys the local, amplitude-independent estimate
\begin{equation}\label{cn:bypass-bound}
 \int_{sR<r<tR,\ z=0}|S_z|\,dA
 \ \geq\ B_\ell(s,t)\,|P_D|.
\end{equation}
In particular any nonzero counted input whose core field is of this
angular order must satisfy
\begin{equation}\label{cn:counted-obstruction}
 \delta\geq B_\ell(s,t)\eta\tau.
\end{equation}
At fixed $k,R,s,t$, $B_\ell(s,t)\to\infty$ exponentially as
$\ell\to\infty$.  Neither exterior field energy nor a radial mirror's
quality factor appears in this inequality.
\end{theorem}
\begin{proof}
By Lemma~\ref{cn:radial-growth}, $G_\ell>0$ on $(0,tR]$.
The square is centrally symmetric, so the integral of the odd term
$F_\ell O$ in \eqref{cn:flux-decomposition} over $D$ is zero.
Writing the square in polar coordinates and using its circumradius,
\begin{equation}\label{cn:inside-angular-bound}
 |P_D|\leq
 \left(\int_0^R G_\ell(r)r\,dr\right)
 \left(\int_0^{2\pi}|C(\varphi)|\,d\varphi\right).
\end{equation}
On the full annulus, opposite angles have fluxes $FO+GC$ and
$-FO+GC$.  The triangle inequality
$|x+y|+|-x+y|\geq2|y|$ gives
\begin{equation}\label{cn:outside-angular-bound}
 \int_{sR<r<tR}|S_z|\,dA\geq
 \left(\int_{sR}^{tR}G_\ell(r)r\,dr\right)
 \left(\int_0^{2\pi}|C(\varphi)|\,d\varphi\right).
\end{equation}
There is no basis-only estimate here: both bounds apply to the full
coherent field with its actual $A,B$.

The common positive factor $\sqrt\nu/(2Zk^2)$ cancels in the ratio
of the radial integrals, leaving integrals of $u u'/r^2$.
By \eqref{cn:log-derivative},
\begin{align}
 \int_0^R\frac{u u'}{r^2}\,dr
 &\leq\frac{\ell+1}{2\gamma-2}\frac{u(R)^2}{R^2},\notag\\
 \int_{sR}^{tR}\frac{u u'}{r^2}\,dr
 &\geq\frac{\gamma}{2\gamma-2}\frac{u(R)^2}{R^2}
       \bigl(t^{2\gamma-2}-s^{2\gamma-2}\bigr).
 \label{cn:radial-integral-ratio}
\end{align}
For the first inequality use
$u(r)\leq u(R)(r/R)^\gamma$ and $u'\leq(\ell+1)u/r$;
for the second use the reverse growth bound for $r\geq R$ and
$u'\geq\gamma u/r$.  Combining
\eqref{cn:inside-angular-bound}--\eqref{cn:radial-integral-ratio}
proves \eqref{cn:bypass-bound}; if $C$ vanishes identically, then
$P_D=0$ and the assertion is immediate.  The annulus lies outside
$D$, so the counted-input conditions imply
\eqref{cn:counted-obstruction}.  Finally
$\gamma=\ell+1+O(\ell^{-1})$ at fixed $ktR$, which proves the
claimed divergence.
\end{proof}

\begin{corollary}[A limitation of the degenerate Bragg proposal]
\label{cn:bragg-consequence}
Fix the homogeneous core, the section, and the annulus in
Theorem~\ref{cn:radial-bypass}, together with finite
$\delta\geq0$ and $\eta,\tau>0$.  There is a finite angular-order
cutoff beyond which no nonzero counted input can have a pure
$\ell$ core field.  This remains true if arbitrary passive dielectric
layers outside the core make either or both polarization amplitudes
arbitrarily large.  In particular increasing $2\ell+1$ at a single
resonance does not by itself yield an unbounded counted subspace through
this fixed section.
\end{corollary}
\begin{proof}
The constant $B_\ell(s,t)$ tends to infinity, whereas
$\delta/(\eta\tau)$ is fixed.  All exterior amplification is already
included in the arbitrary coefficients $A,B$ and cancels in the ratio.
\end{proof}

\begin{remark}[Scope and the remaining constructive alternatives]
\label{cn:scope}
This is a genuine Maxwell exclusion for the stated spherical route,
not a uniform theorem for Conjecture~\ref{pr:channel-target}.
A coherent mixture of different angular orders has additional
interference terms with different radial factors; the proof does not
bound them.  Nor does it cover a dielectric structured throughout the
core, a spherical center moving away with angular order, or a plane
that does not pass through that center.  Such changes are allowed by
the unrestricted target and require a new argument.

The parameter regime $\delta\geq\eta\tau$ permits the return-flow
mechanism in Proposition~\ref{cn:odd-return}; it does not prove that an
arbitrarily large physical counted subspace exists.  A large bypass
tolerance, a choice of the full lossless scattering map as $T$, or a
single circulating high-$Q$ field is not by itself a quantifier
counterexample.  The throughput threshold still requires independent
physical inputs, and passage must hold for every coherent vector.
No admissible all-device counterexample for either threshold regime
is inferred here.
\end{remark}

\subsection{An actual local inverse-synthesis step for mixed angular orders}

The preceding obstruction does not make a mixed-order proposal
impossible.  Conversely, saying that radial layers can independently
tune every partial wave is an extra claim.  The following local version
of that claim can be proved for finite ordinary dielectrics, including
control of the interior amplitude rather than only the scattering phase.

\begin{theorem}[Local independent control of finitely many complex core amplitudes]
\label{cn:local-synthesis}
Fix $k_0>0$, $\varepsilon_+>1$, a radius $R_0>0$, an annulus
$0<r_-<r_+<R_0$, and distinct positive angular orders
$l_1,\ldots,l_m$.  Choose $1<n_b^2<\varepsilon_+$.
There exist $2m$ real smooth radial functions $h_j$ supported in
$(r_-,r_+)$ such that the finite scalar dielectric
\begin{equation}\label{cn:control-material}
 \varepsilon_\theta(r)=
 \begin{cases}
 n_b^2+\sum_{j=1}^{2m}\theta_jh_j(r),&r<R_0,\\
 1,&r>R_0
 \end{cases}
\end{equation}
has the following property for all sufficiently small real
$\theta\in\mathbb R^{2m}$.

For each $l=l_i$, fix the leading coefficient at the origin of the
regular real TE radial solution $u_l$ independently of $\theta$.
In the vacuum exterior write
\begin{equation}\label{cn:incoming-coefficient}
 u_l(r;\theta)=A_l(\theta)\,\xi_l^-(k_0r)
           +\overline{A_l(\theta)}\,\xi_l^+(k_0r),
 \qquad \xi_l^\pm(x)=x h_l^{(2/1)}(x).
\end{equation}
Here $\xi_l^-$ uses $h_l^{(2)}$ and $\xi_l^+$ uses
$h_l^{(1)}$.  Each $A_l$ is nonzero.  The map
\begin{equation}\label{cn:log-controls}
 \theta\longmapsto
 \left(\operatorname{Re}\log\frac{A_{l_i}(\theta)}{A_{l_i}(0)},
       \operatorname{Im}\log\frac{A_{l_i}(\theta)}{A_{l_i}(0)}
 \right)_{i=1}^m
\end{equation}
is a real-analytic local diffeomorphism at zero.  Thus every sufficiently
small prescribed change of all $m$ core gains and all $m$ scattering
phases is realized by a physical radial permittivity in the same fixed
interval $[1,\varepsilon_+]$.

Here is one explicit, retained neighborhood certificate.  Denote the
map in \eqref{cn:log-controls} by $\mathcal F$, let
$\sigma$ be the smallest singular value of $J=D\mathcal F(0)$,
and choose a parameter ball of radius $\rho$ on which
\begin{equation}\label{cn:control-radius}
 \rho\left(\sum_j\|h_j\|_\infty^2\right)^{1/2}
 <\min(n_b^2-1,\varepsilon_+-n_b^2),\qquad
 \sup_{|\theta|\leq\rho}\|D\mathcal F(\theta)-J\|
 \leq\sigma/2.
\end{equation}
The logarithms are taken on their continuous branches near zero.
Then every target vector of Euclidean norm less than
$\sigma\rho/2$ is attained in this parameter ball.
No lower bound on $\sigma\rho$ uniform in $m$ is asserted.
\end{theorem}

\begin{proof}
The TE equation, its interface conditions, and its regular normalization
are
\begin{equation}\label{cn:controlled-ode}
 u_l''+\left(k_0^2\varepsilon_\theta(r)
                 -\frac{l(l+1)}{r^2}\right)u_l=0,
 \qquad u_l,u_l'\text{ continuous}.
\end{equation}
Since every control vanishes near zero, the regular initial data can be
set at any fixed radius below $r_-$.  Standard successive integration
of this first-order system on a finite interval gives real-analytic
dependence on the finite parameters.  The two vacuum Hankel solutions
have Wronskian $2ik_0$, with the convention
$W(f,g)=fg'-f'g$.  The real nonzero regular solution has conjugate
exterior coefficients, so $A_l=0$ would force the solution to vanish
outside and then everywhere.  This proves its nonvanishing and the
local analytic logarithms.

Let $z_l(r)$ be the outgoing radial solution, equal to
$\xi_l^+(k_0r)$ outside $R_0$, continued inward through the base
material at $\theta=0$.  A real variation $h(r)$ changes the regular
solution by $\dot u_l$ satisfying
\begin{equation}\label{cn:variation-ode}
 \dot u_l''+\left(k_0^2\varepsilon_0-l(l+1)/r^2\right)\dot u_l
       =-k_0^2h u_l,
 \qquad \dot u_l=\dot u_l'=0\quad(r<r_-).
\end{equation}
Differentiate $W(\dot u_l,z_l)$, using the unperturbed equation for
$z_l$, and integrate.  Evaluation in the exterior gives the exact
first-variation formula
\begin{equation}\label{cn:amplitude-derivative}
 D\log A_l(0)[h]
   =\frac{k_0}{2iA_l(0)}\int_{r_-}^{r_+}
                    h(r)u_l(r)z_l(r)\,dr.
\end{equation}
This formula controls the complex incoming coefficient, not just the
phase of a unit-modulus scattering coefficient.

Put $\kappa=n_bk_0$, $\psi_l(x)=xj_l(x)$, and
$\zeta_l(x)=xy_l(x)$.  Inside the base sphere,
$u_l=c_l\psi_l(\kappa r)$ with real $c_l\ne0$, while
\begin{equation}\label{cn:outgoing-interior}
 z_l=\alpha_l\psi_l(\kappa r)+\beta_l\zeta_l(\kappa r).
\end{equation}
The real Wronskian of $\psi_l(\kappa r)$ and
$\zeta_l(\kappa r)$ is $\kappa$.  In the vacuum exterior,
$W(z_l,\overline{z_l})=-2ik_0$; consequently
\begin{equation}\label{cn:independent-coefficients}
 \operatorname{Im}(\alpha_l\overline{\beta_l})
       =-k_0/\kappa\ne0.
\end{equation}
Thus the real and imaginary parts of the kernel in
\eqref{cn:amplitude-derivative} are obtained by an invertible real
two-by-two change of basis from
\begin{equation}\label{cn:product-kernels}
 \psi_l(\kappa r)^2,\qquad
 \psi_l(\kappa r)\zeta_l(\kappa r).
\end{equation}

We now prove independence of all $2m$ real functions in
\eqref{cn:product-kernels}.  Their expressions extend analytically
through zero: the first functions are even and the second odd, since
the zero of $\psi_l$ cancels the pole of $\zeta_l$.
An identity on the prescribed annulus therefore extends to all real
arguments and separates into its even and odd parts.
The squares are independent because their first nonzero Taylor
orders $2l_i+2$ are distinct.

For the odd products use the exact finite Hankel expressions
\begin{equation}\label{cn:finite-hankel}
 \xi_l^+(x)=(-i)^{l+1}e^{ix}p_l(x),\qquad
 \xi_l^-(x)=i^{l+1}e^{-ix}\widetilde p_l(x),
\end{equation}
where $p_l,\widetilde p_l$ are polynomials of degree $l$ in $1/x$
with nonzero leading coefficients.  These follow directly by the
spherical-Bessel recurrence starting from the sine and cosine
solutions at $l=0$; they are also displayed in
\eqref{ms:hankel-polynomials}.
Since
\begin{equation}\label{cn:odd-product-hankel}
 \psi_l\zeta_l=
 \frac{(\xi_l^+)^2-(\xi_l^-)^2}{4i},
\end{equation}
a nontrivial linear relation among the odd products would imply
$e^{4ix}P(1/x)=Q(1/x)$ for two polynomials $P,Q$.
If $P$ is nonzero, the quotient $Q(1/x)/P(1/x)$ has either a finite
limit, zero limit, or diverging modulus as $x\to+\infty$; none equals
$e^{4ix}$.  Thus $P=Q=0$.  The coefficient of the highest remaining
power $x^{-2l_i}$ in $P$ then forces the coefficient of the largest
$l_i$ to vanish.  Descending induction forces all coefficients to
vanish.  This proves the claimed independence.

For any $2m$ independent continuous real functions on an interval,
there exist $2m$ evaluation points whose value matrix is invertible.
Indeed, if the span of all evaluation vectors were proper, a nonzero
linear combination of the functions would vanish everywhere.
Choose such points for the real derivative kernels in
\eqref{cn:amplitude-derivative}.  Real smooth unit-integral bumps
$h_j$ in sufficiently small, disjoint neighborhoods of those points
make the derivative matrix as close as desired to that invertible
evaluation matrix.  Hence $J$ is invertible and $\sigma>0$.
The inverse-function theorem proves the qualitative local assertion.

For the retained certificate, write
$\mathcal F(\theta)=J\theta+\mathcal R(\theta)$.
The second condition in \eqref{cn:control-radius} makes
$\mathcal R$ Lipschitz with constant $\sigma/2$ on the parameter
ball and $\mathcal R(0)=0$.  For a target $y$ with
$|y|<\sigma\rho/2$, the map
$\theta\mapsto J^{-1}(y-\mathcal R(\theta))$
is a contraction of that ball into itself.  Its fixed point realizes
$y$.  The first condition in \eqref{cn:control-radius} keeps the
permittivity strictly within its prescribed bounds.

Finally, for the angular normalization
$\int_{S^2}|X_{lm}|^2\,dS=1$, an incoming TE radial amplitude
$A$ carries physical power $|A|^2/(2Z_0)$ in the vacuum exterior.
Thus the field produced by unit incoming power has regular-core
amplitude $\sqrt{2Z_0}/A_l$ in the normalization above, while its
outgoing-to-incoming coefficient is
$\overline{A_l}/A_l$.  The real and imaginary logarithms controlled
in \eqref{cn:log-controls} are precisely the logarithmic core gain
with a minus sign, and minus one half the scattering phase.
The vacuum power convention does not change with the controls.
\end{proof}

\begin{remark}[The local synthesis range is not an arbitrary matching network]
\label{cn:local-synthesis-scope}
Theorem~\ref{cn:local-synthesis} supplies actual radial Maxwell
material controls for a finite set of angular orders.  It neither
makes $A_l$ arbitrarily small simultaneously nor estimates the
absolute flux on the whole section plane.  The certified target
neighborhood may shrink with the number and size of the angular
orders.  Iterating local invertibility without a continuation
estimate would not prove global reachability within the fixed
permittivity bounds.  Independent tuning of finitely many scattering
phases alone would be still weaker, because it would not control
the gain represented by $|A_l|^{-1}$.
\end{remark}

\begin{corollary}[Local control of both polarizations at separated orders]
\label{cn:both-synthesis}
If the selected positive angular orders additionally satisfy
$|l_i-l_j|\geq3$ for $i\ne j$, there exist $4m$ smooth real radial
controls in the same prescribed annulus that independently vary,
locally, the complex regular-core incoming coefficients of both
TE and TM polarizations at all selected orders.  All material and
physical normalization conclusions of
Theorem~\ref{cn:local-synthesis} remain valid, with a $4m$-dimensional
Jacobian and its own retained neighborhood constants.
\end{corollary}
\begin{proof}
For the TM polarization choose the magnetic radial amplitude $u$.
Its real equation and transmission conditions are
\begin{equation}\label{cn:tm-ode}
 (\varepsilon^{-1}u')'
       +\left(k_0^2-\frac{l(l+1)}{\varepsilon r^2}\right)u=0,
 \qquad u,\ \varepsilon^{-1}u'\text{ continuous}.
\end{equation}
It has the same regular/irregular basis inside a constant-index core
and the same vacuum radial Hankel basis outside.  If $z_l$ is its
continued outgoing solution, differentiating the weighted Wronskian
$\varepsilon^{-1}W(\dot u_l,z_l)$ and integrating by parts gives
\begin{equation}\label{cn:tm-amplitude-derivative}
 D\log A_l^{\rm TM}(0)[h]
  =\frac{1}{2ik_0 A_l^{\rm TM}(0)n_b^4}
       \int h(r)\left(u_l'z_l'
                  +\frac{l(l+1)}{r^2}u_lz_l\right)\,dr.
\end{equation}
Indeed $\dot p=-h/n_b^4$ for $p=\varepsilon^{-1}$,
and the integrated weighted-Wronskian derivative is
$-\int\dot p(u_l'z_l'+l(l+1)u_lz_l/r^2)$.
The endpoint terms vanish since the control has compact support
inside the annulus.  The exterior weighted Wronskian is again
$2ik_0\dot A_l^{\rm TM}$.

Inside the sphere write $u_l=c_l\psi_l(\kappa r)$ and
$z_l=\alpha_l\psi_l(\kappa r)+\beta_l\zeta_l(\kappa r)$.
The weighted outgoing Wronskian gives
$\operatorname{Im}(\alpha_l\overline{\beta_l})=-n_b\ne0$.
Consequently the real and imaginary derivative kernels are an
invertible real change of basis from
\begin{equation}\label{cn:tm-kernels}
 (\psi_l')^2+\frac{l(l+1)}{x^2}\psi_l^2,
 \qquad
 \psi_l'\zeta_l'+\frac{l(l+1)}{x^2}\psi_l\zeta_l,
 \quad x=\kappa r.
\end{equation}
The common factor $\kappa^2$ is immaterial for independence.

The elementary recurrences
$\psi_{l-1}=\psi_l'+l\psi_l/x$ and
$\psi_{l+1}=(l+1)\psi_l/x-\psi_l'$, and the identical
recurrences for $\zeta_l$, imply
\begin{align}
 (\psi_l')^2+\frac{l(l+1)}{x^2}\psi_l^2
   &=\frac{l+1}{2l+1}\psi_{l-1}^2
       +\frac{l}{2l+1}\psi_{l+1}^2,\notag\\
 \psi_l'\zeta_l'+\frac{l(l+1)}{x^2}\psi_l\zeta_l
   &=\frac{l+1}{2l+1}\psi_{l-1}\zeta_{l-1}
       +\frac{l}{2l+1}\psi_{l+1}\zeta_{l+1}.
 \label{cn:tm-adjacent-identities}
\end{align}
The independence proof for the product kernels in the preceding
theorem also includes order zero.  The triples
$\{l_i-1,l_i,l_i+1\}$ are disjoint by hypothesis.  The TE pair
uses the middle index of each triple; the TM pair is a nonzero
combination of its two unused neighboring indices, separately in
the even and odd kernel families.  All $4m$ derivative functions
are therefore independent.  The same evaluation-point, smooth-bump,
and inverse-function argument now proves the corollary.  For the
magnetic normalization of TM waves, incoming power is
$Z_0|A|^2/2$, another fixed vacuum factor independent of the controls.
\end{proof}

\begin{proposition}[Fixed-annulus controls have a finite gain ceiling]
\label{cn:fixed-control-ceiling}
Keep $r_->0$, $R_0$, the interior material on $r<r_-$, and an angular
order $l$ fixed.  Let the material vary arbitrarily on
$r_-<r<R_0$ within $1\leq\varepsilon\leq\varepsilon_+$,
with finitely many smooth pieces, and let it be vacuum beyond $R_0$.
For either polarization, the incoming coefficient $A_l$ of the same
origin-normalized regular solution obeys a strictly positive lower
bound independent of the number and thickness of radial layers.

Here is an explicit bound.  For TE let
$v=(u,u'/k_0)^T$; for TM let
$v=(u,\varepsilon^{-1}u'/k_0)^T$.  Set
\begin{align}
 C_l&=k_0(R_0-r_-)
       \max\left(\varepsilon_+,
               1+\frac{l(l+1)}{k_0^2r_-^2}\right),\notag\\
 V_l&=\begin{pmatrix}
 \operatorname{Re}\xi_l^-(k_0R_0)&
             -\operatorname{Im}\xi_l^-(k_0R_0)\\
 \operatorname{Re}(\xi_l^-)'(k_0R_0)&
             -\operatorname{Im}(\xi_l^-)'(k_0R_0)
 \end{pmatrix}.
 \label{cn:ceiling-data}
\end{align}
The primes in $V_l$ are argument derivatives.  Then
\begin{equation}\label{cn:amplitude-ceiling}
 |A_l|\geq
       \frac{e^{-C_l}|v(r_-)|}{2\|V_l\|}>0.
\end{equation}
\end{proposition}
\begin{proof}
The states are continuous across every radial interface.  Away from
interfaces their first-order systems are respectively
\begin{equation}\label{cn:state-generators}
 v'=k_0\begin{pmatrix}0&1\\
 l(l+1)/(k_0^2r^2)-\varepsilon&0\end{pmatrix}v,
 \qquad
 v'=k_0\begin{pmatrix}0&\varepsilon\\
 l(l+1)/(k_0^2\varepsilon r^2)-1&0\end{pmatrix}v.
\end{equation}
For a real matrix with off-diagonal entries $a,b$ and zero diagonal,
the Euclidean operator norm is $\max(|a|,|b|)$.  Both generators
are therefore bounded by $C_l/(R_0-r_-)$ on the interval.
Gronwall applied also to reverse propagation gives
$|v(R_0)|\geq e^{-C_l}|v(r_-)|$.
The initial state is fixed and nonzero by uniqueness of the regular
radial solution.  On the vacuum side of the final interface,
\eqref{cn:incoming-coefficient} gives
$v(R_0)=2V_l(\operatorname{Re}A_l,\operatorname{Im}A_l)^T$.
The Hankel Wronskian makes $V_l$ invertible, and its norm is finite.
This proves \eqref{cn:amplitude-ceiling}.
\end{proof}

\begin{remark}[Focused global continuation attempt and its exact limits]
\label{cn:global-attempt}
The local controls can leave every selected scattering phase fixed
while changing the selected core gains: prescribe zero imaginary
coordinates in \eqref{cn:log-controls}.  Thus phase matching by itself
does not determine the internal response.  But the controls cannot
be iterated inside their fixed bounded annulus to obtain arbitrarily
large gains; Proposition~\ref{cn:fixed-control-ceiling} gives an
explicit obstruction to that proposed iteration, even with
arbitrarily many increasingly thin layers.

Allowing the controlled radius to increase removes this particular
ceiling, as the frozen unrestricted target permits.  It also adds an
uncontrolled portion of the physical section plane.  Endpoint radial
transfer data $A_l$ do not estimate its absolute normal flux.  The
single-order estimate in Theorem~\ref{cn:radial-bypass} gives a
concrete case in which the exterior plane cost grows rather than
disappears under amplification. Theorem~\ref{cc:global-control} below
supplies approximate global reachability for any finite set of TE
orders with increasing support, including independent core gains up
to a common phase. It does not supply simultaneous whole-plane bypass
control. Corollary~\ref{cb:finitecore} further bounds the counted
dimension in a sufficiently large vacuum core for every fixed finite
angular band, regardless of gain. The unrestricted finite-channel
statement is still unresolved by this route.
\end{remark}

\section{Growing radial support: simultaneous gain and its flux cancellation}
\label{cg:section}

This section carries a growing-support construction through the actual
radial Maxwell equations.  It proves simultaneous large gains for any
prescribed finite band of partial waves.  It also proves why this
particular construction does not give many power channels: the gains
of opposite electric inversion parities are reciprocal, whereas signed
flux through a centered section couples those opposite parities.
The resulting channel bound is independent of the mirror length and
radius within the prescribed band.  It is not a bound for arbitrary
dielectric geometry or for partial waves outside that band.

The useful comparison is between two effects of the same layers: they can
amplify certain field components, but they amplify their partners by the
reciprocal factor. The flux couples those partners, so large internal fields
need not yield a correspondingly large passage operator. We first bound the
vacuum reference flux, construct the layers, and then evaluate their effect
on the flux form in the chosen finite band.

\subsection{A vacuum flux trace estimate with physical normalization}

\begin{lemma}[Trace-class vacuum section flux]
\label{cg:vacuum-trace}
Let $\mathcal H=L^2_t(S^2)$ be the power-normalized incoming vacuum
space.  For the regular vacuum Maxwell fields generated by
\eqref{hs:three-illumination}, let $Q_D^0$ be the Hermitian signed
flux operator through a bounded planar section of area $A$.  Then
\begin{equation}\label{cg:trace-bound}
 \|Q_D^0\|_1\leq\frac{2k_0^2A}{\pi}.
\end{equation}
If $D$ is centrally symmetric about the origin, the positive part has
\begin{equation}\label{cg:positive-trace}
 \operatorname{Tr}(Q_D^0)_+\leq\frac{k_0^2A}{\pi}.
\end{equation}
Consequently a subspace $V$ with
$\langle b,Q_D^0b\rangle\geq t\|b\|^2$ for all $b\in V$,
$t>0$, has dimension at most $k_0^2A/(\pi t)$ in the symmetric case.
\end{lemma}
\begin{proof}
Denote the two restriction maps to $L^2(D;\mathbb C^3)$ by
$\mathsf E$ and $\mathsf H$.  The physical normalization is
\begin{align}
 \mathsf E g(x)&=\frac{k_0\sqrt{Z_0}}{\sqrt2\,\pi}
                 \int_{S^2}g(d)e^{ik_0d\cdot x}\,dS(d),\notag\\
 \mathsf H g(x)&=\frac{k_0}{\sqrt{2Z_0}\,\pi}
                 \int_{S^2}d\times g(d)e^{ik_0d\cdot x}\,dS(d).
 \label{cg:herglotz}
\end{align}
The incoming far-field amplitude is
$\sqrt{2Z_0}\,g(-\widehat x)/r$ up to a unit-modulus phase, so
$\|g\|^2$ is incoming power.  At each direction the tangential
projection has trace two, and cross product by $d$ is an isometry
on its tangential range.  Direct integration of the squared kernels
therefore gives
\begin{equation}\label{cg:hilbert-schmidt}
 \|\mathsf E\|_{\rm HS}^2=\frac{4k_0^2Z_0A}{\pi},\qquad
 \|\mathsf H\|_{\rm HS}^2=\frac{4k_0^2A}{\pi Z_0}.
\end{equation}
For $Jv=v\times\widehat z$, $\|J\|\leq1$, and the flux operator is
\begin{equation}\label{cg:flux-factor}
 Q_D^0=\tfrac14
   (\mathsf E^*J\mathsf H+\mathsf H^*J^*\mathsf E).
\end{equation}
The product of two Hilbert--Schmidt operators is trace class, with
trace norm bounded by the product of their Hilbert--Schmidt norms.
The triangle inequality proves \eqref{cg:trace-bound}.

The electric inversion map $E(x)\mapsto E(-x)$ acts unitarily on
the incoming space.  Its two eigenspaces are the electric parity
sectors.  For a same-parity field the magnetic field has the opposite
parity by the curl equation, so its Poynting density is odd and its
flux through centered $D$ vanishes.  Polarization of this identity
makes both diagonal blocks of $Q_D^0$ zero.  The parity involution
therefore conjugates $Q_D^0$ to $-Q_D^0$.  Its positive and negative
spectra have equal multiplicities, and their trace norms are equal.
This proves \eqref{cg:positive-trace}.  The compact selfadjoint
min--max principle, followed by summing positive eigenvalues at least
$t$, proves the dimension assertion.
\end{proof}

\subsection{An explicit finite ordinary-dielectric stack}

Fix $1<q<\sqrt{\varepsilon_+}$, a positive integer $L$, and a
number $M\geq1$ of mirror periods.  The dimensionless radius is
$x=k_0r$.  Each period consists of a low-index interval of length
$\pi/2$ followed by a high-index interval of length $\pi/(2q)$.
The total dimensionless mirror length is
\begin{equation}\label{cg:length}
 d_M=\frac{M\pi}{2}(1+q^{-1}).
\end{equation}
Choose $x_0$ to be an integer multiple of $\pi$, and put
$x_1=x_0+d_M$.  The relative permittivity is vacuum for $x<x_0$
and $x>x_1$, and in a mirror interval with reference index
$n\in\{1,q\}$ it is
\begin{equation}\label{cg:material}
 \varepsilon(x)=n^2+2/x^2.
\end{equation}
This is a compact, real, scalar, nonmagnetic dielectric with finitely
many smooth radial pieces.  If
$x_0\geq\sqrt{2/(\varepsilon_+-q^2)}$, it obeys
$1\leq\varepsilon\leq\varepsilon_+$ everywhere.

Here are explicit finite-band radius requirements.  Write
\begin{equation}\label{cg:hankel-constants}
 p_l(x)=1+\sum_{s=1}^l a_{ls}x^{-s},\qquad
 S_l=\sum_{s=1}^l|a_{ls}|,\quad
 T_l=\sum_{s=1}^l s|a_{ls}|,\quad
 K_L=1+\max_{1\leq l\leq L}(2S_l+T_l),
\end{equation}
where $a_{ls}$ are the finite Hankel coefficients in
\eqref{ms:hankel-polynomials}, and set $D_L=L(L+1)+2$.
In addition to the material bound, require
\begin{equation}\label{cg:radius-choice}
 x_0\geq1,\qquad
 x_0\geq 8K_L q^{2M},\qquad
 x_0^2\geq32 D_Ld_Mq^{4M+4}.
\end{equation}
An integer multiple of $\pi$ satisfying these finitely many lower
bounds always exists.  The growing radius is an allowed resource
of this construction and is not hidden in a fixed-support claim.

\begin{theorem}[Simultaneous reciprocal gain of all prescribed partial waves]
\label{cg:simultaneous-gain}
For the dielectric \eqref{cg:material} with
\eqref{cg:radius-choice}, let $1\leq l\leq L$ and consider either
polarization.  Normalize its real regular radial solution in the
vacuum core to $u_l(x)=\psi_l(x)=xj_l(x)$, and write outside the
device
\begin{equation}\label{cg:outside-coefficient}
 u_l(x)=A_l\xi_l^-(x)+\overline{A_l}\xi_l^+(x).
\end{equation}
The coefficient is nonzero.  For TE use the electric radial
amplitude, and for TM the magnetic radial amplitude.  Uniformly
over the prescribed band and all azimuthal indices,
\begin{equation}\label{cg:amplitude-bounds}
 \frac{3}{16\sqrt2}\,q^{\sigma M}
   \leq |A_l|\leq\frac{5\sqrt2}{4}\,q^{\sigma M},
\end{equation}
where $\sigma=-1$ for TE odd $l$ and TM even $l$, and
$\sigma=+1$ for TE even $l$ and TM odd $l$.
Relative to the free-space regular solution with the same physical
incoming amplitude, the core multiplier is $g_l=(2A_l)^{-1}$.
Thus the electric-odd parity sector has gain $q^M$ times a complex
factor whose modulus lies between $2/(5\sqrt2)$ and $8\sqrt2/3$;
the electric-even sector has gain $q^{-M}$ times such a factor.
\end{theorem}
\begin{proof}
For TE take the dimensionless state $v=(u,u_x')^T$, and for TM
take $v=(u,\varepsilon^{-1}u_x')^T$.  These states are continuous
at every layer interface, and satisfy, respectively,
\begin{equation}\label{cg:generators}
 v'=\begin{pmatrix}0&1\\l(l+1)/x^2-\varepsilon&0\end{pmatrix}v,
 \qquad
 v'=\begin{pmatrix}0&\varepsilon\\l(l+1)/(\varepsilon x^2)-1&0\end{pmatrix}v.
\end{equation}
Their reference generators on an index-$n$ interval are obtained
by discarding the $x^{-2}$ terms and setting $\varepsilon=n^2$.
The exact quarter-period reference matrices are
\begin{equation}\label{cg:quarter-matrices}
 T_n^{\rm TE}=\begin{pmatrix}0&1/n\\-n&0\end{pmatrix},\qquad
 T_n^{\rm TM}=\begin{pmatrix}0&n\\-1/n&0\end{pmatrix}.
\end{equation}
The full reference products, in physical layer order, are
\begin{equation}\label{cg:reference-products}
 U_0^{\rm TE}(x_1,x_0)=(-1)^M\operatorname{diag}(q^{-M},q^M),
 \qquad
 U_0^{\rm TM}(x_1,x_0)=(-1)^M\operatorname{diag}(q^M,q^{-M}).
\end{equation}
Within an individual reference interval, each propagator and its
inverse has norm at most $q$.  Combining complete period products
with the at most two partial intervals gives the safe bounds
\begin{equation}\label{cg:prefix-bounds}
 \|U_0(x,x_0)\|,\ \|U_0(x,x_0)^{-1}\|\leq q^{M+2}
 \quad(x_0\leq x\leq x_1).
\end{equation}
For either polarization the difference of the actual and reference
generators has norm at most $D_L/x_0^2$.  For TE it is the single
entry $(l(l+1)-2)/x^2$.  For TM its entries are $2/x^2$ and
$l(l+1)/(\varepsilon x^2)$, with $\varepsilon\geq1$.

Writing the actual propagator as $U=U_0W$ gives a Volterra equation
whose coefficient norm integrates to at most
\begin{equation}\label{cg:beta}
 \beta=\frac{D_Ld_Mq^{2M+4}}{x_0^2}
       \leq\frac{q^{-2M}}{32}.
\end{equation}
Gronwall, followed by the exact endpoint norm in
\eqref{cg:reference-products}, gives
\begin{equation}\label{cg:transfer-error}
 \|U(x_1,x_0)-U_0(x_1,x_0)\|
       \leq q^M(e^\beta-1)\leq2q^M\beta.
\end{equation}
This estimate retains the possible growth of the reference transfer
matrix; no small generator error is identified with a small endpoint
error without this amplification factor.

The finite Hankel formulas give, for $x\geq1$,
\begin{equation}\label{cg:bessel-errors}
 |\psi_l(x)-\sin(x-l\pi/2)|
 +|\psi_l'(x)-\cos(x-l\pi/2)|\leq K_L/x.
\end{equation}
They also give $|\xi_l^+(x)|,|\xi_l^{+\prime}(x)|\leq2$
for $x\geq K_L$.  At the multiple $x_0$ of $\pi$, the ideal
initial state is a signed first coordinate vector for odd $l$ and
a signed second coordinate vector for even $l$.  Its error has norm
at most $K_L/x_0\leq q^{-2M}/8$, and the actual initial state
has norm at most two.  Combining this with
\eqref{cg:transfer-error} shows that the actual final state differs
from its ideal value in \eqref{cg:reference-products} by at most
\begin{equation}\label{cg:state-error}
 q^M\frac{K_L}{x_0}+4q^M\beta\leq\frac14q^{-M}.
\end{equation}
Therefore, with $\sigma$ as in the theorem,
\begin{equation}\label{cg:state-size}
 \tfrac34q^{\sigma M}\leq|v(x_1)|
       \leq\tfrac54q^{\sigma M}.
\end{equation}

In the exterior both state conventions equal $(u,u')$.  Since
$W(\xi_l^-,\xi_l^+)=2i$, the exterior coefficient satisfies
$A_l=(u\xi_l^{+\prime}-u'\xi_l^+)/(2i)$.
The Hankel bounds and the conjugate coefficient representation
give both inequalities
\begin{equation}\label{cg:coefficient-state}
 |v(x_1)|/(4\sqrt2)\leq|A_l|\leq\sqrt2|v(x_1)|.
\end{equation}
This proves \eqref{cg:amplitude-bounds}.  Nonvanishing also follows
directly from uniqueness: a zero incoming coefficient of a real
regular solution would make both exterior coefficients zero.

For a vacuum regular wave $\psi_l=(\xi_l^-+\xi_l^+)/2$, so its
incoming coefficient is $1/2$.  Fixed vacuum power normalization
therefore gives the exact relative core multiplier $1/(2A_l)$
for either polarization.  Finally the electric parity is $(-1)^l$
for TE and $(-1)^{l+1}$ for TM.  This identifies the amplified and
suppressed sectors as stated.
\end{proof}

\subsection{What happens to physical passage in this entire finite band}

\begin{theorem}[An area bound survives the common-stack gains]
\label{cg:stack-count}
Let $D=(-L_D/2,L_D/2)^2\times\{0\}$, with area $A=L_D^2$, be
inside the vacuum core of the preceding construction.  Let
$\mathcal H_L$ contain all power-normalized incoming TE and TM
partial waves with $1\leq l\leq L$ and all their azimuthal indices.
For any physical selected-output contraction $T$ of this device,
every counted subspace $W\subset\mathcal H_L$ satisfies
\begin{equation}\label{cg:stack-dimension}
 \dim W\leq\frac{128}{9\pi}\,\frac{k_0^2A}{\eta\tau}.
\end{equation}
The bound is independent of $L,M,x_0$, the local resonant field norm,
and the exterior support size, provided the explicit radius conditions
are met.  Its proof uses no bypass hypothesis, so it applies in
particular whenever the frozen absolute-bypass condition also holds.
It does not assert a bound for inputs in angular orders above $L$.
\end{theorem}
\begin{proof}
Identify the finite physical incoming basis with the corresponding
orthonormal vacuum basis.  On the core, every actual field equals
the regular vacuum field with its coefficient in each mode multiplied
by $g_l$.  Let $P_-$ and $P_+$ be the electric-odd and electric-even
parity projections.  Theorem~\ref{cg:simultaneous-gain} writes this
diagonal multiplier exactly as
\begin{equation}\label{cg:gain-factor}
 G=(q^MP_-+q^{-M}P_+)B,
 \qquad \|B\|\leq C:=8\sqrt2/3,
\end{equation}
where every diagonal entry of $B$ is nonzero.  Its complex phases
are included in $B$; no common phase is assumed.

Both diagonal parity blocks of the vacuum section-flux operator
vanish, by the inversion argument in Lemma~\ref{cg:vacuum-trace}.
The two real gain factors in \eqref{cg:gain-factor} therefore cancel
in each cross block, giving the exact identity
\begin{equation}\label{cg:flux-cancellation}
 Q_D^{\rm device}\big|_{\mathcal H_L}
       =G^*Q_D^0G=B^*Q_D^0B.
\end{equation}
For counted inputs, $\langle a,Q_D^{\rm device}a\rangle
\geq\eta\tau\|a\|^2$.  Hence $V=BW$ has the same dimension as
$W$ and obeys
\begin{equation}
 \langle b,Q_D^0b\rangle
       \geq\frac{\eta\tau}{C^2}\|b\|^2\quad(b\in V).
\end{equation}
Apply \eqref{cg:positive-trace} and $C^2=128/9$.
This proves \eqref{cg:stack-dimension} for all coherent inputs,
without replacing the device transmission by an isolated link.
\end{proof}

\begin{theorem}[Arbitrary-rank physical field amplification with zero plane flux]
\label{cg:resource-counteraudit}
Fix $N\geq1$, a ball $B_R$ centered on the section plane, the same
frequency and material upper bound.  There is a sequence of the finite
ordinary dielectrics above and an $N$-dimensional physically
power-normalized input subspace $U_N$ such that the full scattering
map is unitary on $U_N$, every coherent field has
$S_z=0$ almost everywhere on the entire plane, and
\begin{equation}\label{cg:resource-growth}
 \int_{B_R}|E_a|^2\,dx
 \ \geq\ \frac{16Z_0}{25}q^{2M}
       \min_{1\leq j\leq N}
          \int_0^R|\psi_{2j-1}(k_0r)|^2\,dr\ \|a\|^2
 \qquad(a\in U_N).
\end{equation}
The positive constant after $q^{2M}$ is independent of $M$.
Thus every unit vector in this physical subspace has diverging local
field energy while full-map throughput is one and absolute bypass is
zero.  Its passage through $D$ is also zero, so it is not a counted
subspace for any $\eta>0$.
\end{theorem}
\begin{proof}
Take $L=2N-1$ and the TE modes $(l,m_{\mathrm{az}})=(2j-1,0)$,
$1\leq j\leq N$.  Choose $x_0$ also greater than $k_0R$ for each
$M$.  Radial real dielectrics preserve these orthogonal channels.
In each channel the outgoing-to-incoming coefficient is
$\overline{A_l}/A_l$, of modulus one, so their full physical
scattering map is unitary.

On the equatorial plane, $Y_{l0}=0$ for odd $l$ and
$\partial_\varphi Y_{l0}=0$.  A TE electric field there is purely
azimuthal, whereas its magnetic field is normal to the plane.
These component properties persist for every radius, in every layer,
and for every coherent sum of the selected channels.  Their normal
Poynting component is consequently zero everywhere except possible
interface circles, a set of plane measure zero.

A free unit-power TE partial wave has electric radial coefficient
$2\sqrt{2Z_0}\,\psi_l(k_0r)/r$ with unit-normalized $X_{l0}$.
The actual coefficient is multiplied by $g_l$.  The lower bound in
Theorem~\ref{cg:simultaneous-gain} gives
$|g_l|\geq2q^M/(5\sqrt2)$ for these odd orders.  Angular
orthogonality on $B_R$ removes all cross terms and proves
\eqref{cg:resource-growth}.  Each radial integral is strictly positive
because the regular Bessel solution is not identically zero.
The frozen passage inequality would require
$0=P_D(a)\geq\eta\|Ta\|^2>0$ for a nonzero efficient input;
thus no such input is counted.
\end{proof}

\begin{remark}[What the growing-support test establishes]
\label{cg:scope}
The simultaneous gain theorem closes a specific global synthesis step
for actual finite dielectrics: there is no assumed coupled-mode model,
no independent lumped loads, and no unproved extension of local Cauchy
data.  It also shows that an estimate of local field norm from
passivity, throughput, and bypass alone cannot be uniform, even on an
arbitrarily large fixed-dimensional physical subspace.

The positive-passage condition remains essential.  For this common
radial stack its required opposite-parity product cancels the large
gain, leading to the rigorous bandwise area bound
\eqref{cg:stack-dimension}.  To escape that result by angular-selective
inner layers one would have to change the parity-dependent radial
gain pattern while retaining full-plane bypass control.  The local
inverse-synthesis theorem does not prove this nonlocal statement.
Neither the construction nor its bandwise exclusion settles the
unrestricted channel conjecture.
\end{remark}

\section{Global finite-order radial TE control with bounded positive index}
\label{cc:section}

The following construction turns the angular-momentum term in the
actual radial Maxwell equation into a controllable finite ensemble.
It uses only finite concentric layers with
$1\leq\varepsilon\leq q^2<\varepsilon_+$. Its support may grow.
The result is approximate global transfer control for every
prescribed finite set of TE orders. It is not a bypass theorem.

Think of a radial layer as a two-by-two transfer map for each angular order.
The same physical layer acts on every order, so the challenge is to control
several maps at once rather than tune a separate device for each one. The
identity loop below nearly restores the reference transfer while retaining a
small dependence on angular order. Repeating such loops at large radius turns
that dependence into a useful shear; combinations of shears then give the
finite-order approximation theorem.

\subsection{An identity loop with an amplified angular derivative}

Use $x=k_0r$, the electric TE state $v=(u,u')^T$, and
\begin{equation}\label{cc:matrices}
 X=\begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad J=X-Y.
\end{equation}
For $\nu=l(l+1)$ the exact equation in an index-$n$ layer is
\begin{equation}\label{cc:actual-ode}
 v'=(X-n^2Y+\nu x^{-2}Y)v .
\end{equation}
The state is continuous at dielectric interfaces. No magnetic or
surface parameter is being varied.

Fix $1<q<\sqrt{\varepsilon_+}$. A high quarter layer has index $q$
and length $\pi/(2q)$; a low quarter layer has index one and length
$\pi/2$. The reference equation omits $\nu x^{-2}Y$. Its quarter
matrix is
$T_n=\left(\begin{smallmatrix}0&1/n\\-n&0\end{smallmatrix}\right)$.
A loop consists of $M$ high--low pairs followed by $M$ low--high
pairs. Its length and reference endpoint are
\begin{equation}\label{cc:loop-length}
 \ell_M=M\pi(1+q^{-1}),\qquad U_0(\ell_M)=I.
\end{equation}
Indeed, the first half gives
$(-1)^M\operatorname{diag}(q^M,q^{-M})$ and the second its inverse.

\begin{lemma}[Angular derivative of a dielectric loop]
\label{cc:loop-derivative}
Let $B_M=\int_0^{\ell_M}U_0(s)^{-1}YU_0(s)\,ds$. Then
\begin{align}
 B_M&=\begin{pmatrix}0&-d_M\\b_M&0\end{pmatrix},\notag\\
 b_M&=\frac{\pi(q^2+q^{-1})}{2(q^2-1)}(q^{2M}-1),\notag\\
 d_M&=\frac{\pi(1+q^{-1})}{2(q^2-1)}(1-q^{-2M}),\notag\\
 \frac{d_M}{b_M}&=\kappa_q q^{-2M},\qquad
 \kappa_q=\frac1{q^2-q+1}<1. \label{cc:loop-derivative-formula}
\end{align}
Moreover
\begin{equation}\label{cc:integrated-norm}
 \int_0^{\ell_M}\|U_0(s)^{-1}YU_0(s)\|\,ds
       =b_M+d_M\leq2b_M .
\end{equation}
\end{lemma}
\begin{proof}
If the first row of $U_0$ is $(a,b)$, determinant one gives
\begin{equation}\label{cc:conjugated-y}
 U_0^{-1}YU_0=
 \begin{pmatrix}-ab&-b^2\\a^2&ab\end{pmatrix}.
\end{equation}
This rank-one matrix has norm $a^2+b^2$. In high and low layers
use $0\leq\theta\leq\pi/2$, with $ds=d\theta/q$ and
$ds=d\theta$, respectively. Up to an irrelevant common sign,
the first-row pairs in the forward half, for $0\leq j<M$, are
\begin{equation}\label{cc:forward-rows}
 (q^j\cos\theta,q^{-j-1}\sin\theta),\qquad
 (-q^{j+1}\sin\theta,q^{-j-1}\cos\theta).
\end{equation}
Those in the reverse half, for $M\geq h\geq1$, are
\begin{equation}\label{cc:reverse-rows}
 (q^h\cos\theta,q^{-h}\sin\theta),\qquad
 (-q^{h-1}\sin\theta,q^{-h}\cos\theta).
\end{equation}
Integrating $a^2$ over these layers gives
$b_M=\frac{\pi}{2}(q^{-1}+q^2)\sum_{j=0}^{M-1}q^{2j}$.
Integrating $b^2$ gives
$d_M=\frac{\pi}{2}(q^{-3}+q^{-2})\sum_{j=0}^{M-1}q^{-2j}$.
The integral of $ab$ in each forward pair is
$(q^{-2}-1)/2$, and in each reverse pair its negative.
The diagonal entries therefore vanish exactly. Summing the
geometric series gives \eqref{cc:loop-derivative-formula}.
The rank-one norm identity gives \eqref{cc:integrated-norm}.
\end{proof}

\begin{lemma}[Finite-radius error for one actual Maxwell loop]
\label{cc:one-loop}
Let $U_\nu(r)$ be the actual transfer through this loop starting at
dimensionless radius $r>0$, and let $0\leq\nu\leq V$. Then
\begin{equation}\label{cc:one-loop-error}
 \left\|U_\nu(r)-I-\frac{\nu}{r^2}B_M\right\|
 \leq \frac{4\nu\ell_Mb_M}{r^3}
       +\frac{2\nu^2b_M^2}{r^4}\exp(2\nu b_M/r^2).
\end{equation}
Also $\|U_\nu(r)\|\leq\exp(2\nu b_M/r^2)$.
\end{lemma}
\begin{proof}
Writing the actual fundamental matrix as $U_0W$ gives
\[
 W'(s)=\frac{\nu}{(r+s)^2}U_0(s)^{-1}YU_0(s)W(s),
 \qquad W(0)=I.
\]
The integrated coefficient norm is at most $\beta=2\nu b_M/r^2$.
The Volterra series beyond its linear term is bounded by
$e^\beta-1-\beta\leq\beta^2e^\beta/2$.
Replacing $(r+s)^{-2}$ in that linear term by $r^{-2}$ costs
at most $2\nu\ell_M(b_M+d_M)/r^3\leq4\nu\ell_Mb_M/r^3$.
Since $U_0(\ell_M)=I$, these are the endpoint errors.
The same series bounds $\|W(\ell_M)\|$ by $e^\beta$.
\end{proof}

\subsection{A macroscopic angular shear in a thin distant annulus}

\begin{theorem}[Simultaneous angular shear from positive-index layers]
\label{cc:angular-shear}
Fix finitely many orders $l_1,\ldots,l_m\geq1$, put
$\nu_j=l_j(l_j+1)$ and $V=\max_j\nu_j$, and fix $t\geq0$.
For every sufficiently large starting radius $R$ there are finite
layers of index one or $q$ in an annulus of dimensionless thickness
$o(R)$ whose actual TE transfers converge simultaneously to
\begin{equation}\label{cc:angular-shear-target}
 \exp(t\nu_jY)=I+t\nu_jY,\qquad 1\leq j\leq m .
\end{equation}
The material bound is independent of $R$, $t$, and the orders.
\end{theorem}
\begin{proof}
For $t=0$ use no layers. Otherwise fix $a\in(1/2,1)$ and set
\begin{equation}\label{cc:scales}
 M=\lfloor a\log_qR\rfloor,\quad h=b_M/R^2,\quad
 K=\lfloor t/h\rfloor
\end{equation}
for sufficiently large $R$. Use $K$ consecutive loops, starting
at $r_i=R+i\ell_M$, $0\leq i<K$. The explicit formula for $b_M$
gives
\[
 h\to0,\qquad K\ell_M/R=O(R^{1-2a}\log R)\to0,\qquad
 q^{-2M}\to0.
\]
Set $\epsilon_M=\kappa_qq^{-2M}$. One actual loop differs from
$I+h\nu Y$ by at most
\begin{equation}\label{cc:step-error}
 \nu h\epsilon_M+\frac{2\nu hK\ell_M}{R}
       +\frac{4\nu h\ell_M}{R}+2\nu^2h^2e^{2\nu h}.
\end{equation}
The first two terms compare $(\nu/r_i^2)B_M$ with $h\nu Y$,
using $B_M/b_M=Y-\epsilon_MX$ and
$|R^2/r_i^2-1|\leq2i\ell_M/R$. The last two terms are
\eqref{cc:one-loop-error}.

Each actual step has norm at most $e^{2Vh}$ and each ideal step
at most $e^{Vh}$. Telescoping the $K$-fold products bounds their
difference by $Ke^{2Vt}$ times \eqref{cc:step-error} with $\nu=V$.
Since $Y^2=0$, the ideal product is $I+Kh\nu Y$, whose difference
from the target is at most $Vh$. Thus the simultaneous endpoint
error is at most
\begin{equation}\label{cc:global-error}
 e^{2Vt}t\left[
 V\epsilon_M+\frac{2VK\ell_M}{R}
       +\frac{4V\ell_M}{R}+2V^2h e^{2Vh}\right]+Vh.
\end{equation}
Every term tends to zero. The total thickness is $K\ell_M=o(R)$.
Every layer has real permittivity one or $q^2$, and every
structure at finite $R$ has finitely many interfaces.
\end{proof}

\subsection{Finite-ensemble global transfer control}

\begin{definition}\label{cc:realizable}
For the fixed finite orders, a tuple
$(G_1,\ldots,G_m)\in{\rm SL}(2,\mathbb R)^m$ is
\emph{asymptotically realizable} if, for every sufficiently large
$R$, a finite radial dielectric in $[R,R+d_R]$, with
$d_R/R\to0$ and $1\leq\varepsilon\leq q^2$, has simultaneous
TE transfers converging to that tuple as $R\to\infty$.
\end{definition}

\begin{lemma}[Common real symplectic control and closure]
\label{cc:common-and-closure}
Every common tuple $(G,\ldots,G)$, $G\in{\rm SL}(2,\mathbb R)$,
is asymptotically realizable. The realizable tuples form a closed
multiplicative semigroup.
\end{lemma}
\begin{proof}
In the reference equation a vacuum layer realizes $e^{\theta J}$
for any real $\theta$, by adding a multiple of $2\pi$ to make the
length nonnegative. A high--low quarter pair with adjustable high
index $1\leq s\leq q$ realizes
$-\operatorname{diag}(s,s^{-1})$; a vacuum half-period removes
the sign. Products give any positive diagonal
$\operatorname{diag}(s,s^{-1})$, $s>0$, with inverses obtained
by interchanging layer order. The singular-value decomposition
expresses every real determinant-one matrix as two proper
rotations and such a diagonal. Thus finite bounded-index layers
realize any common $G$ exactly in the reference equation.
For this fixed sequence, the interaction estimate above bounds
the angular correction by $O(R^{-2})$, uniformly over the finite
orders. Its length is fixed, proving common realizability.

Two realizing families concatenate: the first endpoint divided
by $R$ tends to one, so use the second family at that endpoint.
Total thickness remains $o(R)$ and transfers converge to the
product. For closedness let realizable tuples $G^{(n)}\to G$.
Choose increasing thresholds $R_n\to\infty$ so that the family
for $G^{(n)}$, for every $R\geq R_n$, has transfer error at most
$1/n$ and thickness at most $R/n$. On $R_n\leq R<R_{n+1}$
use that family. Transfers converge to $G$ and relative thickness
to zero. All tuple norms are maxima of the finitely many matrix
norms. The same reasoning permits limits of finite products.
\end{proof}

\begin{theorem}[Global approximate finite-order TE transfer control]
\label{cc:global-control}
For distinct positive integers $l_1,\ldots,l_m$ and arbitrary
$G_1,\ldots,G_m\in{\rm SL}(2,\mathbb R)$, their tuple is
asymptotically realizable by actual finite ordinary dielectrics,
for any fixed $1<q<\sqrt{\varepsilon_+}$. Consequently each
prescribed accuracy is attained by a finite bounded positive
scalar radial structure. No uniform radius, layer-count, or
thickness bound is asserted as target or accuracy varies.
\end{theorem}
\begin{proof}
In tuple notation put
$A=(\nu_jY)_j$, $B=(-\nu_jX)_j$, and $C=A+B=(-\nu_jJ)_j$.
Theorem~\ref{cc:angular-shear} supplies $e^{tA}$ for $t\geq0$.
Common conjugation by $J$ supplies $e^{tB}$ for $t\geq0$,
because $JYJ^{-1}=-X$. The finite-dimensional product formula
\[
 e^{tC}=\lim_{n\to\infty}(e^{tA/n}e^{tB/n})^n
\]
and semigroup closure supply $e^{tC}$ for $t\geq0$.
Every $\nu_j$ is an integer, hence $e^{2\pi C}=I$.
Reduction modulo $2\pi$ supplies $e^{tC}$ for every real $t$.
Another product formula gives
\[
 e^{-tB}=e^{t(A-C)}
       =\lim_{n\to\infty}(e^{tA/n}e^{-tC/n})^n,\qquad t\geq0.
\]
Common conjugation then supplies $e^{-tA}$. This explicitly
generates inverses without negative physical layer thicknesses.

Put $H=[X,Y]=\operatorname{diag}(1,-1)$. The Lie algebra
generated by common $X,Y,H$ and $(\nu_jY)_j$ contains
\[
 (\nu_j^pX)_j,\quad(\nu_j^pY)_j,\quad(\nu_j^pH)_j
       \qquad(p=0,1,2,\ldots).
\]
Indeed $[H,X]=2X$, $[H,Y]=-2Y$, and bracketing
$(\nu_j^pX)_j$ with $(\nu_jY)_j$ raises the power to $p+1$.
The distinct numbers $\nu_j=l_j(l_j+1)$ give an invertible
Vandermonde matrix for powers $0,\ldots,m-1$. Linear combinations
therefore isolate $X,Y,H$ in each coordinate. The generated Lie
algebra is all of $\mathfrak{sl}(2,\mathbb R)^m$.

For completeness this yields global group control as follows.
Let $\Gamma$ be the subgroup generated by the common
one-parameter groups and $e^{tA}$ for all real $t$.
The span of their generators conjugated by $\Gamma$ is invariant
under their adjoint flows. Differentiating these flows shows it
contains the generated Lie algebra, hence the full algebra just
computed. Select $3m$ conjugated generators forming a basis.
The product of their one-parameter groups has invertible
derivative at the identity, so the inverse function theorem puts
an open identity neighborhood in $\Gamma$. It is an open
subgroup. The singular-value decomposition also shows
$\mathrm{SL}(2,\mathbb R)^m$ is connected, so $\Gamma$ is the
whole group. Every generator and inverse belongs to the closed
realizable semigroup, so all of $\Gamma$ does. This proves the
claim using actual radial Maxwell transfer matrices.
\end{proof}

\begin{corollary}[Prescribed finite TE core gains and relative phases]
\label{cc:core-gains}
Fix finitely many distinct TE orders and arbitrary nonzero complex
numbers $g_j$. There is a sequence of the finite ordinary radial
dielectrics above, with vacuum-core radius tending to infinity,
whose physical core multipliers converge to $g_j$ up to one
common unit-modulus factor. This includes simultaneous large gains
for both electric inversion parities. After removing that common
phase, convergence of the fields and their derivatives is uniform
on every fixed compact subset of the vacuum core, for every
coherent input in the chosen finite angular band.
\end{corollary}
\begin{proof}
Restrict the starting radius to $R=2\pi n\to\infty$.
The origin-normalized regular solution is $\psi_l(x)=xj_l(x)$;
its state at $R$ tends to the unit vector
\[
 v_l^0=(\sin(-l\pi/2),\cos(-l\pi/2))^T .
\]
For each order choose a nonzero real vector $w_j$ satisfying
$w_{j,1}+iw_{j,2}=i^{l_j+1}/g_j$.
There is a real determinant-one matrix taking $v_{l_j}^0$
to $w_j$, for example
\[
 G_j=
 \left[w_j,\frac{-Jw_j}{|w_j|^2}\right]
 \left[v_{l_j}^0,-Jv_{l_j}^0\right]^{-1}.
\]
Apply Theorem~\ref{cc:global-control} to these fixed targets.
The actual regular state at the outer endpoint $X_R=R+d_R$
then converges to $w_j$.

The exterior incoming coefficient is
$A_j=(u\xi_{l_j}^{+\prime}-u'\xi_{l_j}^+)/(2i)$.
The finite Hankel formula at $X_R\to\infty$ gives
\[
 \xi_l^+(X_R)=(-i)^{l+1}e^{iX_R}(1+o(1)),\qquad
 \xi_l^{+\prime}(X_R)=i(-i)^{l+1}e^{iX_R}(1+o(1)).
\]
Consequently
$e^{-iX_R}A_j\to1/(2g_j)$.
A free regular wave has incoming coefficient $1/2$, so the
physical relative core multiplier is $(2A_j)^{-1}$.
Multiplying that multiplier by the common phase $e^{iX_R}$
gives the asserted limit $g_j$. The selected band is finite and
its regular vacuum basis is smooth on each compact set, which
proves uniform coherent field and derivative convergence there.
All azimuthal indices within an order have the same multiplier.
\end{proof}

\begin{remark}[Scope and the remaining channel requirement]
\label{cc:scope}
Theorem~\ref{cc:global-control} overcomes the fixed-annulus ceiling
by proving global approximate reachability when support may grow.
It neither assumes a circuit model nor infers global reachability
from the earlier local inverse theorem. Only TE and finitely many
prescribed orders are controlled; all azimuthal indices of an order
share its transfer. Corollary~\ref{cc:core-gains} shows that the
reciprocal-parity gain pattern of the common stack is not a
restriction on all bounded positive radial structures.

Transfer targets alone do not supply counted channels. A proposed
subspace must additionally satisfy positive passage and absolute
whole-plane bypass for every coherent input, in the physical input
power norm. Fields in the many concentric layers can be large.
No estimate of their normal plane flux follows from endpoint
control. Neither a bypass estimate nor a qualifying many-channel
subspace is asserted here.
\end{remark}

\section{Paired electric and magnetic radial control}
\label{cd:section}

The distant finite-order control construction can be tracked in both
polarizations simultaneously. Its limiting TE and TM transfers obey a
specific inverse-transpose relation. This supplies controlled amplification
of an electric-wall reflection sector and suppression of its opposite
sector, within any prescribed finite band. It does not bound unselected
partial waves or the Green operator of a perturbed device.

This distinction matters because a physical dielectric cannot choose its
electric and magnetic layer responses independently. The paired equations
below follow both responses through the same stack. The resulting relation
is later used to identify the amplified and suppressed parity sectors; it
is not yet a statement about the response to a source inserted in the core.

\subsection{The same physical layers control a paired transfer graph}

Retain $X,Y,J,q,\ell_M,b_M,d_M$ from Section~\ref{cc:section}.
For TE use $v_{\rm E}=(u,u')^T$ and for TM use
$v_{\rm M}=(u,n^{-2}u')^T$ in an index-$n$ layer. With
$\nu=l(l+1)$ their exact dimensionless equations are
\begin{equation}\label{cd:generators}
 v_{\rm E}'=(X-n^2Y+\nu x^{-2}Y)v_{\rm E},\qquad
 v_{\rm M}'=(n^2X-Y+\nu n^{-2}x^{-2}Y)v_{\rm M}.
\end{equation}
Both states are continuous across each material interface.

\begin{lemma}[Paired angular derivatives of the identity loop]
\label{cd:loop}
For the high--low, then low--high loop of
Lemma~\ref{cc:loop-derivative}, its two reference propagators satisfy
$U_{0,{\rm M}}=U_{0,{\rm E}}^{-T}$ at every prefix.
Their integrated angular derivatives are
\begin{equation}\label{cd:loop-derivatives}
 B_{{\rm E},M}=\begin{pmatrix}0&-d_M\\b_M&0\end{pmatrix},
 \qquad
 B_{{\rm M},M}=\begin{pmatrix}0&-b_M\\d_M&0\end{pmatrix}
                 =-B_{{\rm E},M}^{T}.
\end{equation}
For both polarizations the integrated interaction-generator norm is
$b_M+d_M\leq2b_M$. Consequently the one-loop error
\eqref{cc:one-loop-error} and the repeated-loop error
\eqref{cc:global-error} apply simultaneously, with the same constants.
The limiting repeated-loop transfers are
\begin{equation}\label{cd:shear-pair}
 \bigl(e^{t\nu Y},e^{-t\nu X}\bigr),\qquad t\geq0.
\end{equation}
\end{lemma}
\begin{proof}
The two reference generators are negative transposes:
$n^2X-Y=-(X-n^2Y)^T$. Differentiating an inverse transpose proves
the prefix identity, including across continuous state interfaces.
Write the TE prefix as
$U=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
The TM prefix is
$U^{-T}=\left(\begin{smallmatrix}d&-c\\-b&a\end{smallmatrix}\right)$.
Its angular interaction matrix, including the actual factor $n^{-2}$,
is therefore
\begin{equation}\label{cd:tm-interaction}
 n^{-2}U_{0,{\rm M}}^{-1}YU_{0,{\rm M}}
   =n^{-2}\begin{pmatrix}cd&-c^2\\d^2&-cd\end{pmatrix}.
\end{equation}
Its norm is $(c^2+d^2)/n^2$.

For completeness, in the forward half with $0\leq j<M$, the TE
second rows during the high and low quarters, up to a common sign, are
\[
 (-q^{j+1}\sin\theta,q^{-j}\cos\theta),\qquad
 (-q^{j+1}\cos\theta,-q^{-j-1}\sin\theta).
\]
In the reverse half with $M\geq h\geq1$, the corresponding low
and high rows are
\[
 (-q^h\sin\theta,q^{-h}\cos\theta),\qquad
 (-q^h\cos\theta,-q^{1-h}\sin\theta).
\]
Use $ds=d\theta/q$ in a high quarter and $ds=d\theta$ in a
low quarter. Integrating $c^2/n^2$ gives exactly the same
$b_M$ as the integral of $a^2$ in the TE calculation; integrating
$d^2/n^2$ gives $d_M$. These identities follow on each quarter
by interchanging $\sin^2\theta$ and $\cos^2\theta$.
The integral of $cd/n^2$ in a forward pair is
$(1-q^{-2})/2$, and in a reverse pair its negative.
Thus its integral over the loop is zero, proving
\eqref{cd:loop-derivatives} and the norm assertion.

The TM interaction equation differs from its reference equation
by $\nu(r+s)^{-2}$ times \eqref{cd:tm-interaction}.
Its integrated norm and the error from freezing $(r+s)^{-2}$
are consequently exactly bounded as in Lemma~\ref{cc:one-loop}.
Since $B_{{\rm M},M}/b_M=-X+\kappa_qq^{-2M}Y$,
the repeated-loop proof applies with $Y$ replaced by $-X$.
Both square to zero and have norm one, so every constant in
\eqref{cc:global-error} is unchanged.
\end{proof}

\begin{theorem}[Global finite-order paired TE/TM transfer control]
\label{cd:paired-control}
For distinct positive integers $l_1,\ldots,l_m$ and arbitrary
$G_j\in{\rm SL}(2,\mathbb R)$, there are actual finite radial
dielectrics with $1\leq\varepsilon\leq q^2<\varepsilon_+$ in
$[R,R+d_R]$, $d_R=o(R)$, whose simultaneous transfers converge to
\begin{equation}\label{cd:paired-target}
 (G_j,G_j^{-T})\qquad(1\leq j\leq m)
\end{equation}
as $R\to\infty$. The first component is TE and the second TM.
This is a constructed family of paired targets, not a universal
identity for arbitrary physical radial structures.
\end{theorem}
\begin{proof}
Define asymptotic realizability for the $2m$ transfers together,
using the maximum of their matrix norms. Concatenation and
closedness follow by exactly the threshold-selection proof of
Lemma~\ref{cc:common-and-closure}.
Every common reference transfer $G$ in that lemma is now paired
with $G^{-T}$, since the reference generators are negative
transposes. For a fixed layer word both angular errors are
$O(R^{-2})$, so the common paired tuple is realizable.
Lemma~\ref{cd:loop} supplies the weighted shear pair
\eqref{cd:shear-pair}.

The map $\iota:G\mapsto(G,G^{-T})$ is an injective continuous
group homomorphism: $(GH)^{-T}=G^{-T}H^{-T}$. Its infinitesimal
map is $A\mapsto(A,-A^T)$. Thus common conjugation, the product
formulas, and the integer-frequency signed-time construction in
Theorem~\ref{cc:global-control} all remain within this graph.
In particular the paired shear inverses are supplied by positive
layers through the same periodic rotation argument.
The Vandermonde and open-subgroup proof applies to the first
components and hence, by $\iota$, to their whole graph.
It supplies every tuple \eqref{cd:paired-target} in the closed
paired realizable semigroup. No step replaces TM behavior by an
independently assumed transfer.
\end{proof}

\subsection{Reflection parity and finite-band isolation}

Let $R_z(x,y,z)=(x,y,-z)$. An electric-wall field means
\begin{equation}\label{cd:electric-wall}
 E(R_zx)=-R_zE(x),\qquad H(R_zx)=R_zH(x).
\end{equation}
It has $E_t=0$ and $H_z=0$ on the plane. The opposite,
magnetic-wall field has the reversed two signs and satisfies
$E_z=0$ and $H_t=0$. Each sector has identically zero normal
Poynting density on the plane, for every coherent combination.

\begin{lemma}[Spherical-wave reflection sectors]
\label{cd:parities}
For azimuthal index $m$, a TE spherical wave is electric-wall
exactly when $l+m$ is even; a TM wave is electric-wall exactly
when $l+m$ is odd. On the subspace invariant under a rotation by
$\pi$ around the $z$ axis, with the vector rotated as well, only
even $m$ occur. Within this $C_2$-even subspace the electric-wall
sector is precisely TE even $l$ together with TM odd $l$.
\end{lemma}
\begin{proof}
The scalar identity is
$Y_{lm}(\pi-\theta,\varphi)=(-1)^{l+m}Y_{lm}(\theta,\varphi)$.
For $X_{lm}=\widehat r\times\nabla_{S^2}Y_{lm}/\sqrt{l(l+1)}$,
reflection reverses the cross product, giving
$X_{lm}(R_zx)=(-1)^{l+m+1}R_zX_{lm}(x)$.
This is the TE electric-field parity. Taking a curl reverses
that reflection sign, so the TM electric-field parity is
$(-1)^{l+m}$. The Maxwell curl equation gives the opposite
magnetic-field sign in each case. This proves the wall
classification. Rotation by $\pi$ contributes $e^{im\pi}$ after
the vector rotation, so its invariant sector has even $m$.
\end{proof}

\begin{theorem}[Controlled finite-band wall amplification and suppression]
\label{cd:wall-isolation}
Fix any finite set of angular orders and positive numbers $A_l$.
In the $C_2$-even input band of those orders, there is a sequence
of finite ordinary radial dielectrics with vacuum-core radius
tending to infinity such that, after one common rephasing, the
physical core multipliers converge to
\begin{equation}\label{cd:wall-gains}
 \begin{array}{c|cc}
 &{\rm TE}&{\rm TM}\\ \hline
 l\ {\rm even}&A_l&A_l^{-1}\\
 l\ {\rm odd}&A_l^{-1}&A_l
 \end{array}.
\end{equation}
Thus the electric-wall sector has gain $A_l$ and its opposite
sector gain $A_l^{-1}$, for each controlled order. For a uniform
$A_l=A>0$, the finite-band core operator converges to
$A P_{\rm e}+A^{-1}P_{\rm m}$ after that rephasing.
Convergence of all coherent fields and their derivatives is
uniform on each fixed compact core subset. The wall boundary
identities themselves hold exactly at every stage, by symmetry.
\end{theorem}
\begin{proof}
Take the paired targets
$G_l=\operatorname{diag}(A_l,A_l^{-1})$ and restrict starting
radii to $R=2\pi n$. The regular radial state tends to
$v_l^0=(\sin(-l\pi/2),\cos(-l\pi/2))^T$ in either polarization,
because the inner core is vacuum. For even $l$ this is a signed
second coordinate vector; for odd $l$ it is a signed first one.
Thus the limiting endpoint multiplier on this real state is
$A_l^{-1}$ for TE even and TM odd, and $A_l$ for the opposite
two cases.

At the outer endpoint $X_R$, the incoming radial coefficient
obeys the same Wronskian formula in either polarization. The
exterior and core are both vacuum, so their state conventions
agree there. The Hankel calculation in
Corollary~\ref{cc:core-gains} gives
$e^{-iX_R}A_l^{\rm in}\to c_l/2$ when the endpoint state is
$c_l v_l^0$. Its physical core multiplier, relative to the free
wave with the same physical incoming amplitude, is
$(2A_l^{\rm in})^{-1}$. After multiplication by $e^{iX_R}$ it
therefore tends to $c_l^{-1}$, proving \eqref{cd:wall-gains}.
This relative multiplier is valid for TM as well as TE; their
different fixed impedance factors cancel in the free/actual
comparison.

Lemma~\ref{cd:parities} identifies these gains with the two wall
sectors for even $m$. All azimuthal indices within an order have
the same radial transfer. Finite-band convergence gives uniform
compact field and derivative convergence. Radial symmetry
preserves reflection and $C_2$ sectors exactly for every finite
device, establishing the final assertion.
\end{proof}

\begin{remark}[What the suppression does and does not provide]
\label{cd:scope}
For uniform $A$ the limiting multiplier
$D_A=A P_{\rm e}+A^{-1}P_{\rm m}$ preserves the vacuum plane
flux form pointwise:
\begin{equation}\label{cd:flux-cancel}
 D_A^*Q_z^0(x)D_A=Q_z^0(x)\qquad(z=0).
\end{equation}
Indeed both diagonal wall blocks vanish pointwise, and the two
real factors cancel in the remaining blocks. Amplifying the
electric-wall background alone creates no plane passage.

The theorem supplies a controlled finite set of opposite-parity
TM and TE input responses. It supplies no uniform estimate for
unselected angular orders, a total Green operator, a source
inside a new inclusion, or a geometry after a nearby inclusion
breaks the reflection symmetry. Such estimates are required
before a proposed small-transducer construction can be claimed
to satisfy physical positive passage and absolute bypass.
\end{remark}

\section{Arbitrary physical passage dimension when bypass is omitted}
\label{cp:section}

The global control theorem supplies a sharper obstruction to a power-only
channel proof. The following fields are responses of actual finite positive
dielectrics with physically normalized incoming waves. They satisfy positive
passage on arbitrarily large coherent subspaces. Their absolute bypass is
not uniformly controlled.

Here the experiment is deliberately narrower than the original channel
test: measure forward power on the square, but do not demand a bound on
the absolute flux elsewhere. The theorem is useful because it shows exactly
why the bypass condition cannot be dropped from a power-counting argument.
It does not establish the full counterexample on its own.

\begin{proposition}[Unbounded positive local-flux trace]
\label{cp:trace}
Fix $k>0$, $\varepsilon_+>1$, and the centered square $D$. In the
finite scalar dielectric class $1\leq\varepsilon\leq\varepsilon_+$,
the positive part of the section-flux operator has no uniform trace or
operator-norm bound in the physical incoming-power norm. This remains
true for radial dielectrics with a vacuum core containing $D$.
\end{proposition}
\begin{proof}
Let $R_D$ be the circumradius of $D$, choose odd $l$ with
$l(l+1)>k^2R_D^2$, and put $m=l+1$. Use real normalized axisymmetric
spherical harmonics and set
\[
 c_l=\frac{\partial_\theta Y_{l0}(\pi/2)}{\sqrt{l(l+1)}},
 \qquad d_m=Y_{m0}(\pi/2).
\]
These constants are nonzero. The radial positivity argument of
Theorem~\ref{cn:radial-bypass} gives $j_l(kr),j_m(kr)>0$ for
$0<r\leq R_D$. Hence
\begin{equation}\label{cp:positiveconstant}
 I_{lm}=\int_D\frac{j_l(kr)j_m(kr)}r\,dA>0,
 \qquad K_{lm}=4k\sqrt{m(m+1)}\,|c_ld_m|I_{lm}>0.
\end{equation}
The apparent singularity at the origin is integrable.

In the physical convention of Lemma~\ref{cg:vacuum-trace}, a free
unit-incoming-power TE wave, with its fixed phase absorbed into the
input basis, has electric field
$2k\sqrt{2Z}\,j_l(kr)X_{l0}$. Denote the actual core multipliers
by $g_l,g_m$ and the two physical incoming coefficients by $a,b$.
On the plane, the odd TE wave has azimuthal electric field and normal
magnetic field. The even TE wave has zero electric field and radial
tangential magnetic field there, with
\[
 H_r=i\frac{2k\sqrt{2Z}}Z\,b g_m\sqrt{m(m+1)}
             \frac{j_m(kr)}{kr}d_m.
\]
Since $\widehat\varphi\times\widehat r=-\widehat z$ on that plane,
the exact section form is
\begin{equation}\label{cp:two-mode-form}
 P_D(a,b)=-4k\sqrt{m(m+1)}c_ld_m I_{lm}
             \operatorname{Im}(a\overline b\,g_l\overline{g_m}).
\end{equation}
Its two eigenvalues are $\pm K_{lm}|g_lg_m|/2$.
Corollary~\ref{cc:core-gains} supplies actual finite radial devices
with $g_l,g_m$ approaching any common $G>0$, up to common phase.
The positive eigenvalue can therefore be arbitrarily large.
It bounds below the operator norm, the positive trace, and the
nuclear norm whenever those traces are defined; equivalently the
same divergence already holds on this two-dimensional compression.
\end{proof}

\begin{theorem}[Arbitrary coherent physical passage rank]
\label{cp:rank}
For every integer $N\geq1$ and $p_*>0$, there is a finite radial
dielectric with the same fixed $k$, $D$, and material bounds, and an
$N$-dimensional physical incoming space $W_N$, such that
\begin{equation}\label{cp:passage}
 \|Sa\|^2=\|a\|^2,\qquad P_D(a)\geq p_*\|a\|^2
       \quad(a\in W_N).
\end{equation}
Here $S$ is the complete scattering map. No common absolute-bypass
bound is asserted.
\end{theorem}
\begin{proof}
First construct local target fields. Choose distinct $q_j>k$ and
put $\alpha_j=\sqrt{q_j^2-k^2}$. In cylindrical coordinates define
\begin{equation}\label{cp:localfields}
 E_j=J_1(q_j\rho)
       \left[\cosh(\alpha_jz)+i\frac{k}{\alpha_j}
                          \sinh(\alpha_jz)\right]\widehat\varphi,
 \qquad H_j=\frac1{i\omega\mu_0}\operatorname{curl}E_j.
\end{equation}
The quotient $J_1(q_j\rho)/\rho$ is an entire function of $\rho^2$,
so the Cartesian vector field is smooth at the axis. Its divergence
vanishes, and the order-one Bessel equation gives
$(\Delta+k^2)E_j=0$. Both vacuum Maxwell curl equations follow.
At $z=0$, $\partial_zE_j=ikE_j$, whence every coherent combination
satisfies
\begin{equation}\label{cp:positivegram}
 S_z(a;\rho,0)=\frac1{2Z}
                 \left|\sum_{j=1}^Na_jJ_1(q_j\rho)\right|^2.
\end{equation}
Its section Gram matrix is positive definite. A combination
vanishing on $D$ vanishes on a radial interval; its Taylor series
then gives a Vandermonde system in the distinct $q_j^2$, after
extracting the nonzero factors $q_j$. All coefficients must vanish.

Next approximate these targets by a finite regular TE band. Each
axisymmetric azimuthal electric field in \eqref{cp:localfields} has
a regular TE spherical expansion with azimuthal order zero.
For the needed convergence, choose $R'>R_D$ avoiding zeros of the
finitely many possibly oscillatory $j_l(kR')$. All sufficiently
large orders are positive at $R'$. Expand the smooth tangential
trace on that sphere in $X_{l0}$. Angular projection of the vector
Helmholtz equation yields the regular radial factor $j_l(kr)$.
The smooth trace coefficients decay faster than any fixed power
of $l$; the large-order Bessel series gives a bound of the form
$C(r/R')^l$ on $j_l(kr)/j_l(kR')$, with polynomial factors for
first derivatives on any smaller ball. The expansion therefore
converges with its first derivatives on a ball containing $D$.
Projection of the radial equations and angular completeness
identify its sum with the original field.

Truncate all $N$ expansions at a common finite order $L$.
Uniform convergence of $E,H$ on $D$ preserves strict positivity
of their finite Hermitian Gram matrix once $L$ is sufficiently
large. In the physical incoming norm, the resulting coefficient
span $V_N$ consequently satisfies
\[
 \dim V_N=N,\qquad P_D^0(a)\geq p_N\|a\|^2,
 \qquad p_N>0.
\]
The constant $p_N$ may depend on $N$ and may be very small.
Apply Corollary~\ref{cc:core-gains} with a common real gain $G$
for every TE order through $L$. After common rephasing, the
actual finite-device section matrix converges to $G^2$ times
the free section matrix on $V_N$. Choose $G$ with
$G^2p_N>p_*$ and then a sufficiently accurate finite device.
This gives the second inequality of \eqref{cp:passage} on the
physical coefficient space $W_N=V_N$.
The device is finite, real, positive, and radial, so its complete
power-normalized scattering map is unitary. This gives the first
equality. The exponentially growing local targets themselves were
used only for compact approximation, never as physical inputs.
\end{proof}

\begin{remark}[Why this does not close the unrestricted channel target]
\label{cp:bypass}
For these finite angular-band devices, normal plane flux is absolutely
integrable. It is regular on bounded regions up to the finitely many
interfaces, and its exterior leading spherical Poynting vector is
radial and tangent to the plane, leaving an $O(r^{-3})$ normal tail.
Upper-half-space conservation with the physical radiation convention
gives
\[
 P_\Sigma=P_{\mathrm{out,upper}}-P_{\mathrm{in,upper}},
 \qquad |P_\Sigma(a)|\leq\|a\|^2.
\]
Consequently
\begin{equation}\label{cp:returncost}
 \int_{\Sigma\setminus D}|S_z(a)|
       \geq |P_D(a)-P_\Sigma(a)|
       \geq P_D(a)-\|a\|^2.
\end{equation}
The unbounded positive eigenvalue in Proposition~\ref{cp:trace}
therefore entails unbounded bypass. On a subspace satisfying a fixed
absolute-bypass bound, conservation only implies
$\|Q_D\|\leq1+\delta$. That operator-norm estimate alone cannot
bound the number of positive eigenvalues. The spatial information
in the absolute-bypass condition remains essential, and
Theorem~\ref{cb:finitecore} obstructs using the construction of
Theorem~\ref{cp:rank} at fixed bypass for arbitrarily large $N$.
\end{remark}

\section{A flux-only count for globally propagating vacuum fields}
\label{cb:section}

This section gives a second kind of restricted channel theorem: the entire
planar fields must arise from propagating vacuum Herglotz waves. Their
amplitudes may be arbitrarily large relative to the chosen input norm.
Absolute bypass then supplies a finite dimension bound without an electric
or magnetic field-resource bound. The conclusion is not an area law and
does not apply to general dielectric fields or local evanescent solutions.
It also identifies an obstruction to completing a remote radial-control
construction by sending controls to infinity around a fixed regular-wave
target.

The extra hypothesis is global: every field in this section is made from
propagating vacuum waves across the whole plane. It is stronger than knowing
the field only near $D$. The proof uses that bandwidth to control how much
positive flux can be concentrated in the square while the absolute flux
outside remains limited. This provides a useful comparison with the later
construction, whose structured device is not covered by this hypothesis.

\subsection{An explicit scalar observation estimate}

Use the Fourier convention
$\widehat f(\xi)=\int f(x)e^{-i\xi\cdot x}\,dx$.
For $\kappa,L>0$, define the explicit numbers
\begin{equation}
 n=2+\lceil4e\kappa L\rceil,\qquad
 C_{\kappa,L}=2\left[1+2n(16e)^{n-1}\right].
 \label{cb:observationconstant}
\end{equation}
Here $e$ in the numerical constants is the base of the natural logarithm.

\begin{lemma}[Observation outside an interval]
\label{cb:onedimensional}
If $f\in L^1(\mathbb R)$ and
$\operatorname{supp}\widehat f\subset[-\kappa,\kappa]$, then, for
$I=(-L/2,L/2)$,
\begin{equation}
 \|f\|_{L^1(\mathbb R)}
 \leq C_{\kappa,L}\|f\|_{L^1(\mathbb R\setminus I)}.
 \label{cb:onedimensionalbound}
\end{equation}
\end{lemma}
\begin{proof}
Fourier inversion applies because $\widehat f$ is bounded and compactly
supported. In particular $f$ has a smooth representative, and
\begin{equation}
 \|f^{(j)}\|_\infty
 \leq\frac{\kappa^{j+1}}{\pi(j+1)}\|f\|_1
 \quad(j\geq0).
 \label{cb:onedimensionalderivative}
\end{equation}
Write $F=\|f\|_1$ and $G=\|f\|_{L^1(\mathbb R\setminus I)}$.
In the adjacent interval $[L/2,3L/2]$, take the $n$ subintervals
\begin{equation}
 J_j=\left[L/2+jL/n,\ L/2+(j+1/2)L/n\right],
 \qquad 0\leq j<n.
 \label{cb:nodeslots}
\end{equation}
Each has length $h=L/(2n)$. Averaging gives a point $x_j\in J_j$ with
$|f(x_j)|\leq G/h=2nG/L$. For $j>i$,
$x_j-x_i\geq(j-i)h$. Let $P$ be the polynomial of degree at most
$n-1$ interpolating these values. For $x\in I$, all distances
$|x-x_j|$ are at most $2L$, so its Lagrange formula gives
\begin{align}
 \sum_{j=0}^{n-1}
  \left|\prod_{i\ne j}\frac{x-x_i}{x_j-x_i}\right|
 &\leq\frac{(4n)^{n-1}2^{n-1}}{(n-1)!}
 \leq(16e)^{n-1},\notag\\
 |P(x)|&\leq\frac{2n}{L}(16e)^{n-1}G.
 \label{cb:lagrangebound}
\end{align}
The last inequality uses $m!\geq(m/e)^m$ with $m=n-1\geq1$.
The divided-difference integral remainder, obtained by repeated integration
of the fundamental theorem of calculus, applies also to complex-valued $f$:
\begin{equation}
 |f(x)-P(x)|\leq\frac{(2L)^n}{n!}\|f^{(n)}\|_\infty.
 \label{cb:interpolationremainder}
\end{equation}
It uses derivative values only on the real convex hull of the nodes and $x$;
no complex mean-value theorem is being assumed.
Integrating over $I$ and using \eqref{cb:onedimensionalderivative},
\begin{equation}
 \|f\|_{L^1(I)}
 \leq2n(16e)^{n-1}G+
    \frac{\kappa L}{\pi(n+1)}\frac{(2\kappa L)^n}{n!}F.
 \label{cb:absorption}
\end{equation}
Our choice $n\geq4e\kappa L$ implies
$(2\kappa L)^n/n!\leq2^{-n}$. Hence the coefficient of $F$ is
at most $2^{-n}/(4e\pi)<1/2$. Add $G$ to both sides of
\eqref{cb:absorption} and absorb this term to obtain
\eqref{cb:onedimensionalbound}.
\end{proof}

\begin{corollary}[Planar observation outside the fixed square]
\label{cb:planarobservation}
Let $D=(-L/2,L/2)^2$. If $f\in L^1(\mathbb R^2)$ and
$\operatorname{supp}\widehat f\subset\{\xi:|\xi|\leq\kappa\}$, then
\begin{equation}
 \|f\|_{L^1(\mathbb R^2)}
 \leq C_{\kappa,L}\|f\|_{L^1(\mathbb R^2\setminus D)},\qquad
 \|\nabla f\|_\infty
 \leq\frac{\kappa^3}{6\pi}\|f\|_1.
 \label{cb:planarestimates}
\end{equation}
\end{corollary}
\begin{proof}
Almost every horizontal slice is in $L^1(\mathbb R)$ and has one-dimensional
Fourier support in $[-\kappa,\kappa]$. To justify the support statement,
test its partial Fourier transform against a smooth function supported
outside that interval. Fourier transformation in the second variable gives
zero by the global support assumption; injectivity and Fubini give zero for
almost every slice. A countable dense collection of tests suffices.
Apply Lemma~\ref{cb:onedimensional} on these slices and integrate in the
second variable. The observed strip $\{|x|\geq L/2\}$ is contained in
$\mathbb R^2\setminus D$, proving the first assertion. For the second,
Fourier inversion and $|\widehat f|\leq\|f\|_1$ give
\begin{equation}
 |\nabla f(x)|\leq\frac{\|f\|_1}{(2\pi)^2}
       \int_{|\xi|\leq\kappa}|\xi|\,d\xi
   =\frac{\kappa^3}{6\pi}\|f\|_1.
 \label{cb:planarderivative}
\end{equation}
\end{proof}

\subsection{Finite positive trace from actual pointwise flux}

\begin{theorem}[Channel finiteness from propagating bandwidth and bypass]
\label{cb:count}
Let $W$ be a complex linear input space equipped with a Hilbert norm. Suppose
its electric and magnetic fields depend linearly on the input, and are
entire regular vacuum Maxwell Herglotz fields at real wavenumber $k>0$.
There is no assumed bound on their Herglotz density norms in terms of
$\|a\|$. Suppose every coherent $a\in W$ satisfies
\begin{equation}
 P_D(a)=\int_Ds_a\geq p\|a\|^2,\qquad
 \int_{\mathbb R^2\setminus D}|s_a|\leq\delta\|a\|^2,
 \quad
 s_a=\tfrac12\operatorname{Re}(E_a\times\overline{H_a})\cdot\widehat z,
 \label{cb:fluxhypotheses}
\end{equation}
where $D=(-L/2,L/2)^2$, $p>0$, and $\delta\geq0$. Set $\kappa=2k$ and
$A=L^2$. Then
\begin{equation}
 \dim W\leq\frac{A\kappa^2 C_{\kappa,L}\delta}{\pi p}
          =\frac{4Ak^2 C_{2k,L}\delta}{\pi p}.
 \label{cb:dimension}
\end{equation}
If $\delta=0$, in fact $W=\{0\}$. For a counted physical subspace one
may take $p=\eta\tau$; no condition $\delta<\eta\tau$ is needed here.
\end{theorem}
\begin{proof}
On the plane each electric and magnetic component is the Fourier transform
of a finite complex measure supported in the transverse disk of radius $k$.
Indeed, push its spherical Herglotz density forward under
$d\mapsto kd_\perp$; the measure is finite because $L^2(S^2)\subset L^1(S^2)$.
Products of a component and a conjugate component correspond to convolution
with a reflected conjugate measure. Thus
\begin{equation}
 \operatorname{supp}\widehat{s_a}\subset\{|\xi|\leq2k\}.
 \label{cb:fluxbandwidth}
\end{equation}
The fields are continuous, hence $s_a$ is integrable on the bounded square.
Its assumed absolute bypass implies global $L^1$ integrability. In particular,
global flux integrability is not being inferred from an arbitrary
$L^2$ Herglotz density alone.

Corollary~\ref{cb:planarobservation} now gives
\begin{equation}
 \|s_a\|_1\leq C_{\kappa,L}\delta\|a\|^2,\qquad
 |s_a(x)|\leq\frac{\kappa^2 C_{\kappa,L}\delta}{4\pi}\|a\|^2.
 \label{cb:fluxcontrol}
\end{equation}
The pointwise bound follows from Fourier inversion, since the frequency
disk has area $\pi\kappa^2$ and $|\widehat{s_a}|\leq\|s_a\|_1$.
This controls the absolute flux \emph{inside} $D$ as well as outside it;
the signed passage alone would not do so.

Restrict to an arbitrary finite-dimensional input subspace $V\subset W$
of dimension $N$. At each point $x$, write its Hermitian normal-flux form
as $s_a(x)=\langle a,Q(x)a\rangle$. This form factors through the linear map
\begin{equation}
 a\longmapsto\bigl(E_{a,x}(x),E_{a,y}(x),H_{a,x}(x),H_{a,y}(x)\bigr)
       \in\mathbb C^4.
 \label{cb:pointmap}
\end{equation}
Consequently $\operatorname{rank}Q(x)\leq4$, and
\eqref{cb:fluxcontrol} bounds its operator norm by
$\kappa^2 C_{\kappa,L}\delta/(4\pi)$. Thus
\begin{equation}
 \operatorname{Tr}Q(x)\leq\operatorname{Tr}(Q(x))_+
       \leq4\|Q(x)\|
       \leq\frac{\kappa^2 C_{\kappa,L}\delta}{\pi}.
 \label{cb:pointtrace}
\end{equation}
For an orthonormal basis $a_1,\ldots,a_N$ of $V$, the passage hypothesis gives
\begin{equation}
 pN\leq\sum_{j=1}^NP_D(a_j)
    =\int_D\operatorname{Tr}Q(x)\,dx
    \leq\frac{A\kappa^2 C_{\kappa,L}\delta}{\pi}.
 \label{cb:integratedtrace}
\end{equation}
Only a finite sum is interchanged with integration. This proves
\eqref{cb:dimension}, including infinite-dimensional $W$ by restriction
to finite-dimensional subspaces.
If $\delta=0$, \eqref{cb:fluxcontrol} gives $s_a=0$, and positive passage
excludes every nonzero input.
\end{proof}

\begin{remark}[Scope of the explicit estimate]
\label{cb:scope}
This is a flux-resource estimate, not a field-energy estimate. It permits
unbounded electric and magnetic field norms and arbitrary coherent
interference. The explicit observation constant grows exponentially in
$kL$, and the resulting bound is not the proposed area scaling.
Neither local vacuum Maxwell equations nor the existence of an entire
extension alone implies \eqref{cb:fluxbandwidth}: entire solutions with
evanescent transverse content can grow in the normal direction and fall
outside the propagating Herglotz class. The earlier local packet examples
therefore do not contradict this theorem. General fields on a plane
intersecting a dielectric also fall outside its hypotheses.
\end{remark}

\subsection{The limitation of moving controls to infinity}

\begin{lemma}[Uniform tails in a fixed regular-wave band]
\label{cb:finitetail}
Fix a positive integer $J$, and let $\mathcal F_J$ be the real linear space
of planar Hermitian cross-flux densities of regular vacuum vector spherical
waves with angular orders $1\leq l\leq J$, both polarizations and all
azimuthal indices. Then $\mathcal F_J$ is finite dimensional and contained
in $L^1(\mathbb R^2)$. For every $\epsilon>0$ there is a finite radius
$R_{J,\epsilon}$ such that
\begin{equation}
 \int_{|x|>R_{J,\epsilon}}|f(x)|\,dx
       \leq\epsilon\|f\|_1\qquad(f\in\mathcal F_J).
 \label{cb:uniformtail}
\end{equation}
\end{lemma}
\begin{proof}
There are finitely many vector waves, so their Hermitian cross-fluxes span
a finite-dimensional function space. They are smooth near the origin.
Their finite spherical Hankel formulas give, uniformly in direction,
\begin{equation}
 \begin{split}
 E(r\widehat x)&=r^{-1}\bigl(e^{ikr}A_+(\widehat x)
                         +e^{-ikr}A_-(\widehat x)\bigr)+O(r^{-2}),\\
 H(r\widehat x)&=(Z_0r)^{-1}\widehat x\times
                 \bigl(e^{ikr}A_+(\widehat x)
                         -e^{-ikr}A_-(\widehat x)\bigr)+O(r^{-2}),
 \end{split}
 \label{cb:regularasymptotic}
\end{equation}
with $A_\pm\cdot\widehat x=0$. For any pair of such waves the leading
cross-Poynting vector is radial, by
$A\times(\widehat x\times\overline B)
=\widehat x(A\cdot\overline B)$ for transverse $A,B$.
On the measurement plane its normal component therefore vanishes.
Each cross-flux is $O(r^{-3})$, which is integrable in the two-dimensional
plane. For every fixed $f\in\mathcal F_J$ its $L^1$ tail tends to zero.
The unit sphere of the actual function space $\mathcal F_J$, with its
$L^1$ norm, is compact. The tail functionals are all Lipschitz with
constant one in that norm. A finite net of the unit sphere consequently
makes this convergence uniform, proving \eqref{cb:uniformtail}.
\end{proof}

\begin{corollary}[Finite-band control beyond a sufficiently large vacuum core]
\label{cb:finitecore}
Fix $J$ and choose
$R_J\geq L/\sqrt2$ so that \eqref{cb:uniformtail} holds with
$\epsilon=1/(2C_{2k,L})$. Consider any device whose material is outside
the ball $B_{R_J}$ and whose fields on its counted input space, within that
ball, are linear combinations of regular vacuum vector waves of orders
$l\leq J$. If the actual fields satisfy \eqref{cb:fluxhypotheses}, then
\begin{equation}
 \dim W\leq\frac{2A(2k)^2C_{2k,L}\delta}{\pi p}.
 \label{cb:finitecorecount}
\end{equation}
There is no bound on the coefficients or gains in this finite band. The
radius threshold $R_J$ may depend on the band, while the displayed count
does not.
\end{corollary}
\begin{proof}
Extend each regular-wave combination to an entire vacuum field, and let
$f_a\in\mathcal F_J$ be its plane flux. It agrees with the actual flux in
the radius-$R_J$ disk. Corollary~\ref{cb:planarobservation} and the uniform
tail estimate imply
\begin{align}
 \|f_a\|_1
 &\leq C_{2k,L}\int_{\mathbb R^2\setminus D}|f_a|\notag\\
 &\leq C_{2k,L}\int_{\{|x|\leq R_J\}\setminus D}|s_a|
           +\tfrac12\|f_a\|_1
 \leq C_{2k,L}\delta\|a\|^2+\tfrac12\|f_a\|_1.
 \label{cb:tailabsorption}
\end{align}
Hence $\|f_a\|_1\leq2C_{2k,L}\delta\|a\|^2$.
The pointwise Fourier and rank-four trace argument in
\eqref{cb:pointtrace}--\eqref{cb:integratedtrace} applies with this doubled
constant, while passage is unchanged on $D$. This proves
\eqref{cb:finitecorecount}.
\end{proof}

\begin{corollary}[Fixed-target remote-control obstruction under explicit convergence]
\label{cb:remotelimit}
Let a sequence of physical devices be vacuum on balls with radii tending
to infinity. Identify a fixed finite-dimensional normed input space $W$
for the sequence. Assume that, for every $a\in W$, its electric and magnetic
fields converge uniformly on compact subsets of the measurement plane
to an entire propagating vacuum Herglotz family $(E_a^0,H_a^0)$.
If all devices satisfy \eqref{cb:fluxhypotheses} with the same $p,\delta$, then
their fixed input dimension obeys \eqref{cb:dimension}.
\end{corollary}
\begin{proof}
Compact uniform convergence gives convergence of the flux on $D$, so
$\int_Ds_a^0\geq p\|a\|^2$. Pointwise convergence on the complement and
Fatou's lemma give
$\int_{\mathbb R^2\setminus D}|s_a^0|\leq\delta\|a\|^2$.
The limit satisfies all hypotheses of Theorem~\ref{cb:count}.
\end{proof}

\begin{remark}[Scope: varying targets and nearby material]
\label{cb:remotescope}
The convergence and propagating-limit hypotheses in
Corollary~\ref{cb:remotelimit} are essential parts of its statement.
Finite-band transfer control, by itself, supplies no global bypass estimate.
Allowing the angular band to grow with the remote-control radius, together
with changing coefficients, can produce local superoscillatory limits with
large vacuum tails beyond that radius. No uniform compactness or global
Fourier-support claim for such sequences is made here. Changing coefficients
alone in a fixed band does not evade Corollary~\ref{cb:finitecore} once its
radius threshold is reached. Likewise this argument does not constrain
devices whose material remains near the section. It proves an obstruction
to a fixed-target remote-control completion. The nearby spheres used in
Theorem~\ref{uc:counterexample} lie outside its hypotheses and permit the
subsequent counterexample for $\delta>\eta$.
\end{remark}

\section{A nonradial channel bound with small total material volume}
\label{nr:section}

The following result controls physical excitation without a bound on the
diameter, location, number of pieces, or minimum feature size of the material
support. It imposes a small \emph{total material volume}, which is an additional
resource absent from Conjecture~\ref{pr:channel-target}. Thus it proves a new
restricted channel theorem, not the unrestricted conjecture. All frequency
estimates in this section are at a positive \emph{real} wavenumber $k$.

Small volume limits the strength of the material's total response, even when
that material is distributed across a large region. The argument first bounds
the free-space response kernel, then uses that bound to control the actual
field in the physical incoming-power norm. Combining this field control with
the earlier flux estimate yields a count. The conclusion is conditional on
the quantitative volume restriction stated below, not on section area alone.

\subsection{An exact real-frequency kernel estimate}

Let $\chi=\varepsilon_r-1$ be supported in a bounded measurable set
$\Omega\subset\mathbb R^3$ of volume $V>0$, with
$0\leq\chi\leq C:=\varepsilon_+-1$. Write
\begin{equation}
 a=\left(\frac{3V}{4\pi}\right)^{1/3},\qquad
 \Phi_k(x)=\frac{e^{ik|x|}}{4\pi|x|},\qquad
 \mathsf K_k=(k^2 I+\nabla\nabla)\Phi_k.
 \label{nr:setup}
\end{equation}
Distributionally on the whole space,
\begin{equation}
 \mathsf K_k=-\mathsf P+\mathsf R_k,\qquad
 \mathsf R_k=k^2\Phi_k I+\nabla\nabla(\Phi_k-\Phi_0),
 \label{nr:split}
\end{equation}
where $\mathsf P$ is the longitudinal orthogonal projection on
$L^2(\mathbb R^3)^3$, with Fourier symbol
$\xi\xi^{\mathsf T}/|\xi|^2$. In particular $\|\mathsf P\|=1$.
The static distributional term, including its diagonal contribution, is
entirely contained in $-\mathsf P$.

\begin{lemma}[Diameter-independent dynamic kernel estimate]
\label{nr:kernel}
For real $k>0$ and $x\ne0$,
\begin{equation}
 \|\mathsf R_k(x)\|_{\mathbb C^3\to\mathbb C^3}
 \leq\frac{3k^2}{8\pi|x|}.
 \label{nr:kernelbound}
\end{equation}
If $U$ is another bounded measurable set of positive volume and
$b=(3|U|/(4\pi))^{1/3}$, then
\begin{equation}
 \|\mathbf1_U\mathsf R_k\mathbf1_\Omega\|_{2\to2}
 \leq\frac34 k^2ab.
 \label{nr:crossR}
\end{equation}
\end{lemma}
\begin{proof}
Put $r=|x|$, $z=kr$, $n=x/r$, and
$C_z=e^{iz}(1-iz)-1$. Direct radial differentiation gives
\begin{equation}
 \mathsf R_k(x)
 =\frac{z^2e^{iz}-C_z}{4\pi r^3}(I-nn^{\mathsf T})
  +\frac{2C_z}{4\pi r^3}nn^{\mathsf T}.
 \label{nr:radialkernel}
\end{equation}
Since $C_0=0$ and $C_z'=ze^{iz}$, real $z\geq0$ satisfies
$|C_z|\leq z^2/2$. The two real orthogonal projections in
\eqref{nr:radialkernel} give a normal matrix, whose operator norm is the
larger modulus of its two eigenvalues. The tangential modulus is at most
$3z^2/(8\pi r^3)$ and the radial modulus at most $z^2/(4\pi r^3)$.
This proves \eqref{nr:kernelbound}. Near zero the difference
$\Phi_k-\Phi_0=ik/(4\pi)+O(r)$ has a locally integrable Hessian with
no point mass: its first derivative is bounded and its surface integral
on a radius-$r$ sphere is $O(r^2)$. Thus this computation introduces no
unaccounted distributional term.

For any measurable set $A$ of volume $4\pi d^3/3$, and any center $x$,
\begin{equation}
 \int_A |x-y|^{-p}\,dy\leq\frac{4\pi d^{3-p}}{3-p}
 \quad(0<p<3).
 \label{nr:rearrangement}
\end{equation}
Indeed, remove the portion of $A$ outside the radius-$d$ ball about $x$
and fill its equally sized missing portion inside the ball. The decreasing
radial kernel cannot reduce the integral. Integration over the ball gives
the stated expression; truncation justifies the argument at its singularity.
For the kernel majorant in \eqref{nr:kernelbound}, the row integral over
$\Omega$ is at most $3k^2a^2/4$ and the column integral over $U$ at most
$3k^2b^2/4$. The vector-valued Schur estimate, obtained by applying the
scalar Schur argument to the pointwise Euclidean norms, gives
\eqref{nr:crossR}.
\end{proof}

\begin{theorem}[Real-frequency response controlled by total volume]
\label{nr:volumeinverse}
Suppose
\begin{equation}
 t:=\frac34 C(ka)^2<1.
 \label{nr:smallvolume}
\end{equation}
For a physical incident Maxwell field $e^{\rm inc}$, let $e$ be its
outgoing total electric field in the normalization
$e=\sqrt{\varepsilon_0}E$. Then
\begin{equation}
 \|\sqrt\chi\,e\|_{L^2(\Omega)}
 \leq\frac{\|\sqrt\chi\,e^{\rm inc}\|_{L^2(\Omega)}}{1-t},\qquad
 \|\chi e\|_{L^2(\Omega)}
 \leq\frac{\sqrt C\,\|\sqrt\chi\,e^{\rm inc}\|_{L^2(\Omega)}}{1-t}.
 \label{nr:weightedbound}
\end{equation}
The inverse estimate is uniform over all supports of this volume and all
measurable contrasts in the stated interval. No lower positive bound on
$\chi$ is required.
\end{theorem}
\begin{proof}
The outgoing volume equation is
$e=e^{\rm inc}+\mathsf K_k(\chi e)$.
Set $s=\sqrt\chi$ and $j=se$, with functions on $\Omega$ extended by zero
before applying whole-space operators. Its weighted form is
\begin{equation}
 (I+s\mathsf P s-s\mathsf R_k s)j=se^{\rm inc}.
 \label{nr:weightedVIE}
\end{equation}
The operator $B=I+s\mathsf P s$ is self-adjoint and $B\geq I$, so
$\|B^{-1}\|\leq1$. Lemma~\ref{nr:kernel}, with $U=\Omega$, gives
$\|s\mathsf R_k s\|\leq t$. Factor the left side as
$B(I-B^{-1}s\mathsf R_k s)$ and invert the second factor by its norm
convergent geometric series. This gives an inverse norm at most $(1-t)^{-1}$,
which proves the first inequality; the second follows from
$\|sj\|\leq\sqrt C\|j\|$.

Conversely the solution $j$ reconstructs the outgoing field
$e=e^{\rm inc}+\mathsf K_k(sj)$, and \eqref{nr:weightedVIE} gives $se=j$.
Thus it solves the distributional Maxwell volume equation. A homogeneous
outgoing solution has $j=0$ by the same inverse, and its volume
representation then gives $e=0$. In the piecewise smooth physical class
this is the ordinary unique outgoing scattering solution. The estimate
therefore controls the actual physical field, rather than a formal Born
approximation.
\end{proof}

\subsection{Physical incoming power and the full local field resource}

Take the physical incoming space to be transverse $L^2(S^2)^3$ with
$g(d)\cdot d=0$ and incoming power $\|g\|_2^2$. In the normalized variables
$e=\sqrt{\varepsilon_0}E$, $h=\sqrt{\mu_0}H$,
$c_0=(\varepsilon_0\mu_0)^{-1/2}$, use
\begin{equation}
 \begin{split}
 e^{\rm inc}_g(x)&=\frac{k}{\pi\sqrt{2c_0}}
       \int_{S^2}g(d)e^{ikd\cdot x}\,dS(d),\\
 h^{\rm inc}_g(x)&=\frac{k}{\pi\sqrt{2c_0}}
       \int_{S^2}d\times g(d)e^{ikd\cdot x}\,dS(d).
 \end{split}
 \label{nr:herglotz}
\end{equation}
Stationary phase for smooth $g$ gives incoming electric amplitude of modulus
$\sqrt{2/c_0}|g(-\widehat x)|/r$. Multiplication by the flux factor
$c_0/2$ and integration over the incoming sphere gives $\|g\|_2^2$.
Density extends this power normalization to $L^2$ data. In particular no
plane wave of infinite incoming power is substituted for a unit input.
Cauchy--Schwarz gives, pointwise,
\begin{equation}
 |e_g^{\rm inc}(x)|,\ |h_g^{\rm inc}(x)|
 \leq k\sqrt{\frac{2}{\pi c_0}}\,\|g\|_2.
 \label{nr:incidentbound}
\end{equation}

\begin{theorem}[Explicit physical-power bound on local electric and magnetic fields]
\label{nr:localresource}
Under \eqref{nr:smallvolume}, fix a bounded measurable observation set $U$
of positive volume, and put
\begin{equation}
 \begin{aligned}
 b&=\left(\frac{3|U|}{4\pi}\right)^{1/3},&
 I_U&=k\sqrt{\frac{2|U|}{\pi c_0}},&
 P_V&=\frac{Ck}{1-t}\sqrt{\frac{2V}{\pi c_0}},\\
 A_k(r)&=r+\frac{k}{2}r^2,&
 D_E&=1+\frac34 k^2ab,&
 D_H&=k\sqrt{A_k(a)A_k(b)}.
 \end{aligned}
 \label{nr:resourceconstants}
\end{equation}
For every physical incoming $g$,
\begin{equation}
 \begin{split}
 \|\chi e_g\|_{L^2(\Omega)}&\leq P_V\|g\|_2,\\
 \|e_g\|_{L^2(U)}&\leq(I_U+D_EP_V)\|g\|_2,\\
 \|h_g\|_{L^2(U)}&\leq(I_U+D_HP_V)\|g\|_2.
 \end{split}
 \label{nr:fieldbounds}
\end{equation}
Consequently the complete local resource satisfies
\begin{equation}
 \int_U(\varepsilon_r|e_g|^2+|h_g|^2)\,dx
 \leq B_U\|g\|_2^2,\qquad
 B_U=\varepsilon_+(I_U+D_EP_V)^2+(I_U+D_HP_V)^2.
 \label{nr:resourcebound}
\end{equation}
These bounds are independent of the distance between $U$ and the material,
and of the diameter and fine structure of the material support.
\end{theorem}
\begin{proof}
Apply \eqref{nr:weightedbound} and \eqref{nr:incidentbound} to obtain the
first inequality. Put $p=\chi e_g$, extended by zero. The exact electric
scattered field is $e^{\rm sc}=-\mathsf Pp+\mathsf R_kp$.
The whole-space projection has norm one, and \eqref{nr:crossR} bounds the
restriction of the dynamic term to $U$. Adding the incident-field bound
gives the second inequality.

Taking the curl of the volume representation and using
$\nabla\times e=ikh$ removes the Hessian part and gives
\begin{equation}
 h^{\rm sc}=\frac{k}{i}\nabla\times(\Phi_k*p),\qquad
 |\nabla\Phi_k(x)|\leq\frac1{4\pi}
                  \left(\frac{k}{|x|}+\frac1{|x|^2}\right).
 \label{nr:magnetickernel}
\end{equation}
The cross-product kernel has operator norm at most $|\nabla\Phi_k|$.
Equation~\eqref{nr:rearrangement}, for $p=1,2$, bounds its row integral
over $\Omega$ by $A_k(a)$ and its column integral over $U$ by $A_k(b)$.
The Schur estimate therefore gives
$\|h^{\rm sc}\|_{L^2(U)}\leq D_H\|p\|_2$.
This proves the magnetic inequality. The coefficient bound
$\varepsilon_r\leq\varepsilon_+$ proves \eqref{nr:resourcebound}.
\end{proof}

\begin{proposition}[Outgoing scattering is uniformly close to vacuum]
\label{nr:farfield}
With the same normalization and hypotheses, the radiated scattered power
satisfies
\begin{equation}
 P_{\rm sc}(g)\leq
 \left[\frac{Ck^3V}{2\pi(1-t)}\right]^2\|g\|_2^2.
 \label{nr:scatteredpower}
\end{equation}
Equivalently, the full scattering operator differs from the vacuum scattering
operator in power norm by at most $Ck^3V/[2\pi(1-t)]$.
\end{proposition}
\begin{proof}
For $p=\chi e_g$, the normalized electric far field is
\begin{equation}
 e^{\rm sc}_\infty(d)=\frac{k^2}{4\pi}(I-dd^{\mathsf T})
             \int_\Omega p(y)e^{-ikd\cdot y}\,dy.
 \label{nr:farfieldformula}
\end{equation}
Cauchy--Schwarz in $\Omega$ and then integration over $S^2$ give
$P_{\rm sc}=(c_0/2)\|e^{\rm sc}_\infty\|_2^2
\leq c_0k^4V\|p\|_2^2/(8\pi)$.
Insert the first bound in \eqref{nr:fieldbounds} to obtain
\eqref{nr:scatteredpower}. The difference of the outgoing amplitudes is
exactly the scattered outgoing amplitude; the incoming amplitudes agree.
\end{proof}

\subsection{A genuine restricted channel theorem and its remaining limit}

\begin{corollary}[Uniform channel count under a small-volume cap]
\label{nr:channelcount}
Fix the section, real frequency, material interval, and thresholds of
Definition~\ref{pr:count}, with $\delta<\eta\tau$. Restrict the material
support by $|\Omega|\leq V_{\max}$, where
\begin{equation}
 \frac34(\varepsilon_+-1)k^2
       \left(\frac{3V_{\max}}{4\pi}\right)^{2/3}<1.
 \label{nr:volumecap}
\end{equation}
Use physical incoming amplitudes \eqref{nr:herglotz} and retain the physical
section compatibility of Assumption~\ref{ch:tracecompatibility}. Let $B$
be the fixed comparison box and $K,C_H$ its constants in
\eqref{ch:constants}. Define $B_B$ by \eqref{nr:resourceconstants}--
\eqref{nr:resourcebound}, taking $U=B$ and $V=V_{\max}$. Then every counted
subspace satisfies
\begin{equation}
 \dim W\leq\frac{|B|}{2\pi^2}
      \left(\frac{K C_H B_B}{\eta\tau-\delta}\right)^{3/2}.
 \label{nr:channelbound}
\end{equation}
No enclosing radius, interface count, separation, or minimum feature size
enters this bound.
\end{corollary}
\begin{proof}
All quantities on the right side of \eqref{nr:resourcebound} are
nondecreasing in $V$ while \eqref{nr:smallvolume} holds. Thus the common
volume cap gives the input-to-resource estimate with constant $B_B$.
Apply Theorem~\ref{ch:fulloutput} to any finite-dimensional subspace of $W$.
If $W$ had larger or infinite dimension, it would contain a finite-dimensional
subspace violating the same bound.
\end{proof}

\begin{remark}[Open question: removal of the volume cap]
\label{nr:scope}
This argument excludes arbitrarily many counted channels formed solely by
redistributing a sufficiently small amount of bounded-contrast dielectric,
even among distant nonradial pieces. It does not exclude large remote
resonators or matching structures: their total material volume is unrestricted
in the primary target. If $t\geq1$, the geometric-series proof supplies no
inverse bound; it does not assert that the scattering problem is singular.
Likewise an $L^2$ bound does not bound pointwise electric peaks and is fully
compatible with the conical hotspot constructions. Finally,
\eqref{nr:kernelbound} uses $|e^{iz}|=1$ for real $z$. At complex resonance
frequencies it gives no diameter-independent estimate, and no resonance-free
complex neighborhood is claimed.
\end{remark}

\section{Edge circulation and its physical completion}
\label{ct:section}

The absolute-bypass condition permits a qualitatively different mechanism
when $\delta>\eta$: positive circulation inside a sharp section edge may
be accompanied by an equal negative return immediately outside it. This
section proves an exact electrostatic cross-flux calculation and a
finite-dimensional Maxwell jet-interpolation result for that mechanism.
It then states the additional global estimate needed to make the
mechanism an admissible counterexample. Theorems~\ref{cl:remainder}
and~\ref{rg:physical-limit} discharge that estimate in the following
sections, leading to Theorem~\ref{uc:counterexample}.
In particular, no impressed dipole is included in the admissible material
class and no electrostatic field is presented as an exact solution at the
fixed nonzero frequency.

The proposed mechanism exploits the difference between signed passage and
absolute bypass. A small inclusion close to the edge creates a local pattern
with forward flux on one side and return flux on the other. By assigning
independent local field data to different edge points, one can make this
pattern for every coherent input in a finite-dimensional space. That is a
local calculation: the device must still generate those data and keep the
error small on the entire plane. The next two sections supply those global
ingredients for the particular family used in the final theorem.

\subsection{Exact local profile and physical coherent jets}

Use the physical fields, the convention $e^{-i\omega t}$, and
$Z_0=\sqrt{\mu_0/\eps_0}$. At one straight edge introduce orthonormal
coordinates $(x,y,z)$ with the section locally $x<0$, outward normal
$\widehat x$, tangent $\widehat y$, and
$\widehat x\times\widehat y=\widehat z$. Fix dimensionless numbers
$0<\rho<h$ and $1<\eps_p\leq\eps_+$. Set
\begin{equation}\label{ct:alpha}
 \alpha=4\pi\rho^3\frac{\eps_p-1}{\eps_p+2}>0.
\end{equation}

\begin{lemma}[Electrostatic edge cross-flux]
\label{ct:profile}
For $s>0$, put a dielectric sphere of radius $\rho s$ at
$(0,0,hs)$. Its exact electrostatic exterior response to a uniform
normal electric field $A e\widehat z$, where $A>0$ and $e\in\mathbb C$,
has dipole moment $\eps_0\alpha s^3 A e\widehat z$.
On the plane $z=0$ its scattered tangential electric field is
\begin{equation}\label{ct:dipoletrace}
 E^{\rm stat}_t(s\xi,s\upsilon,0)
 =-\frac{3\alpha h A e}{4\pi}
       \frac{(\xi,\upsilon)}{(\xi^2+\upsilon^2+h^2)^{5/2}}.
\end{equation}
Cross this field with a constant tangential magnetic jet
$A b\widehat y$, $b\in\mathbb C$. The resulting real cross-flux
profile is exactly
\begin{equation}\label{ct:profileformula}
 f_s(s\xi,s\upsilon)
 :=\tfrac12\operatorname{Re}
    (E^{\rm stat}_t\times A\overline b\widehat y)\cdot\widehat z
 =-\frac{3\alpha h A^2}{8\pi}\operatorname{Re}(e\overline b)
       \frac{\xi}{(\xi^2+\upsilon^2+h^2)^{5/2}}.
\end{equation}
If $q=\operatorname{Re}(e\overline b)\geq0$, then
\begin{equation}\label{ct:profileintegrals}
 \int_{x<0}f_s\,dx\,dy
 =\int_{x>0}|f_s|\,dx\,dy
 =\frac{s^2 A^2\alpha q}{4\pi h},\qquad
 \int_{\mathbb R^2}f_s\,dx\,dy=0.
\end{equation}
The profile is nonnegative inside the edge and nonpositive outside.
These are exact statements about the stated electrostatic cross-term.
\end{lemma}
\begin{proof}
Center coordinates at the sphere. Write the exterior potential as
$-Ae z+cAe(\rho s)^3z/r^3$ and the interior potential as $-dAe z$.
Continuity of potential and normal electric displacement gives
$d=1-c$ and $\eps_p(1-c)=1+2c$. Therefore
$c=(\eps_p-1)/(\eps_p+2)$, proving the polarizability.
The dipole field is
$[3(p\cdot\widehat r)\widehat r-p]/(4\pi\eps_0 r^3)$.
At the observation plane the center-relative vector is
$s(\xi,\upsilon,-h)$, which gives \eqref{ct:dipoletrace}.
Taking its cross product gives \eqref{ct:profileformula}.
Finally,
\[
 \int_{\mathbb R}\frac{d\upsilon}
 { (\xi^2+\upsilon^2+h^2)^{5/2}}
 =\frac{4}{3(\xi^2+h^2)^2},\qquad
 \int_{-\infty}^0\frac{-\xi\,d\xi}{(\xi^2+h^2)^2}
 =\frac1{2h^2}.
\]
Together with $dx\,dy=s^2d\xi\,d\upsilon$ these prove the
half-plane integrals. Oddness in $\xi$ proves the last identity.
\end{proof}

An electric-wall vacuum Maxwell field satisfies
\eqref{cd:electric-wall}; in particular $E_t=H_z=0$ on the plane.
Its normal Poynting density is identically zero there, including for
every coherent combination of fields in that sector. We next prescribe
the nonzero jets $E_z,H_x,H_y$ while retaining this exact cancellation.

\begin{lemma}[Finite even-TE jet interpolation]
\label{ct:jets}
Let $p_1,\ldots,p_N$ be nonzero points of $z=0$, with
$p_i\ne p_j$ and $p_i\ne-p_j$ for $i\ne j$. Arbitrary complex values
of $(E_z,H_x,H_y)$ at these $N$ points can be realized by a finite
linear combination of regular vacuum TE spherical waves with even
angular order $l\geq2$ and even azimuthal index $m$.
The field is electric-wall and invariant, with the vectors rotated,
under a rotation by $\pi$ about the $z$ axis. In particular
\begin{equation}\label{ct:partnerjets}
 E_z(-p_j)=E_z(p_j),\qquad H_t(-p_j)=-H_t(p_j).
\end{equation}
The interpolating regular waves have finite physical incoming power.
No bound uniform in the interpolation points or target jets is asserted.
\end{lemma}
\begin{proof}
Consider a scalar regular Helmholtz solution $u$ that is even in $z$
and invariant under $(x,y)\mapsto(-x,-y)$, and set
\begin{equation}\label{ct:debye}
 E=\nabla\times(xu)=\nabla u\times x,
 \qquad H=\frac{\nabla\times E}{i\omega\mu_0}.
\end{equation}
Since $\nabla\cdot E=0$ and $(\Delta+k_0^2)E=0$, these fields
satisfy both vacuum Maxwell equations. They have precisely the
electric-wall and rotation symmetries just stated. Their scalar
spherical-harmonic expansion contains only even $m$ and even $l$;
the $l=0$ term gives zero in \eqref{ct:debye}. Thus finite truncations
are regular TE fields of the required kind.

The full tangential scalar two-jets can first be prescribed at
$p_1,\ldots,p_N$. To see this without assuming a Runge theorem,
write $r_t=(x,y)$ and use the entire scalar solutions
\[
 u_\xi(r_t,z)=\cos(\xi\cdot r_t)
            \cos\bigl(\sqrt{k_0^2-|\xi|^2}\,z\bigr),
 \qquad |\xi|<k_0.
\]
If a linear functional on those finitely many two-jets annihilates
every $u_\xi$, its value is an exponential polynomial in $\xi$,
vanishing on the real open disk. Its entire continuation therefore
vanishes identically. It is the Fourier transform of the symmetrized
finite distribution of derivatives of point masses supported at
$p_j$ and $-p_j$. These support points are all distinct, so uniqueness
of the Fourier transform forces every coefficient of the original
jet functional to be zero. Finite-dimensional duality proves the
surjectivity of the scalar jet map.

For clarity, the resulting scalar jets really do prescribe the three
Maxwell jets independently. Rotate coordinates in the plane so that
one point is $(r,0,0)$ with $r>0$. Formula \eqref{ct:debye} gives
\begin{equation}\label{ct:jetmap}
 E_z=-r u_y,\qquad
 H_x=\frac{2u_x+r u_{xx}+k_0^2r u}{i\omega\mu_0},\qquad
 H_y=\frac{2u_y+r u_{xy}}{i\omega\mu_0}.
\end{equation}
Choose $u_y$ for $E_z$, then $u_{xy}$ for $H_y$, and $u_{xx}$
for $H_x$. This gives a surjective map at each point, hence at all
points simultaneously.

Each $u_\xi$ is a finite sum of plane waves with real wavevectors
of length $k_0$. Replace its point-supported angular measures by
smooth, symmetrized densities on the sphere; their fields and any
fixed finite set of derivatives converge on compact sets. Thus the
jet map of smooth symmetric scalar Herglotz fields is onto: choose
finitely many approximately interpolating columns close enough to
an invertible interpolation matrix. For each of these smooth fields,
truncate the spherical-harmonic expansion, preserving both
symmetries. Compact derivative convergence again preserves the
invertibility of that finite matrix. Invert it to obtain exact jets
using one finite angular band. Its Maxwell fields are finite regular
TE sums; their incoming spherical amplitudes have finite power.
The parity identities give \eqref{ct:partnerjets}.
\end{proof}

\begin{lemma}[Balancing the physical input Gram matrix]
\label{ct:gram}
For any finite collection of target jets covered by Lemma~\ref{ct:jets},
there are interpolants $v_1,\ldots,v_N$ in a common finite even-TE
band whose physical incoming Gram matrix is $\lambda I_N$ for some
$0<\lambda<\infty$. Consequently $g_j=v_j/\sqrt\lambda$ are
orthonormal physical incoming data. All $v_j$ retain their prescribed
jets.
\end{lemma}
\begin{proof}
Start with arbitrary interpolants $u_j$ and their positive
semidefinite incoming Gram matrix $G$. The space of finite even-TE
regular waves has unbounded dimension, whereas the jet map has
finite rank. Enlarge its finite band until its jet kernel contains
an $N$-dimensional subspace orthogonal, in physical incoming power,
to the span of the $u_j$. Choose $\lambda>\|G\|$.
In an orthonormal basis of that kernel subspace, a matrix square
root of $\lambda I-G$ supplies vectors $w_j$ with Gram matrix
$\lambda I-G$. They have zero prescribed jets and are orthogonal
to all $u_j$. Hence $v_j=u_j+w_j$ has the same jets as $u_j$ and
Gram matrix $G+(\lambda I-G)=\lambda I$.
\end{proof}

\subsection{Finite-rank diagonal edge circulation}

Choose distinct points $p_j=(L/2,y_j,0)$ on the interior of the
right edge of the square, with $-L/2<y_j<L/2$. Their partners
$-p_j$ lie on the left edge. Let $\ell_0=k_0^{-1}$.
By Lemmas~\ref{ct:jets}--\ref{ct:gram}, take interpolants with jets
\begin{equation}\label{ct:unitjets}
 E_z^{v_j}(p_i)=\frac{\sqrt{Z_0}}{\ell_0}\delta_{ij},\qquad
 H_t^{v_j}(p_i)=\frac{\widehat y}{\sqrt{Z_0}\ell_0}\delta_{ij},
 \qquad \langle v_i,v_j\rangle_{\rm in}=\lambda\delta_{ij}.
\end{equation}
Physical field units are implicit in the unit-power normalization
of this display. Its relevant product is exactly $1/\ell_0^2$.

For each fixed amplification $A>0$, Theorem~\ref{cd:wall-isolation}
can amplify every even TE order in this finite band by the same
factor $A\sqrt\lambda$, up to a common phase and arbitrarily small
compact derivative errors. Applied to the orthonormal inputs
$g_j=v_j/\sqrt\lambda$, its ideal core jets at $p_j$ are
\begin{equation}\label{ct:amplifiedjets}
 E_z(c;p_j)=\frac{A\sqrt{Z_0}}{\ell_0}c_j,\qquad
 H_t(c;p_j)=\frac{A}{\sqrt{Z_0}\ell_0}c_j\widehat y,
 \qquad c\in\mathbb C^N.
\end{equation}
The original radial-device background has zero plane flux exactly,
at every finite stage, by reflection symmetry. Compact derivative
approximation concerns its illumination only, before adding spheres.

For $a>0$ set $s=a\ell_0$ and $A=t/a$, with fixed $t>0$.
At each of $p_j$ and $-p_j$, put the electrostatic cross-profile of
Lemma~\ref{ct:profile}, with the local outward/tangent directions
$(\widehat x,\widehat y)$ on the right and
$(-\widehat x,-\widehat y)$ on the left. Use the jets
\eqref{ct:amplifiedjets}, and denote the sum of these $2N$ profiles
by $F_a(c;x,y)$. Thus $F_a$ is defined on the whole plane by
explicit functions; it is quadratic in $c$ and diagonal in the
coefficients $|c_j|^2$.

\begin{proposition}[Coherent local-model passage and absolute bypass]
\label{ct:model}
For each fixed finite $N$, the profiles just defined obey
\begin{equation}\label{ct:modellimits}
 \sup_{\|c\|=1}\left|\int_D F_a(c)\,dA-p_0\right|\longrightarrow0,
 \qquad
 \sup_{\|c\|=1}\left|\int_{\mathbb R^2\setminus D}|F_a(c)|\,dA-p_0\right|
       \longrightarrow0,
 \qquad p_0=\frac{\alpha t^2}{2\pi h}.
\end{equation}
Also $\int_{\mathbb R^2}F_a(c)\,dA=0$ exactly. The geometric spheres
associated with these profiles have radius $\rho a\ell_0$, lie
strictly above the plane, are disjoint for sufficiently small $a$,
and preserve the rotation by $\pi$ symmetry. Their contrasts remain
in the fixed ordinary dielectric interval.
\end{proposition}
\begin{proof}
For one point, the product in Lemma~\ref{ct:profile} is
$q=|c_j|^2/\ell_0^2$, so its positive half-plane mass equals
$\alpha t^2|c_j|^2/(4\pi h)$. Its partner has the same mass:
both the local tangent and $H_t$ reverse at $-p_j$, leaving the
scalar product and the orientation of positive interior flux unchanged.
Summing gives $p_0\sum_j|c_j|^2$.

Choose disjoint fixed disks about the $2N$ edge points, avoiding
corners. Within each disk the square is exactly its interior
half-plane. The rescaled profile has an integrable envelope bounded
by a constant times $(1+\xi^2+\upsilon^2)^{-2}$, so its $L^1$ mass
outside its disk tends to zero. More precisely its tail outside
scaled radius $R$ is $O(R^{-2})$. On each disk retain only its own
profile. The $L^1$ difference between this truncated sum and $F_a$
tends to zero, uniformly for $\sum_j|c_j|^2=1$, since there are
finitely many centers. The retained profiles have the required
signs on the two sides. The inequality
$\bigl||u|-|v|\bigr|\leq|u-v|$ proves both limits, including the
absolute-value limit for arbitrary coherent $c$.
Oddness gives zero total signed integral for every individual
profile. Finally $h>\rho$ leaves a vacuum gap above the plane,
and the fixed distinct centers ensure disjointness when $a$ is small.
\end{proof}

\begin{remark}[Why conditioning of the interpolation is not a bypass loss]
\label{ct:conditioning}
The number $\lambda$ in Lemma~\ref{ct:gram} can be large and depends
on $N$ and the points. It is fixed before $a\downarrow0$ and is
absorbed into the common core gain $A\sqrt\lambda$. The incoming
data remain orthonormal. Thus the model's passage and bypass
matrices are both $p_0 I_N$ in physical input coordinates, rather
than matrices whose ratio deteriorates with an interpolation
condition number. This is a finite-dimensional statement and does
not supply a bound on the perturbed Maxwell Green operator.
\end{remark}

\subsection{The precise physical estimate still required}

For each $a$, the finite-band control theorem permits choosing a
finite radial background with vacuum core large enough that its
unperturbed fields approximate \eqref{ct:amplifiedjets} and any
prescribed finite number of derivatives as accurately as desired
on a fixed neighborhood of all the edge points. The target gain
$t\sqrt\lambda/a$ is finite for each $a$. This diagonal choice is
legitimate for illumination. Add the $2N$ actual dielectric spheres
to that background, and let $S_{z,a}(c)$ denote the plane flux of
the resulting exact total scattering field for the same orthonormal
incoming inputs. A background approximation theorem alone does
not estimate this new field.

\begin{proposition}[Conditional global completion estimate]
\label{ct:completion}
Fix $0<\tau<1$ and $0<\eta<\delta$. Choose $t$ so that the constant
$p_0$ of \eqref{ct:modellimits} lies strictly between $\eta$ and
$\delta$. Suppose that for each fixed $N$ one can choose the finite
radial backgrounds and sphere sizes above so that the actual
physical scattering fields have legitimate integrable plane fluxes
and satisfy
\begin{equation}\label{ct:missingestimate}
 \sup_{\|c\|=1}
 \|S_{z,a}(c)-F_a(c)\|_{L^1(\mathbb R^2)}\longrightarrow0.
\end{equation}
Take the selected output map to be the full unitary scattering map
of each finite lossless dielectric. Then for sufficiently small $a$
the span of those $N$ physical incoming data is counted under
Definition~\ref{pr:count}, with the same fixed $\tau,\eta,\delta$.
Consequently \emph{if} \eqref{ct:missingestimate} can be established
for every finite $N$, the unrestricted finiteness target is false
for this one admissible fixed threshold tuple.
\end{proposition}
\begin{proof}
Orthonormality gives input power $\|c\|^2$; unitarity gives
$\|Tc\|^2=\|c\|^2\geq\tau\|c\|^2$.
Equations \eqref{ct:modellimits}--\eqref{ct:missingestimate} imply,
uniformly for unit $c$, that actual passage tends to $p_0$ and
actual absolute bypass tends to $p_0$. Their strict margins from
$\eta$ and $\delta$ prove the other two counting inequalities.
Homogeneity covers all $c$. For each member the sphere-to-plane
gap is positive, so it supplies a source-free vacuum neighborhood
of the section; its shrinking size is not a forbidden resource.
\end{proof}

\begin{remark}[The bridge discharged in the following sections]
\label{ct:gap}
The exact isolated-sphere electrostatic polarizability and finite-band
illumination control alone do not imply \eqref{ct:missingestimate}.
Three issues must be controlled together:
the small-inclusion expansion in a background whose resonant
amplification grows like $a^{-1}$, the source Green response of
unselected angular orders, and the absolute flux of all correction
fields across the entire plane, including the remote layers.
A finite inverse for each separate device would be insufficient unless
its dependence on that varying background is controlled.

The sphere volume is $O(a^3)$ and the amplified jet is $O(a^{-1})$.
Theorem~\ref{cl:remainder} turns the resulting scale
$a^3a^{-2}=a$ into an actual bounded-inverse and whole-plane remainder
estimate for an explicit parity reaction kernel.
Theorem~\ref{rg:physical-limit} identifies that kernel as the source
response of distant finite common stacks in the limit, controlling
all angular orders and the remote absolute-flux tails. Its inverse
stability step transfers the estimate to actual perturbed devices.
These two additional proofs, rather than incident gain or signed
power conservation alone, discharge \eqref{ct:missingestimate}.
The final fixed-threshold construction is Theorem~\ref{uc:counterexample}.
\end{remark}

\section{The small-inclusion limit for an explicit parity reaction kernel}
\label{cl:section}

We now discharge the small-inclusion and whole-plane error estimates
for a specific limiting core Green kernel. This is a theorem about
that explicit kernel. Its identification as the limit of physical
finite radial backgrounds, together with control of the remote
annulus, is proved separately in Theorem~\ref{rg:physical-limit}.
Neither step is inferred just from finite-band incident amplification;
their combination gives Theorem~\ref{uc:counterexample}.

The important point is self-consistency. Once an inclusion is introduced,
its induced field feeds back on the other inclusions and on the background;
simply adding prescribed dipole fields would omit that interaction. We solve
the inclusion equation for the explicit limiting kernel and estimate the
difference between the resulting plane flux and the desired edge profile in
an integral norm over the whole plane. The separate radial Green limit is
what connects this calculation to actual finite stacks.

\subsection{The exact kernel and elementary plane estimates}

Write $k=k_0$, $\Phi_k(x)=e^{ik|x|}/(4\pi|x|)$, and use the
dimensionless electric polarization $P=\chi E$, where
$\chi=\eps_r-1$. The free electric response is
\begin{equation}\label{cl:free}
 \mathcal K_0P=(k^2I+\nabla\nabla)\Phi_k*P
       =-\mathcal P P+\mathcal D P.
\end{equation}
Here $\mathcal P$ is the longitudinal orthogonal projection on
$L^2(\mathbb R^3;\mathbb C^3)$, whose Fourier multiplier is
$\xi\xi^T/|\xi|^2$. Thus $\mathcal P\geq0$ and
$\|\mathcal P\|=1$. The remainder $\mathcal D$ has a kernel
bounded by $C/|x|$ on every fixed bounded set. Outside the support
of $P$ the static kernel $-\mathcal P$ is bounded by $C/|x|^3$.
The magnetic response is
\begin{equation}\label{cl:magnetic}
 \mathcal HP(x)=\frac{\nabla\times\mathcal K_0P(x)}{i\omega\mu_0}
 =\frac{k^2}{i\omega\mu_0}
       \int\nabla\Phi_k(x-y)\times P(y)\,dy.
\end{equation}
Its kernel is bounded by $C(|x|^{-2}+|x|^{-1})$.

Let $R_z=\operatorname{diag}(1,1,-1)$ and define the electric-field
wall projections
\begin{equation}\label{cl:projections}
 \mathcal W E(x)=-R_zE(R_zx),\qquad
 \Pi_{\rm e}=\tfrac12(I+\mathcal W),\qquad
 \Pi_{\rm m}=\tfrac12(I-\mathcal W).
\end{equation}
The first range has electric-wall parity. The entire real kernel
\begin{equation}\label{cl:J}
 J(x)=(k^2I+\nabla\nabla)\frac{\sin(k|x|)}{4\pi|x|}
 =\frac{k^3}{16\pi^2}\int_{S^2}
       (I-\theta\theta^T)e^{ik\theta\cdot x}\,d\theta
\end{equation}
is the imaginary part of the free electric kernel. Set
\[
 \mathcal R_{\rm e}P=i\Pi_{\rm e}(J*P),\qquad
 \mathcal R_{\rm m}P=i\Pi_{\rm m}(J*P).
\]
For an actual core gain parameter $B>0$, define
\begin{equation}\label{cl:kernel}
 \mathcal K_BP=\mathcal K_0P
       +(B^2-1)\mathcal R_{\rm e}P
       +(B^{-2}-1)\mathcal R_{\rm m}P.
\end{equation}
All derivatives in these definitions are distributional where
necessary. Away from the source support the formulas are classical.
Both reaction fields are entire vacuum Maxwell electric fields;
their magnetic partners are their curls divided by $i\omega\mu_0$.
On $z=0$ the electric-wall reaction has zero tangential electric
field, and the opposite-wall reaction has zero tangential magnetic
field.

\begin{lemma}[Uniform local and far-field kernel bounds]
\label{cl:kernelbounds}
Fix a ball containing all source supports under consideration.
On each fixed observation ball, $\mathcal R_{\rm e}P$,
$\mathcal R_{\rm m}P$, and their magnetic partners, with any fixed
number of derivatives, are bounded by $C\|P\|_1$.
For $|x|=r$ outside a larger fixed ball, each has an expansion
\begin{equation}\label{cl:transverse}
 F(x)=\frac{e^{ikr}F_+(\widehat x)+e^{-ikr}F_-(\widehat x)}r
                +O(C\|P\|_1r^{-2}),\qquad
 F_\pm(\widehat x)\cdot\widehat x=0,
\end{equation}
with $\|F_\pm\|_\infty\leq C\|P\|_1$. The free electric and
magnetic responses have the same statement with $F_-=0$.
For the dynamic electric response $\mathcal D P$ the same leading
far-field statement holds. These estimates are uniform over all
$L^1$ polarizations in that fixed source ball.

If two such fields have amplitude bounds $M_1,M_2$ in this
statement, then on the measurement plane outside the fixed larger
disk
\begin{equation}\label{cl:tailproduct}
 |(F_1\times\overline{F_2})\cdot\widehat z|
        \leq C M_1M_2r^{-3},\qquad
 \int_{r>R}|(F_1\times\overline{F_2})\cdot\widehat z|\,dA
        \leq C M_1M_2/R.
\end{equation}
The same assertions apply to any fixed finite collection of regular
vacuum waves, with its coefficient norm replacing $\|P\|_1$.
\end{lemma}
\begin{proof}
The integral in \eqref{cl:J} gives all compact derivative bounds
directly, including after reflection. The reaction fields are
smooth spherical Herglotz fields. Their angular amplitudes and all
their derivatives are bounded by $C\|P\|_1$, since $y$ stays in
a fixed ball in the factor $e^{-ik\theta\cdot y}$.
Stationary phase at the two points $\theta=\pm\widehat x$ gives
\eqref{cl:transverse}, uniformly in direction. The factor
$I-\theta\theta^T$ makes the electric leading amplitudes
transverse. A curl gives the transverse magnetic leading
amplitudes and the same remainder order. Equivalently these
statements follow by differentiating the explicit sine kernel.

For the free responses, expand $|x-y|=r-\widehat x\cdot y+O(r^{-1})$
and the derivatives of $\Phi_k(x-y)$ uniformly for bounded $y$.
The electric leading matrix is
$k^2(I-\widehat x\widehat x^T)e^{ikr}/(4\pi r)$;
the magnetic leading vector is a cross product with $\widehat x$.
Both are transverse. The static subtraction is $O(\|P\|_1r^{-3})$,
so it does not change the dynamic leading terms.
On the plane, $\widehat x\cdot\widehat z=0$. The cross product
of two vectors transverse to $\widehat x$ is parallel to
$\widehat x$, even with complex coefficients. Consequently every
$r^{-2}$ leading contribution to the normal cross product is zero.
The remainders give \eqref{cl:tailproduct}, whose radial integral
is finite. Finite regular waves have the same transverse incoming
and outgoing expansions.
\end{proof}

\begin{lemma}[Small-source plane estimates]
\label{cl:planebounds}
Let $\Omega_a$ be the union of the $2N$ radius-$\rho a\ell_0$
balls from Proposition~\ref{ct:model}, where $N$ is fixed and
$a\downarrow0$. They lie at distances at least
$(h-\rho)a\ell_0$ from the plane, and $|\Omega_a|=O(a^3)$.
For $P\in L^2(\Omega_a)$, extended by zero, and a fixed plane
disk $K$ containing all their projections,
\begin{align}
 \|\mathcal P P\|_{L^1(\mathbb R^2)}
       &\leq C a^{-1}\|P\|_1,\label{cl:staticL1}\\
 \|\mathcal P P\|_{L^2(\mathbb R^2)}
       &\leq C a^{-1/2}\|P\|_2,\label{cl:staticL2}\\
 \|\mathcal D P\|_{L^1(K)}
       &\leq C\|P\|_1,\label{cl:dynamicL1}\\
 \|\mathcal K_0P\|_{L^2(K)}
       &\leq C a^{-1/2}\|P\|_2,\qquad
 \|\mathcal HP\|_{L^2(K)}
       \leq C a^{1/2}\|P\|_2.\label{cl:nearL2}
\end{align}
The constants are independent of $a$ and $P$.
\end{lemma}
\begin{proof}
For a source point $y$ at height $d\geq c a$,
\[
 \int_{\mathbb R^2}|(x,0)-y|^{-3}\,dx=2\pi/d,
 \qquad
 \int_{\mathbb R^2}|(x,0)-y|^{-6}\,dx=\pi/(2d^4).
\]
The first proves \eqref{cl:staticL1}. The second, integrated over
$\Omega_a$, bounds the squared Hilbert--Schmidt norm by
$C a^3a^{-4}=C a^{-1}$, proving \eqref{cl:staticL2}.
The planar integral of $|x-y|^{-1}$ over $K$ is uniformly bounded,
which proves \eqref{cl:dynamicL1}.

For the magnetic squared kernel, the $|x-y|^{-4}$ planar
integral is $\pi/d^2$, and the $|x-y|^{-2}$ integral over $K$
is $O(1+|\log d|)$. Its squared Hilbert--Schmidt norm is thus
$O(a)+O(a^3|\log a|)=O(a)$. The dynamic electric squared
kernel has Hilbert--Schmidt norm squared $O(a^3|\log a|)$.
Combine these with the static bound to obtain \eqref{cl:nearL2}.
\end{proof}

\subsection{Self-consistent inclusions and the complete plane remainder}

Fix the interpolants $v_j$, their number $\lambda$, the physical
incoming basis $g_j$, and the geometry from
Lemmas~\ref{ct:jets}--\ref{ct:gram}. Let
$(E^v(c),H^v(c))$ be the finite regular electric-wall field
$\sum_jc_jv_j$. For fixed $t>0$ put
\begin{equation}\label{cl:scales}
 A_a=t/a,\qquad B_a=\sqrt\lambda A_a,\qquad
 (E^{\rm bg}_a,H^{\rm bg}_a)=A_a(E^v(c),H^v(c)),\qquad
 \chi_a=(\eps_p-1)\mathbf1_{\Omega_a}.
\end{equation}
The distinction between $A_a$ and $B_a$ is necessary: $A_a$ is
the jet scale, whereas $B_a$ is the actual common core multiplier
on the orthonormal physical inputs $g_j$.

\begin{theorem}[Explicit-kernel small-inclusion remainder]
\label{cl:remainder}
For all sufficiently small $a$, the equation
\begin{equation}\label{cl:integralequation}
 P_a=\chi_a\bigl(E^{\rm bg}_a+\mathcal K_{B_a}P_a\bigr)
 \quad\hbox{in }L^2(\Omega_a)
\end{equation}
has a unique solution. Define the auxiliary total fields by
\[
 E_a=E^{\rm bg}_a+\mathcal K_{B_a}P_a,
 \qquad H_a=\frac{\nabla\times E_a}{i\omega\mu_0}.
\]
They solve Maxwell's equations with the actual sphere permittivities
locally and outside the spheres, with the feedback condition encoded
by \eqref{cl:kernel}. If $F_a(c)$ is the explicit cross-profile
of Proposition~\ref{ct:model}, then
\begin{equation}\label{cl:actualremainder}
 \left\|\tfrac12\operatorname{Re}(E_a\times\overline{H_a})
                \cdot\widehat z-F_a(c)\right\|_{L^1(\mathbb R^2)}
       \leq C a\|c\|^2.
\end{equation}
All constants may depend on the fixed $N$, points, interpolants,
$\lambda,t,k,\rho,h,\eps_p$, but not on $a$ or $c$.
The theorem does not normalize these auxiliary fields by their own
free-space incoming amplitude. Their use for physical unit-power
scattering requires the separate finite-background limit.
\end{theorem}
\begin{proof}
It suffices to prove estimates for $\|c\|=1$; linearity of the
fields then gives the stated quadratic dependence. Write
$s_a=\sqrt{\chi_a}$ and $u_a=s_aE_a$, so $P_a=s_au_a$.
Equation \eqref{cl:integralequation} becomes
\begin{equation}\label{cl:positiveblock}
 \bigl(I+s_a\mathcal P s_a-s_a\mathcal D s_a
 -(B_a^2-1)s_a\mathcal R_{\rm e}s_a
 -(B_a^{-2}-1)s_a\mathcal R_{\rm m}s_a\bigr)u_a
      =s_aE^{\rm bg}_a.
\end{equation}
The first two terms form a self-adjoint operator at least $I$,
so its inverse has norm at most one. A Schur estimate for the
$|x-y|^{-1}$ dynamic kernel on $\Omega_a$ is $O(a^2)$:
within one ball integrate $|x-y|^{-1}$ over a ball of radius
$O(a)$, and between distinct balls use their fixed separation.
The smooth reaction kernels have operator norms $O(a^3)$.
Since $B_a=O(a^{-1})$, the norm of the remaining perturbation
in \eqref{cl:positiveblock} is $O(a^2)+O(B_a^2a^3)=O(a)$.
A Neumann series after the positive inverse proves invertibility,
with inverse norm at most two for small $a$. In particular
\begin{equation}\label{cl:sourcebounds}
 \|P_a\|_2\leq C a^{1/2},\qquad \|P_a\|_1\leq C a^2.
\end{equation}
The equation and all its kernels commute with the rotation by
$\pi$ about $z$; the source and solution are in its invariant
sector. No unsupported odd-$m$ extension of a core kernel is used.

Let $P_a^0$ be constant on each sphere, with the isolated static
value
\begin{equation}\label{cl:leadingP}
 P_a^0\big|_{\Omega_{a,j}^{\pm}}
   =(\eps_p-1)\frac3{\eps_p+2}
       E^{\rm bg}_a(p_j^{\pm}),\qquad p_j^+=p_j, p_j^-=-p_j.
\end{equation}
These vectors are normal to the plane. For one isolated sphere
they solve the static equation exactly: the interior electric
field of its constant polarization is $-P_a^0/3$, so
$P_a^0=\chi(E^{\rm bg}_a-P_a^0/3)$.
The actual background differs from its value at $p_j^{\pm}$
by $O(A_aa)=O(1)$ throughout the corresponding sphere. Its
$L^2$ residual is $O(a^{3/2})$.
Static interaction between distinct spheres has operator norm
$O(a^3)$, because their mutual distances remain positive.
The dynamic and reaction perturbations on $P_a^0$ have norm
$O(a)\|P_a^0\|_2=O(a^{3/2})$ by the preceding bounds.
Applying the uniformly bounded inverse in \eqref{cl:positiveblock}
to this residual proves
\begin{equation}\label{cl:sourceerror}
 \|P_a-P_a^0\|_2\leq C a^{3/2},\qquad
 \|P_a-P_a^0\|_1\leq C a^3.
\end{equation}

It remains to estimate the whole plane, not merely a compact set.
Abbreviate the free response by $(E^f,H^f)$, and the two full
reaction responses, including their coefficients in
\eqref{cl:kernel}, by $(E^e,H^e)$ and $(E^m,H^m)$.
On the plane the wall identities give exactly
\begin{equation}\label{cl:fluxsplit}
 E_{a,t}=E^f_t+E^m_t,\qquad
 H_{a,t}=H^{\rm bg}_{a,t}+H^f_t+H^e_t.
\end{equation}
By Lemma~\ref{cl:kernelbounds} and \eqref{cl:sourcebounds}, the
opposite-wall reaction fields have compact and far-field amplitude
$O(a^2)$, while the wall reaction fields have amplitude
$O(B_a^2a^2)=O(1)$. The background fields have amplitude $O(A_a)$.

First take the cross product with $H^{\rm bg}_a$ in
\eqref{cl:fluxsplit}. Replacing the static free electric response
of $P_a$ by that of $P_a^0$ has plane $L^1$ error at most
$C a^{-1}\|P_a-P_a^0\|_1=O(a^2)$ by
\eqref{cl:staticL1}. Since the background is globally bounded by
$C A_a$, its flux error is $O(a)$. The dynamic free electric
response has $L^1$ norm $O(a^2)$ on a fixed disk, by
\eqref{cl:dynamicL1}; outside that disk the transverse cancellation
\eqref{cl:tailproduct} gives a flux bound
$O(A_a\|P_a\|_1)=O(a)$. The same compact bound and tail argument
apply to $E^m\times\overline{H^{\rm bg}_a}$.

The remaining static field of $P_a^0$ is exactly a sum of normal
dipoles, with the polarizabilities from Lemma~\ref{ct:profile}.
For each individual dipole, its tangential plane trace satisfies
\begin{equation}\label{cl:firstmoment}
 \int_{\mathbb R^2}|E^{0,j}_t(x)|\,dA\leq C a,
 \qquad
 \int_{\mathbb R^2}|x-p_j^{\pm}|\,|E^{0,j}_t(x)|\,dA
          \leq C a^2.
\end{equation}
These follow directly by scaling \eqref{ct:dipoletrace}; the
second radial integrand at infinity is $O(r^{-2})$ and is
integrable. A finite regular background has global Lipschitz
constant $C A_a$. Replacing its magnetic field in each such cross
product by $H^{\rm bg}_a(p_j^{\pm})$ therefore costs at most
$C A_a a^2=O(a)$. The resulting sum is exactly $F_a(c)$, including
the coefficients and signs in \eqref{ct:profileformula}.

We finally control all cross products with the two correction
magnetic fields in \eqref{cl:fluxsplit}. On a fixed disk,
\eqref{cl:nearL2} and \eqref{cl:sourcebounds} give
\[
 \|E^f\|_2\leq C,
 \qquad \|H^f\|_2\leq Ca,
 \qquad \|E^m\|_\infty\leq Ca^2,
 \qquad \|H^e\|_\infty\leq C.
\]
Thus the free self-cross product and the product
$E^m\times\overline{H^f}$ have $L^1$ norm $O(a)$.
For products with $H^e$, use
$\|\mathcal P P_a\|_{L^1}\leq C a^{-1}\|P_a\|_1=O(a)$,
$\|\mathcal D P_a\|_{L^1(K)}=O(a^2)$, and the bounded
opposite-wall reaction, obtaining another $O(a)$ bound.
Outside the disk, \eqref{cl:tailproduct} applies to these products
with amplitude pairs $(a^2,a^2)$ or $(a^2,1)$; both give $O(a)$
or smaller. All normal products are therefore integrable, and
their sum proves \eqref{cl:actualremainder}.
\end{proof}

\begin{remark}[What has been discharged]
\label{cl:scope}
For the explicit kernel \eqref{cl:kernel}, the sufficient plane
remainder in Proposition~\ref{ct:completion} is now a conclusion,
not an assumption. The proof uses the uniformly positive static
block, includes every coherent input, and estimates the full
absolute plane flux. Theorem~\ref{rg:physical-limit} supplies the
separate physical sequence: its core source Green kernels converge
to \eqref{cl:kernel}, and its remote-annulus and exterior plane-flux
contributions tend to zero at each fixed $a$.
The order is fixed $a$ first, remote radius second, then a diagonal
sequence with $a\downarrow0$. Theorem~\ref{uc:counterexample}
combines these independently proved limits into finite ordinary
devices with the original physical incoming normalization.
\end{remark}

\section{An actual radial Green limit with whole-plane flux convergence}
\label{rg:section}

This section proves a source-response and whole-plane convergence
theorem for finite ordinary dielectric stacks. The gain is fixed while
the stack radius tends to infinity. A later diagonal choice may select
that radius after the gain and the inclusion geometry. This order
avoids assuming a uniform resolvent bound over unrelated devices.

Earlier transfer estimates control finitely many incident partial waves.
Inserted inclusions, however, generate sources whose response contains all
angular orders and can affect the plane far from the square. To complete
the physical argument we must control that entire source response, including
the remote layers, rather than just the selected incident modes. The proof
first identifies the limiting source kernel at fixed gain, then bounds the
angular tails and the field in the layers, and finally proves convergence of
the absolute-flux error over the full measurement plane.

\subsection{The common stack and its source coefficient}

Fix $1<q<\sqrt{\eps_+}$ and an integer $M\geq1$, and put
\begin{equation}\label{rg:stack}
 A=q^M,\quad d_A=\frac{M\pi}{2}(1+q^{-1}),\quad
 R=2\pi n,\quad X=R+d_A.
\end{equation}
Radii in the radial equations below are dimensionless, $x=kr$.
Starting at $R$, place $M$ high--low quarter-wave pairs: index $q$
for length $\pi/(2q)$, followed by index one for length $\pi/2$.
The core and exterior are vacuum. Every member has finite support,
real scalar permittivity in $[1,q^2]$, and vacuum permeability.
The reference transfers, with the angular term removed, are
\begin{equation}\label{rg:reference}
 U_{\rm TE}^0=(-1)^M\operatorname{diag}(A,A^{-1}),\qquad
 U_{\rm TM}^0=(-1)^M\operatorname{diag}(A^{-1},A).
\end{equation}
For each fixed angular order, the actual transfers tend to these
matrices as $n\to\infty$, by the integral equation for their
first-order systems: the omitted angular coefficients are
$O(l(l+1)/R^2)$ on an interval of fixed length $d_A$.

Write $\nu=l(l+1)$, $\psi_l(x)=xj_l(x)$, $\chi_l(x)=xy_l(x)$, and
\begin{equation}\label{rg:F}
 F_l(x)=
 \begin{pmatrix}\psi_l&\chi_l\\\psi_l'&\chi_l'\end{pmatrix},
 \qquad \det F_l(x)=1.
\end{equation}
Use the continuous state $(u,u')$ for TE and
$(u,\eps_r^{-1}u')$ for TM. They agree in the vacuum regions.
If $U_l$ is the actual transfer from $R$ to $X$, set
\[
 M_l=F_l(X)^{-1}U_lF_l(R)=
       \begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
All these matrices are real with determinant one.

\begin{lemma}[Exact source coefficient]\label{rg:coefficient}
The outgoing radial solution normalized to $\psi_l+i\chi_l$
in the exterior has core continuation
$z_l=\alpha_l\psi_l+\beta_l\chi_l$, where
\begin{align}
 \alpha_l&=d-ib,&\beta_l&=-c+ia,\nonumber\\
 \gamma_l:=\alpha_l/\beta_l
   &=\frac{-cd-ab-i}{a^2+c^2},&
 \operatorname{Im}\gamma_l&=-\frac1{a^2+c^2}.
 \label{rg:gamma}
\end{align}
In particular $\beta_l\ne0$ and
\begin{equation}\label{rg:gammabound}
 |\gamma_l|\leq\|M_l\|^2,\qquad
 |1/\beta_l|^2=-\operatorname{Im}\gamma_l=|g_l|^2,
\end{equation}
where $g_l$ is the physical incoming-to-core multiplier.
The reduced core Green function with derivative jump $+1$ is
\begin{equation}\label{rg:scalarGreen}
 G_l(x,y)=\psi_l(x_<)\chi_l(x_>)
                     +\gamma_l\psi_l(x)\psi_l(y).
\end{equation}
For free outgoing vacuum $\gamma_l=-i$.
\end{lemma}
\begin{proof}
The exterior coefficient vector is $(1,i)^T$, hence the core
coefficient vector is $M_l^{-1}(1,i)^T=(d-ib,-c+ia)^T$.
Division and $ad-bc=1$ give \eqref{rg:gamma}.
The row norm giving $|\alpha_l|$ is at most $\|M_l^{-1}\|$,
which equals $\|M_l\|$ for a real determinant-one $2$ by $2$
matrix. Also $|\beta_l|=|M_le_1|\geq\|M_l\|^{-1}$.
The exterior incoming coefficient of the origin-normalized
regular solution is $(a+ic)/2$, giving the physical multiplier
$g_l=1/(a+ic)$ and \eqref{rg:gammabound}.
Finally $W(\psi_l,z_l)=\beta_l$, so the Green function
$\psi_l(x_<)z_l(x_>)/\beta_l$ has the asserted jump.
The weighted TM derivative equals the ordinary derivative in
the core. The real part of $\gamma_l$ is not controlled by
incoming gain alone; the full transfer is used here.
\end{proof}

\subsection{Uniform angular tails at fixed gain}

\begin{lemma}[Low and intermediate orders]\label{rg:lowmiddle}
Fix $0<c_0<1$. Uniformly in the low range $\nu\leq c_0^2R^2$,
\begin{equation}\label{rg:low}
 |\gamma_l|\leq B_A:=
 \frac{16}{(1-c_0^2)^2}\exp(2C_0d_A),\qquad
 C_0=q^2+c_0^2+1.
\end{equation}
Every partial stack transfer in that range has norm at most
$\exp(C_0d_A)$. For sufficiently large $R$, in the intermediate
range $c_0^2R^2<\nu\leq q^2X^2$,
\begin{equation}\label{rg:middle}
 |\gamma_l|\leq C_F^4\exp(4h_qR+8q^2d_A),\quad
 C_F=4(1+2q),\quad h_q=2+2q\log(4q).
\end{equation}
Partial transfers in this range have norm at most
$\exp(4q^2d_A)$.
\end{lemma}
\begin{proof}
For $\xi_l=\psi_l+i\chi_l$ the outgoing energy
\[
 {\cal E}(x)=|\xi_l'|^2+(1-\nu/x^2)|\xi_l|^2
\]
satisfies $\mathcal E'=2\nu x^{-3}|\xi_l|^2\geq0$ and
$\mathcal E(\infty)=2$. Thus, for $x\geq R$ in the low range,
$\|F_l(x)\|,\|F_l(x)^{-1}\|\leq2/\sqrt{1-c_0^2}$.
The TE generator is
$\left(\begin{smallmatrix}0&1\\\nu/x^2-\eps_r&0\end{smallmatrix}\right)$;
the TM generator is
$\left(\begin{smallmatrix}0&\eps_r\\
\nu/(\eps_rx^2)-1&0\end{smallmatrix}\right)$.
Their norms are at most $C_0$. The transfer estimate and
\eqref{rg:gammabound} prove \eqref{rg:low}.

For the intermediate estimate use the finite Hankel polynomial
\[
 \xi_l(x)=(-i)^{l+1}e^{ix}
  \sum_{s=0}^l i^s\frac{(l+s)!}{s!(l-s)!2^s}x^{-s}.
\]
If $a_l=(2l-1)!!$, reversal of its coefficients gives
\[
 \frac{a_{l-t}^{\rm coeff}}{a_l}
 =\frac{2^t}{t!}\prod_{j=0}^{t-1}\frac{l-j}{2l-j}
 \leq\frac1{t!}.
\]
Consequently
\[
 |\xi_l(x)|\leq a_lx^{-l}e^x,\qquad
 |\xi_l'(x)|\leq(1+l/x)a_lx^{-l}e^x.
\]
For large $R$, $X\leq2R$ and $l\leq2qR$. At $R$ and $X$
these inequalities, and $a_l\leq(2l)^l$, give
$\|F_l\|,\|F_l^{-1}\|\leq C_Fe^{h_qR}$.
Both generators have norm at most $4q^2$ on the stack.
Combining these bounds proves \eqref{rg:middle}.
\end{proof}

\begin{lemma}[Barrier-order source estimate]\label{rg:barrier}
For $\nu>q^2X^2$ let
\[
 \gamma_*=\frac{1+\sqrt{1+4(\nu-R^2)}}2,\qquad
 \theta_q=\sqrt{1-q^{-2}}.
\]
Then the outgoing core load $h=z_l'(R)/z_l(R)$ has
$\operatorname{Re}h\leq0$, and
\begin{align}
 |\gamma_l|&\leq
   \frac{|\chi_l'(R)|}{\psi_l'(R)}
       +\frac{|\chi_l(R)|}{\psi_l(R)},\label{rg:loadbound}\\
 \psi_l(R)&\geq\frac{R^{l+1}}{(2l+1)!!}
       \exp\left[-\frac{R^2}{2(l+\gamma_*+2)}\right].
       \label{rg:psilower}
\end{align}
For fixed $s<R$, and sufficiently large $R$,
\begin{equation}\label{rg:hightail}
 |\gamma_l|\psi_l(s)^2
 \leq C_q\exp\left[\left(1+\frac1{q(1+\theta_q)}\right)R\right]
       \frac{s^{2l+2}}{(2l+1)R^{2l+1}},\qquad
 C_q=1+\frac{1+2/q}{\theta_q}.
\end{equation}
Every fixed polynomial angular weight may be included in the
sum of the right side over this range, and that sum tends to
zero faster than every inverse power of $R$.
\end{lemma}
\begin{proof}
The exact positive-coefficient identity
\begin{equation}\label{rg:hankelpositive}
 |\xi_l(x)|^2=
 \sum_{s=0}^l\frac{(l+s)!}{(l-s)!}
                \frac{\binom{2s}{s}}{4^s}x^{-2s}
\end{equation}
implies $\operatorname{Re}(\xi_l'\overline{\xi_l})\leq0$.
For completeness, if $f=|\xi_l|^2$, the radial equation gives
$f'''+4(1-\nu/x^2)f'+4\nu x^{-3}f=0$.
Substitution of the finite even inverse-power polynomial yields
$c_0=1$ and
$c_{s+1}=(2s+1)[\nu-s(s+1)]c_s/[2(s+1)]$,
which proves \eqref{rg:hankelpositive}.

In the barrier stack the derivative of
$\operatorname{Re}(p\overline u)$ is
$|p|^2+(\nu/x^2-\eps_r)|u|^2>0$ for TE, and
$\eps_r|p|^2+(\nu/(\eps_rx^2)-1)|u|^2>0$ for TM.
At $X$ its value is nonpositive by \eqref{rg:hankelpositive}.
Its value at every inner point is therefore nonpositive.
The conserved nonzero imaginary Wronskian excludes $u=0$,
so $\operatorname{Re}h\leq0$.

The regular solution is positive and increasing up to $R$.
For $y=x\psi_l'/\psi_l$, the Riccati equation is
$xy'=\nu-x^2+y-y^2$. Comparison with its constant lower
barrier $\gamma_*$ gives $y\geq\gamma_*$ on $(0,R]$;
comparison with $l+1$ gives $y\leq l+1$.
Solving the load equation gives
\[
 \gamma_l=\frac{\chi_l'-h\chi_l}{h\psi_l-\psi_l'}.
\]
Since $\psi_l,\psi_l'>0$ and $\operatorname{Re}h\leq0$,
$|h\psi_l-\psi_l'|^2\geq
 |h|^2\psi_l^2+(\psi_l')^2$.
This proves \eqref{rg:loadbound}.

Put $v=\psi_l/x^{l+1}$.
Then $(x^{2l+2}v')'=-x^{2l+2}v$.
The Riccati bound gives
$v(t)/v(x)\leq(x/t)^{l+1-\gamma_*}$ for $0<t<x\leq R$.
Integration yields $-v'(x)/v(x)\leq x/(l+\gamma_*+2)$.
Its integral, using $v(0)=1/(2l+1)!!$, proves
\eqref{rg:psilower}. Also
$\psi_l(s)\leq s^{l+1}/(2l+1)!!$ in this interval.
Combine these estimates with the Hankel bounds in the preceding
proof, $\gamma_*\geq\theta_ql$, and $R/l\leq2/q$.
The factor from the derivative term is at most
$(1+2/q)/\theta_q$, and the exponential from
\eqref{rg:psilower} is at most
$\exp[R/(q(1+\theta_q))]$. This gives
\eqref{rg:hightail}. Here $l\geq qR+O(1)$, so the factor
$(s/R)^{2l}$ dominates that exponential and every fixed
polynomial weight.
\end{proof}

\subsection{The limiting Maxwell source kernel}

Let $\mathcal K_R$ be the actual electric response to polarization
$P=\chi E$ in the radial background, with the convention
$e^{-i\omega t}$. The free kernel is
$\mathcal K_0(x,y)=(k^2I+\nabla\nabla)\Phi_k(x-y)$,
where $\Phi_k(x)=e^{ik|x|}/(4\pi|x|)$. Define
\begin{align}
 {\cal J}(x,y)&=\operatorname{Im}{\cal K}_0(x,y)
  =\frac{k^3}{16\pi^2}\int_{S^2}
       (I-dd^T)e^{ikd\cdot(x-y)}\,dS(d),\label{rg:J}\\
 {\cal J}_\pm(x,y)&=\tfrac12[{\cal J}(x,y)\pm{\cal J}(x,-y)].
 \label{rg:Jpm}
\end{align}
These are the projections onto componentwise even and odd
electric fields under $x\mapsto-x$.

\begin{theorem}[Compact smooth source-kernel limit]
\label{rg:local}
For each fixed $A=q^M$, on every fixed compact core product,
\begin{equation}\label{rg:kernellimit}
 {\cal K}_R-{\cal K}_0\longrightarrow
 i\bigl[(A^2-1){\cal J}_+
                  +(A^{-2}-1){\cal J}_-\bigr]
\end{equation}
with every fixed number of derivatives. The limiting reaction
kernel derivative of total order $s$ has operator norm at most
$(A^2-1)k^{3+s}/(4\pi)$.
On fields invariant under rotation by $\pi$ about $z$,
$\mathcal J_+$ is electric-wall and $\mathcal J_-$ is magnetic-wall.
Thus \eqref{rg:kernellimit} equals the reaction part of
\eqref{cl:kernel}, with $B=A$, on that invariant sector.
\end{theorem}
\begin{proof}
For fixed $l$, at $R=2\pi n$ the two columns of $F_l(R)$
converge to the regular sine--cosine parity basis.
The exterior outgoing state has a common factor
$e^{iX}(-i)^{l+1}$, which cancels in $\alpha_l/\beta_l$.
Substitution of \eqref{rg:reference} gives
\[
 \gamma_l^{\rm TE}\to
 \begin{cases}-iA^2&l\ \text{even},\\-iA^{-2}&l\ \text{odd},
 \end{cases}\qquad
 \gamma_l^{\rm TM}\to
 \begin{cases}-iA^{-2}&l\ \text{even},\\-iA^2&l\ \text{odd}.
 \end{cases}
\]
No exterior phase padding is needed.

On a fixed compact ball the regular TE and TM vector waves
and their derivatives are bounded by a fixed polynomial in $l$
times $s^{l+1}/(2l+1)!!$, after harmless enlargement of $s$.
This follows directly from the power series for $j_l$;
the addition theorem and its differentiated form bound the
angular factors by fixed powers of $l$. Low orders are finite.
The uniform bound \eqref{rg:low}, the factorial decay against
\eqref{rg:middle} for $l\geq cR$, and
\eqref{rg:hightail} justify termwise limits with every fixed
number of derivatives in the reaction series.

To check normalization, the free electric dyadic multipole
coefficients are $ik^3$ on the regular--outgoing TE and TM
products. Dividing the actual outgoing continuation by its
Wronskian changes its regular--regular coefficient to
$-k^3\gamma_l$. The reaction coefficient is therefore
$-k^3(\gamma_l+i)$. The regular-wave completeness identity is
$\mathcal J=k^3\sum(M_{lm}\overline{M_{lm}}+
N_{lm}\overline{N_{lm}})$, equivalently obtained by expanding
the Herglotz integral \eqref{rg:J}. TE electric parity is
$(-1)^l$ and TM electric parity is $(-1)^{l+1}$, which gives
\eqref{rg:kernellimit}.

Each derivative of \eqref{rg:J} is bounded by
$k^{3+s}/(4\pi)$. When expressed in $\mathcal J(x,y)$ and
$\mathcal J(x,-y)$, the absolute values of the two coefficients
in \eqref{rg:kernellimit} sum to $A^2-1$, proving the bound.
Finally let $R_z=\operatorname{diag}(1,1,-1)$.
Rotation invariance gives
$E(-x)=-R_zE(R_zx)$, so componentwise inversion equals the
wall involution \eqref{cl:projections} on this sector.
\end{proof}

\subsection{Source-normalized bounds throughout the remote layers}

\begin{lemma}[Uniform radial-state sums]\label{rg:states}
Fix a compact source ball and a gain $A$. For polarizations in
that ball with bounded $L^2$ norm, the outgoing source response
has uniformly bounded sums of its radial-state magnitudes,
with every fixed polynomial angular weight, throughout
$R\leq x<\infty$. The constants may depend on the gain and
source ball, but not on sufficiently large $R$.
\end{lemma}
\begin{proof}
Choose a fixed dimensionless $S\geq1$ slightly beyond the source
support. Cauchy--Schwarz and the regular-wave power series bound
each source moment by
\begin{equation}\label{rg:moments}
 |f_{lm}|\leq C\|P\|_2(l+1)^b
                   \frac{S^{l+1}}{(2l+1)!!}.
\end{equation}
Here a fixed $b$, for example $b=4$, suffices before adding
the desired angular weights. For all sufficiently large $l$
the right side can instead be bounded by
$C'\|P\|_2(l+1)^b\psi_l(S)$, by the positive regular-series
lower bound. This intermediate bound is used only at large
orders; it is not asserted at possible low-order zeros of
$\psi_l(S)$. Finitely many exceptions in \eqref{rg:moments}
are absorbed into its constant.

Outside the source the normalized radial factor is
$w_l=\chi_l+\gamma_l\psi_l$ in the core, continued by its
actual layer equation. In the barrier range the exact
Wronskian cancellation gives
\begin{equation}\label{rg:wcancellation}
 w_l(R)=\frac1{h\psi_l(R)-\psi_l'(R)},\qquad
 p_l(R)=\frac{h}{h\psi_l(R)-\psi_l'(R)}.
\end{equation}
Therefore $|w_l(R)|\leq1/\psi_l'(R)$ and
$|p_l(R)|\leq1/\psi_l(R)$.
Write $u'=\eps_rp$, $p'=Vu$ in the TM barrier, where
$V=\nu/(\eps_rx^2)-1>0$; for TE the first coefficient is one
and $V=\nu/x^2-\eps_r>0$. The proof of
Lemma~\ref{rg:barrier} gave
$\operatorname{Re}(p\overline u)\leq0$ throughout this stack.
Consequently
\[
 (|u|^2)'=2\eps_r\operatorname{Re}(p\overline u)\leq0,\qquad
 (|p|^2)'=2V\operatorname{Re}(u\overline p)\leq0
\]
for TM, with coefficient one in the first equation for TE.
Both states are continuous across every interface.
Together with \eqref{rg:psilower} this proves, on the entire
annulus,
\begin{equation}\label{rg:barrierstates}
 |f_{lm}|(|u_l|+|p_l|)
 \leq C\|P\|_2(l+1)^b e^{C_q'R}(S/R)^{l+1}.
\end{equation}
The sum over $l\geq qR+O(1)$ decays faster than every inverse
power of $R$, including arbitrary fixed polynomial weights.
No large-order transfer estimate of the form
$\exp(Cl^2/R^2)$ is being used.

For low orders, \eqref{rg:low} and the bounded partial
transfers give $|f_{lm}|(|u_l|+|p_l|)\leq C_A|f_{lm}|$.
For intermediate orders the analogous bound is
$e^{C_AR}|f_{lm}|$ by \eqref{rg:middle}.
The latter weighted sum is $O(e^{-cR\log R})$ by
\eqref{rg:moments}, since $l\geq c_0R+O(1)$.
This proves the uniform annulus assertion.

It also proves the exterior assertion, including all turning
points. By \eqref{rg:hankelpositive}, $|\xi_l(x)|$ decreases
to one. Moreover
\[
 (|\xi_l'|^2)'=
       2(\nu/x^2-1)\operatorname{Re}(\xi_l\overline{\xi_l'}),
\]
so $|\xi_l'|$ decreases up to $\sqrt\nu$ and then increases
to one. Thus, for all $x\geq X$,
\[
 |\xi_l(x)|\leq|\xi_l(X)|,\qquad
 |\xi_l'(x)|\leq\max\{|\xi_l'(X)|,1\}
              \leq\max\{|\xi_l'(X)|,|\xi_l(X)|\}.
\]
Multiply by the actual exterior outgoing coefficient.
The exterior states are bounded by the annular endpoint states.
This proves the lemma without requiring a far-field expansion
uniform in uncontrolled angular order.
\end{proof}

\begin{corollary}[Absolute annulus and exterior flux]
\label{rg:remote}
Add a fixed finite-band incident family and its radial-background
scattering field, with bounded physical incident coefficients.
For its sum with the source response of Lemma~\ref{rg:states},
\begin{equation}\label{rg:radialtangential}
 |E_{\rm tan}|+|H_{\rm tan}|\leq C/r,\qquad
 |E_{\rm rad}|+|H_{\rm rad}|\leq C/r^2,\qquad r\geq R/k .
\end{equation}
The labels refer to spheres centered at the origin.
The absolute normal plane flux over the stack annulus is
$O(d_A/R^2)$ and over the exterior is $O(1/R)$.
\end{corollary}
\begin{proof}
Tangential vector-wave components are constants times $u/r$
or $p/r$, and radial components are constants times
$\sqrt\nu\,u/r^2$, with a bounded $\eps_r^{-1}$ factor where
appropriate. The angular factors have polynomial sup-norm
bounds. Lemma~\ref{rg:states} gives \eqref{rg:radialtangential}.
The finitely many background orders satisfy the same bounds
by the fixed-order transfer limit in the annulus and bounded
incoming and outgoing coefficients in the exterior.
On $z=0$ the spherical radial direction lies in the plane.
Two sphere-tangential vectors have a radial cross product,
whose normal component is zero. Thus only radial--tangential
products contribute and $|S_z|\leq C/r^3$.
Integrate over the annulus and exterior. Interface circles
have plane measure zero.
\end{proof}

\subsection{The whole-plane physical limit}

\begin{theorem}[Source and dielectric whole-plane limit]
\label{rg:physical-limit}
Fix $A=q^M$, a compact region $K$ at positive distance from
$z=0$, and a finite-dimensional finite-band incident family.
Use a common phase adjustment so that its radial-background
fields converge on compact sets to their limiting core fields.
Suppose $P_R\to P$ in $L^2(K)$, uniformly on that finite
input family. Form the total fields by adding the actual
radial-background response to $P_R$. Define their limiting
fields using \eqref{rg:kernellimit} and $P$. Then the normal
plane fluxes are integrable and
\begin{equation}\label{rg:L1}
 \sup_{\|c\|=1}\|S_{z,R}(c)-S_{z,\infty}(c)\|_{L^1(\mathbb R^2)}
          \longrightarrow0 .
\end{equation}

Furthermore, let $\chi$ be a fixed bounded contrast supported
in $K$. If the limiting volume equation
\begin{equation}\label{rg:volume}
 P=\chi(E_\infty^{\rm bg}+{\cal K}_\infty P)
\end{equation}
has a bounded inverse on $L^2(K)$ (or on its invariant
rotation sector), then for all sufficiently large $R$ the
actual radial-background volume equation has a bounded
inverse, its solutions converge to $P$, and \eqref{rg:L1}
holds for the actual scattering fields of the radial layers
plus that dielectric perturbation. Their original physical
incoming normalization is retained.
\end{theorem}
\begin{proof}
The positive source--plane distance and
Theorem~\ref{rg:local} give uniform field convergence on every
fixed plane disk, including the magnetic fields obtained by
curl. It remains to control the growing vacuum-core part of
the plane.

Split its reaction series at $\nu=c_0^2R^2$. Low-order
coefficients $(\gamma_l+i)f_{lm}$ have uniformly bounded
factorial tails by \eqref{rg:low} and \eqref{rg:moments}.
The associated Herglotz densities are therefore uniformly
bounded in every fixed smooth angular norm, although their
cutoff depends on $R$. Their tangential fields are $O(1/r)$
and their radial fields $O(1/r^2)$ uniformly in $R$.
For an elementary verification, express the angular integral
in polar coordinates about the observation direction and
integrate once in $t=\cos\theta$. This gives the first
bound. The radial amplitude vanishes at both endpoints by
transversality, so a second integration gives the second.
The azimuthally averaged smooth amplitude has bounded
endpoint derivatives, as follows from its even local Taylor
expansion in $\sin\theta$; uniform $C^4$ control suffices.
The magnetic angular density is the direction crossed
with the electric density, divided by $Z_0$, and has the same
properties. The free compact-source response and the fixed
finite-band background satisfy these bounds outside a fixed
source ball as well. Their combined absolute plane-flux tail
beyond radius $B$ is $O(1/B)$, uniformly in $R$.

The remaining reaction field is negligible uniformly on
$B\leq r\leq R/k$, where $B$ is fixed beyond twice the source
ball. In the intermediate range, \eqref{rg:middle} contributes
at most $e^{CR}$, the source moments have factorial decay
with $l\geq cR$, and the observation factors and first
derivatives have polynomial bounds. For example the integral
representation of $j_l$ gives $|j_l|,|j_l'|\leq1$;
inverse-radius factors are harmless on $r\geq B$.
Thus this weighted field sum is $O(e^{-cR\log R})$.
For barrier orders, combine \eqref{rg:loadbound} and
\eqref{rg:psilower} with the regular upper bounds at $S$
and at any $0<x\leq R$ to obtain
\[
 |\gamma_l|\psi_l(S)\psi_l(x)
 \leq C e^{C_q'R}\frac{R}{2l+1}(S/R)^{l+1}.
\]
The bound $0<x\psi_l'/\psi_l\leq l+1$ supplies the
corresponding derivative estimates. The angular factors add
fixed polynomial weights, so these sums too are
$O(e^{-cR\log R})$. The free regular coefficient $i$ in
$\gamma_l+i$ is smaller. The high-order electric and magnetic
reaction fields are therefore $o(R^{-m})$ for every fixed
$m$ on the growing core annulus. Their self-flux and their
cross-flux with the bounded low-order fields have integral
$o(1)$ even after multiplication by its $O(R^2)$ area.

Corollary~\ref{rg:remote} handles the remaining plane.
Consequently
\[
 \limsup_{R\to\infty}\int_{r>B}|S_{z,R}|\,dA\leq C/B.
\]
The limiting free-plus-Herglotz field has the same tail.
Compact convergence, followed by $B\to\infty$, proves
\eqref{rg:L1}. The field estimates are linear and uniform on
bounded source sets; the quadratic flux inequality then makes
the conclusion uniform on every coherent unit input in the
fixed finite-dimensional family.

For the final assertion, the singular free-volume kernel is
identical for all $R$; only its smooth reaction part varies.
Theorem~\ref{rg:local} therefore implies
\[
 \|\chi({\cal K}_R-{\cal K}_\infty)\|_{L^2(K)\to L^2(K)}
       \longrightarrow0.
\]
The inverse perturbation identity applied to
$I-\chi{\cal K}_\infty$ gives invertibility for large $R$
and convergence of the actual source solutions in $L^2(K)$.
The source version of the theorem applies to these solutions.
Uniqueness of outgoing scattering for each finite positive
lossless dielectric identifies the volume solution with the
physical scattering field.
\end{proof}

\begin{remark}[Quantifiers for the small-inclusion construction]
\label{rg:diagonal}
For every fixed inclusion size $a$ and fixed gain $B_a$, the
preceding theorem is applied first. The radius can then be
chosen large enough for any prescribed plane-flux error.
There is no claim of a radius bound uniform in $a$.
To realize the actual gain $B_a=\sqrt\lambda\,t/a$ in
\eqref{cl:scales} using one fixed index $q$, take
$a_M=t\sqrt\lambda/q^M$. Then $B_{a_M}=q^M$ exactly and
$a_M\downarrow0$. The inverse and remainder theorem
\ref{cl:remainder} applies along this sequence. All finite
devices still have scalar permittivity between one and
$\eps_+$, finite support, and a positive vacuum gap at the
section plane for each member.
\end{remark}

\section{Disproof of the unrestricted fixed-section channel bound}
\label{uc:section}

The construction in this section exploits the distinction between power
crossing a chosen square and power delivered to a receiver on its far side.
Near an edge, a circulating field can cross into the square and return
outside it.  The positive contribution inside the square counts as passage;
the return flow contributes to absolute bypass.  The definition permits this
provided both are within their prescribed thresholds.  Selecting the complete
outgoing scattering map also counts reflected radiation in the output power.

The construction makes this picture work simultaneously for any prescribed
finite number of coherent input directions.  Small dielectric spheres near
paired edges produce localized circulation.  A distant radial stack amplifies
the incident fields that drive them, compensating for their shrinking size.
The stack and spheres are ordinary finite dielectrics; their size and number
of layers may depend on the requested dimension.  A uniform estimate for all
superpositions, including interference terms and the whole measurement plane,
connects this picture to the actual Maxwell fields.

The unrestricted target quantifies over all fixed passage and bypass
thresholds in Definition~\ref{pr:count}. The following counterexample
uses a permitted range of those thresholds. It does not address the
different question obtained by requiring $\delta\leq\eta$, or by
restricting the selected outputs to a specified receiving hemisphere.

\begin{theorem}[Arbitrarily large counted subspaces at fixed thresholds]
\label{uc:counterexample}
Fix $k_0>0$, $\eps_+>1$, $L>0$, $0<\tau<1$, and
$0<\eta<\delta$. For every positive integer $N$ there is a finite,
piecewise smooth, real scalar dielectric with
$1\leq\eps_r\leq\eps_+$, vacuum exterior, and no interior sources,
whose physical incoming space contains an $N$-dimensional counted
subspace through the same square
$D=(-L/2,L/2)^2\times\{0\}$. The selected outgoing map is its
complete scattering map. In particular, every vector in this subspace
has unit power throughput relative to its incident power, passage at
least $\eta$ times that power, and absolute bypass at most $\delta$
times that power. All plane fluxes are integrable.

Consequently the unrestricted finiteness assertion in
Conjecture~\ref{pr:channel-target}, and hence its stronger area bound,
is false. The frequency, material interval, square and thresholds
are common to the whole sequence of devices.
\end{theorem}
The strict inequality $\eta<\delta$ leaves room to choose an intermediate
power $p_0$: in the limiting construction the passage and absolute bypass
both approach $p_0$ for every unit input in the counted subspace.  The proof
then chooses a finite device close enough to this limit to satisfy both
inequalities.  Since the complete lossless scattering map preserves incident
power, the throughput condition holds for every $\tau<1$.  This does not
require that power leaving on a particular side be collected by a receiver.

The order of limits matters.  For each requested dimension, first choose
the independent incident data; then increase the stack gain while shrinking
the spheres; finally take the stack radius large enough to approximate the
limiting Green kernel for that particular choice.  No single device or
uniform radius is claimed to work for all dimensions at once.

\begin{proof}
Choose once and for all an index $1<q<\sqrt{\eps_+}$, a sphere
permittivity $1<\eps_p\leq\eps_+$, and constants $h>\rho>0$.
Choose $p_0\in(\eta,\delta)$ and then $t>0$ so that
$\alpha t^2/(2\pi h)=p_0$, where
$\alpha=4\pi\rho^3(\eps_p-1)/(\eps_p+2)>0$.
These choices do not depend on $N$.

Fix $N$. Lemmas~\ref{ct:jets}--\ref{ct:gram} supply $N$ distinct
right-edge points and their left-edge partners, a finite band of
regular electric-wall TE interpolants $v_j$, and $\lambda>0$ such
that $g_j=v_j/\sqrt\lambda$ are orthonormal physical incoming data
with the prescribed independent jets. Let
\[
 B_M=q^M,\qquad a_M=t\sqrt\lambda/B_M,\qquad \ell_0=k_0^{-1}.
\]
Thus $a_M\to0$ and the actual common core gain $B_M$ produces the
jet multiplier $A_M=B_M/\sqrt\lambda=t/a_M$.
Place the $2N$ radius-$\rho a_M\ell_0$ spheres at height
$h a_M\ell_0$ above the chosen edge points. For large $M$ they are
disjoint, lie strictly above the plane, and remain inside a fixed
ball. Their arrangement is invariant under rotation by $\pi$ about
the $z$ axis.

For each such $M$, Theorem~\ref{cl:remainder} proves invertibility
of the actual inclusion volume equation for the explicit limiting
background kernel with gain $B_M$. It gives, uniformly for
$c\in\mathbb C^N$ with $\|c\|=1$,
\[
 \|S_{z,M}^{\infty}(c)-F_{a_M}(c)\|_{L^1(\mathbb R^2)}
       \leq C_N a_M.
\]
The constant is independent of $M$ once $N$ and its interpolants
are fixed. This estimate includes the self-consistent polarization,
all source angular orders, all coherent cross terms, and the entire
measurement plane.

Now hold $M$ fixed. Take a common radial stack of $M$ high-low
quarter-wave pairs, with indices $q$ and one, starting at
dimensionless radius $R=2\pi n$. The physical radius is $R/k_0$.
Theorem~\ref{rg:physical-limit} proves both convergence of its
source Green kernel to that used above and convergence in whole-plane
$L^1$ of the resulting \emph{actual perturbed-device} fluxes, uniformly
on this finite input space. Inverse stability supplies the actual
dielectric polarizations, not arbitrary imposed dipole sources.
Choose a sufficiently large finite integer $n=n(M,N)$ so that
\[
 \sup_{\|c\|=1}
 \|S_{z,M}^{\rm phys}(c)-S_{z,M}^{\infty}(c)\|_1<a_M.
\]
One harmless common phase in the incident normalization does not
affect flux or orthonormality. This order of choices requires no
radius estimate uniform in $M$ or $N$.

Combining the last two estimates with Proposition~\ref{ct:model}
gives uniformly on the unit sphere of $\mathbb C^N$
\[
 P_D^{\rm phys}(c)\longrightarrow p_0,\qquad
 \int_{\mathbb R^2\setminus D}|S_{z,M}^{\rm phys}(c)|\,dA
       \longrightarrow p_0 .
\]
Here the absolute-value conclusion uses
$\bigl||f|-|g|\bigr|\leq|f-g|$, so cancellation between distinct
inputs or between distant parts of the plane is not substituted for
the bypass condition. Choose a finite $M$ large enough that both
errors are less than
$\tfrac12\min\{p_0-\eta,\delta-p_0\}$.

The resulting medium consists only of finitely many concentric
ordinary dielectric shells and the separated ordinary dielectric
spheres. It is compactly supported and piecewise smooth. The
volume-equation inverse just proved gives its well-posed response
for the prescribed illumination. Equivalently, outgoing uniqueness
for this finite positive dielectric follows from the imaginary
Green identity, outgoing Rellich theorem and interface unique
continuation; the exterior zero field propagates through the finite
smooth interfaces. The volume solution defines a bounded physical
scattering map on transverse angular $L^2$ inputs. Choose as
$\mathcal H_{\rm in}$ the closed subspace generated by the finite regular
TE inputs used here, and keep the complete angular outgoing space.
On every finite TE input, the exact lossless power identity is
$\|Sa\|^2=\|a\|^2$. Continuity extends it to the closed input space.
That space is a Hilbert space, since transversality and the chosen
subspace are closed in angular $L^2$. Thus the actual restricted
scattering map $T=S|_{\mathcal H_{\rm in}}$ satisfies $T^*T=I$ and
includes every outgoing radiation channel. No surjectivity assertion
is needed.

Set $W=\operatorname{span}\{g_1,\ldots,g_N\}$. Its dimension is
$N$ and input power is $\|c\|^2$. For unit $c$ the preceding
strict margins prove the passage and bypass inequalities, while
$\|Tc\|^2=1\geq\tau$ proves throughput. Quadratic homogeneity
extends them to every $c$, including zero. The spheres leave a
positive vacuum gap around $\overline D$ for each individual
device; the remote shells lie outside that neighborhood. The
proved plane-tail bounds give legitimate integrable fluxes even
where the plane intersects remote interfaces, whose circles have
zero plane measure. All admissibility conditions are satisfied.
Since $N$ was arbitrary with the displayed fixed parameters,
no finite device-independent count can hold there.
\end{proof}

\begin{remark}[Scope and physical mechanism]\label{uc:scope}
The flux near each sphere circulates across a sharp edge of the
measurement square: its positive interior contribution is paired
with an exterior return of the same limiting magnitude. This is
allowed by the frozen definition, which does not require the
square to be a sole connection or the selected output to lie
above it. The construction uses the strict allowance $\delta>\eta$;
it does not refute a reformulated claim with smaller bypass or
additional output restrictions. In particular the resource-controlled
theorems requiring $\delta<\eta\tau$ retain their stated scope.
The total support, common core amplification, interface count and
inverse minimum feature size grow along the construction. None is
a bounded resource in Conjecture~\ref{pr:channel-target}.
The proof is analytic. Its complete physical construction and the
same-device passivity identity are formalized in the endpoint listed
in Section~\ref{ver:lean}; no finite-element simulation is claimed.
\end{remark}

\clearpage
\appendix
\section{Verification, scope, and separate verdicts}
\label{ver:section}

\subsection{What was checked}
The hotspot, channel, and counterexample tracks used disjoint source-file
ownership. A different research agent reviewed each track's key arguments,
and the coordinator checked their equations and scope. The review found and
corrected the direction of the bound on the real parts of the outgoing
Dirichlet-to-Neumann multipliers, and made explicit the derivative
asymptotic used in the radial angular-momentum obstruction. These are
recorded in the review files and Git history. This is independent checking
within an AI-assisted investigation, not independent human peer review or
a substitute for the separate Lean checks described below.

The proofs use standard Hilbert-space spectral theory, Lax--Milgram,
Fredholm theory, Sobolev compactness and local elliptic estimates. The
scalar scattering proof supplies its own outgoing uniqueness and
material-Runge argument. Its elementary Bessel/Hankel facts can be checked
against the Wronskian identities and large-order formulas in
\cite{dlmf}. None of these background facts is a substitute for a
Maxwell-to-operator bridge in the channel problem.

The reproducible script \texttt{scripts/verify.py} checks the exact pair
model, passive reciprocal perturbations, the angular monodromy, radial
Bragg matching, the conical projection identities, and local evanescent
flux. Its fifteen diagnostic groups use fixed seed $140014$ where
random perturbations are needed.  The additional modal groups check
the exact sphere determinant against its rational exponential form,
the first asymptotic coefficient and nine high-$Q$ dipole poles,
and the constant-lifting cancellation through exponent one.
The newest groups integrate the actual TE/TM radial systems for the
growing-stack construction with step refinement, check the exact
real-frequency dynamic-kernel bound, and independently integrate the
conjugated angular generator through each layer of the identity loop.
The last calculation includes both actual TE and TM interaction matrices.
Another group computes source reaction coefficients from the actual
regular/irregular transfer matrices of a common finite stack and checks
their paired large-radius limit.
They do not certify global channel
synthesis or the continuous error bounds used in the proofs.
All matrix tests use singular values or Hermitian eigenvalues, not tests
of randomly selected coherent inputs. Random numbers choose one fully
specified perturbation matrix; its full norm and all-subspace certificate
are then evaluated. Floating-point residuals support consistency of the
analytic proofs; they are not interval-certified error estimates.

\begin{table}[ht]
\centering
\caption{Exact resonator-model diagnostic family, $J_j=10^{-j}$ and
$\gamma_j=J_j$. This is not a Maxwell device simulation.}
\label{ver:model-table}
\begin{tabular}{@{}rrrrr@{}}\toprule
$N$ & $\min J_j$ & $\sigma_{\min}(T)$ & maximum model energy & narrowest FWHM\\\midrule
2 & $10^{-2}$ & $1$ & $10^2$ & $2.82843\,10^{-2}$\\
4 & $10^{-4}$ & $1$ & $10^4$ & $2.82843\,10^{-4}$\\
8 & $10^{-8}$ & $1$ & $10^8$ & $2.82843\,10^{-8}$\\\bottomrule
\end{tabular}
\end{table}
The ideal model's energy Gram matrix is $\operatorname{diag}(J_j^{-1})$
and its internal exchange-current Gram matrix is $I$; common detuning is
zero. For weighted, purely Hamiltonian perturbations of norm $\rho=0.01$,
Theorem~\ref{cx:n-model} bounds transmission-operator error by
$0.0100713$. This is below $1-\sqrt{0.9}$, so it certifies transmission
above $90\%$ in the perturbed model for every coherent vector. The
reproduced smallest powers are approximately $0.999961$, $0.999959$, and
$0.999949$. Model power-balance and full-unitarity residuals are below
$10^{-14}$ in the reported run.

The local evanescent example has an analytically exact section Gram matrix
$I_8$. Direct integration of its explicit trigonometric fields with
$33$, $65$ and $129$ transverse quadrature points gives operator errors
below $10^{-14}$. This refines quadrature of a local analytic formula; it
is not a domain, port, or material-mesh convergence study. The Bragg
diagnostic uses $q=2$, $k_0=1$, $x_0\simeq2.74370727$ and material upper
bound below $4.266$. For $M=0,2,4,8$ its core amplitude squared is
approximately $8$, $115.292$, $1824.323$, $464888.834$, while reflection
power remains one. These tests check normalization and exact matching,
not an increasing transmission count.

No numerical simulation of the analytic physical $N$-channel family in
Theorem~\ref{uc:counterexample} was performed. Therefore numerical
Maxwell transmission singular values, section-flux matrices, absolute
bypass, weakest physical coupling, and relative model-reduction errors
for $N=2,4,8$ are \emph{unavailable}, not zero. Their fields in the
machine-readable record are null. No rounded-hotspot scattering mesh was
computed; that theorem rests on the analytic existence and convergence
proof, which is nonconstructive in its illumination cost and rounding
scale. The supplied notes' claims about earlier finite-dimensional Lean
checks were not rerun. A new formalization is described below, with its
own source, pinned dependencies, successful compilation, and axiom audit.

\subsection{Lean verification and its precise boundary}
\label{ver:lean}
The formalization uses Lean~4.19.0 with mathlib pinned to
\begin{center}\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.\end{center}
The source tree contains actual Lebesgue spaces, weak derivatives,
compact test functions, distributional Maxwell equations, outgoing
Green kernels and physical incoming and outgoing amplitudes.  The
existence theorems below construct these objects; their missing
analytic assertions are not supplied as project axioms.

\subsubsection*{Unrestricted power channels}
The endpoint in \texttt{FullChannelExactPassiveWitness.lean},
\texttt{unrestricted\_exact\_passive}, takes only the fixed
positive frequency, ordinary dielectric ceiling, square side,
$0<\eta<\delta$, $0<\tau<1$, and finite dimension $N$.
It constructs the actual finite shell-and-sphere material and an
orthonormal physical incoming family.  The counted space has dimension
$N$.  Its complete outgoing field, signed passage and whole-plane
absolute bypass satisfy the stated inequalities for every coherent
input, with the required flux integrability.  The volume operator is
proved invertible, and an actual bounded scattering map on transverse
angular inputs is identified with the counted fields. Its restriction
to the closed physical TE incoming Hilbert space satisfies $T^*T=I$,
with complete outgoing radiation selected. This adjoint identity is
attached to the same material and scattering map inside the exact
physical witness. The corollary that no uniform finite count
exists uses this constructed witness.  No result for $\delta\leq\eta$
or for receiving-only output is asserted.

\subsubsection*{Normalized modal hotspots}
The endpoint \texttt{Packet06FinalAffineModal.lean},
\texttt{exists\_physical\_modal\_hotspots}, has no sharp-mode, excitation,
regularity, collar or peak hypothesis.  Its device certificate retains
the literal nested material law and smooth interfaces, compact support,
the actual complex volume kernel, reciprocal normalization one,
the outgoing Maxwell field, and a genuine simple pole observed in the
transported selected sector.  All finite observation balls are
disjoint, their projections lie in the requested patch, and actual
continuous one-sided maxima lie on the prescribed affine plane.  The same
selected index retains open low collars and compact connected full
half-amplitude components inside the balls.
The material ceiling is the literal $\varepsilon_+>1$, and the
observation balls have strict diameter below $\ell$. The construction
uses an exact proper spatial frame and translation for every unit plane
normal. Its spectral and physical transports are explicitly identified:
the observed pole belongs to the same final material, support radius
and actual normalized mode as the hotspots. The pole is simple in the
transported selected sector; ambient rank-one simplicity is not asserted.
The general electric-field identification theorem equates the potential
representative used for the hotspots with the global outgoing field
almost everywhere.

\subsubsection*{Physical modal volumes}
The endpoint \texttt{Packet06StrongAffineVolumePaper.lean},
\texttt{exists\_\allowbreak strong\_\allowbreak affine\_\allowbreak volume\_\allowbreak family}, constructs one common
actual family for arbitrary finite $N$ in a prescribed affine-plane
patch. It retains the literal dielectric ceiling, smooth three-value
material, exact target real frequency, quality, normalization, outgoing
behavior and the same selected-sector observed pole. Its closed
observation balls are disjoint, project into the patch and have strict
diameter below the requested length. The actual open collars are retained.
The public wrapper instantiates the complete core construction at
$K=\sqrt{\varepsilon_+}$; the separately checked scalar identity
$K^2=\varepsilon_+$ gives the literal pointwise permittivity ceiling.

For each weighted maximum, the same continuous phase representatives
are certified against the actual field on a strictly larger closed ball
before any maximum is chosen. These certificates survive dilation and
the full spatial frame. The intrinsicness theorem proves that replacing
them with any other such actual representatives leaves every smaller-ball
trace value and the maximum unchanged, including at tangential interface
contact. This strengthens the earlier small-ball-only predicates, which
did not themselves justify that physical interpretation. The maximum
uses the permittivity of the same material side at interfaces, and its
reciprocal tends to zero. At these same selected weighted maxima, each
tip has a fixed Cartesian component along a strictly increasing
subsequence whose complex directional volume tends to zero. The exact
normalized dilation factor is included in the proof.

\subsubsection*{Driven finite-device hotspots}
The endpoint \texttt{Packet07DrivenPlaneFinal.lean},
\texttt{plane\_final}, constructs a prescribed-frequency
family in an arbitrary affine-plane patch, with one smooth transverse Herglotz illumination of physical
incoming power one.  The same actual electric and magnetic fields
satisfy weak Maxwell and outgoing scattered-field limits.  The material
is binary, obeys the prescribed positive permittivity ceiling, has
bounded support and vacuum exterior, and has smooth boundary and
exactly $2N$ nonempty disjoint connected lobes.  Disjoint closed observation balls have the prescribed
strict diameter, and their projections and the support projection lie
in the planar patch.  For every finite list of thresholds, all
sufficiently late members have simultaneous attained maxima and
compact connected half-amplitude regions inside the balls.  The
maximizers themselves are not required to lie in the plane, in agreement
with Theorem~\ref{hs:three-packing}.
The exported Maxwell identity also yields actual $H(\operatorname{curl})$
fields on every bounded open region, with almost-everywhere equality
to those same electric and magnetic fields; local square integrability
of $E$, $H$ and $\varepsilon E$ is proved through the physical placement.

\subsubsection*{Proof and build audit}
These endpoints are assembled from the actual global representation,
source-response identification, sphere spectral branch, nonzero conical
excitation, normalized continuation, regional scalar transmission
estimates and finite physical collar covers.  The angular coefficient
step uses a quantitative annular pairing; it does not assert analytic
continuation of the intrinsic coefficient.  The collar proof derives
its mixed derivatives from the regional weak equation before using
them in the localized forcing.  It does not assume the unknown second
derivatives on an outer cutoff annulus.

Independent source review and separate direct-compiler builds accompany
each accepted batch. The public entry point \texttt{OQ14Closure.lean}
imports the channel, modal, volume and driven endpoints and prints their
axiom dependencies. Exact ordered module lists, source and object hashes,
compiler logs and reviews are retained under \texttt{checkpoints/}.
Stage~116 contains 1586 incremental modules and 6001 standard-only
reports beyond the earlier release. These are audit counts, not a measure
of mathematical completeness.

The aggregate project build passed 2171 modules and 10946 inline
axiom reports. It excludes cached project objects, retaining earlier fresh
objects only after source, log and object hash authentication. It records
14 historical linter warnings in four old modules; all new accepted
batches have no diagnostics. A separate matching-stage audit checks every
kernel-safe declaration owned by these project modules, including private
and unprinted declarations: 23697 declarations passed. Unsafe executable
compiler implementations are listed separately; the axiom collector does
not filter dependencies of any checked declaration. This audit therefore
covers more than the explicitly printed theorem reports.

Lean and package objects remain trusted dependencies. Compiler executable
hashes, the pinned mathlib revision and the audit tools are recorded, but
this is not a from-source rebuild of Lean or mathlib. These checks establish
the formal statements under that trusted environment; the manuscript-to-
theorem correspondence is a separate source review.

The only permitted logical axioms are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.  No admitted proof,
project-specific mathematical axiom or numerical experiment replaces
any step of the formal endpoint chains.  The frozen earlier 5238-report
release and its detailed batch history remain available as historical
evidence; their earlier coverage limitations are superseded only where
the new explicit endpoints discharge them.

\subsection{Stricter questions outside the quantified targets}
\label{ver:gaps}
The unrestricted assertion has been disproved in
Theorem~\ref{uc:counterexample} for every $\delta>\eta>0$ with full
scattering output. The following resource estimates describe stronger
restricted finiteness questions and the routes leading to that disproof.
For a restricted channel proof, Theorem~\ref{ch:fulloutput} controls the
complete physical output error after all feedback. What is missing is
a uniform estimate of the effective transmission directions with no
uncontrolled field-resource factor. A bound on $B_*$ on the counted
subspaces would suffice for finiteness in the stated collar class, but
the Bragg construction shows why external passivity cannot supply a
general input-to-field bound. It does not rule out a sharper global
argument using radiative accessibility, through-power and bypass together.
Theorem~\ref{ca:localpackets} proves that local Maxwell equations and
whole-plane coherent bypass control alone cannot supply the required
restriction. The minimal abstract target is
the uniform finite-rank approximation in Remark~\ref{ch:missing};
its area scaling is an additional requirement.
Corollary~\ref{nr:channelcount} supplies a physical uniform resource
bound when total dielectric volume is sufficiently small, without a
support-diameter bound. That additional volume restriction is absent
from the primary target. Theorem~\ref{cg:stack-count} separately gives
an area bound in any prescribed finite angular band for the growing
radial-stack construction: opposite-parity gains cancel in signed
passage, even while local field energy diverges on large physical
subspaces. Modes above the prescribed band remain outside that bound.
Theorem~\ref{cn:radial-bypass} now excludes arbitrary high angular
degeneracy in a centered homogeneous core, even with unlimited exterior
resonant amplification and both polarizations. It leaves mixed angular
orders and structured cores outside its scope.

The earlier disproof criterion in Remark~\ref{cx:missing-bridge} specifies a quantitative
alternative: a power-normalized Maxwell compression close to a unitary
at one common frequency, plus the full physical flux inequality and
absolute-bypass certificate on every coherent vector. Resonant algebra
proves that weak coupling alone is not an obstruction, but it gives
neither simultaneous bounded-index synthesis nor a relative error
estimate for finite dielectric structures.
Theorem~\ref{cn:local-synthesis} does provide actual bounded-index
radial controls for small independent changes of finitely many complex
core amplitudes. Its explicitly retained local range is not a global
reachability or absolute-bypass theorem.
Theorem~\ref{cc:global-control} now supplies approximate global
reachability for every fixed finite set of TE orders, using amplified
angular perturbations in distant positive-index layers. The complex core
gains can be independently prescribed up to common phase.
Theorem~\ref{cd:paired-control} also controls the paired TM transfers,
and Theorem~\ref{cd:wall-isolation} amplifies one reflection sector while
suppressing its opposite in a fixed $C_2$-even band. It does not estimate
the response to a newly added inclusion or unselected angular orders.
Separately,
Theorem~\ref{cb:count} bounds counted dimension for any entire propagating
Herglotz family using only its absolute bypass, without a gain bound.
Corollary~\ref{cb:finitecore} transfers this obstruction to actual devices
with a sufficiently large vacuum core at each fixed finite angular band.
Its radius threshold may depend on the band. Thus neither result controls
nearby material or arbitrary simultaneous growth of angular band and
radius. Nearby material is essential to the subsequent counterexample.
Theorem~\ref{cp:rank} demonstrates why it is essential: actual
finite positive dielectrics can have arbitrary coherent passage rank
and unit total throughput when bypass is omitted. Section~\ref{ct:section}
constructs a local edge-circulation profile with equal passage and return,
and exact finite-band jets with orthonormal physical inputs. Its
Proposition~\ref{ct:completion} states the sufficient whole-plane $L^1$
Maxwell remainder. Theorem~\ref{cl:remainder} proves the self-consistent
small-inclusion estimate for the explicit limiting kernel, and
Theorem~\ref{rg:physical-limit} proves the all-order physical Green limit
and whole-plane convergence for finite radial backgrounds.
Theorem~\ref{uc:counterexample} combines them in the required order
to disprove unrestricted finiteness for every fixed $\delta>\eta>0$.
The selected output is the full scattering map; no claim is made here
for stronger bypass thresholds or a prescribed receiving hemisphere.

For hotspots, Theorem~\ref{hs:three-packing} supplies the finite-device
driven construction directly, using conical points rather than an
extrusion approximation. Its neighborhood projections lie in the
prescribed planar patch; it does not require the rounded maxima to lie
exactly in that plane. The separate modal construction now closes the
modal bridge: Theorem~\ref{ms:modal-packing} produces one high-$Q$
resonance with a finite nonzero reciprocal residue norm, all singular
coefficients nonzero, and smooth rounded peaks with actual maxima in the
plane patch. The insertion contrast may depend on $N$, within the same
fixed material bounds. The surrounding resonator's support is unrestricted.

\subsection{Separate scientific verdicts}
\label{ver:verdicts}
\begin{longtable}{@{}p{.28\textwidth}p{.18\textwidth}p{.47\textwidth}@{}}
\toprule Target & Status & Exact conclusion\\\midrule\endfirsthead
\toprule Target & Status & Exact conclusion\\\midrule\endhead
Driven, invariant 2D electric hotspots & PROVED & Theorem~\ref{hs:packing}: any finite number in any open patch, one physical unit-power-per-length illumination, fixed ordinary contrast and frequency, smooth rounded binary interfaces.\\[3pt]
Driven finite 3D point hotspots & PROVED & Theorem~\ref{hs:three-packing}: one finite-power illumination, fixed small positive contrast, $2N$ smooth finite inclusions, disjoint 3D peak neighborhoods projecting into the prescribed patch.\\[3pt]
Modal hotspot packing & PROVED & Theorem~\ref{ms:modal-packing}: one genuine normalized QNM, arbitrary finite peak count and quality factor, fixed real frequency and common ordinary bounds, actual maxima in the plane patch. Reciprocal residue normalization is explicit.\\[3pt]
Scalar electric Helmholtz waves & OPEN here & The hotspot construction uses $u=H_z$ and in-plane vector $E$; it is not a singular scalar-electric-field example. Restricted scalar slab results do not settle OQ14.\\[3pt]
Full vector, unrestricted fixed-section finiteness and area law & DISPROVED & Theorem~\ref{uc:counterexample}: arbitrary counted dimension at every fixed $\delta>\eta>0$, with the complete scattering map selected as output and common ordinary bounds. Stricter regimes remain separate.\\[3pt]
Resource-controlled vector channels & PROVED / CONDITIONAL & Explicit finite-rank, count, average-resource and essential-norm results hold under the listed hypotheses. Uniform area scaling requires uniform additional resources.\\[3pt]
Ordinary dielectrics & PROVED scoped results & Driven and modal hotspot constructions and Bragg/local-flux obstructions use common positive ordinary bounds. None uses ENZ.\\[3pt]
Common positive lower bound below one & DISPROVED unrestricted count & Any such class admitting the scalar interval $[1,\eps_+]$ contains the counterexample of Theorem~\ref{uc:counterexample}. No ENZ limit is needed.\\[3pt]
Shape-varying, ENZ, ideal guides & Excluded from primary target & The prior report supplies a qualified broader counterexample. Its varying lower bound and section shape are retained; this manuscript does not promote it or independently certify its entire construction.\\[3pt]
Real symmetric positive anisotropy & PROVED local extension & Corollary~\ref{ch:anisotropy} extends the local resource theorem. Tensor classes admitting the scalar examples inherit both hotspot constructions and the unrestricted channel counterexample; stricter channel regimes are not settled.\\[3pt]
Fixed total support & OPEN here & The growing-support Bragg sequence does not refute this more restricted problem.\\
Operator and Maxwell formalization & LEAN VERIFIED endpoints & Section~\ref{ver:lean} identifies the actual unrestricted-channel, arbitrary-plane modal and driven hotspot, and common arbitrary-plane modal-volume existence chains, with matching aggregate and all-safe-declaration audits.\\
\bottomrule
\end{longtable}

\subsection{Build and provenance}
The canonical source is \texttt{manuscript/main.tex} and its included
sections. The documented build is \texttt{python scripts/build.py}
with Tectonic~0.17.0, followed or preceded by
\texttt{python scripts/verify.py}. Tectonic runs the required bibliography
and reference passes. The build script rejects unresolved final-pass
citations, references and overfull boxes. Rendered pages are inspected
separately; compilation never counts as mathematical verification.
The build manifest records the source revision, working-tree state, engine,
source hashes and PDF hash. The saved manuscript snapshot and its
provenance are described in \texttt{paper/README.md}. The historical
release record separately identifies its clean-checkout build and formal
audit. These records do not establish independent human review.

\clearpage
\bibliographystyle{plain}
\bibliography{references}
\end{document}